\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=26mm,vmargin=25mm,headheight=15pt]{geometry}
\usepackage{microtype,xcolor,enumitem,booktabs,longtable,array,fancyhdr}
\definecolor{ink}{HTML}{193F54}\definecolor{sea}{HTML}{07675D}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdftitle={Strong Hilbert representations of orthomodular lattices},pdfauthor={Joaquim Reizi Higuchi}]{hyperref}
\setlist{itemsep=3pt,topsep=5pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]\newtheorem{lemma}[theorem]{Lemma}\newtheorem{proposition}[theorem]{Proposition}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}\newtheorem{remark}[theorem]{Remark}\newtheorem*{criterion}{The discrete criterion}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\N}{\mathbb N}\newcommand{\Q}{\mathbb Q}\newcommand{\Lh}{\mathcal L}

\newcommand{\pSevenANN}{\mathbb N}
\newcommand{\pSevenAZZ}{\mathbb Z}
\newcommand{\pSevenAFF}{\mathbb F}
\newcommand{\pSevenAbb}{\mathbf b}

\newcommand{\pSevenARows}{\mathcal R}

\newcommand{\pSevenAim}{\mathrm{ran}}
\newcommand{\pSevenAcs}{\overline{\operatorname{span}}}

\newcommand{\pSevenASub}{\operatorname{Sub}}
\newcommand{\pSevenAcl}{\overline}
\newcommand{\pSevenAgrade}{\mathsf{Grid}}
\newcommand{\pSevenAwt}{\operatorname{wt}}
\newcommand{\pSevenAeps}{\varepsilon}

\newcommand{\pSevenAdi}{\mathrm i}

\newcommand{\pSevenAdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\pSevenMZ}{\mathbb Z}
\newcommand{\pSevenMSig}{\Sigma^1_1}
\newcommand{\pSevenMPiC}{\Pi^1_1}

\newcommand{\pSevenMhit}{\mathsf{hit}}
\newcommand{\pSevenMstart}{\mathsf{start}}

\newcommand{\pSevenMdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\pSevenMU}{\mathcal U}

\newcommand{\pSevenLZZ}{\mathbb Z}
\newcommand{\pSevenLdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\pSevenLAAra}{\mathbb A}
\newcommand{\pSevenLPlanes}{\mathcal P}
\newcommand{\pSevenLPrj}{\operatorname{Proj}}
\newcommand{\pSevenLsig}{\Sigma^1_1}
\newcommand{\pSevenLRhy}{\mathcal R}
\newcommand{\pSevenLsupp}{\operatorname{supp}}
\newcommand{\pSevenLFrac}{\operatorname{Frac}}
\newcommand{\pSevenLGr}{\operatorname{Gr}}
\newcommand{\pSevenLdiag}{\operatorname{diag}}
\newcommand{\pSevenLSpan}{\operatorname{span}}

\newcommand{\pSevenLii}{\mathrm i}

\newcommand{\pSevenGZ}{\mathbb Z}
\newcommand{\pSevenGSig}{\Sigma^1_1}

\newcommand{\pSevenGhit}{\mathsf{hit}}

\newcommand{\pSevenGdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\pSevenGU}{\mathcal U}
\newcommand{\pSevenGOm}{\Omega}

\newcommand{\pSevenNN}{\mathbb N}
\newcommand{\pSevenNZ}{\mathbb Z}
\newcommand{\pSevenNSig}{\Sigma^1_1}

\newcommand{\pSevenNran}{\operatorname{ran}}

\newcommand{\pSevenNeps}{\varepsilon}
\newcommand{\pSevenNdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\pSevenNU}{\mathcal U}

\newcommand{\pSevenNBai}{\pSevenNN^\pSevenNN}
\newcommand{\pSevenNCh}{\mathsf C}
\newcommand{\pSevenNCB}{\pSevenNCh_{\pSevenNBai}}
\newcommand{\pSevenNsw}{\leq_{\mathrm{sW}}}
\newcommand{\pSevenNew}{\equiv_{\mathrm{sW}}}
\newcommand{\pSevenNfield}{\mathbb F}

\newcommand{\pSevenNlpo}{\mathsf{LPO}}

\newcommand{\pSevenOZ}{\mathbb Z}
\newcommand{\pSevenOSig}{\Sigma^1_1}

\newcommand{\pSevenOran}{\operatorname{ran}}

\newcommand{\pSevenOhit}{\mathsf{hit}}
\newcommand{\pSevenOstart}{\mathsf{start}}

\newcommand{\pSevenOdoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\newcommand{\pSevenOfield}{\mathbb F}

\newcommand{\pSevenOPath}{\mathsf{Path}_{\rm rec}}

\newcommand{\pSevenOcat}{\mathbin{{}^\frown}}

\title{\color{ink}\bfseries Strong Hilbert Representations of Orthomodular Lattices:\\ Criteria, Complexity, and the Geometry of Witnesses\\[4pt]\large A unified study of Harding--Wang Problem 7}
\author{Joaquim Reizi Higuchi\\\small Graduate School, Program in Natural Sciences, The Open University of Japan\\\small \href{https://orcid.org/0009-0006-1392-3770}{ORCID 0009-0006-1392-3770}}
\date{24 December 2026 (integrated draft v0.3)}
\begin{document}\maketitle
\begin{abstract}
We develop a unified account of strong embeddability of orthomodular lattices into real and complex Hilbert lattices, addressing Harding and Wang's Problem 7. An exact discrete criterion reconstructs an embedding from coherent bounded rational tests of the full operation table. A complementary transfinite operator-norm criterion characterizes countable representability by the survival of nonzero projections. A projective construction gives analytic completeness for countable simple modular height-three tables generated by three points, including extension of a prescribed chart. Explicit horizontal sums and block trees illustrate positive constructions; exact closed-range and amalgamation obstructions explain limitations of finite local data. For finite full tables the recognition problem is lightface $\Sigma^1_1$-complete already for a specified class of simple nonmodular height-four lattices. A fixed finite table exhibits sharp transfinite norm complexity. We also refine existence to uniform choice and individual witness degrees, and summarize preservation criteria for quotients, reduced products and forcing. Distinctions between the different input languages and between strong and weak representation are maintained throughout. This article reorganizes published and internally reviewed working results into one proof sequence; full formal verification and independent external review are not claimed.
\end{abstract}
\tableofcontents\clearpage
\section{The problem, the comparison class, and the main conclusions}\label{sec:foundations}
The lattice of closed subspaces of a Hilbert space is a basic model of quantum logic, going back to Birkhoff and von Neumann \cite{BVN}. For the algebraic theory of orthomodular lattices see Kalmbach \cite{Kalmbach}. Harding and Wang \cite[Section 5, Problem 7]{HWcurrent} ask for a description of the orthomodular lattices which embed in such a lattice. We consider the full lattice operations and the two bounds. In particular, the problem is not the representation of a finite orthogonality hypergraph by projections, and not the problem of recognizing a complete complemented geometry as the entire lattice of an orthomodular space.

\paragraph{Classical representation theory and its limits here.}
Piron-type coordinatization (see the discussion in \cite{HWcurrent,HollandSoler}) concerns irreducible propositional systems satisfying additional geometric hypotheses; Soler's theorem \cite{Soler,HollandSoler} identifies the scalar fields of an orthomodular space under an infinite orthonormal-family hypothesis. These are isomorphism or coordinatization results for highly structured ambient geometries. A faithful subortholattice of a Hilbert lattice need not inherit atomicity of the ambient atoms, completeness or the covering property. Amemiya and Araki's completeness argument for orthomodular pre-Hilbert spaces \cite{AA} highlights the role of closure in this geometry. Gleason's measure theorem \cite{Gleason} identifies countably additive measures in its Hilbert-lattice setting. Greechie constructed OMLs without even finitely additive states \cite{Greechie}, so representability already fails for those lattices. Other OMLs may have strongly order-determining families of states without an embedding. The embedding work of Gudder and Michel \cite{criterion:GM} is specifically relevant; we formulate a different explicit criterion with simultaneous coordinate bounds and exact intersection witnesses, rather than claiming that the existence of a characterization is itself new.

\paragraph{Decision and witness problems.}
Finite-dimensional satisfiability of lattice terms is studied by Herrmann and Ziegler \cite{HZ}, and the equational problems for finite-height modular lattices by Herrmann \cite{Herrmann22}. Fritz's undecidability theorem \cite{criterion:Fritz}, building on Slofstra's solution-group construction \cite{Slofstra}, concerns validity of projection implications; it does not by itself prove undecidability for \emph{full} finite orthomodular lattice tables. The distinction between a finite partial diagram and a finite full table is central here. The effective selection results use closed choice and computable names rather than just truth of an existential assertion; compare Brattka, de Brecht and Pauly \cite{Brattka12}. Neither an oracle for existence nor a positive finite test automatically supplies a computable chart.

\subsection{Common definitions}
All lattices in the main results are bounded orthomodular lattices (OMLs). Thus an ortholattice has an order-reversing involution $x\mapsto x'$ with $x\vee x'=1$, $x\wedge x'=0$ and the orthomodular law
\[
x\le y\quad\Longrightarrow\quad y=x\vee(y\wedge x').
\]
For a Hilbert space $H$ over $\mathbb R$ or $\mathbb C$, write $\Lh(H)$ for the closed linear subspaces. Its operations are
\[
U\wedge V=U\cap V,\qquad U\vee V=\overline{U+V},\qquad U'=U^\perp.
\]
A strong embedding preserves both bounds, binary meet and join, and orthocomplement and is injective. A homomorphism need not be injective; a weak model has only the positive relations explicitly imposed on it. Countable or arbitrary joins are not required of a strong embedding unless separately stated. The one-element lattice can be represented on the zero Hilbert space; all recognition and complexity assertions for nonzero targets concern nontrivial lattices. We identify an image subspace with its orthogonal projection when using operator methods. Height counts strict order steps. For infinite dimensions we use Hilbert dimension or, equivalently, metric density as the size bound.

Let $\mathsf{Rep}$ denote the class of strongly Hilbert-representable OMLs. Four tasks must be distinguished:
\begin{enumerate}[label=(\arabic*)]
\item \emph{Recognition}: given all operations, determine membership in $\mathsf{Rep}$.
\item \emph{Construction}: exhibit an embedding, with prescribed structure or dimension when specified.
\item \emph{Certification}: establish a sufficient obstruction or a finite test; incomplete tests need not characterize recognition.
\item \emph{Effective selection}: given a promised positive input, produce names of one or more witnesses with the prescribed computational or geometric properties.
\end{enumerate}
We work in ZFC unless stated otherwise. At first we use set-sized input tables; the effective results explicitly restrict the coding to finite or countable inputs.

\subsection{Reduction of the target and exact finite-dimensional tests}
\begin{proposition}\label{syn:separable}
Let $L$ be a nontrivial countable OML and suppose $L$ admits a strong embedding into $\Lh(H)$. Then it admits a strong embedding into a separable Hilbert space over the same field and into any fixed infinite-dimensional Hilbert space over that field.
\end{proposition}
\begin{proof}
Write $P_a$ for the orthogonal projection onto the range assigned to $a$. For each distinct $a,b$ select a vector $v_{a,b}$ such that $(P_a-P_b)v_{a,b}\ne0$. Take the closed span $K$ of all finite projection words applied to these countably many vectors. This is a nonzero separable common invariant space. Since all $P_a$ are self-adjoint, $K^\perp$ is invariant as well. For every $a$, the subspace $P_aH$ splits into its intersections with $K$ and $K^\perp$. Intersection, orthogonal complementation, and closed sum split accordingly. Hence $a\mapsto P_aK$ preserves each named operation, including both bounds, and is injective by the chosen vectors. If $K$ is finite, use countably many orthogonal copies; otherwise $K$ is already infinite-dimensional separable. Enlargement to any infinite-dimensional carrier follows by taking the orthogonal sum of copies on a multiplicity space of the appropriate Hilbert dimension. Intersections and closed sums commute with this orthogonal sum, and injectivity is retained.
\end{proof}
\begin{proposition}\label{syn:field}
Existence of a strong embedding over the reals and existence over the complexes agree, both with unrestricted dimension and with an unspecified finite dimension.
\end{proposition}
\begin{proof}
For a real Hilbert space replace each closed real subspace by its complexification; membership is equivalent to membership of both the real and imaginary components. This proves preservation of intersections, closures of sums and complements and also injectivity. For a complex Hilbert space forget scalar multiplication by $i$; with the real part of the inner product, the real orthogonal complement of a complex subspace agrees with its complex orthogonal complement, since the subspace is closed under $i$. Intersections and closed sums are unchanged as sets. The dimension is doubled in the finite complex-to-real case, so this does not prove a same-dimension statement.
\end{proof}
\begin{proposition}\label{syn:fixed}
Given a finite operation table and an integer $d\geq 1$, existence of a strong embedding into a real or complex Hilbert lattice of dimension $d$ is decidable.
\end{proposition}
\begin{proof}
For each label $a$ impose the polynomial conditions $P_a=P_a^*=P_a^2$, $P_0=0$, $P_1=I$, and $P_{a'}=I-P_a$. For $c=a\wedge b$, impose $P_aP_c=P_bP_c=P_c$ and
\[
\operatorname{rank}(P_c)=d-\operatorname{rank}\begin{pmatrix} I-P_a\\I-P_b\end{pmatrix}.
\]
The inclusion and rank equality say exactly that the range of $P_c$ is the desired intersection. All joins follow by De Morgan duality. Require $(P_a-P_b)$ to have a nonzero entry whenever $a\ne b$; over the complexes split entries into real and imaginary parts. Each rank condition is a finite Boolean combination of polynomial minor equations and inequations. Quantifier elimination over the real closed field of real numbers decides the resulting formula.
\end{proof}
For finite OMLs the finite-dimensional theorem in Section~\ref{sec:recognition} identifies exactly the modular ones (and determines the smallest dimension). This is compatible with Proposition~\ref{syn:fixed}: a finite input table need not admit any finite-dimensional realization even when an infinite-dimensional realization exists.

\subsection{Dependency structure of the results}
The following table organizes the central mathematical statements by what is recognized or constructed. The proof sequence is arranged by method: first the discrete criterion, then its norm counterpart, then the geometric and complexity constructions, and finally the structure of the space of representations. Published supporting results used as lemmas or as side branches are cited where needed, instead of reprinting their independent proofs.
\begin{longtable}{@{}p{.27\textwidth}p{.47\textwidth}p{.18\textwidth}@{}}
\toprule
Mathematical question & Main outcome & Location\\\midrule\endhead
Arbitrary strong embedding & Coherent integer-coordinate bounds and reconstruction & Sec.~\ref{sec:recognition}\\
Norm recognition & Exact support conditions, transfinite quotient norm, countable faithfulness & Sec.~\ref{sec:norm}\\
Countable input & Analytic completeness; three generating points; extension of a fixed chart & Sec.~\ref{sec:countable}\\
Positive families & Horizontal sums, chains, loops and block trees; geometric constructions & Sec.~\ref{sec:construct}\\
Finite full input & Analytic completeness for simple nonmodular height-four tables & Sec.~\ref{sec:finite}\\
Fixed finite table & Sharp transfinite norm bound and fixed reflection-word test & Sec.~\ref{sec:fixed}\\
Effective construction & Strong Weihrauch and Medvedev degrees, prescribed supports and distributions & Secs.~\ref{sec:choice}--\ref{sec:spectra}\\
Obstructions and preservation & Qualitative versus actual ranges; reduced products, reflection and forcing & Secs.~\ref{sec:obstructions}--\ref{sec:permanence}\\\bottomrule
\end{longtable}

The strongest finite-table complexity theorem and the countable three-generator theorem must not be conflated. Nor does a classification of the information in individual witnesses automatically determine the membership problem at a smaller height. Sections~\ref{sec:finite}, \ref{sec:fixed} and \ref{sec:spectra} successively refine existence, observation of a single table, and effective selection; their logical directions are not interchangeable.

\section{An exact discrete criterion}\label{sec:recognition}
The criterion below is the starting point of the programme. It uses the entire operation table, not only orthogonality on blocks. We retain the explicit row construction and reconstruction from \cite{D25132370,D25403273}. In this section the one-element OML is represented on the zero space. Inner products are linear in the second argument.
\begin{criterion}
Construct the index set $I$ and rational affine rows $\pSevenARows(L)$ of
Section~\ref{criterion:sec:rows}. Then $L$ embeds if and only if one can assign
$\pSevenAbb_i\in\N$ for $i\in I$ so that, for every finite list of rows
$F$ and every integer $m>0$, the following finite test succeeds.
Choose integers $z_i$ for the coordinates used in $F$ satisfying
\[
 |z_i|\le m\pSevenAbb_i,\qquad
 f(z/m)\ \ge -\pSevenAwt(f)/m \quad(f\in F).
\]
Here $\pSevenAwt(f)$ is the sum of the absolute values of the variable
coefficients before collecting terms.
\end{criterion}
The bounds are fixed before the finite row lists and precision requests.
\subsection{The rows and finite integer tests}\label{criterion:sec:rows}\label{orig:criterion:2}

Start with the operation table of $L$. Form a set $X$ of formal finite
terms by the grammar
\[
 t ::= o_x\ \mid\ p_x(t)\ \mid\ a_{xyn}(t)\ \mid\ b_{xyn}(t)
 \quad(x,y\in L,\ n\in\N).
\]
There are no equations on these terms. Set $I=X\times X$, with a scalar
variable $k_{ts}$ at $(t,s)$. An affine row is built from variables and
rational constants by addition and multiplication by rational constants.
Its intended sign is nonnegative. In the list below an equality $A=B$
contributes the two rows $A-B$ and $-(A-B)$.
Define $\pSevenAwt(k_{ts})=1$, $\pSevenAwt(q)=0$ for a constant,
$\pSevenAwt(f+g)=\pSevenAwt(f)+\pSevenAwt(g)$ and $\pSevenAwt(qf)=|q|\pSevenAwt(f)$.

\begin{definition}\label{criterion:def:rows}
Take all instances of the following rows, with $x,y\in L$,
$t,s\in X$ and $n\in\N$. We suppress parentheses in unary terms.
\begin{align}
 k_{ts}&=k_{st},\tag{S}\\
 \sum_{i,j=1}^d c_i c_j k_{t_i t_j}&\ge 0
  &&(d\in\N,\ t_i\in X,\ c_i\in\Q),\tag{P}\\
 k_{p_xt,s}+k_{p_{x'}t,s}&=k_{t,s},\tag{D}\\
 k_{p_xt,p_{y'}s}&=0 &&(x\le y),\tag{O}\\
 k_{p_0t,p_0t}&=0,\tag{Z}\\
 k_{p_xo_x,p_xo_x}&=1 &&(x\ne0),\tag{U}\\
 \frac{1}{n+1}-Q(t,d_0,l,r)&\ge0.\tag{M}
\end{align}
In (M) use the following expressions, with no additional variables,
\[
 \begin{split}
 d_0&=p_{x\wedge y}t,\qquad l=p_{x'}a_{xyn}t,\qquad r=p_{y'}b_{xyn}t,\\
 D(s)&=k_{t,s}-k_{d_0,s}-k_{l,s}-k_{r,s},\\
 Q(t,d_0,l,r)&=D(t)-D(d_0)-D(l)-D(r).
 \end{split}
\]
These are $\pSevenARows(L)$. Count all occurrences in a row, including repeated
coordinates. Thus (P) has weight $(\sum_i |c_i|)^2$ and (M) has weight 16.
\end{definition}

\begin{definition}
For any set of such rows $\pSevenARows$ on any set $I$ let $\pSevenAgrade(\pSevenARows)$
mean
\begin{equation}\label{criterion:eq:grid}
 \begin{gathered}
 \exists\,\pSevenAbb\in\N^I\quad
 \forall F\subseteq_{\mathrm{fin}}\pSevenARows\quad
 \forall m\in\pSevenANN_{>0}\quad
 \exists\,z\in\pSevenAZZ^{I_F}\\
  \bigl(\forall i\in I_F\quad |z_i|\le m\pSevenAbb_i\bigr)
  \quad\text{and}\quad
  \bigl(\forall f\in F\quad m f(z/m)\ge-\pSevenAwt(f)\bigr).
 \end{gathered}
\end{equation}
Here $I_F$ is the finite set of coordinates occurring in $F$. We call
$\pSevenAbb$ a budget. The symbols to the right of the choice of $\pSevenAbb$ refer
to finite data. When $L$ is infinite, a row can be supplied together
with its generating parameters from Definition~\ref{criterion:def:rows}.
\end{definition}

\begin{theorem}\label{criterion:th:grid}
For every OML $L$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L$ embeds in $\Lh(H)$ for some complex Hilbert space $H$.
\item $L$ embeds in $\Lh(H)$ for some real Hilbert space $H$.
\item There is a real assignment satisfying all rows $\pSevenARows(L)$.
\item $\pSevenAgrade(\pSevenARows(L))$ holds.
\end{enumerate}
In either field one may take $\dim H\le\max(\aleph_0,|L|)$, where
dimension means the cardinality of an orthonormal basis.
\end{theorem}

The role of (M) is to describe a closure, allowing the norms of the
approximating summands to grow. Even convergence of orthogonal
projections in operator norm need not preserve their meets.
For example, in a plane the lines $\pSevenAFF e_1$ and
$\pSevenAFF(e_1+n^{-1}e_2)$, $n\ge1$, meet in zero. The projections onto the
second lines converge in norm to the first projection, so the limiting
meet is the first line. Here and below $\pSevenAFF$ denotes $\R$ or $\C$.

\begin{lemma}\label{criterion:lem:round}
For any $I$ and any set $\pSevenARows$ of rational affine rows,
$\pSevenAgrade(\pSevenARows)$ is equivalent to the existence of a real assignment
$k$ with $f(k)\ge0$ for every $f\in\pSevenARows$.
\end{lemma}
\begin{proof}
Given $k$ put $\pSevenAbb_i=\lceil |k_i|\rceil$. At precision $m$ take
$z_i=\lfloor mk_i\rfloor$. Both endpoints of the scaled box are integers,
so the bounds hold, and each coordinate changes by at most $1/m$.
Induction on the expression for $f$ gives
$|f(z/m)-f(k)|\le\pSevenAwt(f)/m$.

Conversely fix a single budget witnessing \eqref{criterion:eq:grid}. The product
$C=\prod_{i\in I}[-\pSevenAbb_i,\pSevenAbb_i]$ is compact. For every $f$ and $m>0$
impose the closed condition $f(k)\ge-\pSevenAwt(f)/m$ on $C$. For any
nonempty finite collection, take the union of its rows and the maximum
of its precisions. A solution to that one test, divided by the precision
and extended by zero, meets the collection. Thus all the closed
conditions have a common point. Taking all precisions for each fixed
$f$ gives $f(k)\ge0$.
\end{proof}

\begin{remark}\label{criterion:rem:linear}
There is an alternative test with no search over integer tables. For
$f=c_f+\sum_i a_{fi} k_i$ now collect like terms. For a fixed budget,
the condition on all finite lists and precisions is equivalent to
\begin{equation}\label{criterion:eq:dual}
 \sum_{f\in F}\lambda_f c_f+
 \sum_{i\in I_F}\pSevenAbb_i\left|\sum_{f\in F}\lambda_f a_{fi}\right|\ge0
 \qquad(F\subseteq_{\rm fin}\pSevenARows,\ \lambda_f\in\N).
\end{equation}
Indeed the expression is the maximum of $\sum_f\lambda_f f$ on
the box. If the compact convex image of the finite box under
$k\mapsto(f(k))_{f\in F}$ misses the nonnegative orthant, strict
separation gives a combination with negative maximum. The separating
weights must be nonnegative since the orthant is unbounded in every
positive coordinate direction. By continuity one may take nonnegative
rational weights and clear denominators. Hence \eqref{criterion:eq:dual} gives
feasibility on every finite box. Compactness gives a simultaneous
assignment with the same budget. The rounding argument applies with
that budget. The reverse implication follows from the compactness
argument of Lemma~\ref{criterion:lem:round}.
\end{remark}

\subsection{Reconstruction of a Hilbert lattice embedding}\label{criterion:sec:proof}\label{orig:criterion:3}
\begin{lemma}\label{criterion:lem:faith}
A bounded ortholattice homomorphism from an OML is injective if it
sends every nonzero element to a nonzero element.
\end{lemma}
\begin{proof}
If the images of $x,y$ are ordered in this order, then
$x\wedge(x\wedge y)'$ maps to zero. Thus this term is zero, whence
$x=x\wedge y$ by orthomodularity applied to $x\wedge y\le x$.
The map reflects order.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion:th:grid}]
Let $S$ be an embedding over either field. For each $x\ne0$ choose
a unit vector $v_{o_x}$ of $S_x$ and take $v_{o_0}=0$.
Let $P_x$ be the orthogonal projection onto $S_x$. Interpret $p_xt$
by $v_{p_xt}=P_xv_t$. For each $x,y,n,t$ put $z=x\wedge y$. Since
\[
 v_t-P_zv_t\ \in\ S_z^\perp
      =\pSevenAcl{S_{x'}+S_{y'}},
\]
choose $v_{a_{xyn}t}\in S_{x'}$ and $v_{b_{xyn}t}\in S_{y'}$ so that
\begin{equation}\label{criterion:eq:err}
 \left\|v_t-v_{d_0}-v_l-v_r\right\|^2\le\frac1{n+1}.
\end{equation}
The choice can be made recursively by term length since the projected
versions of these two new vectors equal the vectors themselves.
Set $k_{ts}=\operatorname{Re}\langle v_t,v_s\rangle$. Symmetry,
positivity, the orthogonal decomposition for each projection and the
inclusion $S_x\subseteq S_y$ for $x\le y$ give (S)--(O).
The bottom and unit conditions give (Z) and (U). Expansion of the
squared norm in \eqref{criterion:eq:err} gives (M).

Conversely let $k$ satisfy all rows. On finitely supported functions on
$X$ use the sesquilinear form with matrix $(k_{ts})$. For every fixed
finite tuple, rational positivity extends to real coefficients by
continuity. By symmetry the quadratic form at a complex vector is the
sum of the values on its real and imaginary parts. Thus over either
field this is a positive semidefinite form. Cauchy--Schwarz makes
its null space orthogonal to everything. Take the quotient by this
space and complete. The images $v_t$ of the formal basis have dense
linear span, with $\langle v_t,v_s\rangle=k_{ts}$. The cardinal bound
follows by taking finite combinations over a countable dense subfield.

Define $S_x=\pSevenAcs\{v_{p_xt}:t\in X\}$. Row (D), tested against all
$v_s$, yields the vector equality
\begin{equation}\label{criterion:eq:split}
 v_t=v_{p_xt}+v_{p_{x'}t}.
\end{equation}
By (O) with $y=x$ the two closed spans on the right are orthogonal.
Their sum is closed and contains every $v_t$, so $S_{x'}=S_x^\perp$.
Using (O) for all $x\le y$ now gives $S_x\subseteq S_y$.
Condition (Z) gives $S_0=0$ and hence $S_1=H$.

Let $z=x\wedge y$. We have $S_z\subseteq S_x\cap S_y$.
If $w\in S_x\cap S_y\cap S_z^\perp$, then $w$ is orthogonal to
$v_{d_0},v_l,v_r$. By (M) and Cauchy--Schwarz,
\[
 |\langle w,v_t\rangle|\le \|w\|/\sqrt{n+1}
 \qquad(n\in\N).
\]
Thus $w$ is orthogonal to a total family and is zero. Subtracting the
projection onto $S_z$ from an arbitrary vector of $S_x\cap S_y$
proves equality. De Morgan's law gives $S_{x\vee y}=\pSevenAcl{S_x+S_y}$.
Condition (U) and Lemma~\ref{criterion:lem:faith} give injectivity.
Lemma~\ref{criterion:lem:round} completes the equivalence.
\end{proof}

\begin{remark}\label{criterion:rem:amplify}
For any nonzero Hilbert space $K$, the map
$U\mapsto U\otimes K$ preserves all the required operations and
reflects order. In an orthonormal basis of $K$ it is just a sum of
copies, so intersection and orthogonal complement are componentwise.
The same reasoning applies to a direct sum of different representations
of a single source. In particular every nontrivial countable positive
instance embeds in the one fixed space $\ell^2(\N,\C)$.
One can also realify a complex representation, using invariance under
multiplication by $\pSevenAdi$ to identify the orthogonal complements, or
complexify a real representation by taking real and imaginary parts
componentwise. In finite dimension realification doubles dimension.
The two fields need not give the same answer at a prescribed finite
dimension, as illustrated after Theorem~\ref{criterion:th:field}.
\end{remark}

\subsubsection{Prescribing the size of the target}

For an infinite cardinal $\kappa$, a small modification of the discrete
criterion specifies whether the Hilbert dimension can be at most
$\kappa$. This can matter even for sources of cardinality at most
$2^{\aleph_0}$. For example, an uncountable family of pairwise
orthogonal nonzero elements precludes a separable target.

\begin{corollary}\label{criterion:cor:size}
Fix an infinite cardinal $\kappa$. An OML $L$ embeds in a real, or
equivalently complex, Hilbert lattice of dimension at most $\kappa$
if and only if there exist functions $c_n:X\to\kappa$ for $n\in\N$
such that $\pSevenAgrade$ holds for $\pSevenARows(L)$ enlarged by the following rows,
one for each $n,t,s$ with $c_n(t)=c_n(s)$,
\[
  (n+1)^{-1}-k_{tt}+k_{ts}+k_{st}-k_{ss}\ \ge 0.
\]
\end{corollary}
\begin{proof}
From a representation use the vectors in the forward proof of
Theorem~\ref{criterion:th:grid}. Choose a dense set of size at most $\kappa$
by finite rational linear combinations of basis vectors, using complex
rational coefficients in the complex case. For $c_n(t)$ use the index
of a point at distance less than $1/(2\sqrt{n+1})$ from $v_t$.
The triangle inequality gives the new rows on the real parts of
the inner products. Conversely, by Lemma~\ref{criterion:lem:round} we have
exact rows. In the reconstruction choose one term per nonempty fiber
of each $c_n$. The vectors at the chosen terms approximate every
$v_t$ arbitrarily well, so their closed linear span is the whole
space. There are at most $\kappa$ of them.
\end{proof}

We record the finite-table boundary as well. The height of a finite
lattice is the maximum number of strict steps in a chain.

\begin{proposition}\label{criterion:prop:finitemodular}
A finite OML has a finite-dimensional Hilbert representation if and
only if it is modular. For such a lattice the least dimension is its
height. These statements hold over either field.
\end{proposition}
\begin{proof}
In finite dimension sums are closed and the modular law holds.
A finite modular ortholattice is a product of Boolean algebras
and height-two modular ortholattices \cite[Theorem 2.10]{criterion:HR}.
Split Boolean factors into two-element factors. Represent each such
factor on a line, and each height-two factor by a plane with one
distinct perpendicular pair of lines per complementary pair of atoms.
In a plane two different lines meet at zero and span the plane.
The orthogonal direct sum now represents the product in dimension
equal to the sum of the heights, which is the height of the product
by counting the steps in each coordinate. Every strict inclusion
costs at least one dimension. For the one-element source use dimension
zero.
\end{proof}

For the full list of possible \emph{finite} dimensions, take a
nontrivial finite modular source and write the
decomposition with all Boolean factors split and with only non-Boolean
height-two factors remaining. If there is a two-element factor, every
dimension at least the height is possible by enlarging that factor.
Otherwise exactly the even dimensions at least the height are possible.
In fact the central factors split the target orthogonally. In a
non-Boolean height-two factor, every pair of distinct atom images
has dimensions summing to the dimension of that factor. Three such
atoms force all dimensions there to be equal. Conversely each plane
representation can be amplified by an arbitrary positive integer.

\section{An operator-norm recognition criterion}\label{sec:norm}
The Gram construction builds a representation from coherent bounds. A dual analytic approach starts from a universal algebra retaining order and complementation, then imposes exact intersections by successive support-kernel conditions. Write $p_x$ for the formal projection associated with $x\in L$ and $N_\infty$ for the terminal quotient seminorm defined below. Representations in this section are complex and nonzero; real representability follows from Section~\ref{sec:foundations}.
\begin{theorem}\label{norm:main}
For countable $L$, $N_\infty(a)$ is the supremum over irreducible homomorphisms into Hilbert lattices, with empty supremum zero. An embedding exists precisely when $N_\infty(p_x)=1$ for every $x\ne0$. For arbitrary $L$ the latter test detects embeddability of all countable sublattices closed under the operations. For computable tables the first stationary stage is at most $\omega_1^{\rm CK}$ and strict rational upper bounds on rational complex $*$-polynomials form a lightface $\pSevenMPiC$ set.
\end{theorem}
The norm is taken over irreducible homomorphisms, meaning that no nontrivial orthogonal projection commutes with the image family. Dense regularity of projections is the analytic input of Akemann and Eilers \cite{norm:AE}; universal algebras with strong relations are treated by Boava and de Castro \cite{norm:BC}. The transfinite construction concerns the additional exact intersection requirements. Its formal supplement is scoped to the countable theorem.
\subsection{Simultaneous injectivity}\label{orig:norm:2}
Let $\mathcal A$ be a unital complex $C^*$-algebra and $h_i$ positive contractions. Representations are unital on nonzero spaces. Call one admissible if every $\pi(h_i)$ is injective. Put
\[
 E_{i,n}=1-(1-h_i)^n,\quad n\ge1,\qquad
 \|b\|=\sup_n\|E_{i,n}b\|\quad(\text{all }i,\ b\in\mathcal A). \tag{R}
\]
Here $i$ ranges over the given index set. In any representation $E_{i,n}$ and its square increase strongly to the support of $h_i$. Indeed on the kernel both vanish, and $\|(1-h)^nh\|\le1/(n+1)$ suffices on the range and then its closure. In the universal representation the right side of (R) is thus $\|s(h_i)b\|$, by contraction on the support and strong convergence. Taking adjoints and normalizing a nonzero $h_i$ gives precisely \cite[Theorem 2.1 and Lemma 2.4]{norm:AE}. If $h_i=0$ and $\mathcal A\ne0$, take $b=1$. Both sides are Lipschitz with constant one. Any norming family of admissible representations implies (R).

\begin{proposition}\label{norm:pure}
Suppose $\mathcal A\ne0$ is separable, the family is at most countable and (R) holds. States giving admissible GNS representations form a dense $G_\delta$ in the state space and relatively in the pure state space. Countably many admissible irreducibles suffice to determine the norm. If $\mathcal A$ is primitive, one faithful admissible irreducible suffices.
\end{proposition}
\begin{proof}
On the weak star state space $S$, fix $a,i$ and set
\[
 f(\varphi)=\inf_n\varphi(a^*(1-E_{i,n}^2)a),\qquad G_\epsilon=\{f<\epsilon\}.
\]
This decreasing limit is affine, nonnegative and upper semicontinuous. If the open convex $G_\epsilon$, $\epsilon>0$, fails to be dense, separate a point from its closure. Translating by a scalar gives $c=c^*$ positive at some state and such that $\varphi(c)>0$ implies $f(\varphi)\ge\epsilon$. Use $c=1$ for the empty set. Choose $0<\delta<\max_S\varphi(c)$ and $d=(c-\delta)_+\ne0$. In a faithful representation every nonzero $d\xi$, normalized, gives expectation at least $\delta$ on $c$. Hence
\[
 \|E_{i,n}ad\xi\|^2+\epsilon\|d\xi\|^2\le\|ad\xi\|^2.
\]
For a vector with $d\xi\ne0$ this gives $ad\ne0$ and
$\epsilon\|d\xi\|^2\le\|ad\xi\|^2\le\|a\|^2\|d\xi\|^2$.
Thus $0<\epsilon\le\|a\|^2$. For every vector we can now
subtract at least $(\epsilon/\|a\|^2)\|ad\xi\|^2$ from the
right side to bound the first term. Taking the supremum over
unit vectors with the resulting nonnegative coefficient gives $\|E_{i,n}ad\|^2\le(1-\epsilon/\|a\|^2)\|ad\|^2$, contradicting (R).

For a pure state $\psi$ and a neighborhood $U$ open in $S$, $\psi$ lies outside the closed convex hull of $S\setminus U$ by the converse to Krein--Milman. Separation gives a neighborhood $V$ of $\psi$ such that every finite convex combination in $V$ puts mass at least $\eta>0$ in $U$. Indeed bound the separating functional by its two maxima on $S$ and $S\setminus U$ and take a threshold strictly between its latter maximum and its value at $\psi$. For $U=S$ take $\eta=1$. Some finite convex combination of pure states belongs to $V\cap G_{\eta\epsilon}$ by Krein--Milman. Affinity and nonnegativity give a pure summand in $U\cap G_\epsilon$.

The compact metrizable space $S$ and its pure part are Baire, since nonextreme points are the union over $k$ of compact sets of midpoints of pairs at distance at least $1/k$. Intersect the open sets for all $i$, a countable dense set of $a$ and $\epsilon=1/k$. Vanishing of $f$ says the cyclic vector acted on by $a$ is orthogonal to the kernel of $\pi_\varphi(h_i)$. Cyclicity gives precisely admissibility. Pure states norm $b^*b$ by evaluation, so density gives the asserted supremum. Choose witnesses within $1/k$ on a countable dense set and take their direct sum for a faithful admissible representation.

Finally the unit vector states of a faithful irreducible representation are pure and have closed convex hull $S$, since they detect spectral upper endpoints of self-adjoint elements. They are dense among pure states by the same separation argument. For $0\le r<\|b\|$ the pure states satisfying $\|\pi_\varphi(b)\|>r$ form an open set, witnessed by
$\varphi(a^*b^*ba)>r^2\varphi(a^*a)$ for some $a$. It contains all those vector states since each vector is cyclic. Add these conditions for rational $r$ and countably many dense $b$ to the Baire intersection. Isometry on the dense set implies faithfulness.
\end{proof}

\subsection{Descent by closed ideals}\label{orig:norm:3}
For a closed two-sided ideal $I$ let $N_I$ be the quotient seminorm, identically zero for the zero quotient. Define
\[
 t_{I,i}(b)=\sup_n N_I(E_{i,n}b),\qquad
 D(I)=\operatorname{Ideal}\big(I,\ (b^*b-t_{I,i}(b)^2\,1)_+ : i,b\big),
\]
using closed two-sided generation. For $J\supseteq I$ functional calculus gives
\[
 J\supseteq D(I)\quad\Longleftrightarrow\quad
 N_J(b)\le t_{I,i}(b)\quad\text{for all }i,b. \tag{1}
\]
Testing dense $b$ suffices. Thus $D$ is increasing and extensive, and fixed points are exactly the ideals giving (R) in the quotient. In particular every admissible kernel is fixed.

Start at $I_0=0$, apply $D$ at successors and close the union at limits. Write $N_\alpha=N_{I_\alpha}$. At a limit $\lambda$ the distance formula gives $N_\lambda=\inf_{\alpha<\lambda}N_\alpha$. If $\operatorname{cf}\lambda>\omega$, for each $i,b$ choose a common $\beta<\lambda$ where all $N_\beta(E_{i,n}b)$ already have their limit values, by taking the supremum of stages within $1/k$ for all $n,k$. Then
\[
 N_\lambda(b)\le N_{\beta+1}(b)\le t_{I_\beta,i}(b)=t_{I_\lambda,i}(b).
\]
Consequently the least fixed point $I_\infty$ is reached by $\omega_1$. If $\mathcal A$ is separable, take a countable dense set $B$.
For each $b\in B$ and $k\ge1$ choose a countable ordinal
$\beta(b,k)$ with $N_{\beta(b,k)}(b)<N_{\omega_1}(b)+1/k$.
Their supremum $\beta$ is countable. Then $N_\beta=N_{\omega_1}$
on $B$, hence everywhere by continuity. Taking kernels gives
$I_\beta=I_{\omega_1}$. This selection never ranges over $i$,
so the index set of the contractions can be uncountable.

With separability and countably many $i$, Proposition~\ref{norm:pure} applied to the stationary quotient gives
\[
 I_\infty=\bigcap_{\pi\ {\rm admissible}}\ker\pi,\qquad
 N_\infty(b)=\sup_{\pi\ {\rm admissible}}\|\pi(b)\|
 =\sup_{\pi\ {\rm admissible,\ irreducible}}\|\pi(b)\|. \tag{2}
\]
Indeed all admissible representations factor through the quotient and a nonzero quotient has a faithful admissible direct sum. In the zero case there are no representations of this kind. Even for $C([0,1])$ and $h(t)=t$, (R) holds by density of $(0,1]$ but evaluation at zero fails admissibility.

\subsubsection{The lattice presentation}
Use the universal unital algebra $\mathcal A(L)$ on projections with just
\[
 p_0=0,\quad p_1=1,\quad p_{x^\perp}=1-p_x,\quad
 p_yp_x=p_x\quad(x\le y).
\]
The supremum seminorm on polynomials is bounded by the coefficient sum. Divide out its kernel and complete, using the zero algebra when there are no models. Set
\[
 h_{xy}=(2-p_x-p_y+p_{x\wedge y})/2.
\]
Twice this element is the sum of $1-p_x,1-p_y,p_{x\wedge y}$ and twice its complement is $p_x-p_{x\wedge y}+p_y\ge0$. Its kernel is the intersection of the first three kernels. Thus injectivity says exactly that the ranges intersect in the prescribed meet. Joins follow by complementation. Admissible representations correspond to homomorphisms, possibly with identifications.

A homomorphism is injective if it kills no nonzero element. Indeed equal images force $(x\vee y)\wedge(x\wedge y)^\perp$ to vanish in the image, and the orthomodular law then yields equality if the zero class is trivial. This proves the countable embedding criterion by (2), using the direct sum there. The separating irreducibles act on separable spaces by cyclicity. Given any embedding, adjoining it by direct sum to any homomorphism shows that the supremum over embeddings is the same. For simple $L$ every homomorphism here is injective as a lattice map, without any assertion of algebraic faithfulness. Even a least nonidentity congruence suffices for existence of an irreducible embedding when countable and embeddable. Separate a pair identified by that congruence. Realification and complexification preserve existence since intersections and complements are preserved, and countable amplification allows a fixed infinite dimensional separable target in the countable case. These operations need not preserve irreducibility.

\subsubsection{Why cardinality matters}
Even a simple representable uncountable lattice can have no irreducible homomorphism. Take the projections of a type $\mathrm{II}_1$ factor $M$ in a faithful normal realization. If a congruence kills $p$ and $\|p-q\|<1$, then $q\wedge p^\perp=0$ forces it to kill $q$. Subdivide a norm continuous path of unitary conjugations (use a bounded self-adjoint logarithm). The zero class is therefore invariant under all unitary conjugations. Trace comparison and equivalence of complements imply that killing a nonzero projection kills all projections of smaller or equal trace. Partitioning the identity into finitely many equal pieces of sufficiently small trace proves simplicity.

Suppose a bounded ortholattice homomorphism into the projections
on a nonzero complex Hilbert space $H$ has irreducible image.
Here bounded means that the lattice bounds are preserved.
Orthogonal projections have orthogonal images, and their finite
orthogonal sums are their joins. Thus the projection map is a
finitely additive measure with values of norm at most one.
By \cite[Theorem A]{norm:BW}, applicable since $M$ has no type
$\mathrm I_2$ summand, it extends to a bounded complex linear
map $\Phi:M\to B(H)$. On finite real spectral sums this map
preserves self-adjointness and squares. Norm approximation and
polarization therefore make it a unital Jordan $*$-map, as in
\cite[\S2]{D25134274}.

\paragraph{Countable additivity by graph projections.}
The corollary stated in the published abstract of Bunce and
Hamhalter \cite{norm:BH} covers this situation, since the source
has neither abelian nor type $\mathrm I_2$ direct summands.
We give a direct argument for the finite factor here. It is
important that normality has not been assumed.

Write $H_0$ for the original faithful normal representation
space of $M$, and $\tau$ for its normalized faithful normal
trace. Let $p=\sum_{j\ge1}p_j$ for mutually orthogonal projections,
with the sum taken strongly. First assume $0<\tau(p)\le1/2$.
By comparison there is a partial isometry $v\in M$ with
$v^*v=p$ and $vv^*=q\le1-p$. Form the norm convergent sum
\[
 a=\sum_{j\ge1}2^{-j}p_j,\qquad a_N=\sum_{j=1}^N2^{-j}p_j .
\]
On $pH_0$ the operator $a$ is injective, since $a\xi=0$
implies $p_j\xi=0$ for every $j$. Let $g$ be the projection
onto the graph of $va:pH_0\to qH_0$ inside $H_0$, and $g_N$
the analogous projection for $va_N$ on the same domain.
Indeed $b=p+va$ acts on $pH_0$ by $\xi\mapsto\xi+va\xi$,
and $b^*b=p+a^2\ge p$ there. Hence
\[
 g=(p+va)(p+a^2)^{-1}_{pMp}(p+av^*)\in M .
\]
The inverse is taken in the corner with unit $p$. The same
formula for $g_N$ gives norm convergence $g_N\to g$. Yet
\[
 g\wedge p=0,\qquad p-\sum_{j=1}^Np_j\le g_N .
\]
The first assertion uses injectivity and the second uses the
kernel of the truncation.

If $\zeta\in\Phi(p)H$ is orthogonal to all $\Phi(p_j)H$, then
finite additivity places it in the image space of the tail
projection for every $N$. Order preservation gives
$\Phi(g_N)\zeta=\zeta$. Boundedness of the linear extension
gives $\Phi(g)\zeta=\zeta$, whereas
$\Phi(g)\wedge\Phi(p)=\Phi(g\wedge p)=0$. Thus $\zeta=0$.
Since the image summands are orthogonal and lie under $\Phi(p)$,
their strong sum is $\Phi(p)$. The zero case is immediate.

For arbitrary $p$, split each $p_j$ into two orthogonal
projections of equal trace by diffuseness and comparison in
the factor. Each of the two resulting sequences has sum of
trace $\tau(p)/2$. Apply the preceding argument to each and
then add the two orthogonal sums. This proves countable
additivity without passing an infinite sum through an
unproved normal extension.

\paragraph{From additivity to the contradiction.}
For each $k\ge1$ at most $k$ members of an orthogonal family
have trace at least $1/k$. Faithfulness therefore makes the
nonzero members countable. Every positive vector functional
composed with $\Phi$ is positive by preservation of squares
and completely additive on projections by the preceding
argument. The projection criterion for normality makes each
such functional normal. Testing increasing bounded positive
nets against all vectors now shows that $\Phi$ is normal.

St{\o}rmer's decomposition \cite[Theorem 3.3]{norm:St} (see also \cite[(2.1)]{norm:Ar}) splits it over central projections of the generated von Neumann algebra. This algebra is $B(H)$ by irreducibility, so one gets a normal unital homomorphism from $M$ or its opposite. It is faithful by factoriality and onto because its range is weakly closed and generates $B(H)$. This contradicts absence of minimal projections.

\subsection{A calculus of strict bounds}\label{orig:norm:4}
Use the free unital $*$-algebra over $\mathbb Q(i)$ on self-adjoint letters $p_x$. Its evaluation has dense image. Put $(a,r)\in C_\alpha$ if $N_\alpha(a)<r$, for rational $r>0$. To conclude $(a,r)$ choose a finite list of polynomial, nonnegative rational and lattice pair triples $(b_j,t_j,i_j)$. Require that every model on a nonzero space of the initial projection relations satisfying $\|b_j\|\le t_j$ satisfies $\|a\|<r$. This side condition involves no meet requirements. The premises are
\[
 (E_{i_j,n}b_j,t_j+1/k)\qquad\text{for every listed }j,\quad n,k\ge1.
\]
An empty list gives an axiom.

\begin{lemma}
The side condition has finite certificates decidable with finitely many table queries.
\end{lemma}
\begin{proof}
Introduce moments of all words in the closed complex unit disk and extend linearly to $\varphi$. Require normalization at $1$, conjugate symmetry and positivity on $|d|^2=d^*d$ for all polynomials $d$. Add
\[
 \varphi(|p_xd|^2)\le\varphi(|d|^2),\quad
 \varphi(|ud|^2)=0,\quad
 \varphi(|b_jd|^2)\le t_j^2\varphi(|d|^2),\quad
 \varphi(|a|^2)\ge r^2
\]
for all $x,d,j$ and initial relations $u=0$, including idempotence. A countermodel gives these moments by extending evaluation at the spectral maximum of $a^*a$ to a state of the generated algebra. No norm attaining vector is assumed. Conversely the positive form gives a Hilbert space by dividing out null vectors and completing. Complex scalars extend by continuity, equivalently by positivity of each finite Gram matrix. Left multiplication by each letter is symmetric and contractive and the relations hold on a dense domain. The last inequalities give the listed bounds and a counterexample on the cyclic unit vector. By compactness of the product of disks, inconsistency of the closed conditions has a finite witness. Record its instances and supporting table entries and check infeasibility by real closed field decision on real and imaginary parts.
\end{proof}

\begin{proposition}
Axioms give $C_0$ exactly. Conclusions from $C_\alpha$ give $C_{\alpha+1}$ exactly. At limits take unions.
\end{proposition}
\begin{proof}
Use a faithful representation of the initial algebra when nonzero to preserve strictness for axioms. All premises together say $t_{I_\alpha,i_j}(b_j)\le t_j$. By (1) a faithful representation of the next nonzero quotient satisfies the list, proving soundness. Zero quotients are automatic.

Conversely impose all bounds $\|b\|\le t$ for rational polynomials $b$, pairs $i$ and rational $t>t_{I_\alpha,i}(b)$. A representation satisfying them kills $I_\alpha$ because there is at least one pair and $t_{I_\alpha,i}(b)\le N_\alpha(b)$ on dense polynomial images. By (1) its kernel contains $I_{\alpha+1}$ and conversely this suffices. For any true successor goal the moments with all these constraints and the negated goal are inconsistent. Compactness selects a finite list with a certificate, and all its premises hold at stage $\alpha$. The limit claim follows from strictness and the infimum formula.
\end{proof}

Strict cuts determine norms on dense images, so the two processes first stabilize together. Membership in the least closed set $C_\infty$ is equivalent to a well-founded derivation tree by decreasing first-entry stages down the tree and conversely by well-founded induction. Each tree has countably many nodes and mentions only countably many elements including certificate queries. Close them under the operations and constants to obtain a countable subalgebra carrying the proof. Proofs pass upwards unchanged.

\begin{corollary}
For arbitrary $L$ the following are equivalent.
\begin{enumerate}[label=(\roman*)]
\item Every nonzero $x$ has $N_\infty(p_x)=1$.
\item Every countable subalgebra embeds.
\item Some set forcing extension admits an embedding of $L$.
\item Every set forcing extension making $L$ countable admits such an embedding.
\end{enumerate}
\end{corollary}
\begin{proof}
Projection norms are zero or one. Apply countable support to $(p_x,1/2)$ and the countable criterion for the first equivalence. Proofs remain well founded by their ordinal rankings, giving (iii) implies (i). Conversely the ground model least closed set remains closed. Finite syntax, certificates and the premise enumeration of each rule are unchanged and closure quantifies only over these fixed sets. Thus the least closed set is absolute. Apply the countable criterion after collapse to get (iv) from (i). A collapse exists.
\end{proof}
Indeed all ground model rational polynomial norms at stationarity equal the corresponding suprema over homomorphisms after collapse by equality of strict cuts. No absoluteness of metric completeness is used. The example of size $\aleph_1$ in \cite[section on failure of detection by countable sublattices]{D25132370} separates (ii) from actual embeddability even for complete modular lattices of height three.

\subsection{The effective bound}\label{orig:norm:5}
For a computable table code rules with certificates by integers. Given a goal we can decide whether a code applies, whether it is an axiom and otherwise enumerate its premises by index. Build a recursive tree starting with the list $[g]$. At depth $s$ inspect a position and code, using the first two coordinates of a computable enumeration of triples so every pair recurs infinitely. For an absent position or invalid rule take just successor zero with list unchanged. For an axiom stop. Otherwise allow every successor $u\in\N$, appending premise number $u$ to the list.

Along an infinite branch every rule for every listed goal has some premise listed. Induction on stages excludes all listed goals from $C_\infty$. Conversely starting outside $C_\infty$, closure always permits a choice keeping the list outside. Thus derivability is uniformly $\pSevenMPiC$ and absence of vanishing proofs for all nonzero elements is $\pSevenMSig$.

In a well-founded tree each node of rank $\rho$ has a listed goal in $C_{\rho+1}$. Leaves use axioms and dummy steps inherit the claim. At a branching node of rank $\rho$ the child ranks $\rho_u$ satisfy
\[
 \rho=\sup_u(\rho_u+1),\qquad \rho_u+1\le\rho\quad\text{for every }u.
\]
Thus all the child conclusions belong to the same $C_\rho$ by
monotonicity, even when the supremum is not attained. If one
of these is an old listed goal we are done. Otherwise every
child supplies its own appended premise, so the rule under
inspection puts its conclusion, an old listed goal, in
$C_{\rho+1}$. The Kleene--Brouwer ordering is a computable well-order bounding the rank. Every derivable goal therefore enters below $\omega_1^{\rm CK}$, the first noncomputable ordinal. This completes Theorem~\ref{norm:main}.

If stabilization occurs earlier, take a computable well-order with that stage as last element. Arithmetic recursion determines the stage record uniquely. Existence of a real coding such a record and reporting membership at the end, or reporting nonmembership, gives two analytic definitions. Thus $C_\infty$ would be hyperarithmetic. By strictness of the effective analytic hierarchy, $\pSevenMPiC$-completeness for one table forces equality for that table.

\subsection{One irreducible norming embedding}\label{orig:norm:6}
Let $\mathcal B_4$ be the Boolean lattice on four atoms. A horizontal sum identifies bounds and gives proper elements from different summands meet zero and join one. Proper excludes both bounds.
\begin{theorem}\label{norm:hs}
For any countable embeddable orthomodular lattice $M$ with a proper element, $M\boxplus\mathcal B_4$ has an irreducible embedding on a separable infinite dimensional space attaining all stationary norms simultaneously. Its stationary algebra is primitive.
\end{theorem}
\begin{proof}
The sum is simple. Killing a proper element identifies its complement with one, killing every proper element across the sum by taking meets, hence also a complementary pair. Use the zero class argument of Section~\ref{orig:norm:3}.

\paragraph{Extension.}
Restrict any embedding to a separable common reducing space by taking unit vectors in every nonzero range, adding countably many norm approximating vectors if desired, and closing the span of their orbits under all finite projection products. Reduction respects intersections and relative complements. Amplify countably so every proper image has infinite dimension and codimension.

Fix such an image of $M$ on $H$ and an orthogonal decomposition into four infinite dimensional spaces $F_j$. Move the latter by a unitary $U$. The strong unitary group is Polish by testing operators and inverses on a basis (inversion is strongly continuous here). For a proper image $V$ and a proper nonempty sum $F$ of the $F_j$, the condition $V\cap UF=0$ is $G_\delta$ by testing density of $V^\perp+UF^\perp$ on a basis to every accuracy. It is dense. Given finitely many vectors and a unitary $U_0$, choose a finite block split $N+N$ by $F,F^\perp$ containing the vectors, and a block split equally by $V,V^\perp$ containing their images. Extend the prescribed isometry on their span to a block unitary. Perturb so the compression from the first half to the second target half is nonsingular. Its determinant is nonzero somewhere and real analytic on the connected unitary group. Map remaining halves onto opposite halves. Countable intersection gives all cross meets and by complements all joins. Thus every separable embedding extends after amplification, retaining its polynomial norms.

\paragraph{Irreducibility.}
Fix one proper image projection $P$ and write $Q_j$ for projection onto $UF_j$. Scalarity of the joint commutant of $P,Q_1,\ldots,Q_4$ is $G_\delta$. To see this, let $\mathbb B$ be the operator unit ball and
fix a metric $\rho$ inducing the weak operator topology on it.
For example, for an orthonormal basis $(e_m)_{m\ge1}$ take
\[
 \rho(B,C)=\sum_{m,n\ge1}2^{-m-n}
       |\langle(B-C)e_m,e_n\rangle|.
\]
Boundedness extends convergence of these entries to all matrix
coefficients. The ball is compact in this topology, as is its
scalar part $\mathcal S=\{\lambda I:|\lambda|\le1\}$. For each
$k\ge1$ impose $\rho(B,\mathcal S)\ge1/k$ and commutation of
$B$ with $P$ and all $Q_j$. These conditions are closed in
$(U,B)$, since the distance function is continuous and strong
convergence of the self-adjoint projections permits passage to
the limit on either side of a weakly convergent contraction.
Projection along the compact factor $\mathbb B$ gives a closed
set of unitaries. The union over $k$ detects every nonscalar
commutant by rescaling, proving the assertion.

For density let $W_0=F_1\oplus F_2$, $Q=Q_1+Q_2$. Use the block approximation with $W_0$ and $PH$. Arrange that compression from first half to first half has distinct singular values in $(0,1)$. The endpoint determinants for its squared modulus and the discriminant can be made simultaneously nonzero, as seen on plane rotations of distinct acute angles. Extend on the remainder by plane rotations with all angles distinct and avoiding the finite list. In the block, images of right singular vectors have mutually orthogonal first components and mutually orthogonal second components, all nonzero. Their normalized components pair off into reducing planes for $P,Q$.

Every operator commuting with both is scalar on each plane. On $QH$ it preserves each simple eigenline of $QPQ$, and a generator and its $P$-image span the plane. Next perturb inside $QH$ so $Q_1$ has no zero off-diagonal entries in this eigenbasis. Each pair gives an open dense condition. At the current splitting take a finite space containing the pair and unit vectors from the two ranges $Q_1H,Q_2H$. Sending the pair to the normalized sum and difference of these vectors gives a nonzero entry for the corresponding conjugation. Real analyticity allows arbitrarily small perturbations. Pull the perturbing unitary back by $U|_{W_0}$ and right multiply $U$ by this pullback extended by identity on $W_0^\perp$. Baire on the unitary group of $W_0$ gives all entries simultaneously with $Q$ fixed. Commutation with $Q_1$ now equates all plane scalars.

\paragraph{Keeping the norms.}
For each rational complex polynomial $a$ in the whole sum and each nonnegative rational $r$ below its supremum over embeddings, choose a witness to $\|a\|>r$. Restrict and amplify as above. Fix the $M$ part of the direct sum of infinitely many copies of every witness. Vary only the Boolean decomposition. Each strict lower test is open by evaluation on a vector, even before requiring cross meets.

Approximate the $U_0$-images of finitely many test vectors within finitely many direct summands. Reserve an unused copy $K$ of the desired witness. Choose an isometry $J$ of $H$ onto $K^\perp$ identical on those finitely many summands, possible by infinite multiplicity. On $K^\perp$ take the decomposition $JU_0F_j$ and on $K$ take the witness decomposition. A unitary realizing the combined decomposition can agree with $JU_0$ on the span in each $F_j$ of the corresponding components of the test vectors, by extending between infinite dimensional remainders. It approximates $U_0$ on the test vectors since $J$ fixes the approximants. The reserved copy reduces both families and gives the strict lower test. No other cross intersection is needed at this approximation step.

Intersect all three families of dense conditions. Simplicity and (2) identify the attained suprema with the stationary norms. Isometry on a dense algebra gives a faithful irreducible representation of the quotient.
\end{proof}

\section{Countable inputs, projective coordinates, and the three-generator boundary}\label{sec:countable}
The preceding discrete criterion gives an upper complexity bound. The scalar projective construction supplies matching hardness and a local/global obstruction. We then strengthen the input restrictions by a three-generated plane with a fixed representable subplane and a fixed extension problem.
\subsection{Countable tables and a projective test case}\label{criterion:sec:field}\label{orig:criterion:4}

\subsubsection{A tree of budgets}
Suppose $L$ is countable. Choose an injection $e:I\to\N$ and a schedule
$(F_n,m_n)_{n\in\N}$ listing all pairs of a finite list of generated
rows and a positive precision. Repetitions do no harm. Call a finite
string $p\in\N^N$ admissible if the following check accepts. For each
$n<N$ such that $e(I_{F_n})\subseteq[0,N)$, run the test in
\eqref{criterion:eq:grid} on $F_n,m_n$ with $\pSevenAbb_i=p(e(i))$.
Accept if all of these tests succeed. Unused indices may be given zero
integer witnesses.

\begin{proposition}\label{criterion:prop:tree}
The admissible strings form a tree, and $L$ embeds if and only if this
tree has an infinite branch. For presentations on $\N$ one can choose
the coding $e$ and the schedule effectively, making the tree recursive
uniformly in the operation table.
\end{proposition}
\begin{proof}
Every test applied to a prefix was applied to the longer string with
the same bounds at its used coordinates. A budget extends along $e$
to an infinite branch. Conversely every scheduled test is eventually
applied along any branch, since only finitely many indices are used.
Restricting the branch along $e$ gives one budget. Use
Theorem~\ref{criterion:th:grid}. For effectiveness, code terms and rational
lists as finite strings. Use a fixed effective enumeration of all
finite lists of row parameters paired with positive precisions.
Compute its symbols and side conditions from the table. A failed side condition
can be replaced by an empty test. Every test takes finite time by its
explicit integer bounds.
\end{proof}

Thus a negative instance has a well-founded tree of obstructions.
One may equivalently assign ordinals to admissible nodes, strictly
decreasing under extension. Indeed a well-founded tree has such a rank
by recursion on successors, while no branch can carry decreasing ordinals.
The branching is generally infinite, so testing all finite depths does
not decide the existence of a branch.

\subsubsection{Recovering a field}
For a formally real field $F$ let $P(F)=\pSevenASub_F(F^3)$ with the standard
bilinear dot product. Here formally real means that $-1$ is not a sum
of squares. The form is anisotropic, so each subspace and its orthogonal
complement span the whole space directly. This is a complete modular
ortholattice of height three. Representations into lattices of algebraic
subspaces with involution are studied, for example, in
\cite[\S7, Lemma 7.4]{criterion:HS}. In the present problem sums in the target
can acquire additional vectors on closure. In particular a
one-dimensional subspace of a coordinate plane can give a graph
with proper dense domain.

\begin{theorem}\label{criterion:th:field}
For every countable formally real field $F$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $P(F)$ embeds in $\Lh(H)$ for some complex Hilbert space $H$.
\item $F$ embeds as a field in $\R$.
\item $P(F)$ embeds in $\Lh(\C^3)$.
\end{enumerate}
\end{theorem}
\begin{proof}
For (b) to (c) apply a real embedding of $F$ to basis coordinates and
take complex spans. Ranks of matrices over $F$ are unchanged since
nonzero minors remain nonzero. The map preserves sums, and hence
intersections by the dimension formula and inclusion. It preserves
orthogonality on generators and takes complementary dimensions to
complementary dimensions. It sends every nonzero subspace to a nonzero
one, so Lemma~\ref{criterion:lem:faith} applies. Clearly (c) implies (a).

For (a) to (b) we first identify the three coordinate images and then
recover a sufficiently large ring of bounded operators.

\smallskip\noindent\emph{Coordinate projections.}
Let $S$ denote the embedding and let $H=X_1\oplus X_2\oplus X_3$ be
the orthogonal decomposition into the images of the coordinate axes.
They are all nonzero. Write $[a,b,c]$ for the image of the ray spanned
by $(a,b,c)$, using this notation only for a nonzero triple. For an
axis or coordinate plane $E$ of the source the image of the coordinate
projection of a subspace $U$ onto $E$ is
\[
 S(E)\cap\pSevenAcl{S(U)+S(E)^\perp}=\pSevenAcl{P_{S(E)} S(U)}.
\]
Indeed the left side is the image of $E\wedge(U\vee E^\perp)$.
The equality follows by orthogonally projecting a convergent sequence
of sums, and by $P_{S(E)}u=u-P_{S(E)^\perp}u$. Thus each retained tuple
belongs to the indicated image, and the retained tuples are dense there.

\smallskip\noindent\emph{Identifying the axes.}
For $(u,v,w)\in[1,1,1]$ the vectors $(u,0,w)$ and $(0,v,w)$
belong to $[1,0,1]$ and $[0,1,1]$ respectively. Their difference belongs
to the join, and to the plane of the first two coordinates. That intersection is
$[1,-1,0]$. It is orthogonal to $(u,v,0)\in[1,1,0]$, giving
$\|u\|=\|v\|$. Permuting the roles of the axes gives all three equalities.
Density of the retained pairs gives the same norm equality for all
vectors in each two-coordinate diagonal. Each diagonal is therefore
the graph of a unitary between the corresponding axes. In fact its
projection to either axis is dense and closed, the latter by the norm
equality and completeness. On the dense set obtained from $[1,1,1]$
these unitaries compose consistently, hence they do so everywhere.
We henceforth identify the three axes with one Hilbert space $E_0$.
Pair diagonals have entries $(u,u)$ and their relative orthocomplements
have entries $(u,-u)$.

\smallskip\noindent\emph{Graphs and signs.}
For $a\in F$ the pairs in $[1,a,0]$ form the graph of a closed linear
operator $T_a$ with dense domain, since this subspace meets the second
axis in zero and projects densely to the first. It has zero kernel
if $a\ne0$. The graph is independent of the ordered choice of two
coordinates under our identifications. Indeed from $(u,v,0)$ one
can move $v$ to the spare coordinate with either sign by adding
$(0,-v,\pm v)$ and intersecting the join with the plane on the first
and third axes. In the source the join with $[0,-1,\pm1]$ followed
by this intersection takes $[1,a,0]$ to $[1,0,\pm a]$, with the
same sign. One can do this for any two positions.
Reversing the move gives equality of the transported spaces. Two
moves change a single sign. For a signed exchange use
\[
 (u,v,0)\ \longmapsto\ (u,0,-v)\ \longmapsto\ (0,u,-v)\
       \longmapsto\ (-v,u,0).
\]
Taking all signs positive exchanges the entries without a sign
change. The displayed moves send $[1,a,0]$ to $[-a,1,0]$.
The two rays are orthogonal,
so for all $(u,v),(u',v')$ on the first graph,
$\langle v,u'\rangle=\langle u,v'\rangle$.
In particular every everywhere-defined bounded $T_a$ is self-adjoint.

\smallskip\noindent\emph{Bounded slopes.}
If $a^2+b^2=1$ and $(u,v,w)\in[1,a,b]$, then $(-u,v,w)$ belongs
to $[-1,a,b]$. To see this, apply the sign rule to the retained pairs
$12$ and $13$. The two planes obtained by adjoining the missing axis
to the respective signed pair rays have meet $[-1,a,b]$. The two
triple rays are orthogonal, so
\[
 \|u\|^2=\|v\|^2+\|w\|^2.
\]
The retained pairs are dense in their graphs. Therefore both operators
are contractions on their domains. The closed graphs and dense domains
give everywhere-defined contractions.

Let $R\subseteq F$ consist of the scalars with bounded everywhere-defined
operators. It contains $0,1$, with operators $0,I$, and is closed under
negatives by the sign rule. For $a,b\in R$, the vectors of $[1,a,b]$
have the form $(u,T_a u,T_b u)$ for a dense set of $u$.
Adding $(0,T_b u,-T_b u)$ places $(u,(T_a+T_b)u,0)$ in
$[1,a+b,0]$, by the join with $[0,1,-1]$ and the meet with the
first coordinate plane. This closed graph thus contains the graph of
the bounded sum on the whole space. Being single-valued it equals that
graph. For $a\ne0$ retain the pairs $12,23,13$ of $[1,a,ab]$.
The same dense-domain argument gives $T_{ab}=T_bT_a$.
For $a=0$ the assertion follows from $T_0=0$.
Thus $R$ is a subring and $a\mapsto T_a$ is a unital ring homomorphism
into commuting bounded self-adjoint operators.
For each $s\in F$ put
\[
 c=\frac{1-s^2}{1+s^2},\qquad d=\frac{2s}{1+s^2}.
\]
The denominators are nonzero. Since $c^2+d^2=1$, both scalars lie
in $R$. The formula $s=d/(1+c)$ proves $\operatorname{Frac}(R)=F$.

\smallskip\noindent\emph{A single real character.}
The complex unital $C^*$-algebra generated by the $T_a$, $a\in R$, is
commutative. By the commutative Gelfand representation theorem \cite{criterion:Arveson} it is
$C(K)$ for its nonempty compact Hausdorff character space $K$. Each
$T_a$ becomes a real-valued continuous function. For $a\ne0$ its zero
set has empty interior. Otherwise a nonzero continuous function
supported in that interior would correspond to a nonzero operator $B$
with $T_aB=0$, contradicting the injectivity of $T_a$.
By countability and the Baire theorem there is a character $\chi$
avoiding all these zero sets. Now $a\mapsto\chi(T_a)$ embeds $R$
in $\R$ and extends uniquely to its fraction field. This proves (b).
\end{proof}

\begin{remark}\label{criterion:rem:fielddim}
For a fixed dimension the scalar field can matter. For example
$\Lh(\C^3)$ cannot embed in $\Lh(\R^3)$. If it did, the coordinate
axes would map to three mutually perpendicular real lines. The diagonal
identifications and sign moves in the proof use just the indicated
incidences and orthogonalities, which hold also in the complex source
with its Hermitian form. The pair of distinct rays $[1,\pSevenAdi,0]$ and
$[1,-\pSevenAdi,0]$ would therefore map to real lines of slopes $r,-r$.
They must be perpendicular, so $r^2=1$. Both possibilities already
occur as the images of the ordinary diagonals, contradicting injectivity.
\end{remark}

Countability in the last step matters. Take more than continuum many
independent indeterminates and the rational function field in them over
$\Q$. This field cannot embed in $\R$ by cardinality. It is formally
real since a putative sum of squares equal to $-1$ would involve only
finitely many indeterminates, which could be specialized to real numbers
avoiding the zero sets of the finitely many denominators.
On the product of unit intervals with
product probability measure, send each indeterminate to its coordinate.
Every nonzero polynomial involves only finitely many coordinates and
vanishes on a null set by induction and Fubini. A rational function
is therefore a finite real-valued measurable function almost everywhere,
and nonzero ones are nonzero almost everywhere. To each subspace of
$F^3$ assign the $L^2$ sections with values almost everywhere in the
complex span of a pointwise evaluated basis. This is closed since the
orthogonal projection onto that span is a measurable matrix of norm at
most one, obtained by Gram--Schmidt off a null set. For every fixed
finite computation, ranks are preserved almost everywhere by minors.
Hence meets and orthocomplements are preserved, the former by pointwise
intersection and the latter by the pointwise orthogonal projection.
A nonzero subspace has a nonzero square-integrable section by normalizing
one evaluated basis vector pointwise. Complements give joins and
Lemma~\ref{criterion:lem:faith} gives injectivity. Only finitely many null sets
are discarded for each calculation.

This construction with just one indeterminate $t$ also illustrates
the domain issue. The slope $1/t$ gives the graph of multiplication
by $1/t$ on $\{f\in L^2(0,1): f/t\in L^2(0,1)\}$. This domain
contains the functions supported away from zero and misses the
constant function $1$.

\subsubsection{A criterion on a field of arbitrary cardinality}

There is a replacement for a single real character when $F$ is
uncountable. Define the following subring intrinsically,
\[
 R_0=\pSevenAZZ[C_F]\subseteq F,\qquad
 C_F=\{a\in F:\exists b\in F,\ a^2+b^2=1\}.
\]
It has fraction field $F$ by the circle parametrization in the proof
of Theorem~\ref{criterion:th:field}. All the operators indexed by $R_0$ in that
proof are bounded regardless of cardinality.

\begin{theorem}\label{criterion:th:moment}
Let $F$ be a formally real field of any cardinality. The lattice
$P(F)$ embeds in a Hilbert lattice if and only if there is an additive
map $\lambda:R_0\to\R$ with $\lambda(1)=1$ and
$\lambda(a^2)\ge0$ for every $a\in R_0$ such that
\begin{equation}\label{criterion:eq:approx-inverse}
 \inf_{m\in\pSevenANN_{>0},\,s\in R_0}
     \frac{\lambda((m-ds)^2)}{m^2}=0
       \qquad(0\ne d\in R_0).
\end{equation}
\end{theorem}
\begin{proof}
For necessity use the representation $a\mapsto T_a$ of $R_0$
on $E_0$ from the proof of Theorem~\ref{criterion:th:field}. Fix a unit
vector $e$ and set $\lambda(a)=\langle e,T_a e\rangle$.
This is real and $\lambda(a^2)=\|T_a e\|^2$. On the closed real
linear span of the $T_a e$, each $T_d$ with $d\ne0$ restricts to
an injective self-adjoint operator for the real inner product.
Its range is dense there, since its orthogonal complement is
the kernel. As $e=T_1 e$ and the rational span consists of the
vectors $T_s e/m$, the required infimum is zero.

For the converse, every $a\in R_0$ satisfies
\begin{equation}\label{criterion:eq:squarebound}
 N^2-a^2\text{ is a sum of squares in }R_0
           \quad\text{for some }N\in\N.
\end{equation}
Indeed this holds for each generator, since its partner belongs to
$C_F$ too. It is invariant under negation and an increase of the
integer bound by adding copies of $1^2$. For addition with a common
bound $N$ use
\[
 (2N)^2-(a+b)^2=2(N^2-a^2)+2(N^2-b^2)+(a-b)^2.
\]
For multiplication use
$(NM)^2-(ab)^2=M^2(N^2-a^2)+a^2(M^2-b^2)$.
In particular,
$\lambda(a^2 r^2)\le N^2\lambda(r^2)$ for all $r\in R_0$.

Take a total Gram family $v(a)$ in a real Hilbert space $E$ with
$\langle v(a),v(b)\rangle=\lambda(ab)$. Positivity holds on integer
linear combinations by additivity, hence on rational combinations
and by continuity on real ones. Totality and the inner product
formula give additivity of $v$. For $u\in R_0^3$ let
$V(u)=(v(u_1),v(u_2),v(u_3))$. Send an $F$-subspace $U$ to
\[
 S(U)=\pSevenAcs\{V(u):u\in U\cap R_0^3\}\ \subseteq E^3 .
\]
This preserves the bounds, and orthogonal subspaces have orthogonal
images by the identity
$\langle V(u),V(w)\rangle=\lambda(u\cdot w)$.

To check joins, let $w\in (U+W)\cap R_0^3$ for two
subspaces $U,W$. Clear finitely many denominators to
write $d w=u+z$ with $0\ne d\in R_0$ and $u,z$ in the respective
subspaces with entries in $R_0$. For $s,m$ as in
\eqref{criterion:eq:approx-inverse}, $V(sdw)/m$ lies in $S(U)+S(W)$.
Taking $N$ common to the three entries of $w$ in
\eqref{criterion:eq:squarebound}, we obtain
\[
 \|V(w)-V(sdw)/m\|^2
   \le 3N^2\,\lambda((m-ds)^2)/m^2 .
\]
Thus $S(U+W)=\pSevenAcl{S(U)+S(W)}$. In particular a subspace and its
dot complement have orthogonal images with dense sum, so the images
are exact orthocomplements, and meets follow. Finally each nonzero
$U$ contains a nonzero $u\in R_0^3$ by clearing denominators.
If $d$ is a nonzero entry then $v(d)\ne0$. Otherwise
$\lambda(d^2)=0$ and the bound for $s$ gives $v(sd)=0$ for every
$s$, contradicting \eqref{criterion:eq:approx-inverse} since $\|v(1)\|=1$.
Use Lemma~\ref{criterion:lem:faith} and complexify.
\end{proof}

\subsection{Complexity of countable input}\label{criterion:sec:hard}\label{orig:criterion:5}

We use full tables on $\N$ with the product topology on their entries,
including the two constants. The OML axioms cut out a closed subspace.
A set is \emph{analytic} if it is the projection of a closed set after
adjoining a sequence of natural numbers. Completeness below is for
continuous reductions from analytic subsets of Baire space. For
effective input we use indices of programs for all table operations,
declaring invalid or partial tables negative.

\begin{theorem}\label{criterion:th:analytic}
The set of embeddable OML tables on $\N$ is complete analytic,
hence non-Borel. The
corresponding index set is $\Sigma^1_1$-complete under computable
many-one reductions. Both hardness results hold with outputs restricted
to complete modular ortholattices of height three whose every finite
partial diagram embeds in $\Lh(\C^3)$. On these outputs a positive
instance always has a representation in $\C^3$.
\end{theorem}

Here a finite partial diagram specifies a finite subset of the lattice
with distinct elements kept distinct and all named operations whose
arguments and results belong to the subset. We prove the lower bound
in two steps. First we code the branch problem by the presence of a
transcendental real in a compact set. Then a countable field enforces
exactly that condition.

\begin{lemma}\label{criterion:lem:treegap}
Uniformly relative to a tree $T\subseteq\N^{<\N}$ containing the
empty string, one can enumerate a set $G_T$ of pairs of rationals
$-1<a<b<1$ such that $T$ has an infinite branch if and only if some
transcendental $x\in(-1,1)$ avoids every $(a,b)$ in the list.
\end{lemma}
\begin{proof}
Code a pair $(k,\delta)\in\N\times\{0,1\}$ by a block of
$2k+\delta$ zeros followed by a one. A finite binary word is legal if
the sequence of first entries of its completed blocks belongs to $T$.
An unfinished final block imposes no additional condition.
Map legal infinite streams to the usual ternary Cantor set by using
digits $0,2$ for the two symbols, and call the image $K_T$.
Equivalently intersect the nested finite unions of closed ternary
cylinders for the legal prefixes of each length. The separated
cylinders at a fixed level give unique prefixes and their diameters
tend to zero. Thus $K_T\subseteq[0,1]$ is compact.
If there is no branch, every such stream is eventually zero, hence
its value is rational. Along a branch the free bits $\delta$ give a
continuum of distinct values. Since the algebraic reals are countable,
some value is transcendental.

Enumerate every pair as in the statement for which $[a,b]$ is disjoint
from one of the finite unions of cylinders. This requires only finite
tests with rational endpoints and finitely many membership queries to
$T$. By compactness the resulting pairs are exactly those with
$[a,b]\cap K_T=\varnothing$. Their open intervals cover the complement
of $K_T$ in $(-1,1)$ by rational density. Transcendental values cannot
be endpoints of $[-1,1]$.
\end{proof}

\begin{lemma}\label{criterion:lem:gapfield}
Given an enumeration of any $G$ of rational pairs $-1<a<b<1$, form
the following field in a fixed algebraic closure of $\Q(t)$, with
$t$ an indeterminate,
\begin{equation}\label{criterion:eq:gapfield}
 F_G=\Q(t)\Big(\sqrt{1-t^2},\
              \sqrt{(t-a)(t-b)}\ \big|\ (a,b)\in G\Big).
\end{equation}
It is countable and formally real. It embeds in $\R$ if and only if a
transcendental in $(-1,1)$ avoids all the indicated gaps. A field table
is computable uniformly in the enumeration, allowing empty stages.
\end{lemma}
\begin{proof}
Any embedding makes $t$ a transcendental real, and the squares in
\eqref{criterion:eq:gapfield} must be nonnegative. Conversely choose an allowed
transcendental and specialize $t$ to it. This embeds $\Q(t)$ into
$\R$. Extend into $\C$ along the algebraic extension. Each chosen
root has nonnegative real square and hence is real. Thus the extension
on the displayed field has real image. For finitely many pairs there
is always such a transcendental, in the interval just above $-1$ below
all the left endpoints. Any expression of $-1$ as a sum of squares in
$F_G$ would use only finitely many roots, an impossibility. Countability
follows from the generators.

For the uniformity assertion, process the radicands as they arrive,
keeping a list $d_1,\ldots,d_j$ independent modulo squares in
$\Q(t)^\times$. This independence is decidable for these particular
products. Record parity at each rational linear factor and the sign of
the leading coefficient, which is $1$ or $-1$. The product is a square
exactly when all parities vanish and the sign is positive. This follows
from unique factorization, and a square root in the positive case is
obtained by halving exponents. If a new radicand $d$ satisfies
$d\prod_{i\in S}d_i=q^2$, both square roots
$\pm q/\prod_{i\in S}\sqrt{d_i}$ already lie in the field.

For clarity, independent square classes give a basis of the extension
over $\Q(t)$ consisting of all square-free monomials in the selected
roots. Inductively all independent sign changes act on the old field.
If $y^2$ is a nonzero base-field element then each sign change sends
$y$ to $\pm y$. Distinct monomials have distinct sign characters, so
$y$ is a multiple of just one monomial. An independent next radicand
therefore has no square root in the old field. Its adjunction doubles
the degree and permits all sign changes, proving the induction.

Arithmetic and equality in each finite stage are effective in this
basis, with inverse of a nonzero element found by linear algebra.
The old basis coordinates are preserved by appending zeros at later
stages. At time $s$ run the gap enumeration for $s$ steps from the
start and visit the first $s$ expressions for each stage seen so far,
including the initial field. Discard repetitions by equality in
a common stage. This gives a duplicate-free enumeration
of an infinite field since it already contains the rationals. To compute
operations on enumeration indices, find the operands, calculate the
result at a common stage, and search the enumeration for its index.
All searches terminate even if no further gap is ever enumerated.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion:th:analytic}]
The upper bound follows from Proposition~\ref{criterion:prop:tree}. For fixed
budgets, failure of any prefix test on a full table is detected by
finitely many entries. Thus the relation between valid tables and their
admissible infinite sequences is closed. For indices, totality and the
OML axioms are arithmetical, and the remaining condition has one
existential function quantifier followed by arithmetical tests.

We recall the reduction benchmark (see also \cite{criterion:Kechris} for the
classical setting). The set of trees on $\N$ with a branch is complete
analytic. Indeed represent an analytic subset of $\N^\N$ by a closed
set of pairs of sequences. The tree of equal-length prefix pairs
meeting that closed set has precisely the closed set as its paths.
For an input sequence, take the section at its successive prefixes.
Membership of a finite string uses only a finite prefix of the input.
Adding the empty string if necessary does not change branch existence.
In the effective setting the same benchmark is complete for
$\Sigma^1_1$ on recursive tree indices. Explicitly, write an existential
function quantifier followed by an arithmetical formula in prenex form.
Code the numerical existential choices as functions of preceding
universal choices, all combined with the original witness in one
sequence. This gives a universal list of computable oracle checks.
At level $n$ simulate the first $n$ checks for $n$ steps on the given
prefix, postponing any check that queries a missing entry. Reject on
a completed failure. This recursive tree has a branch exactly when
there is a witness, since each total evaluation uses finite time
and finitely many queries. One may use a decidable matrix with only
total oracle evaluations by taking the usual bounded computation
predicates in the arithmetical formula.

Apply Lemmas~\ref{criterion:lem:treegap} and~\ref{criterion:lem:gapfield} and output the
table of $P(F_{G_T})$. In dimension three, enumerate subspaces by their
unique reduced row echelon bases, with zero rows removed. Equality,
intersection, sum and the dot complement are computed by elimination.
The table is infinite, for example by the different rational slopes.
The construction is uniform with a tree oracle, so each output entry
uses only finitely many queries and the map on tree codes is continuous.
For a recursive tree the program index can be obtained uniformly.
Theorem~\ref{criterion:th:field} gives the required equivalence. A finite partial
diagram involves finitely many coordinates of finitely many subspaces
and therefore only finitely many adjunctions. The corresponding finite
stage embeds in $\R$, and extension of scalars preserves the diagram
by ranks. This proves the assertion about finite partial diagrams.
\end{proof}

\paragraph{Why Borel tests cannot suffice.}
Here are details of the diagonal argument for the non-Borel conclusion.
Write $\mathcal N=\N^\N$. Enumerate all pairs of finite strings of
equal length. A code $c\in\mathcal N$ selects those pairs at whose
indices its values are nonzero. Let $U(c,x)$ mean that for some
$y\in\mathcal N$ all pairs of corresponding prefixes of $x,y$ are
selected. The condition before projection is closed, and the sections
$U(c,\cdot)$ run through all analytic subsets of $\mathcal N$ by the
prefix description above. Then $\{x:U(x,x)\}$ is analytic and its
complement cannot be any section $U(c,\cdot)$, by taking $x=c$.
Every Borel subset of $\mathcal N$ is analytic \cite[\S14]{criterion:Kechris}.
Thus this diagonal set is non-Borel, and so is the set in
Theorem~\ref{criterion:th:analytic} by the continuous reduction.

\begin{corollary}\label{criterion:cor:finiteinsuff}
There is no algorithm deciding embeddability for computable countable
OML tables, even with the promise in Theorem~\ref{criterion:th:analytic}.
Even in that family, unbudgeted finite satisfiability of the rows is
insufficient.
\end{corollary}
\begin{proof}
For the first statement one can already use the recursive tree that
has its unique string $0^n$ at level $n$ exactly while a given
computation has not halted in its first $n$ steps, always retaining
the root. For the second, take any well-founded input tree. A finite
list of rows uses only finitely many source elements, including the
parameters of subterms, the bounds, and the values of the operations
needed in the rows. Embed their finite partial diagram in $\Lh(\C^3)$.
Use projections onto those spaces and make the finitely many
decomposition choices as in the forward proof of
Theorem~\ref{criterion:th:grid}. Repeated occurrences of a term use the same
choice. This gives a real solution to the finite list. A common budget
for all lists and precisions would give a representation by
Theorem~\ref{criterion:th:grid}, contradicting the reduction for the chosen
well-founded tree in Theorem~\ref{criterion:th:analytic}.
\end{proof}

In fact such a negative instance satisfies every universal sentence
of $\Lh(\C^3)$ and of $\Lh(\ell^2(\N,\C))$ in the given signature.
A violation would be witnessed by finitely many subterm values.
Use the finite diagram property and, for the second target, amplification.
This observation applies in particular to all quasi-identities.
The failures of quasi-identities are existential witnesses with a
disequation. The transfer here is of universal truths from target to
source.

\subsubsection{A failure of detection by countable sublattices}

\begin{theorem}\label{criterion:th:long}
There exists a complete modular ortholattice $L$ of height three
and cardinality $\aleph_1$ such that every countable subortholattice
embeds in $\Lh(\C^3)$, while $L$ has no embedding in any Hilbert
lattice. In fact every countable subset is contained in a countable
subortholattice with such a three-dimensional embedding.
\end{theorem}
\begin{proof}
Take indeterminates $x_\alpha$ for $\alpha<\omega_1$. In an algebraic
closure of their rational function field over $\Q$ adjoin one choice
of each of the following roots,
\[
 \sqrt{1-x_\alpha^2}\quad(\alpha<\omega_1),\qquad
 \sqrt{x_\beta-x_\alpha}\quad(\alpha<\beta<\omega_1).
\]
Call the resulting field $F$. For $J\subseteq\omega_1$ let $F_J$
be generated over $\Q$ by the variables and chosen roots whose
indices are all in $J$. Every countable subset of $F$ lies in some
$F_J$ with $J$ countable, by finite support of each expression.

Each such $F_J$ embeds in $\R$. Choose pairwise disjoint open
subintervals of $(0,1)$ ordered according to $J$, by embedding the
countable lexicographic order $J\times\{0,1\}$ into the rationals
in $(0,1)$. To construct that order embedding, enumerate the elements
and at each step insert a rational respecting the finitely many previous
choices. In the respective intervals choose algebraically independent
reals by avoiding the countably many reals algebraic over the field
generated at each finite stage. This realizes the required strict order.
Map the variables to these values and extend the embedding into $\C$
along the algebraic extension. The specified roots are all real because
their squares are positive reals. In particular $F$ is formally real,
since a contrary witness would involve only finitely many indices.

Take $L=P(F)$. It has cardinality $\aleph_1$ by finite bases and
the distinct slopes. For a countable subset of $L$, include all the
entries of chosen bases in one $F_J$ as above. The scalar extension
$P(F_J)\to P(F)$ is a lattice embedding with orthocomplement by
the rank argument of Theorem~\ref{criterion:th:field}. Its image contains the
prescribed subset and embeds in $\Lh(\C^3)$.

Suppose now that $L$ has a Hilbert representation. In the bounded
operator construction of Theorem~\ref{criterion:th:field}, every $x_\alpha$
belongs to $R$ by the circle relation. If $\alpha<\beta$ write
$\sqrt{x_\beta-x_\alpha}=a/b$ with $a,b\in R$, $b\ne0$. Put
$D=T_{x_\beta}-T_{x_\alpha}$. This is self-adjoint and injective.
Since $D T_b^2=T_a^2$, commutativity gives
\[
 \langle T_b v,D T_b v\rangle=\|T_a v\|^2\ge0 .
\]
The range of $T_b$ is dense by self-adjointness and injectivity.
Thus $D$ is positive, and $\langle v,Dv\rangle>0$ for $v\ne0$,
by the positive square root and injectivity. For a fixed unit $v$,
$\alpha\mapsto\langle v,T_{x_\alpha}v\rangle$ is strictly increasing.
The intervals between successive values would contain uncountably
many distinct rationals. This contradiction finishes the proof.
\end{proof}

Thus even testing every countable piece in the smallest dimension
allowed by height can miss a global obstruction. This distinguishes
the simultaneous choice in \eqref{criterion:eq:grid} from choices made afresh
on smaller sublattices.

\subsection{Three generating points and fixed-chart extension}\label{orig:planes:1}\label{sec:planes}
The scalar planes above need not be generated by three points. The stronger family is obtained by a twisted division ring with involution and a fixed base. A plane includes the points, lines, bounds and polarity; its height counts strict steps, its points are atoms, and generation includes the polarity. The fixed-chart statement matters because abstract embeddability need not imply extension of a prescribed witness.
A marking by three elements determines a binary sequence by listing
the truth values of all equalities between terms in three variables
in a fixed effective order. Call this the \emph{equality diagram}.
A finite part may prescribe both equalities and disequalities.
A tree is a prefix-closed subset of $\N^{<\N}$ containing the
empty sequence. Write $[T]$ for its set of branches.

\begin{theorem}\label{planes:family}
There is a computable representable plane $L_*$ with generating
points $U_*,V_*,W_*$ and a uniform construction from trees $T$
of countably infinite simple complete modular ortholattices $L_T$
of height three, generated by points $U_T,V_T,W_T$, with the
following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $L_T$ embeds into a Hilbert lattice if and only if
$[T]\ne\varnothing$. One may use either field and any fixed
infinite-dimensional Hilbert space over it.
\item There is an embedding $j_T:L_*\to L_T$ taking the first two
marks to their counterparts. Its image together with $W_T$ generates
$L_T$. With just the first two marks named, $L_T$ and $L_*$ have
the same universal theory and the same existential theory.
\item There is a single computable sequence of points
$(W_{*,d})_{d\ge1}$ in $L_*$ such that for each $T$ there are
indices $d_1<d_2<\cdots$ for which the equality diagrams of
$(U_*,V_*,W_{*,d_n})$ converge to that of $(U_T,V_T,W_T)$.
Thus every finite part is realized in $L_*$ with the first two
points unchanged.
\item One finite diagram common to $L_*$ and every $L_T$ excludes
realizations in all nonzero finite-dimensional Hilbert spaces.
\end{enumerate}
The tables on $\N$, the markings, the embeddings $j_T$ and the
equality diagrams are computable relative to $T$, uniformly.
\end{theorem}

A representation is fixed in the next assertion, including all its
values on the base plane. Extending it means exact agreement on
$j_T(L_*)$ after identification by $j_T$.

\begin{theorem}\label{planes:extension}
There is a fixed computable embedding $\rho_*:L_*\to\Lh(H_0)$ on
a separable infinite-dimensional complex Hilbert space such that
\[
 [T]\ne\varnothing
 \ \Longleftrightarrow\
 \exists\rho:L_T\hookrightarrow\Lh(H_0)\quad \rho j_T=\rho_* .
\]
Every finite part of the diagram with parameters from the whole
base plane has a realization in $\Lh(H_0)$ fixing $\rho_*$.
With just the constants $\rho_*(U_*),\rho_*(V_*)$, one can instead
ask for a single closed subspace satisfying a countable set of
equations. These systems are uniformly computable from $T$, have a
solution exactly for trees with branches, and every finite subsystem
has a solution inside $\rho_*(L_*)$.
\end{theorem}

\begin{theorem}\label{planes:targets}
Let $M$ be a nonzero complex von Neumann algebra.
The plane $L_T$ embeds into its projection lattice $\pSevenLPrj(M)$
if and only if $T$ has a branch and $M$ has no nonzero central
summand of type $\mathrm I_n$ for any $1\le n<\infty$.
In particular a single hyperfinite $\mathrm{II}_1$ factor suffices
for all positive instances.
\end{theorem}

\begin{corollary}\label{planes:complex}
Hilbert representability of the marked tables and of the equality
diagrams in Theorem~\ref{planes:family} is complete analytic, even subject
to the stated structural and finite restrictions. The upper bounds
refer to the ambient codes with these restrictions. The lower
bound reductions take values within the constructed family and
do not require recognition of its exact image. The extension
and single-unknown problems of Theorem~\ref{planes:extension} are complete
analytic as well. For computable inputs the corresponding index
sets are $\pSevenLsig$-complete. For embeddings into $\pSevenLPrj(M)$ the continuous
lower bound holds for every fixed $M$ satisfying the type condition,
with complete analytic complexity when $M$ has separable predual.
The effective result holds for a standard presentation of the
hyperfinite $\mathrm{II}_1$ factor.
\end{corollary}

For instance, taking the tree consisting of the root alone
gives a computable negative example. Every finite part of its
marked diagram occurs in the same positive plane as for a tree
with a branch. Thus the finite obstruction in Theorem~\ref{planes:family}(iv)
distinguishes dimensions even though it cannot distinguish
representability.

Here and in Section~\ref{planes:codes}, completeness uses continuous
reductions from analytic subsets of Baire space, or computable
many-one reductions for the lightface class $\pSevenLsig$ of sets of
integers. The lower bounds use only the displayed family. Upper
bounds concern ambient coding spaces with the indicated restrictions.
In particular, we need no recognition procedure for the exact range
of the construction.

\subsubsection{Background and strategy}
The countable field criterion of \cite[Theorem~4.2]{D25132370} is an
essential input. For a countable formally real field $F$, the
standard plane over $F$ is representable precisely when $F$
embeds into $\R$. The tree construction in \cite[Theorem~5.1]{D25132370}
already gives complete analytic complexity for countable tables.
Its positive planes embed into $\Lh(\C^3)$. Here we need to
recover an entire field from a bounded number of points and to
compare finite calculations made in different planes. In particular,
our finite obstruction occurs even in the positive cases.
The example of \cite[Theorems~1.1 and 4.1]{criterion:Higuchi} admits no
bounded ortholattice embedding into a $\sigma$-complete
orthomodular lattice,
even without requiring preservation of countable joins. Here
every source plane is itself complete.

Herrmann \cite[p.~241]{planes:Herr} constructed a three-generated modular
ortholattice with an infinite independent sequence of perspective
elements. For projective geometries, ring interpretations and
generating orthogonal frames see Herrmann and Roddy
\cite[Theorems~2.10 and 4.12, Proposition~4.15 and Corollary~4.16]{criterion:HR}.
The task here is to obtain the frame and the scalars from three
points in dimension three. We use graph operations familiar from
coordinatization \cite[Fact~12]{planes:Complexity}. The finite-dimensional
decision problems in \cite[Theorem~20]{planes:Complexity} and the word
problem for classes in \cite[Proposition~4.17]{criterion:HR} differ from
recognizing representability from a supplied decidable word problem.
The reconstruction of regular rings in \cite[Theorem~6.2 and
Corollary~6.3]{planes:HN} uses inner product space representations with
algebraic joins. A Hilbert representation here may have nonclosed
algebraic sums.

We first build a division ring with involution and compute its
center. Three points then recover its two generators. To build the
Hilbert representation we clear denominators before taking closures
and prove a dimension equality by finite compressions. An index-two
calculation supplies the common obstruction. The final steps use two
different changes of scale on integer coordinates. A variable scale
transfers finite calculations into one plane. A fixed scale preserves
the representation of the whole base plane.

\subsection{Encoding a field by two elements}\label{planes:ring}\label{orig:planes:2}

Let $F$ be a countable formally real field, $E=F(\pSevenLii)$ with
$\pSevenLii^2=-1$, and use conjugation on $E$. Choose a sequence listing
$F^\times$ with repetitions allowed and
$c_1=c_2=1,\ c_3=2$. Put
\[
 q_n=(1+\pSevenLii c_n)/(1-\pSevenLii c_n).
\]
Then $q_n^*=q_n^{-1}$ and $q_n^2\ne1$. The index $n$ will be a
distance between two coordinates. Our aim is to recover the sequence
of squares $c_n^2$ by conjugating one generator by powers of the other.

\subsubsection{A twisted group algebra}
Let $A=\pSevenLZZ^{(\pSevenLZZ)}$, with basis $\epsilon_j$ and shift
$\theta\epsilon_j=\epsilon_{j+1}$. For $u,v\in A$ put
\[
 \alpha(u,v)=\prod_{j<k}q_{k-j}^{-u_kv_j}.
\]
This shift-invariant bicharacter makes the $E$-space $R_0$ with
basis $a^u$ an associative algebra by
$a^ua^v=\alpha(u,v)a^{u+v}$. Writing $a_j=a^{\epsilon_j}$ gives
$a_ja_k=q_{k-j}a_ka_j$ for $j<k$, and $a^u$ is the product in
increasing order of indices. Extend the shift to $R_0$ and set
\[
 R=R_0[t,t^{-1};\theta],\qquad
 \Gamma=A\rtimes_\theta\pSevenLZZ .
\]
Thus $ta_jt^{-1}=a_{j+1}$. For $g=(u,m),h=(v,l)$,
\[
 gh=(u+\theta^m v,m+l),\qquad b_g=a^ut^m,\qquad
 b_gb_h=\alpha(u,\theta^m v)b_{gh}.
\]
Each $b_g$ is invertible. Conjugate-linear extension of
$b_g^*=b_g^{-1}$ defines an involution since conjugation inverts
each multiplier. In particular the identity coefficient of
$x^*x$ is the sum of the squared moduli of the coefficients of $x$.

\begin{lemma}\label{planes:ore}
$R_0$ and $R$ are two-sided Ore domains. In the division ring
$D=\pSevenLFrac R$ the involution extends uniquely, and for any finite list
one has $\sum x_i^*x_i=0$ only if all $x_i=0$.
\end{lemma}
\begin{proof}
Order $A$ by the last coordinate of disagreement. The product of
two highest terms has nonzero coefficient and is the unique highest
term. The same argument in the $t$-degree proves the assertion
about zero divisors for $R$.

We give the dimension argument for the Ore condition, a special
case of the amenable crossed-product result in
\cite[\S1.2, Theorems~1.5 and 1.6]{planes:LLS}. The finite sets
\[
 B_N=\{(u,m): |m|\le N,\ \pSevenLsupp u\subseteq[-N,N],\
                      |u_j|\le N\text{ for all }j\}
\]
are right F\o lner. Right multiplication by the index of $t$ can
leave the box only at one endpoint of the time interval. Right
multiplication by the index of $a_0$ increases just $u_m$, so the
fraction leaving is $1/(2N+1)$. The same estimates hold for the
inverses. These elements generate $\Gamma$, so a telescoping
estimate for translated symmetric differences gives
$|B_NS\setminus B_N|=o(|B_N|)$ for finite $S$. Inversion gives
left F\o lner sets.

For nonzero $x,y\in R$ take $S$ containing both supports and the
identity. Choose nonempty finite $B$ with $|SB|<2|B|$. Left
multiplication by $x$ and by $y$ takes the span of $B$ injectively
into the span of $SB$. The images intersect nontrivially, giving
a common right multiple. Apply the involution for the other side.
For $R_0$ the same proof uses boxes in the finitely many coordinates
involved, and also works within each such coordinate algebra.

Ore localization now gives $D$ and extends $*$ by passage to the
opposite ring. For $x_i\in R$ the identity coefficient of the sum
in question is a sum of squares in $F$, so formal reality suffices.
For $x_i\in D$ take a nonzero common right denominator $d$ and
multiply the equality on the left by $d^*$ and on the right by $d$.
\end{proof}

We use infinite cyclic lamps and a multiplier. The finite-lamp
example of \cite{planes:LSch} illustrates the importance of the domain
hypothesis. For rank completions of ordinary amenable group algebras
see also \cite[Theorems~1 and 2]{planes:Elek}.

\subsubsection{Recovering the scalars}
Write $X_j=a_j+a_j^{-1}$, $Z_j=a_j-a_j^{-1}$, $X=X_0$, $Z=Z_0$.
Let $K$ be the division subring of $D$ generated over the prime
field by $X$ and $t$. Since $X^*=X$ and $t^*=t^{-1}$ it is stable
under $*$. Generation here permits division.

\begin{proposition}\label{planes:center}
The center and the self-adjoint elements of the center satisfy
\[
     \mathrm Z(K)=E,\qquad
     \mathrm Z(K)\cap\{x\in K:x^*=x\}=F .
\]
\end{proposition}
\begin{proof}
Fix $n>0$, put $Y=t^nXt^{-n}$, $q=q_n$, $s=q+q^{-1}$, and write
$a=a_0$, $b=a_n$. Expanding with $ab=qba$ gives
\[
 C=X^2Y+YX^2=sB+(4-s^2)Y,\qquad B=XYX.
\]
Indeed the coefficients at $a^{2\varepsilon}b^\delta$ agree by
$1+q^{-2\varepsilon\delta}=s q^{-\varepsilon\delta}$ for signs
$\varepsilon,\delta$. At $b^\delta$ the coefficients in $C,B$
are $4,s$, respectively. Thus with $[P,Q]=PQ-QP$ we have
$[Y,C]=s[Y,B]$. The coefficient of $a^2b^2$ in
$YXYX-XYXY$ is $q^{-3}-q^{-1}\ne0$. Right division gives $s\in K$
and hence
\[
                  c_n^2=4/(s+2)-1\in K.
\]
We know the squares of every $x\in F$ and of $x+1$, including zero.
Subtraction recovers $2x$. Also $q_1=q_2=\pSevenLii$, whence
\[
                  X_0X_2X_1=\pSevenLii X_1X_2X_0.
\]
For each choice of exponents $\varepsilon,\delta,\eta=\pm1$
on $a_0,a_1,a_2$, the ratio of coefficients in the two ordered
products is $\pSevenLii^{\varepsilon(\delta+\eta)-\delta\eta}=\pSevenLii$.
All factors are nonzero, proving $E\subseteq K$.

In fact the centralizer of $K$ in $D$ is $E$. Let $z\in D$
commute with $K$ and use the two Ore conditions to write
$z=Q^{-1}S=P R_1^{-1}$ with $Q,S,P,R_1\in R$ and $Q,R_1\ne0$.
Since $t^k X_k\in K$, multiplying the commutation equation on
the left by $Q$ and on the right by $R_1$ gives
\[
                 Q t^k X_k P=S t^k X_k R_1 \qquad(k>0).
\]
We choose one $k$ for which no two terms in either expansion
can have the same group index. Take an integer $N\ge0$ bounding the absolute
values of all time coordinates and all occupied lamp positions in
the four supports, and put $k=10(N+1)$. For $g=(u,m)$ in the
support of $Q$ or $S$, $h=(v,n)$ in that of $P$ or $R_1$ and
$\varepsilon=\pm1$, the monomial $b_g t^k a_k^\varepsilon b_h$
has index
\[
 \bigl(u+\theta^{m+k}v+\varepsilon\epsilon_{m+2k},\ m+k+n\bigr).
\]
Indeed $a_k^{-1}=a^{-\epsilon_k}$, and the intervening time shift
acts on both the marked lamp and the right factor. The three
lamp contributions have disjoint windows
\[
 [-N,N],\qquad [k-2N,k+2N],\qquad [2k-N,2k+N].
\]
The last recovers $m$ and the sign, the first recovers $u$, and
the middle then recovers $v$. The total time determines $n$.
Thus the index determines the triple $(g,\varepsilon,h)$.

The coefficient contributed by the ordered monomial is the same
nonzero phase on each side, namely
\[
 \alpha(u,\varepsilon\epsilon_{m+2k})\,
 \alpha(u+\varepsilon\epsilon_{m+2k},\theta^{m+k}v).
\]
Cancelling it in the coefficient comparison gives
$Q_g P_h=S_g(R_1)_h$, with missing coefficients read as zero.
Fix $h$ with $(R_1)_h\ne0$. Then $S=cQ$ for
$c=P_h/(R_1)_h\in E$, so $z=c$ by centrality of the scalars.
Conversely $E$ centralizes all of $D$. Since $E\subseteq K$,
this proves the center assertion. Conjugation fixes just $F$ there.
The restriction to the center is essential. For instance $X$ is
self-adjoint but $tXt^{-1}=X_1\ne X$ by the monomial basis.
\end{proof}

\begin{lemma}\label{planes:index}
The automorphism $\iota$ fixing $E,t$ and inverting all lamps
satisfies
\[
                  D=K\oplus ZK,\qquad D^\iota=K .
\]
\end{lemma}
\begin{proof}
The rule is multiplicative since $\alpha(-u,-v)=\alpha(u,v)$ and
negation commutes with the shift. It fixes $K$ and negates $Z\ne0$.
For $j\ne0$ let $q=q_j$ for $j>0$ and $q=q_{-j}^{-1}$ otherwise.
Put $r=(q+q^{-1})/2$, $h=(q-q^{-1})/2\ne0$. Commuting signed
powers past each other contributes $r-\varepsilon\delta h$, so
\begin{equation}\label{planes:comm}
 X_jX=rXX_j-hZZ_j,\qquad X_jZ=rZX_j-hXZ_j .
\end{equation}
Consequently $ZZ_j\in K$ and, since $Z^2=X^2-4$,
$Z_j=Z(Z^{-2}ZZ_j)\in ZK$.
The right $K$-space $W=K+ZK$ is preserved by left multiplication
by $X$ and $Z$ since they commute and $Z^2\in K$. It is preserved
by $t$ since $tZ=Z_1t$, and by $E$ by centrality. The elements
preserving $W$ form a division subring, since a nonzero such map
is injective and $W$ is finite dimensional over $K$. This subring
contains $a_0=(X+Z)/2$ and all its shifts, hence is $D$. Now
$1\in W$ implies $W=D$. The two summands have opposite signs
under $\iota$, proving directness and the assertion about fixed
elements.
\end{proof}

\subsection{Three points recover the plane}\label{planes:points}\label{orig:planes:3}

For a division ring $B$ with involution as in Lemma~\ref{planes:ore},
let $\pSevenLPlanes(B)$ be all right subspaces of $B^3$ with the polarity
from the form $x^*y$ on columns. Write $[x]=xB$ for a point.
Anisotropy gives orthogonalization and the direct decomposition
into any subspace and its polar. Indeed, for a nonzero column
$v$, subtracting $v(v^*v)^{-1}v^*x$ from $x$ makes the result
orthogonal to $v$, and one proceeds inside this polar. The lattice is modular of height
three and complete, since any span is a finite subspan. It is
simple even as a bounded lattice. A nontrivial congruence first
identifies a proper inclusion by meeting two identified elements
with one of them. Meeting with a point in the difference then
collapses that point to zero. For any other point $p$, choose a
third point on the line through it and the collapsed point.
Joining the latter with the third point and meeting with $p$
collapses $p$ as well. Three independent points span the unit.

Extension of scalars along any inclusion of the division rings
under consideration preserves ranks by elimination. Consequently
it preserves inclusion and reflects equality, preserves sums by
construction and intersections by dimension. For inclusions
respecting the involution, orthogonality and complementary
dimensions give preservation of polars.

\subsubsection{Graph operations}
In a chosen ordered basis let $E_i$ be its axes,
$E_{ij}=E_i\vee E_j$, and $N_{ij}=[e_i-e_j]$. In this paragraph
we can equally well use three copies of a vector space with
$N_{ij}$ the graph of minus the identity. For distinct $i,j,k$
let $\pSevenLGr_{ij}(A)$ have entries $x,Ax$ in slots $i,j$ and zero
elsewhere. In the division ring case $A$ acts by left multiplication.
The following operations use algebraic sums.

Joining a graph with $N_{jk}$ and meeting with $E_{ik}$ replaces
the output slot $j$ by $k$, with unchanged value. Indeed adding
$(0,y,-y)$ to $(x,Ax,0)$ forces $y=-Ax$ when the middle slot
vanishes. The input moves in the same way. Three moves through
the spare slot interchange the positions of input and output.
Reading the result in the original direction gives the inverse
when $A$ is invertible. For addition take
\[
 (\pSevenLGr_{12}(A)\vee E_3)\wedge(\pSevenLGr_{13}(B)\vee E_2)
            =\{(x,Ax,Bx)\}.
\]
Joining with $N_{23}$ and cutting with $E_{12}$ gives the graph
of $A+B$. For composition take
\[
 (\pSevenLGr_{12}(A)\vee E_3)\wedge(E_1\vee\pSevenLGr_{23}(B))
            =\{(x,Ax,BAx)\}.
\]
Joining with $E_2$ and cutting with $E_{13}$ gives $BA$ in
that order. The graph of zero is an axis. Composing two copies of
$-1$ gives $1$, and composing with $-1$ negates a value.
All of this works without orthogonality of the chosen basis.

\begin{proposition}\label{planes:three}
In standard coordinates put
\[
 U=[u],\quad V=[v],\quad W=[w],\qquad
 u=\begin{pmatrix}1\\0\\0\end{pmatrix},\quad
 v=\begin{pmatrix}1\\X\\0\end{pmatrix},\quad
 w=\begin{pmatrix}1\\X^{-1}t\\1+X\end{pmatrix}.
\]
The points $U,V,W$ generate $L=\pSevenLPlanes(K)$ as an ortholattice.
\end{proposition}
\begin{proof}
The columns are a basis since $X$ and $1+X$ are nonzero by their
supports. Use this basis temporarily. Its Gram matrix is
\[
 \begin{pmatrix}
 1&1&1\\
 1&1+X^2&1+t\\
 1&1+t^{-1}&2+t^{-1}X^{-2}t+2X+X^2
 \end{pmatrix}.
\]
Each row gives the equation of the corresponding polar. Cutting
the first polar with the three coordinate planes gives exactly
the $N_{ij}$. By the graph operations the coefficients obtainable
in these coordinates form a division subring. Cutting either
remaining polar with $E_{1j}$, $j=2,3$, gives the negative of
its $j$th coefficient as a graph with value in slot one.
Thus we obtain, in succession, $X^2$, $t$ and the last diagonal
entry. Subtracting $2+t^{-1}(X^2)^{-1}t+X^2$ and dividing by two
recovers $X$. The subring is all of $K$.

Normalize any nonzero coordinate of a column to one by right
multiplication. Two graphs with that common input determine the
point by the intersection used for addition. Joining points
gives every subspace.
\end{proof}

\subsubsection{A common finite obstruction}\label{planes:obstruction}
The following argument only uses equations. This detail matters
when passing to a central summand of a target.

\begin{proposition}\label{planes:finite}
There is a single finite configuration contained in every plane
$\pSevenLPlanes(K)$ constructed from a field $F$ and a sequence $c$
as in Section~\ref{planes:ring}. Its indicated bounded lattice equations
have no solution in any nonzero finite-dimensional Hilbert lattice.
The configuration can be taken with all induced operation entries, including
indications of values outside it.
\end{proposition}
\begin{proof}
The scalar $q=q_3=(-3+4\pSevenLii)/5$ is no root of unity, since otherwise
$q+q^{-1}=-6/5$ would be a rational algebraic integer.
Use left multiplication on the right $K$-basis $(1,Z)$ of
Lemma~\ref{planes:index}. Write $A,A',B,B'$ for the matrices of
$a_0,a_0^{-1},a_3,a_3^{-1}$. They satisfy
\begin{equation}\label{planes:finiteeq}
 AA'=A'A=BB'=B'B=I_2,\qquad AB=(q I_2)BA,\qquad 5q^2+6q+5=0,
\end{equation}
and $q$ commutes with all entries. For clarity, the following
list specifies the scalar equations, with indices $i,j\in\{1,2\}$.
Use one label for $q$ and one for each entry of the four matrices.
Write $p_{ij}(C,D)=C_{i1}D_{1j}+C_{i2}D_{2j}$.
\[
\begin{array}{lll}
 \text{inverse}&p_{ij}(C,D)=\delta_{ij}&
 (C,D)\in\{(A,A'),(A',A),(B,B'),(B',B)\}\\
 \text{twist}&p_{ij}(A,B)=q\,p_{ij}(B,A)&\\
 \text{commutation}&q C_{ij}=C_{ij}q&C\in\{A,A',B,B'\}\\
 \text{scalar}&5q^2+6q+5=0.&
\end{array}
\]
The last equation is imposed just once. To see that even the entries can be chosen in a
common ring, put $r=(q+q^{-1})/2$, $h=(q-q^{-1})/2$, $D_3=Z^{-2}ZZ_3$.
Formula~\eqref{planes:comm} gives the multiplication matrices
\[
 \begin{split}
 L_X&=\pSevenLdiag(X,X),\qquad L_Z=\begin{pmatrix}0&Z^2\\1&0\end{pmatrix},\\
 L_{Z_3}&=\begin{pmatrix}0&Z_3Z\\D_3&0\end{pmatrix},\qquad
 L_{X_3}=\pSevenLdiag(X_3,rX_3-hXD_3).
 \end{split}
\]
Here $Z_3Z$ is fixed by $\iota$. Take the half sums and differences
of the corresponding matrices. Their entries lie in the fixed
subring under inversion of both lamps in the fraction division
ring of the two-lamp algebra on $a_0,a_3$ over $\Q(\pSevenLii)$.
The same monomial basis and the same commutation scalar embed
that algebra, and hence its fractions, in every $D$. Its fixed
division ring lies in every $K$ and is stable under $*$.

Use the standard coordinate axes, impose their direct sum by
the equations
\[
 E_1\wedge E_2=0,\quad E_{12}=E_1\vee E_2,\quad
 E_{12}\wedge E_3=0,\quad E_{12}\vee E_3=1,
\]
and include the plane $P$ given by $x_1+x_2+x_3=0$. Require
$P\wedge E_i=0$, $P\vee E_i=1$ and $N_{ij}=P\wedge E_{ij}$.
For each scalar variable impose $G\wedge E_{12}=G$ on its graph,
with the corresponding containment on each other axis pair used
in the construction. Require
$G\wedge E_2=0$ and $G\vee E_2=E_{12}$. Include all intermediate
values of the graph operations for the scalar equations above,
including commutations, and identify the two sides of each
equation. These are finite instructions, using $-1$ and $1$ as
constructed above. Identify coincident labels by their actual
values in the common plane. Scalar extension preserves this
finite set, so we may include its polars and record all induced
entries, including which results leave the set.

One can also express the indicated equations by fixed terms
in the three marks. Indeed $X_j=t^jXt^{-j}$ and
$\pSevenLii=X_0X_2X_1(X_1X_2X_0)^{-1}$ are available uniformly.
Equation~\eqref{planes:comm} and its adjoint give
\[
 ZZ_3=h^{-1}(rXX_3-X_3X),\qquad
 Z_3Z=h^{-1}(XX_3-rX_3X),
\]
since $r^*=r$, $h^*=-h$ and both $Z$ and $Z_3$ are skew-adjoint.
Now $D_3=(X^2-4)^{-1}ZZ_3$. Thus all scalar entries above have
fixed expressions in the recovered coordinates. To construct the
standard axes, negative diagonals and scalar graphs, convert each
of their spanning columns to the basis $(u,v,w)$ by back substitution.
The change-of-basis matrix with columns $u,v,w$ is upper triangular
with diagonal $1,X,1+X$. The last nonzero coordinate of each
original column is fixed across all planes by the common division
ring construction, and its position survives this conversion.
Normalize there and intersect the two extended graphs as in
Proposition~\ref{planes:three}. The plane $P$ is the join of $N_{12}$
and $N_{13}$. This explains uniformity at the level of the equality
diagram. The obstruction below uses only the displayed requirements
on the labeled configuration.

Suppose the equations hold in a nonzero finite-dimensional
space. In this paragraph joins are algebraic sums. The quotient
by $P$ identifies every axis linearly with the same nonzero
space $J$, since each is a complement of $P$. Indeed, $J=0$ would make $P$ the whole space, so
$P\wedge E_i=0$ would force every axis to vanish, contradicting
their join being the nonzero unit. This also rules out collapse
when labels are allowed to coincide. The identifications
need not be isometric. The quotient map on their direct sum is
addition, so $N_{ij}$ really is the negative diagonal. Each
graph gives an everywhere defined endomorphism of $J$, and all
the operations above apply. Thus~\eqref{planes:finiteeq} holds for
operators on $J\oplus J$ with scalar variable represented by
$Q$ on $J$. Complexify in the real case. An eigenvalue $\lambda$
of $Q$ is $q$ or its conjugate. The nonzero eigenspace of
$\pSevenLdiag(Q,Q)$ for $\lambda$ is invariant under both matrices and
their inverses. Taking determinants there gives $\lambda^m=1$
where $m>0$ is its dimension, a contradiction.
\end{proof}

In any Hilbert embedding, if a point has finite-dimensional
image then each other point does too. Indeed the two points have
a common complement inside their line, given by a third point.
Adding the finite-dimensional image to this closed complement
is a closed sum, so the complement has finite codimension in the
image of the line. The other point injects into that quotient.
Three independent points would then span a finite-dimensional
target, contrary to Proposition~\ref{planes:finite}.

\subsection{Closed subspaces and exact dimension}\label{planes:rank}\label{orig:planes:4}

\begin{theorem}\label{planes:criterion}
For every choice of $F$ and sequence as above, $\pSevenLPlanes(K)$ is
representable if and only if $F$ embeds into $\R$.
\end{theorem}
\begin{proof}
Since $F\subseteq K$ is fixed pointwise by the involution,
extension of scalars embeds $\pSevenLPlanes(F)$ into $\pSevenLPlanes(K)$.
The necessity is precisely the implication from Hilbert
representability to a real field embedding in
\cite[Theorem~4.2]{D25132370}, applied to this countable formally real
field. A real representation can first be complexified.
The quoted implication allows arbitrary point dimensions and
closed joins.

Conversely fix an embedding into $\R$ and extend it to
$E\to\C$ using the usual imaginary unit. Identify $R$ with
its image as finite coefficient vectors in $\ell^2(\Gamma)$.
Left and right multiplication by $b_g$ give commuting families
in the sense that each left operator commutes with each right
operator. They are unitary weighted permutations. Left multiplication
by any element of $R$ is bounded and respects the involution
as adjoint.

For a right $D$-subspace $U$ of $D^d$ put
\[
 \mathcal T(U)=\overline{\pSevenLSpan_{\C}(U\cap R^d)}
                 \subseteq \ell^2(\Gamma)^d .
\]
It reduces the right unitaries, since their inverses preserve
$U\cap R^d$ as well. The construction is monotone. For finite
vectors the scalar inner product is the identity coefficient of
$x^*y$, so $\mathcal T(U^\perp)\subseteq\mathcal T(U)^\perp$.
We show that there is no loss of dimension in this inclusion.

For any closed subspace $W$ reducing the right unitaries write
$P_W$ for its projection and set
\[
 \tau(W)=\sum_{i=1}^d\langle P_W\delta_{i,e},\delta_{i,e}\rangle .
\]
Translation gives the same sum at every group element. This
quantity is additive on orthogonal sums and vanishes only for
the zero space, since the diagonal entries are squared norms
of projected basis vectors. For nested such spaces equality of
the values implies equality of the spaces by orthogonal difference.

Choose a $D$-basis $c_1,\ldots,c_r$ of $U$ in $R^d$, clearing
right denominators. Let $S$ contain their supports and $e$.
For a finite nonempty $B\subset\Gamma$ the $r|B|$ vectors
$c_j b_g$, $g\in B$, are $E$-independent by independence first
of the $c_j$ over $D$ and then of the $b_g$ over $E$. A nonzero
minor of their coordinate matrix on $SB$ stays nonzero in $\C$.
If $W$ is closed, reduces the right unitaries and contains all
these vectors, compression of $P_W$ to the
coordinates over $SB$ is a positive contraction with eigenvalue
one on their span. Its ordinary matrix trace therefore gives
\begin{equation}\label{planes:bound}
                       r|B|\le |SB|\tau(W).
\end{equation}
Taking left F\o lner sets yields $\tau(\mathcal T(U))\ge r$.
For $U^\perp$ the bound is $d-r$, so orthogonality and the
total value $d$ force both equalities and
$\mathcal T(U^\perp)=\mathcal T(U)^\perp$.

The closed span of the translates of the chosen basis alone
already gives $\mathcal T(U)$, by~\eqref{planes:bound} and equality for
nested spaces. Select a basis of $U+V$ from the union of two
cleared bases. This proves
$\mathcal T(U+V)=\mathcal T(U)\vee\mathcal T(V)$, with closure
on the right. Duality gives exact intersections. Strict inclusions
are preserved by the dimension equality, and taking an intersection
shows that distinct subspaces have distinct images. The bounds
are preserved. Extend scalars from $K$ to $D$ and take $d=3$.
For a real target forget the complex structure, which preserves
the orthocomplements of complex subspaces. Orthogonal sums of
copies give any prescribed infinite Hilbert dimension.
\end{proof}

The basis description also locates the image projections. Let
$N$ be the von Neumann algebra generated by the left weighted
translations. With $C$ the rectangular matrix of the cleared
columns, the image is the closure of the range of left multiplication by
$C$, since the translates are its values on basis vectors. Its
projection is the support of $CC^*$ in $M_d(N)$. No multiplication
of unbounded operators is needed for the lattice operations.

\subsection{The target algebra}\label{planes:targetproof}\label{orig:planes:5}

We prove the target assertion first for an arbitrary $F$ in
place of the tree condition, with $F\hookrightarrow\R$ on the
right side of Theorem~\ref{planes:targets}.

\begin{lemma}\label{planes:hyper}
For each real embedding, $N$ and $M_3(N)$ are isomorphic to the
separable hyperfinite $\mathrm{II}_1$ factor $\pSevenLRhy$.
\end{lemma}
\begin{proof}
The vector state at $\delta_e$ is tracial on finite complex
linear combinations of left translations. Only inverse pairs
contribute, and the two products have equal phase since
$b_{g^{-1}}$ is a scalar multiple of $b_g^{-1}$. Separate
ultraweak continuity extends the trace identity to $N$.
The right orbit of $\delta_e$ contains a basis, so $\delta_e$
is separating for $N$ and this normal state is faithful.

Every nonidentity conjugacy class in $\Gamma$ is infinite. Shift
a nonzero finitely supported lamp vector when the time is zero.
For time $m\ne0$ conjugation by $(k\epsilon_0,0)$ adds
$k(\epsilon_0-\epsilon_m)$ to the lamp vector. For a central
operator $z$ the absolute values of the coefficients of
$z\delta_e$ are constant on conjugacy classes, since conjugation
of a basis unitary gives the corresponding conjugate index up
to phase and preserves the trace. Square summability and separation
give scalar center. The algebra is infinite dimensional with
separable predual, hence a separable $\mathrm{II}_1$ factor.

For clarity we adapt the averaging argument of
\cite[Proposition~10.1.3]{planes:AP} to the multiplier. In the trace
space $L^2(N)=\ell^2(\Gamma)$ the right unitaries generate the
right multiplication algebra. Its commutant is $N$ by
\cite[Theorem~7.1.1]{planes:AP}. Write $V_g$ for right multiplication
by $b_{g^{-1}}$. Then $\operatorname{Ad}V_g$ is a genuine action
because the reversed order and the phases disappear. Take a left
invariant mean $m$ from the left F\o lner sets, for instance a
weak star cluster point of their uniform means. Define
\[
 \langle \mathcal E(B)\xi,\eta\rangle
     =m_g\langle V_g B V_g^*\xi,\eta\rangle .
\]
The bound $\|B\|\|\xi\|\|\eta\|$ defines an operator. Invariance
puts it in $N$. The map is unital and positive, fixes $N$
pointwise and is an $N$-bimodule map, directly on coefficients.
Thus it is a conditional expectation. By the classification of
injective factors \cite{planes:Connes}, in the form
\cite[Definition~10.2.1 and Theorems~11.1.3 and 11.2.2]{planes:AP},
$N\cong\pSevenLRhy$. Amplifying a generating sequence of finite-dimensional
subalgebras shows the same for $M_3(N)$.
\end{proof}

\begin{proposition}\label{planes:generalM}
For any nonzero von Neumann algebra $M$,
$\pSevenLPlanes(K)\hookrightarrow\pSevenLPrj(M)$ exactly when
$F\hookrightarrow\R$ and $M$ has no nonzero homogeneous finite
type~$\mathrm I$ central summand.
\end{proposition}
\begin{proof}
We first justify the finite and properly infinite decomposition
without a countability assumption. We use central comparison and
the implication from mutual subequivalence to equivalence
\cite[Theorems~2.4.8 and 2.4.4]{planes:AP}. Take a maximal orthogonal
family of nonzero finite central projections. Its sum $f$ is finite,
since an isometry in $fMf$ is unitary on every summand, hence on
their sum. The complementary algebra with unit $c=1-f$ has no
nonzero finite central projection.

Suppose $c\ne0$. Every infinite projection $e$ contains a nonzero
properly infinite projection. Indeed take a proper isometry $v$
in $eMe$ and set $d=e-vv^*$. The projections $v^n d(v^*)^n$
for $n\ge0$ are orthogonal copies of $d$, and the even and odd
subsums are each equivalent to their total. Now let $p$ be the
sum of a maximal orthogonal family of nonzero properly infinite
projections under $c$. Every nonzero central cut of $p$ is properly
infinite, by cutting and summing the two orthogonal copies in each
member. The remainder $c-p$ is finite by maximality. On any
central part where $p\precsim c-p$, the cut of $p$ must therefore
vanish, making that central part finite and hence zero in $cMc$. Comparison
gives $c-p\precsim p$ throughout. The two copies in $p$ then
give $c\precsim p$, whence $c\sim p$ is properly infinite.
All sums here use strong limits over finite subsets.

A unital normal $*$-embedding
preserves supports of positive operators by increasing bounded
functional calculus, hence preserves joins of projections and
then meets and complements. A faithful normal representation of
$M$ therefore gives the necessity of the field condition.

Suppose a nonzero central summand is $M_n(Z_0)$ with $Z_0$
abelian and $1\le n<\infty$. Restrict the finite equations of
Proposition~\ref{planes:finite} to that summand. Central restriction
preserves the equations even if it identifies labels. Pass to
the abelian von Neumann algebra generated by the finitely many
matrix entries and the unit. Meets are unchanged because
\[
              P\wedge Q=\mathop{\rm s\!-\!lim}_{k\to\infty}(PQP)^k
\]
for projections, by the spectral theorem. Restrict further to
the support of a normal state on this abelian algebra. The state
is faithful there. The joint spectral representation of the real
and imaginary parts of the generators gives a probability space
and essentially bounded matrix functions. For each meet the same
matrix powers converge pointwise to the fiberwise meet, and
bounded convergence gives the strong limit in the multiplication
representation. Complements are pointwise and joins follow by
duality. Outside a single null set all the finitely many equations
hold in dimension $n$, contradicting Proposition~\ref{planes:finite}.
This step does not presume normality of evaluation at a character.

Conversely suppose the field and type conditions hold.
The properly infinite central part, if present, has a unital
normal copy of $B(\ell^2)$. Indeed proper infiniteness allows
us to split off two orthogonal copies of its unit and to repeat
the construction in the second copy. This gives countably many
orthogonal projections each equivalent to the unit. Add the
remainder to the first projection. The enlarged projection
contains a copy of the unit and is dominated by it, so it is
still equivalent to the unit by \cite[Theorem~2.4.4]{planes:AP}.
The associated matrix units give the
normal copy by identifying the representation space with the
orthogonal sum of these equivalent ranges. Use Section~\ref{planes:rank}
on this part.

Let $M_f$ denote the finite central part and suppose it is
nonzero. By \cite[Theorem~5.5.7 and Remark~5.5.6]{planes:AP}, its type
$\mathrm I$ part is a product of homogeneous finite type $\mathrm I$
algebras, so the hypothesis forces that part to vanish. Hence
$M_f$ has no nonzero abelian projection and is of type
$\mathrm{II}_1$. We explain how the construction for factors
in \cite[Proposition~4.2.6]{planes:AP} extends to this setting.

Every projection of $M_f$ splits into two orthogonal equivalent
projections \cite[Proposition~5.5.8]{planes:AP}. Indeed, for any nonzero
projection $e$ the corner $eM_fe$ is nonabelian, so it has a noncentral
projection $p$. Then $pM_f(e-p)\ne0$, since otherwise both
off-diagonal corners would vanish. The polar decomposition
of a nonzero element of this corner gives equivalent nonzero
subprojections of $p$ and $e-p$. Now take a maximal family of
pairs of equivalent nonzero projections below $e$, all projections
in the family being mutually orthogonal. The same argument in
any nonzero residual corner would supply another pair. The strong sums
of the initial and final projections therefore partition $e$
and are equivalent via the strong sum of the partial isometries.
This argument uses nets of finite sums for arbitrary families.

Starting with the unit, halve the first diagonal corner at each
stage and transport the resulting matrix units through the old
ones. This gives nested unital matrix algebras
$M_2\subset M_4\subset\cdots$ with the standard doubling
inclusions. Compose the faithful normal center-valued trace
of $M_f$ \cite[Remark~9.1.7]{planes:AP} with every normal state of
its center. The resulting normal tracial states detect every nonzero positive
element. Indeed, faithfulness sends such an element to a nonzero
positive element of the center, on which some normal state takes
a strictly positive value. This joint faithfulness suffices here.
Distinct equivalent projections can have the same value under
every one of these traces.
They agree on the union of matrix algebras by uniqueness of the
normalized matrix trace, hence on the von Neumann algebra $B$
it generates by ultraweak density. Their common restriction is
therefore faithful and normal on $B$. In its trace representation
the union is $L^2$-dense by bounded strong approximation.
Identifying the union with the usual dyadic matrix union gives
a unitary identification of the trace completions intertwining
left multiplication. Taking von Neumann closures gives a normal
isomorphism $B\cong\pSevenLRhy$. No faithful normal state on the original
center was required. Apply Lemma~\ref{planes:hyper} and take the central
direct sum of the representations on the nonzero parts.
\end{proof}

\subsection{From trees to computable planes}\label{planes:tree}\label{orig:planes:6}

\subsubsection{The input fields}
We adapt \cite[Lemmas~5.2 and 5.3]{D25132370}, using the countable
real closed field $\pSevenLAAra$ of real algebraic numbers as ground
field. This choice will allow finite calculations to be transferred
back to one fixed plane. Isolating intervals and integer polynomials
give computable arithmetic, order and equality on $\pSevenLAAra$.

\begin{lemma}\label{planes:fieldtree}
Uniformly from $T$ one obtains a countable formally real field
$F_T$ with a specified inclusion of $\pSevenLAAra$, such that
$F_T\hookrightarrow\R$ exactly when $[T]\ne\varnothing$.
The field table and inclusion are computable relative to $T$.
\end{lemma}
\begin{proof}
Encode $(k,\delta)\in\N\times\{0,1\}$ by $2k+\delta$ zeros
followed by a one. In Cantor space keep all strings for which
the sequence of $k$'s from every finite list of completed initial
blocks belongs to $T$. Map a string $(b_j)_{j\ge1}$ to
$\sum_{j\ge1}2b_j3^{-j}$. The resulting compact set $C_T$ is
the intersection of the decreasing finite unions of closed ternary
intervals obtained by testing prefixes. A branch gives continuum
many choices of the $\delta$'s. Without a branch each surviving
string is eventually zero and gives a rational number.

Enumerate all rational $-1<a<b<1$ with $[a,b]\cap C_T=\varnothing$
by testing disjointness at finite stages. Compactness ensures
that each disjoint interval is eventually found. Dovetail so
that no particular stage must produce an output. For an
indeterminate $z$, adjoin in an algebraic closure of $\pSevenLAAra(z)$
\[
 F_T=\pSevenLAAra(z)\big(\sqrt{1-z^2},\
              \sqrt{(z-a)(z-b)}\ \text{for all enumerated pairs}\big).
\]
For any finite list of radicals choose a transcendental value
just to the right of $-1$ below all the listed left endpoints.
The resulting embedding of the rational function field extends
into $\C$ and each listed radical has real image. This proves
formal reality since any sum-of-squares witness uses only finitely
many generators.

A real embedding fixes $\pSevenLAAra$ by order and isolation of roots.
The image of $z$ is transcendental and lies strictly between
$-1$ and $1$. It must belong to $C_T$, since any other such value
lies inside an enumerated gap. Conversely a transcendental member
of $C_T$ gives an embedding by the same extension argument for
all radicals at once. Such a member exists exactly in the branch
case.

For effectiveness, a product of listed radicands is a square in
$\pSevenLAAra(z)$ exactly when all linear factors have even multiplicity
and the leading sign is positive. All roots in the list are
rational and the leading coefficients are $\pm1$. Keep a basis
of the square classes encountered so far by finite binary
elimination. Dependent radicals can be expressed using a rational
factor and products of the retained radicals, with either choice
of sign. The square-free products of the independent radicals
form a basis over $\pSevenLAAra(z)$. Indeed, inductively the independent
sign changes act on these products by distinct characters. If
a new ground-field radicand already has a square root in the
extension, that root is a simultaneous eigenvector, as each sign
change sends it to itself or its negative. It must be a multiple
of one basis element, contradicting independence of square classes.
Thus the next degree doubles and the sign changes extend. This
gives nested exact arithmetic, including inversion by solving a
finite linear system. Enumerate all expressions available at
each stage by dovetailing and discard repetitions. The infinite
ground field guarantees a total enumeration on $\N$, with its
given constants effectively located.
\end{proof}

\subsubsection{Computing the table and the word problem}\label{planes:algorithm}
Given the field and a sequence $c$ as in Section~\ref{planes:ring}, use
pairs over $F$ for $E$ and finite dictionaries of monomials for
$R$. A right fraction is recorded as $p r^{-1}$ with $r\ne0$.
For $p r^{-1},q s^{-1}$ search for $ru=sv\ne0$ by enumeration.
Lemma~\ref{planes:ore} guarantees termination. Equality is $pu=qv$,
and the sum is $(pu+qv)(ru)^{-1}$. For the product, if $q\ne0$
find $rx=qy\ne0$. Then
\[
        r^{-1}q=xy^{-1},\qquad
        (pr^{-1})(qs^{-1})=px(sy)^{-1}.
\]
A zero numerator is handled separately. Inversion interchanges
numerator and denominator for nonzero fractions, and the adjoint
is $(r^*)^{-1}p^*$, computed by the same rules. Enumerate expressions
in $0,1,X,t$ avoiding divisions by zero and retaining first occurrences
in $D$. The resulting list of $K$ is infinite in characteristic
zero. Search it for the results of each operation.

Enumerate subspaces by at most three spanning columns. Column
operations use scalars on the right. To find the kernel of a
matrix acting on columns, reduce rows by left operations, with
free parameters on the right. Concatenation gives sums. For
column matrices $P,Q$ compute the kernel of $[P\ {-Q}]$ and
take the vectors $Px$ from a basis of pairs $(x,y)$ in this
kernel to span the intersection. The polar is the kernel of
$P^*$. Mutual containment decides equality. Discarding duplicates
and searching for operation values yields the table, with
the marks of Proposition~\ref{planes:three}. There are infinitely many
points already from rational slopes. Term evaluation now decides
the marked word problem relative to the input. Conversely, from
a diagram of an infinite generated algebra one recovers the
marked table by enumerating terms, retaining the first representative
of each class and looking up the class of each composite.

Every output coordinate uses only finitely many oracle answers.
The reductions are continuous and send computable trees uniformly
to computable presentations. It remains to choose the sequences
so that they have the promised local behavior.

\subsection{Finite calculations in one plane}\label{planes:transfer}\label{orig:planes:7}

\subsubsection{A universal sequence of coefficients}
Build a computable sequence $c^*$ in $\pSevenLAAra^\times$ starting with
$1,1,2$. Enumerate all nonempty finite strings
$(s_1,\ldots,s_l)$ over $\pSevenLAAra^\times$, each infinitely often.
At each step take $d$ larger than all previously assigned indices,
set $c^*_{dj}=s_j$ for $1\le j\le l$, and fill the remaining gaps
through $dl$ with ones. Each initial segment is eventually fixed.
This gives a listing of $\pSevenLAAra^\times$ realizing every prescribed
finite string at arbitrarily large scales. Use a subscript $*$
to denote the objects for this sequence, in particular $K_*$,
$L_*=\pSevenLPlanes(K_*)$ and the triple of Proposition~\ref{planes:three}.
Theorem~\ref{planes:criterion} gives a representation of $L_*$.

For $F_T$ prescribe
\begin{equation}\label{planes:scale}
 c_1=c_2=1,\qquad c_3=2,\qquad c_{4n}=c^*_n\quad(n\ge1),
\end{equation}
and use the remaining places to enumerate $F_T^\times$.
Let $L_T=\pSevenLPlanes(K_T)$ denote the resulting plane. Write
\[
 W_d=[(1,X^{-1}t^d,1+X)^{\mathsf t}]\qquad(d\ge1)
\]
in any such plane, using $W_{*,d}$ and $W_{T,d}$ to specify it.
Thus $W=W_1$.

\begin{lemma}\label{planes:base}
There is a uniform embedding $j_T:L_*\to L_T$ sending the three
generators to $U_T,V_T,W_{T,4}$. The third image is given by a
fixed term in the marked generators of $L_T$, and $W_T$ lies
outside the image.
\end{lemma}
\begin{proof}
For $d\ge1$ let $\delta_d:\Gamma\to\Gamma$ multiply lamp indices
and the time coordinate by $d$, leaving each lamp value unchanged.
It is an injective homomorphism because the shift through $m$
becomes the shift through $dm$. For $d=4$ equation~\eqref{planes:scale}
preserves every multiplier from the base. Sending the base lamps
to $a_{4j}$ and the base shift to $t^4$ gives an injective
$*$-map of the algebras, and hence of their division rings.
It takes $X_*,t_*$ into $K_T$. Extend scalars on the plane.
In the basis $(u,v,w)$ of Section~\ref{planes:points} the column for
$W_4$ is $(-y,y,1)^{\mathsf t}$ where $y=X^{-2}(t^4-t)$.
Indeed its second standard coordinate is $Xy+X^{-1}t$.
The recovery of $X,t$ and the graph operations are uniform terms
and all inversions used here are of elements known to be nonzero.
This also makes $j_T$ computable by expressing each base element
as a term in the generators.

If $W_T$ were in the image, normalization at the first coordinate
would put $X^{-1}t$ in the image division ring, hence also $t$
since $X$ belongs to it. Writing $t=p r^{-1}$ with $p,r$ in the
image of the base algebra and $r\ne0$ would give $tr=p$.
All time degrees on the left are $1$ modulo four and those on
the right are $0$ modulo four. This contradicts linear independence
of the monomials and $tr\ne0$.
\end{proof}

\subsubsection{What a finite calculation records}

\begin{lemma}\label{planes:specialize}
Take any $F,c$ as in Section~\ref{planes:ring} and any finite list of
equalities and disequalities between terms true at $(U,V,W)$.
The same list holds at $(U_*,V_*,W_{*,d})$ in $L_*$ for arbitrarily
large $d$.
\end{lemma}
\begin{proof}
First evaluate the finitely many terms by the algorithm of
Section~\ref{planes:algorithm}, using spanning columns without looking
up their enumeration numbers. Keep a finite record of all pivots,
zero tests, and final tests of mutual containment, including a
failed containment for each unequal pair. In fraction operations
record the successful common multiples together with the equations
and nonvanishing conditions that certify them. For example, the
test $pu\ne qv$ with $ru=sv\ne0$ certifies inequality independently
of which witnesses a search might find first. Earlier failed search
attempts need not be recorded. Each inversion has its own nonzero
test. In particular, when constructing the initial columns, record
the fraction witness for $X^{-1}$, its nonzero denominator,
$XX^{-1}=X^{-1}X=1$ and the ordered product $X^{-1}t$ in the
second coordinate of the third column. Thus the specialized
record starts with the prescribed marks.
This leaves finitely many equations and inequations in $R$,
and the record suffices to repeat the same elimination, including
calculations of polars.

Expand the products and adjoints into finitely many monomials.
Their indices are fixed group elements. Compare the coefficient
at every index, retaining a nonzero coefficient whenever required.
Only finitely many distances occur in the multipliers. Take $l\ge3$
at least their maximum and introduce variables for $c_1,\ldots,c_l$,
requiring nonzero entries and the initial values $1,1,2$. Split
every auxiliary coefficient in $E$ into its two $F$-coordinates.
Conjugation changes the second sign. Multiplication, equality and
nonvanishing now give a finite Boolean combination of polynomial
conditions over $\Q$, after clearing denominators with their
nonzero tests. The scalar factors $1+c_j^2$ are positive in any
ordering. The original witnesses satisfy these conditions in a
real closure of $F$. Indeed the Artin--Schreier theorem gives
an ordering of the formally real field and a real closure for
that ordering. By Tarski's completeness theorem for real closed
ordered fields the existential sentence over $\Q$ holds also
in $\pSevenLAAra$. If $F$
contains $\pSevenLAAra$, any finitely many designated algebraic coefficients
may be kept fixed by specifying their minimal polynomials and rational
isolating intervals. The order on $\pSevenLAAra$ is unique.

Let $c'_1,\ldots,c'_l$ be the resulting entries. Choose arbitrarily
large $d$ with $c^*_{dj}=c'_j$ for all these $j$. Replace each group
index by $\delta_d$ of that index and each coefficient by its new
value. Every product and adjoint used in the record has exactly
the required multiplier, and distinct monomials remain distinct.
Thus the fraction witnesses and the pivot tests still work.
The resulting initial columns are those for $U_*,V_*,W_{*,d}$.
Auxiliary calculations may have taken place in $D_*$, but all
three columns are over $K_*$. Faithful extension of scalars
reflects the final answers back to $L_*$.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{planes:family} and \ref{planes:targets}]
Lemma~\ref{planes:fieldtree}, Theorem~\ref{planes:criterion} and
Proposition~\ref{planes:generalM} give the embedding assertions.
Simplicity, completeness and generation follow from
Section~\ref{planes:points}, and Proposition~\ref{planes:finite} supplies the
common obstruction. The algorithms and Lemma~\ref{planes:base} give the
stated uniformity.

For the logical assertions name $U,V$ only. Write any finite
tuple in $L_T$ as terms in its three marks. A quantifier-free
formula on this tuple involves finitely many atomic equalities.
Transfer their full truth pattern by Lemma~\ref{planes:specialize}.
This transfers existential sentences to $L_*$, and $j_T$ gives
the converse. Negation gives agreement on universal sentences.
In particular any finite diagram of elements with the two constants
can be realized in $L_*$, including all required distinctions.
There is no assertion of full elementary equivalence.

Fix $T$ and put $d_0=0$. At step $n\ge1$ use
Lemma~\ref{planes:specialize} to choose $d_n>d_{n-1}$ matching the
first $n$ bits of the marked equality diagram, including the
zero bits. Each fixed bit then agrees from some stage on. Thus
the limit in part \textup{(iii)} is a subsequential limit, with
the subsequence allowed to depend on $T$. This also embeds
$L_T$ into any nonprincipal ultrapower
of $L_*$ over $\N$ by evaluating terms along this sequence,
with the first two marks constant. Eventual agreement makes
the map well defined and injective. The approximating triples
need only generate subalgebras of $L_*$.
\end{proof}

\subsection{Extending a fixed representation}\label{planes:fixed}\label{orig:planes:8}

Use the natural embedding of $\pSevenLAAra$ into $\R$. Denote the
representation of $L_*$ in Section~\ref{planes:rank} by $\rho_0$,
and take $\rho_*=\bigoplus_{\N}\rho_0$ on
$H_0=\bigoplus_{\N}\ell^2(\Gamma)^3$. This choice allows us
to fix the representation exactly.

\begin{lemma}\label{planes:cosets}
Whenever a field containing $\pSevenLAAra$ has a real embedding and
its sequence satisfies~\eqref{planes:scale}, the representation of the
larger plane on $\ell^2(\Gamma)^3$ is unitarily identifiable
on the base plane with $\rho_*$.
\end{lemma}
\begin{proof}
Put $\Delta=\delta_4(\Gamma)$. The right cosets $\Delta g$
are countably infinite in number, since lamps outside $4\pSevenLZZ$
give infinitely many distinct cosets already at time zero.
On each coset identify the base Hilbert space with the corresponding
coordinate space by the unitary
\[
                  b_h\longmapsto b_{\delta_4(h)} b_g .
\]
Here a monomial denotes its coefficient vector. The product
on the right includes its phase. The real embedding fixes
$\pSevenLAAra$, so associativity and~\eqref{planes:scale} show that the unitary
intertwines base left multiplication with the restricted left
action. For any base subspace choose cleared basis columns.
Their images are still a basis after scalar extension. The
column operator on the larger space is the direct sum, under
these identifications, of the base column operators. The closure
of its range is the direct sum of their range closures, by
approximation on finitely many cosets. Section~\ref{planes:rank} now
identifies all the base subspaces simultaneously. Enumerate the
cosets once to identify the larger space with $H_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{planes:extension}, except computability]
For a tree with a branch use Lemmas~\ref{planes:fieldtree}
and~\ref{planes:cosets} and transport the entire representation by the
same unitary. Conversely any extension is a representation,
so Theorem~\ref{planes:family} applies.

For the finite assertion with the entire base fixed, consider
finitely many term comparisons in $W_T$ and parameters
$j_T(x)$, $x\in L_*$. This covers a finite diagram with further
elements by writing them as terms. Express each base parameter
using the base generators, hence using $U_T,V_T,W_{T,4}$. Apply
the finite record argument of Lemma~\ref{planes:specialize} through the
real closed field step, keeping every encountered $c_{4j}=c^*_j$
and every designated algebraic coefficient fixed. Complete the
new list over $\pSevenLAAra$ by prescribing all remaining multiples
of four as in~\eqref{planes:scale}, filling other unused positions
with ones. This still lists $\pSevenLAAra^\times$. Keep the original
indices in the record. We get a plane over this new sequence
in which the same finite comparisons hold, with its own embedded
copy of the entire base. Lemma~\ref{planes:cosets} realizes them in
$H_0$ with that copy sent exactly to $\rho_*$. The new point
is allowed to lie anywhere in $\Lh(H_0)$.

With just the two fixed subspaces $P=\rho_*(U_*)$ and
$Q=\rho_*(V_*)$, let the system $\mathcal S_T(Y)$ consist of
all equations
\[
                 s(P,Q,Y)=t(P,Q,Y)
       \quad\text{for which}\quad
                 s(U_T,V_T,W_T)=t(U_T,V_T,W_T).
\]
Membership is decidable relative to $T$. For any finite part
Lemma~\ref{planes:specialize} gives a solution $\rho_*(W_{*,d})$,
now inside the base image. A solution of the full system defines
a bounded ortholattice homomorphism on $L_T$ by evaluation of
terms, because the system includes every true equality.
The kernel congruence cannot be total since $0\ne1$ in the
target. Simplicity gives injectivity. Conversely an extension
gives the required solution. We do not require an arbitrary
solution with two parameters to fix the rest of the base.
\end{proof}

\subsubsection{Computability of the fixed subspaces}
We use the strong representation of an orthogonal projection by
norm approximations to its values on the standard basis. For a
base subspace compute a cleared basis and enumerate its translates
as in Section~\ref{planes:rank}. Their coordinates belong to $\pSevenLAAra(\pSevenLii)$.
Let $Q_s$ project onto the span of the first $s$ vectors.
Finite elimination and the Gram matrix of an independent sublist
compute $Q_s$ exactly on finitely supported algebraic vectors.
These projections increase strongly to the desired projection
$P_U$ on one copy. If the basis has size $r$, for each $g$ we have
\[
 \sum_{i=1}^3\|(P_U-Q_s)\delta_{i,g}\|^2
       =r-\sum_{i=1}^3\langle Q_s\delta_{i,g},\delta_{i,g}\rangle .
\]
Indeed $Q_s\le P_U$ makes the difference a projection, and the
diagonal sum for $P_U$ is $r$ by~\eqref{planes:bound} and its equality
argument. The right side is computable and decreases to zero.
Search until it is below the square of the desired tolerance.
The zero subspace is immediate. This supplies a uniform algorithm
on base elements, also after countable amplification, proving
the remaining assertion of Theorem~\ref{planes:extension}.

\subsection{Codes, complexity and the two-generator boundary}\label{planes:codes}\label{orig:planes:9}

\subsubsection{Promises and ambient spaces}
Use the product topology for operation tables on $\N$ and for
binary sequences coding term equalities or membership in a set
of equations. Include the indices of marks in a table code.
A code for a base extension also gives the map from the fixed
computable table of $L_*$, and a new generating atom. Require
the map to be an embedding and the named atom to lie outside
the image and generate together with it. These conditions are
arithmetical. For the word version use a congruence on the terms,
with infinitely many classes, and reconstruct the table as in
Section~\ref{planes:algorithm}. For our marked extensions one may
recover the base map using the fixed term of Lemma~\ref{planes:base}.

The lattice laws, height three, atomicity of the marks and
generation are arithmetical on these codes. Finite height gives
completeness by choosing a finite join of maximal height among
finite subjoins of any set, and dually for meets. Simplicity says
that from any one pair of distinct elements identified, the pair
$(0,1)$ follows by a finite congruence derivation using the table.
Indeed the pairs with finite derivations form the generated
congruence. Occurrence of the fixed diagram is an existential
test over indices. It can be specified using actual values from
the common two-lamp ring, with equalities decidable by
Section~\ref{planes:algorithm}.

Equality of the two existential theories with two constants
is arithmetical by quantifying over quantifier-free formulas
and finite witness tuples in both tables. It also gives equality
of the universal theories. Membership in the closure of the
range of the computable sequence means that every initial segment
matches some $d$. For a subsequential limit require, for every
length $n$ and bound $b$, a match on the first $n$ bits at
some $d>b$. Both conditions are arithmetical. For the equation systems,
finite solvability within the base image is tested by quantifying
over finite subsystems and indices of base elements. For extensions
with the whole base fixed we give the lower bound with the
finite realization promise of Theorem~\ref{planes:extension}. Solvability
of the full extension already implies that promise, so imposing
it does not change the yes set.

\subsubsection{Upper and lower bounds}
We give details to distinguish the descriptive and effective
statements. For countable tables it suffices to consider a
separable infinite-dimensional target. This follows from
\cite[Theorem~2.3]{D25132370}, or directly by taking a separable
common reducing subspace for the countable family of image
projections. Start with a distinguishing vector for every
distinct pair and close the linear span of their orbits under
finite products. Restrictions to this subspace preserve all
operations by reduction and the strong limit for meets.
Amplify if needed.

On a fixed computable separable Hilbert space, code a contraction
by rapidly Cauchy sequences of finite rational vectors for its
basis images, using rational complex coordinates in the complex
case. Test contractivity on all finite rational combinations.
This gives a unique bounded extension, and self-adjointness
and idempotence are arithmetical tests on the basis. Products
can be evaluated by approximating the inner value and using
contractivity of the outer operator. Equality, inequality, the
two bounds and complement are arithmetical. For a meet require
convergence of $(PQP)^k$ on every basis vector to the prescribed
value. This uses only quantifiers over integers and yields the
meet by the spectral theorem. Treat joins by duality.

Existentially code all projections at once, including intermediate
values for all terms in a system, and check the local operation
relations. This avoids any dependence of the quantifier depth
on the depth of the terms. To enforce injectivity for a table,
require $P_i\ne P_j$ for every pair of distinct indices $i,j$.
In the equality diagram of a marked algebra, a bit of $1$
requires equality of the corresponding term values, and a bit
of $0$ requires inequality. In both tests one can express
inequality of projections by
\[
      P\ne Q\quad\Longleftrightarrow\quad
      \exists m,k\in\N\quad \|(P-Q)e_m\|>2^{-k},
\]
where $(e_m)$ is the fixed orthonormal basis. A code for a set
of equations has a different convention. A bit of $0$ simply
omits the equation. For an extension also require agreement on
each base element using the preceding computation of $\rho_*$.

These tests give analytic upper bounds and lightface $\pSevenLsig$
upper bounds on indices of total computable inputs, with totality
itself included as an arithmetical condition. Partial programs
and invalid codes are rejected.

For a fixed $M$ with separable predual use a faithful normal
representation on a separable Hilbert space. The projections
of $M$ form a closed subspace of the unit ball in the strong
operator topology, hence a Polish space. Multiplication on the
ball is jointly strongly continuous, and the preceding limits
are Borel. This gives the analytic bound without assuming an
effective presentation of $M$. For $\pSevenLRhy$ use the trace completion
of the dyadic matrix union. Gram--Schmidt on a list of its matrix
units, skipping zero residuals, gives a computable orthonormal
basis with algebraic coordinates at finite stages. Right
multiplication by each such unit is computable on that basis
by finite matrix arithmetic. Requiring all projections to commute
with these countably many right operators is arithmetical and
picks out the left algebra by \cite[Theorem~7.1.1]{planes:AP}.
This proves the effective bound for this target.

For the lower bounds recall the tree normal form. An analytic
subset of Baire space is the projection of a closed set of
pairs of elements of Baire space. Take the tree of common-length prefixes of this closed
set. At $x$ keep each nonempty string $s$ whose pair with
$x\upharpoonright |s|$ lies in the tree, and always include the
root. This depends continuously on $x$ and has a branch exactly
on the given set.

For the effective version write the arithmetical predicate
under the existential function quantifier in prenex form with
a matrix of bounded computation tests, introducing number
quantifiers for computation histories as needed. Replace each
existential number witness by a Skolem function of the preceding
universal number variables. Code these functions and the original
oracle together as $f\in\N^\N$. Enumerating the remaining
universal tuples gives tests $R(e,k,f)$ for input $e$ and
$k\in\N$. Each test halts for \emph{every} total $f$, since
only bounded computations and finitely many function evaluations
remain. The desired condition is $\exists f\,\forall k\,R(e,k,f)$.

Keep a string of length $n$ unless one of the tests with $k<n$
returns false within $n$ steps using only the given coordinates.
Suspend a test that asks for an unavailable coordinate. Rejection
persists under extension, so this gives a recursive tree uniformly
in $e$. A failed test on a total $f$ has finite running time and
finite oracle use, hence rejects some prefix. Totality of the
tests rules out undetected divergence on a branch. Thus branches
are precisely witnesses with the added functions.
This gives the index lower bound even
using uniformly total inputs. Compose with the constructions
above to prove Corollary~\ref{planes:complex}. All output restrictions
hold on both sides of the reduction. For $M$ with a forbidden
summand the exclusion concerns planes containing the common
diagram, with no classification asserted for arbitrary sources.

\clearpage
\subsubsection{Why the number of points matters}
Two distinct points of our plane span a line $l$. Relative to
$l\oplus l^\perp$, their generated ortholattice lies in the
product of the two-element lattice on $l^\perp$ and the sublattice
of $l$ consisting of its bounds, the two points and their
relative polars. This is closed under all operations, since
distinct points on $l$ meet in zero and span $l$. It embeds in
a real three-dimensional Hilbert lattice by choosing distinct
orthogonal pairs in a real plane. A single point is easier.
More generally, countable ortholattices of height two consist of
complementary pairs of atoms between the bounds and embed in a
real plane. The two-element lattice embeds on a line, and the
one-element algebra cannot preserve distinct target bounds.

The parameter count in Theorem~\ref{planes:extension} concerns arbitrary
subspaces, so the preceding argument about two points would not
suffice. We recall why the free orthomodular lattice on two
generators is finite. For $x,y$ take the four pairwise orthogonal
meets of a choice from $x,x^\perp$ with a choice from $y,y^\perp$,
and let $c$ be their join. For each generator, say $x$, write $c=a\vee b$ as the join
of the pieces below $x$ and those below $x^\perp$, respectively.
Then $x=a\vee(x\wedge a^\perp)=a\vee(x\wedge c^\perp)$ by
orthomodularity and $x\le b^\perp$. This places both generators
in the following product. The elements $(a\vee b)$ with $a\le c$, $b\le c^\perp$ form
a copy of $[0,c]\times[0,c^\perp]$ with relative complements.
Indeed joins are componentwise, and
$(a\vee b)\wedge c=a$ by the orthomodular law in its dual form
$(a\vee c^\perp)\wedge c=a$. The other coordinate is similar.
The join of the two relative complements is orthogonal to
$a\vee b$ and together they span the unit, hence it is the
complement. This proves the product assertion and gives meets.
On $c$ the four pieces give a Boolean algebra of size at most
$16$. On $c^\perp$ all four mixed meets vanish, so the two
coordinates, their relative complements and the bounds are
closed under the operations, giving at most six elements.
Thus there are at most $96$ elements in the free algebra.
The argument applies to the free algebra itself.

Consequently with only one fixed parameter and one unknown,
all equation systems reduce to subsets of a fixed finite list
of equation classes. Terms can be classified effectively, for
example by their evaluations in all orthomodular tables of
size at most $96$ with all choices of two elements. For any
fixed parameter and target, the collection of solvable subsets
of this finite list is fixed. Which classes occur in the input
is arithmetical, so the index problem is arithmetical and the
corresponding problem on binary sequences is Borel. This establishes
minimality of two parameters in the stated sense. The systems
in Theorem~\ref{planes:extension} may have infinitely many equations.
The construction does not give a finite presentation or a
complexity lower bound for a fixed finite number of relations.

\clearpage
\paragraph{Scope of formal verification.}
Theorem \texttt{P7.PlaneTotal.exists\_plane} in the Lean~4.31 supplement has the following scope. Its input is a countable
field $F$ of characteristic zero in which every finite sum of
squares vanishes only when every summand vanishes. No embedding
of $F$ into $\R$ is assumed. For the same choice of coefficient
data it gives a countable, complete, simple, atomic modular
ortholattice of height three generated by three distinct atoms.
Embeddability into a complex Hilbert lattice, embeddability into
one on a separable complex space and embeddability of $F$ into
$\R$ as a field are equivalent.

The formal finite obstruction uses one program of 80 equations
on 21 input positions. Different positions may have the same
value. The finite set includes the values of the inputs and
all subterms. Even a partial assignment into the subspace
lattice of a nonzero finite-dimensional real or complex space
preserving the bounds and every meet and join whose arguments
and result lie in that set is impossible. Neither injectivity
nor preservation of the polarity is required for this obstruction.
The program is uniform in its 21 positions. Representatives by
terms in the three generating atoms are chosen separately in
each plane. The common three-atom terms and common induced
table of Proposition~\ref{planes:finite} across the family are outside this check.

Formal verification of the main results and of the paper as a
whole is incomplete. In particular the specialization of finite
calculations in Section~\ref{orig:planes:7}, the complexity and extension results
and the classification of von Neumann algebra targets are
outside the scope of the supplement.
\section{Constructing representations: horizontal sums, block trees, and geometry}\label{sec:construct}
The criteria apply to arbitrary inputs but do not explain the mechanics of positive examples. We next use exact joins to construct representations. Unlike the finite-dimensional constructions, these can require infinite-dimensional atom images. The horizontal-sum and block-tree proofs follow \cite{D25132370}; graph, topology and prescribed-chart results are complementary, not applications of unrestricted amalgamation.
\subsection{Horizontal sums and the measure algebra}\label{criterion:sec:horizontal}\label{orig:criterion:6}

Consider a nonempty family of nontrivial OMLs. Their horizontal sum
identifies just the bounds of the components. Elements strictly between the bounds will be
called proper. Proper elements in different components meet in $0$ and
join to $1$. Discard two-element components, which contribute no proper
elements. If none remain, the result is the two-element OML.
If one remains, it is the sum. In what follows $A$ indexes the
remaining components, $|A|\ge 2$, and the sum is written
$\bigoplus_{i\in A} L_i$.

Say that a representation $S$ has a \emph{separating vector} if there is
a unit vector $e$ whose projection onto $S_x$ is nonzero for every
$x\ne0$. Equivalently $e$ belongs to no $S_y$ with $y\ne1$.
This is a condition relative to the specified family of subspaces.

\begin{theorem}\label{criterion:th:horiz}
Fix an infinite cardinal $\kappa$. The horizontal sum embeds in a
complex Hilbert lattice of dimension at most $\kappa$ if and only if
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|A|\le\kappa^{\aleph_0}$, and
\item each component has an embedding in dimension at most $\kappa$
with a separating vector.
\end{enumerate}
In particular, with no dimension bound one only needs the second
condition with unrestricted dimension. In the separable case it is
enough that each component embeds separably and $|A|\le 2^{\aleph_0}$.
\end{theorem}

\noindent
For necessity, choose a unit vector in one proper image from each
component. These vectors are distinct, and each is separating for every
other component. Every vector in Hilbert dimension at most $\kappa$
has at most countable support in an orthonormal basis, so there are
at most $\kappa^{\aleph_0}$ vectors. In the separable case a countable
amplification of an embedding supplies a separating vector. Use a
square-summable sequence of nonzero multiples of a dense sequence
of unit vectors and normalize. For the converse we give the construction.

\subsubsection{A range avoiding a family of subspaces}
In a separable Hilbert space a nonclosed operator range can be moved
off itself by a unitary \cite[Theorem 3.3]{criterion:ES}. We will need simultaneous
avoidance for a possibly uncountable family. The next construction uses
only a common vector outside the prescribed closed sums.

\begin{lemma}\label{criterion:lem:avoid}
Let $V$ be a complex Hilbert space and $\mathcal D$ a family of closed
subspaces. Suppose $J:V\to V$ is bounded linear and
$Jv\in D\Rightarrow v=0$ for each $D\in\mathcal D$. On
$H=\ell^2(\N,V)$ there is a bounded injective operator $A_0$ of
dense range satisfying
\[
 \pSevenAim A_0\cap\ell^2(\N,D)=0 \qquad(D\in\mathcal D).
\]
\end{lemma}
\begin{proof}
Fix $k:\N\to\N$ with every fiber infinite. Put $r_j=2^{-j}$ and
define bounded operators by
\[
 (Mx)_j=r_j x_j,\qquad (Nx)_j=r_j J(x_{k(j)}).
\]
Indeed $\|(Nx)_j\|\le r_j\|J\|\|x\|$ and $\sum_j r_j^2<\infty$.
The diagonal $M$ is injective and its range includes all finitely
supported vectors. Put $c=(1+\|N\|)^{-1}$ and $A_0=(I+cN)M$.
The first factor is invertible since $c\|N\|<1$.
If $A_0x$ has all entries in $D$, division by $r_j$ gives
$x_j+cJ((Mx)_{k(j)})\in D$. For a fixed $n$ let $j$ tend to infinity
along $k(j)=n$. Since $x_j\to0$ and $D$ is closed, $J((Mx)_n)\in D$.
The hypothesis gives $(Mx)_n=0$ for each $n$, so $x=0$.
\end{proof}

\begin{lemma}\label{criterion:lem:rotate}
Let $A_0$ be a bounded injective operator of dense range on $H$.
For a family of bounded self-adjoint $R_i$ on $H$ with $R_i-R_j$
injective for $i\ne j$, there are unitaries $U_i$ such that
\[
 U_i-U_j\text{ is injective for }i\ne j,\qquad
 \pSevenAim(U_j^*U_i-I)\subseteq\pSevenAim A_0.
\]
In particular, for $i\ne j$ and linear subspaces $Y,Z$ with
$\pSevenAim A_0\cap(Y+Z)=0$, one has $U_iY\cap U_jZ=0$.
\end{lemma}
\begin{proof}
Set $B_i=A_0R_i A_0^*$. These are self-adjoint with injective pairwise
differences because $A_0^*$ is injective. Put $D_i=I-\pSevenAdi B_i$.
These operators are invertible by self-adjointness, and
$U_i=D_i^*D_i^{-1}=2D_i^{-1}-I$ are unitary.
The formula $U_i-U_j=2D_i^{-1}(D_j-D_i)D_j^{-1}$
proves injectivity. Both $U_i-I=2\pSevenAdi B_iD_i^{-1}$ and its adjoint
have range contained in $\pSevenAim A_0$, since $B_i$ commutes with
$D_i^*$ and its inverse. Apply
$U_j^*U_i-I=(U_j^*-I)U_i+(U_i-I)$.
If $U_i y=U_j z$ for $y\in Y,z\in Z$, then
$z-y=(U_j^*U_i-I)y$ belongs to $\pSevenAim A_0\cap(Y+Z)$.
Hence $z=y$ and injectivity gives $y=0$.
\end{proof}

\begin{lemma}\label{criterion:lem:many}
On a complex Hilbert space of infinite dimension $\kappa$ there are
$\kappa^{\aleph_0}$ bounded self-adjoint operators with injective
pairwise differences.
\end{lemma}
\begin{proof}
Let $K=\ell^2(\N\times\kappa,\C)$. Each sequence $\alpha\in\kappa^\N$
gives a distinct unit vector $h_\alpha$ by normalizing
$\sum_{n\ge0}2^{-n}e_{(n,\alpha(n))}$. On the full Fock space
$\bigoplus_{m\ge0}K^{\otimes m}$, with degree zero $\C$, let
$L(h)$ prepend $h$ to a tensor. This space has dimension $\kappa$.
Use $L(h_\alpha)+L(h_\alpha)^*$. A difference is a positive multiple
of $S+S^*$ for a creation isometry $S$ associated with a unit vector.
The adjoint powers $(S^*)^n$ tend strongly to zero by truncating to
finitely many degrees. If $(S+S^*)v=0$ then $(S^*)^2v=-v$,
which implies $v=0$.
\end{proof}

\subsubsection{The joint placement}
\begin{proof}[Proof of sufficiency in Theorem~\ref{criterion:th:horiz}]
Choose distinct codes $\alpha_i:\N\to\kappa$ for $i\in A$.
By amplification put all the component representations in one space
$K$ of dimension $\kappa$, with the same unit separating vector $e$
after unitary identifications. Here $e$ can be taken to be an original
separating vector tensored with a fixed unit vector before identification.

For each $n\in\N$ take the tensor product of $\kappa$ copies of
$(K,e)$ with reference vector $\Omega=\bigotimes e$.
Concretely, complete the span of tensors having only finitely many
entries different from $e$, with inner product the product of the
coordinate inner products. A basis of $K$ containing $e$ gives a basis
of these elementary tensors by using only basis entries. This gives
dimension $\kappa$. Factoring out any one or two specified coordinates
is a unitary tensor decomposition by this same basis. At level $n$
place the representation of component $i$ in the single coordinate
$\alpha_i(n)$, tensoring with the identity on the remainder.
Take the direct sum over $n$ of these representations, on $H_0$,
and denote the respective images by $S_i(x)$.
Remark~\ref{criterion:rem:amplify} ensures that each is an embedding.

In $H_0$ take a unit vector $v_0$ with nonzero multiples of $\Omega$
in every summand. For $i\ne j$ and proper $x\in L_i,y\in L_j$, put
$D=\pSevenAcl{S_i(x)+S_j(y)}$. We claim $v_0\notin D$.
At a level with different code values project the two specified factors
onto the component images of $x'$ and $y'$, respectively. The tensor
product of these projections annihilates the sum at that level, but
its value on $\Omega$ is nonzero by the separating vector property.
This proves the claim for each such $D$.

Fix $W$ of dimension $\kappa$ and set $V=H_0\otimes W$. There is a
unitary $T:V\to W$ by dimension. The isometry $Jv=v_0\otimes Tv$
satisfies $Jv\in D\otimes W\Rightarrow v=0$ for each of the preceding
closed sums. Apply Lemma~\ref{criterion:lem:avoid} on $H=\ell^2(\N,V)$
with this family $D\otimes W$. The space $H$ still has dimension
$\kappa$. Obtain $U_i$ by Lemmas~\ref{criterion:lem:many} and~\ref{criterion:lem:rotate}.
Now represent $x\in L_i$ by
\[
 U_i\,\ell^2\bigl(\N,S_i(x)\otimes W\bigr).
\]
The sum of two unrotated spaces from different proper components is
contained in $\ell^2(\N,D\otimes W)$ for the appropriate $D$.
The last part of Lemma~\ref{criterion:lem:rotate} gives zero cross meets.
It applies also to the two complements, so all cross joins are top.
The bounds agree and proper images are nonzero, proving the assertion.
Taking a sufficiently large $\kappa$ removes the dimension bound.
\end{proof}

\begin{corollary}\label{criterion:cor:ba}
For Boolean components, condition \textup{(ii)} of
Theorem~\ref{criterion:th:horiz} is equivalent to the existence on each
component of a strictly positive finitely additive probability $\mu$
for which the metric $\mu(x\mathbin{\triangle}y)$ has density at most
$\kappa$. In particular the horizontal sum of two copies of the
Lebesgue measure algebra on $\R$ embeds separably.
\end{corollary}
\begin{proof}
For a separating vector $e$ put $\mu(x)=\|P_{S_x}e\|^2$.
Disjoint Boolean elements have orthogonal images. The four cells
of the Boolean algebra generated by $x,y$ yield an orthogonal
decomposition, so $\|(P_{S_x}-P_{S_y})e\|^2=\mu(x\triangle y)$.
The metric density bound follows since a metric subspace of a space
of infinite density at most $\kappa$ also has density at most $\kappa$.

Conversely complete the complex simple functions on finite Boolean
partitions in the positive inner product obtained by integrating
against $\mu$. Common refinements give consistent inner products by
finite additivity. Multiplication by each indicator gives a projection.
The two-cell decomposition and common refinements give complements,
intersections and joins on the completion, since the products of these
commuting projections are the projections of the intersections.
The constant $1$ is separating by strict positivity, and
Lemma~\ref{criterion:lem:faith} gives injectivity. Indicators of a metric dense
set have dense linear span, proving the dimension claim. On the Lebesgue
measure algebra use the equivalent probability measure with density
$e^{-|t|}/2$. Finite unions of bounded intervals with rational endpoints
are dense for its symmetric-difference metric.
\end{proof}

For comparison, in finite dimension a proper image from one component
and any proper image from another have complementary dimensions.
Replacing one by its orthocomplement shows that every proper image has
half the total dimension. In the Boolean case each remaining component must
therefore have just four elements. Indeed two strictly comparable
proper elements would give a strict inclusion of equal-dimensional
images, and a Boolean algebra with a proper element and no such
comparison has exactly two atoms. Conversely up to continuum many
four-element components fit in a plane by choosing distinct pairs of
orthogonal lines. This rules out a finite-dimensional representation
of the Lebesgue example.

\subsection{Chains, loops and trees of blocks}\label{criterion:sec:blocks}\label{orig:criterion:7}
We next give positive constructions with prescribed overlaps.
A block on a triple is the eight-element Boolean algebra with the
three indicated atoms. We follow the diagram of
\cite[Definition 5.1]{HWcurrent}, reading the three marks in a block as
atoms.\footnote{The expression \emph{3-element Boolean algebra} there
cannot be literal. The figure and the identifications of atoms and
coatoms specify the Boolean algebra on three atoms.}
An $n$-chain has blocks
$\{v_{i-1},v_i,b_i\}$ for $1\le i\le n$. The $n$-loop has $v_n=v_0$.
Each $b_i$ occurs in only one block. The four-block loop does not give
a lattice, since opposite vertices have two common orthogonal atoms.
The two-block chain is a product of a line factor with a
height-two factor. A direct construction for the three-block chain occurs in
\href{https://zenodo.org/records/24890033}{Higuchi, \emph{Finite-Height
Transfer for Product Types in Hilbert Orthomodular Lattices},
v0.2, \S5, Proposition 10}.

Consider the following two classes of finite or countable nonempty
families of triples.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item Start with a simple graph $G=(V,E)$ without isolated vertices,
triangles or cycles of length four. The blocks are
$\{i,j,b_e\}$ for $e=\{i,j\}\in E$, with a distinct private atom
$b_e$ for each edge.
\item The bipartite incidence graph of blocks and atoms is a tree.
Every atom belongs to at least one block.
\end{enumerate}
For either class take $0,1$, the atoms and their distinct formal
complements as coatoms. For proper elements the only strict comparisons
are $x<y'$ when $x,y$ are distinct atoms in a common block.
Call two such atoms orthogonal. Two distinct atoms have at most one
common orthogonal atom. In (A) adjacent vertices have just the private
atom of their edge, and nonadjacent vertices have at most one common
graph neighbor. An atom common to the orthogonal neighborhoods of a
vertex and a private atom must be an endpoint adjacent to the vertex,
unique by triangle exclusion. For two private atoms it must be a
shared endpoint. In (B) the unique path in the incidence tree forces
the common atom, if any. Within a single block it is the third atom.
Thus two distinct atoms join to the complement of their common
orthogonal atom when it exists and to $1$ otherwise. The dual rule
gives coatom meets. Incomparable atom--coatom pairs meet at $0$ and
join to $1$. These rules yield an ortholattice. For $x<y'$ in a
block with third atom $z$ one has $x'\wedge y'=z$, $x\vee z=y'$,
giving orthomodularity.

\begin{theorem}\label{criterion:th:blocks}
Every lattice in \textup{(A)} or \textup{(B)} embeds in
$\Lh(\ell^2(\N,\pSevenAFF))$, over $\R$ and over $\C$.
In particular this holds for all $n$-chains with $n\ge1$ and
all $n$-loops with $n\ge5$.
\end{theorem}

\subsubsection{Which intersections to enforce}
For (A) assign subspaces $A_i$ to vertices with $A_i\perp A_j$ on edges.
For a clique $F$ (empty, singleton or edge) put
$S_F=\bigoplus_{i\in F}A_i$, and $S_\varnothing=0$.
Use $B_e=S_e^\perp$ for private atoms. All labels are then $S_F$
or $S_F^\perp$. Require all atom images to be nonzero, together
with the following tests.
\begin{enumerate}
\item[(I)] For disjoint nonempty cliques $F,G_0$, require
$S_F\cap S_{G_0}=0$.
\item[(II)] For disjoint nonempty cliques $F,G_0$ such that no member
of $F$ is adjacent to every member of $G_0$, require
$S_F\cap S_{G_0}^\perp=0$.
\item[(III)] For distinct nonadjacent $i,j$, require
$A_i^\perp\cap A_j^\perp=D$, where $D=A_h$ if $h$ is a common graph
neighbor, and $D=0$ if there is none.
\end{enumerate}

\begin{lemma}\label{criterion:lem:table}
These requirements suffice for an embedding in case \textup{(A)}.
\end{lemma}
\begin{proof}
Two positive labels intersect in $S_{F\cap G_0}$ by subtracting
the projection onto the common summands and using (I). For
$S_F\cap S_{G_0}^\perp$ discard $F\cap G_0$ from $F$ by orthogonality.
Keep the summands indexed by vertices adjacent to all of $G_0$.
They lie in the intersection and may be subtracted. Test (II) kills
the remaining part when both remaining test cliques are nonempty.
When $G_0$ is empty all summands have been kept.
For two negative labels put $W=F\cup G_0$. If $W$ is a clique, the
meet is $S_W^\perp$. Otherwise take a nonedge $i,j$ in $W$.
By (III) the meet is zero unless there is a common neighbor $h$.
Then the meet is $A_h$ exactly if $h$ is adjacent to every member of
$W$, and zero otherwise. Indeed apply the mixed rule separately to
$A_h\cap A_w^\perp$ for each $w\in W$, which also gives zero for $w=h$.

Indeed these formulas give zero between distinct vertex atoms.
A vertex meets $B_e$ in zero since it cannot be adjacent to both
endpoints. For different edges $e,f$ the union contains an edge and
at least three vertices, so $B_e\cap B_f=0$ by triangle exclusion.
A vertex lies under an edge sum exactly for an endpoint, with zero
meet otherwise. For a private atom against a vertex complement the
negative rule gives the private atom exactly for an endpoint, and zero
otherwise. Against any edge sum the private atom has zero meet by the
mixed rule. A vertex against a vertex complement gives precisely graph
adjacency. For different coatoms, two vertex complements meet by (III)
or the edge definition, two edge sums meet in the shared summand if
present, and an edge sum meets a vertex complement in the summand
indexed by the endpoint adjacent to the vertex, if present. This covers
all meets. Complementation gives joins. Every nonzero label contains
an atom, so use Lemma~\ref{criterion:lem:faith}.
\end{proof}

\subsubsection{Changing a finite-dimensional assignment}
In a finite-dimensional $M$ allow zero labels and require only edge
orthogonality. Include $M$ as the first summand of a larger space.

\begin{lemma}\label{criterion:lem:move}
Given one test \textup{(I)}, \textup{(II)} or \textup{(III)} and
$\delta>0$, there is an assignment on a finite-dimensional $M\oplus K$
satisfying that test and preserving the edge constraints, with
\[
 \|P_{\widetilde A_i}(v,0)-(P_{A_i}v,0)\|
   \le\delta\|v\| \qquad (i\in V,\ v\in M).
\]
\end{lemma}
\begin{proof}
Take $0<t<\min(1,\delta)$. For (I) let $K$ be a copy of $M$
and move each $A_f$, $f\in F$, to $\{(v,tv):v\in A_f\}$.
Leave all other vertices in $M$. On an internal edge inner products
are multiplied by $1+t^2$, and on crossing edges they are unchanged.
The new sum on $F$ intersects $M$ in zero.

For (II) some $g\in G_0$ has no neighbor in $F$. Otherwise, for a
singleton on either side, a member of $F$ would be adjacent to all of
$G_0$. For two disjoint edges, if both vertices of $G_0$ have neighbors
in $F$ but no common one, the two crossing edges form a matching.
Together with $F$ and $G_0$ they give a four-cycle. Put $K=A_g^\perp$ in $M$ and
use its copy as the new summand. Set
\[
 \widetilde A_g=(A_g\oplus0)\oplus\{(tk,k):k\in K\},\qquad
 \widetilde A_l=\{(v,-tP_Kv):v\in A_l\}\quad(l\sim g).
\]
Leave all remaining vertices in $M$. The neighbor graphs are
orthogonal to the enlargement by cancellation, and no two neighbors
are adjacent. All other edges retain orthogonality by the first
coordinate. The sum over $F$ stays in $M$. An old vector perpendicular
to $\widetilde A_g$ is perpendicular to $A_g$ and $K$, hence zero.

For (III) put $K=(A_i+A_j+D)^\perp$ in $M$. Use the same enlargement
and neighbor graphs at $i$ with this $K$, and also put
$\widetilde A_j=A_j\oplus K$ with the whole new copy in the second
coordinate. Any common neighbor stays in $M$ since $P_K D=0$.
Other neighbors of $j$ were untouched. Thus all edges are respected.
Orthogonality to $\widetilde A_j$ forces the second coordinate to
vanish. Orthogonality also to $\widetilde A_i$ means that the first
coordinate belongs to $(A_i+A_j+K)^\perp=D$, since
$D\perp A_i+A_j$. The designated $D$ has not moved.

For the estimate, moving a subspace to the graph of a map of norm at
most $t$ changes its projection by at most $t$ in operator norm.
Singular value decomposition reduces this to a line of slope $s\le t$,
where the change has norm $s/\sqrt{1+s^2}$. At the enlarged vertex
the extra graph over the new copy is orthogonal to the old summand,
so the same estimate applies relative to adding the unrotated copy.
The unrotated enlargement at $j$ has no effect on old inputs.
\end{proof}

\subsubsection{Extending off a path in an incidence tree}
In (B) a finite path of blocks with all their atoms is a diagram of
type (A) for a path graph. Consecutive shared atoms are the internal
vertices. At each end choose one remaining atom for the endpoint and
the other for the private atom. For a single block choose any two
atoms as vertices. No outside block can meet this connected diagram
in two atoms, or create an extra common orthogonal atom for a pair
of its atoms, by uniqueness of paths. The indicated path diagram
is therefore a sublattice with complements.

\begin{lemma}\label{criterion:lem:reattach}
Suppose a finite-dimensional assignment of an incidence tree splits
each block into three mutually orthogonal subspaces summing to $M$.
Fix a finite path of blocks, one test for its path graph, finitely
many atoms to monitor and a tolerance $\pSevenAeps>0$. The assignment can be
extended to some finite-dimensional $M\oplus K$, with the given test
exact, all block decompositions respected, and each monitored
projection changed on $M$ by at most $\pSevenAeps$ in operator norm.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{criterion:lem:move} on the path with a tolerance $\delta$ to be
chosen. The path private projections, each the complement of the sum
of two vertex projections, change on $M$ by at most $2\delta$.

Here is the extension across one attached block. Write $I:M\to M\oplus K$
for inclusion. Suppose the old shared projection $P$ and its replacement
$Q$ satisfy $\|QI-IP\|\le\eta<1$. Put
\[
 T=QIP+(1-Q)I(1-P).
\]
Then $T-I=(QI-IP)(2P-1)$, so $\|T-I\|\le\eta$.
The map $T$ takes the two old summands into the respective new ones.
Its polar isometry $W=T(T^*T)^{-1/2}$ does too, since $T^*T$ commutes
with $P$. All singular values of $T$ are between $1-\eta$ and $1+\eta$,
so $\|W-I\|\le2\eta$. Split $(1-Q)(M\oplus K)$ using the $W$-images
of the other two old summands, allocating the leftover orthogonal
space to either one. For each of these new projections $Q_l$ and
old projections $P_l$, one has $Q_lW=WP_l$ and hence
$\|Q_lI-IP_l\|\le4\eta$.

Root the rest of the incidence tree at the path. Only finitely many
further blocks on paths to monitored atoms need control. On these
apply the preceding step outward, taking $\delta$ sufficiently small
that doubling followed by the requisite finite number of factors
of four stays below $\min(1,\pSevenAeps)$. Every other block meets the
already constructed part in just its parent atom when processed in
order of distance. Split the remaining complement arbitrarily, allowing
zero summands. This imposes no further requirement on $K$.
\end{proof}

\subsubsection{All tests in one space}
\begin{proof}[Proof of Theorem~\ref{criterion:th:blocks}]
In $H=\ell^2(\N,\pSevenAFF)$ consider assignments of one orthogonal projection
to each atom, with each block giving a decomposition of the identity.
Equip projection tuples with the product of strong operator topologies.
The unit ball of operators is completely metrizable in that topology
by testing on a countable dense sequence. Indeed a Cauchy sequence
there converges pointwise on the dense set and then everywhere by
the common norm bound. Self-adjointness is closed by inner products,
and products are strongly continuous on bounded sets by inserting an
intermediate product. Thus the projection and block conditions are
closed in the countable product.

Fix once and for all a scalar assignment of zeros and ones with one
one per block. In (A) choose all private atoms. In (B) one can start
at any atom, set it to one, and extend outwards, choosing exactly one
new one when the shared atom is zero. Moreover any prescribed atom
can be made one, also in (A), by choosing just that vertex among the
vertices or by using the all-private assignment.
Let $\mathcal X$ be the closure of the assignments obtained on a finite
initial coordinate span, followed on the tail by the fixed scalar
assignment. On the finite span any block decompositions, including
zero summands, are allowed. This nonempty complete metric space is a
Baire space. The set on which a given atom is nonzero is open and
dense. For density add a fresh scalar coordinate on which that atom
is one, far enough out to stay in the prescribed neighborhood.

In (A) use the tests on the graph. In (B) use all the tests on
each finite path of blocks. This still gives countably many tests.
Each is $U\cap W=D$, where $D\subseteq U\cap W$ follows already from
the block constraints, and the projections onto $U,W,D$ depend
strongly continuously on the assignment. For a basis vector $e$
and a positive integer $m$ require
\begin{equation}\label{criterion:eq:dense}
 \exists\,u,v,w\in H\qquad
 \big\|e-P_{U^\perp}u-P_{W^\perp}v-P_D w\big\|<1/m .
\end{equation}
This is open, being a union of open conditions for fixed vectors.
It is dense as well. Start with a finite-span assignment in any given
nonempty open set of $\mathcal X$. Enlarge its initial span $M$ along
the fixed tail to include $e$ and approximate the finitely many input
vectors specifying a basic neighborhood by vectors of $M$.
Lemmas~\ref{criterion:lem:move} and~\ref{criterion:lem:reattach}, respectively, make the
test exact on a larger finite span while changing the finitely many
monitored projections as little as desired on $M$. In (A) private
projections change by at most twice the vertex tolerance.
The input approximations suffice because projections are contractions.
Use the fixed assignment beyond the larger span. On that span
$U^\perp+W^\perp+D$ fills the span, by the exact intersection and
finite dimension, giving \eqref{criterion:eq:dense} even with zero error there.

By Baire choose one assignment satisfying every such condition and
every nonzero requirement. For each test the linear sum
$U^\perp+W^\perp+D$ is dense, so $U\cap W\cap D^\perp=0$.
Since $D\subseteq U\cap W$, this is exactly the test. Apply
Lemma~\ref{criterion:lem:table} to the graph or to every finite path.
In (B) any two labels occur together in some such path, by choosing
blocks containing their underlying atoms. The path is a sublattice,
so this proves every meet in the entire diagram. Complements give
joins, and Lemma~\ref{criterion:lem:faith} gives the embedding.
\end{proof}

For example a central triple with a further block on each of its
three atoms has nine atoms and twenty elements. Its incidence graph
is a tree although the central block has no private atom.

\begin{corollary}\label{criterion:cor:finite}
The $1$- and $2$-chains embed in $\Lh(\pSevenAFF^3)$.
The $n$-chains for $n\ge3$ and $n$-loops for $n\ge5$ have no
finite-dimensional embedding. In any representation of these latter
lattices some pair of image subspaces has nonclosed algebraic sum.
\end{corollary}
\begin{proof}
Use a coordinate basis for one block. For two use the triples of
directions $e_1,e_2,e_3$ and $e_1+e_2,e_1-e_2,e_3$. The four lines
in the first coordinate plane consist of two perpendicular pairs.
Together with zero and that plane they are closed under relative
complement, intersection and span. Their product with the two
subspaces of the last axis gives exactly the twelve labels.

For each of the other graphs choose disjoint edges $e,f$, put
$x=b_e$, $y=b_f$ and $z=i'$ for an endpoint $i$ of $e$.
Then $x<z$, $y\wedge z=0$ and $x\vee y=1$ since the private
atoms have no common orthogonal atom. Thus $x\vee(y\wedge z)=x$
while $(x\vee y)\wedge z=z$. If all sums were closed the algebraic
modular law for vector spaces would hold on the image. In finite
dimension all sums are closed.
\end{proof}

\subsection{Scope of the criterion}\label{criterion:sec:end}\label{orig:criterion:8}

Theorem~\ref{criterion:th:grid} applies to the entire class in Problem~7.
For a countable source its quantifiers can be read as one infinite
sequence of natural numbers followed by finite checks. The well-founded
trees in Section~\ref{criterion:sec:hard} show why making the bounds coherent
can be decisive even in a lattice of height three. Neither a bound on
the size of subdiagrams nor an algorithm on finite input tables follows
from this characterization. In particular the question whether a
finite OML given by its full table admits an embedding in some complex
Hilbert lattice remains a separate decision problem.

\paragraph{Formal material.}
A companion Lean development uses closed submodules, the algebraic
infimum and the topological closure of the algebraic supremum.
Its main statements characterize embeddings over each of the two
fields by the same integer tests. It also treats the analytic complexity of the set of tables,
the projective field criteria, the example at $\aleph_1$, horizontal
sums with a prescribed infinite density bound and the Boolean
probability criterion. The accompanying statement index
specifies the scope of the formal results. The effective coding
arguments in Section~\ref{criterion:sec:hard}, the dual criterion,
the finite-dimensional classification of finite lattices and the
block argument in Section~\ref{criterion:sec:blocks} are mathematical arguments
in the text. The classification of countable tables in Lean uses
continuous reductions. For the separating family in the horizontal
sum argument Lean uses anticommuting signed permutations in place
of creation operators.
\section{Finite full-table recognition}\label{sec:finite}\label{orig:height4:1}
The discrete criterion gives analytic membership for countable inputs, hence for finite inputs. The issue is hardness while preserving every table entry. Earlier non-enumerability at height four \cite{D25133164,D25137874,D25407202}, analytic completeness for partial diagrams \cite{D25138969}, and analytic completeness at height sixteen \cite{D25139717,D25383667} are different statements. The construction below achieves the stronger restriction to simple nonmodular full tables, not merely the partial-diagram problem. We reproduce the strong-table construction from \cite{D25139729}, relying on the earlier local disk and path lemmas in \cite{D25139717}. A state is normalized and additive on orthogonal pairs. Simple means no nontrivial congruences.
Let $\mathcal D$ be the finite simple nonmodular OMLs of height
four for which every maximal orthogonal set of atoms has four
members and a state assigns $1/4$ to each atom. Inputs give the
values of $0,1,\wedge,\vee,{}^\perp$ on an initial segment of
$\N$, including every entry of both binary tables. The state
is not supplied.

\begin{theorem}\label{height4:main}
The set of codes of members of $\mathcal D$ embeddable in some
$\Lh(H)$ is lightface $\pSevenGSig$-complete for computable many-one
reductions. The reduction always produces members of $\mathcal D$.
The answer is unchanged on prescribing either field and any one
infinite-dimensional Hilbert space over it.
\end{theorem}

\begin{theorem}\label{height4:promise}
Fix a recursively enumerable first-order theory $\mathcal T$
in the indicated signature true in one infinite-dimensional
Hilbert lattice. There exist a countably infinite OML
$M\models\mathcal T$ and a computable sequence $(L_a)$ in
$\mathcal D$, all embedding in $M$, for which the set of $a$
admitting a Hilbert lattice embedding of $L_a$ is $\pSevenGSig$-complete.
Any set of codes answering correctly on this sequence is
$\pSevenGSig$-hard.
\end{theorem}

The proof replaces a sixteen-outcome frame by two overlapping four-outcome measurements. Independent local transport controls noncommuting reflections, while exceptional roots need separate angle perturbations. Realizability of block-sum equations alone is insufficient.

\paragraph{Input formats and the earlier results.}
A positive partial table specifies the required operations on a finite collection of distinct names; an induced partial table additionally marks every non-named operation value as outside the collection. In \cite{D25138969}, both realizability predicates are effective analytic-complete, and the same reduction works when a single fixed countable OML satisfying the specified recursively enumerable theory contains all induced diagrams, including negative instances for Hilbert realizability. That result cannot be used as a finite OML full-table reduction: closing under operations may create infinitely many values. The earlier full-table construction \cite{D25133164,D25137874} gives non-recursively-enumerable positive instances at exact height four over a prescribed infinite-dimensional carrier. The height-sixteen result \cite{D25139717} strengthens it to analytic completeness even with a faithful state taking values $j/16$. In the present argument we keep the stronger complexity while reducing the height to four and enforcing simplicity, all orthogonal atom frames of size four, and uniform atom weights.

\paragraph{Upper bound.}
The restrictions defining $\mathcal D$ are decidable by finite enumeration of congruences, chains, orthogonal families and state values. Reduction to a fixed infinite-dimensional space follows from Section~\ref{sec:foundations}; analytic membership follows by the uniform tree in Section~\ref{sec:countable}. No finite-dimensional approximation substitutes for exact joins.
\subsection{The input to the construction}\label{height4:input}\label{orig:height4:2}
We state precisely the part of \cite[\S\S2--4]{D25139717} used
below. A reflection is a self-adjoint unitary, possibly scalar.
Write $F_D=I-2P_D$ for the reflection with negative space $D$.
A word specifies an ordered product of reflections equal to
$\pm I$. In intermediate systems one may also require an
ordered pair of negative spaces to be orthogonal. Call these
the primitive pairs. All spaces in the construction are complex.

\paragraph{Computational input.}
By \cite[Proposition~2.1]{D25139717}, in the recurrent computation
construction of \cite{D25138969} one can choose a universal analytic
set $\pSevenGU$ and effectively produce from $n$ zero sums of signed
unitary words, with the additional condition
$\ker(V+V^*)=0$ for one variable. Solvability on a nonzero
space is equivalent to $n\in\pSevenGU$. For every lightface analytic
predicate $R(a)$ there is an index $e$ with
$R(a)\iff\langle e,a\rangle\in\pSevenGU$. On positive inputs one has
weighted permutations of a countable basis and diagonal $V$
with entries $d+i\sqrt{1-d^2}$, $0<d<1$. These last two
properties matter here. In that reduction a recurrent run
gives the clock values $\sum_{r\ge0}2^{-r-1}\mathbf1_{\{\pSevenGhit
\text{ at time }t+r\}}$. Compulsory intervening non-hit steps
exclude the endpoint one and recurrence excludes zero.
An initial isometry into the start projection is built by
splitting the amplified basis into two infinite pieces and
extending the injection separately on each to a permutation.
This is why a finite-support model is available despite the
initial isometry needing no inverse. The clock graphs
\[
 R_*=\{(x,x)\},\qquad Z_*=\{(x,-V^2x)\}
\]
are then distinct nonorthogonal lines on each coordinate pair.
In arbitrary solutions their intersection is zero precisely
when the kernel condition holds.

\paragraph{Local relations.}
We use the effective construction of \cite[\S3, Lemma~3.1]{D25139717}
unchanged. For clarity, its interface is as follows.
\begin{enumerate}
\item It gives words and primitive pairs in finitely many
sectors, with a distinguished sector containing the two graphs.
When the sectors are nonzero and the primitive requirements
hold, identification by the prescribed exchanges recovers
the zero sums on a common nonzero axis and the indicated graphs.
Each sector occurs in a primitive pair.
\item On positive inputs there is a model on a countable sector
sum with finite-support preserving operators. Every primitive
target has infinite dimension. Each relation separately generates
a finite group. For any two relations, each finite list of
basis vectors lies in a common finite-dimensional reducing
space spanned by finitely supported vectors. We call this last
property finite-support reduction. It includes the relevant
sector projections.
\end{enumerate}
The ingredients explain why this interface is useful. A swap
$(x,y)\mapsto(U^*y,Ux)$ reads a unitary between axes. Conjugating
a swap by one on a consecutive edge composes the labels. For
a zero sum pad by cancelling terms after doubling to get a
power of two $r$. The constant row and the row $(U_jx)_{j\le r}$
are orthogonal exactly for a zero sum. Containment in the row
is tested by orthogonality to the negative swap graphs with
labels $U_jU_1^*$. Partition by the Walsh translates forces
equality since the first-coordinate image is the same for
every translate. The diagonal character signs and support
products have separate defining words. Each relation is placed
in its own sector and occurrences are linked through private
intermediate sectors. Thus a pair of transports meeting in a
sector sees only one local list there, or the two clock graphs
on their coordinate pairs. We use neither a finite group for
the full system nor any sixteen-outcome relations.

\subsection{Two overlapping decompositions}\label{height4:core}\label{orig:height4:3}
Write $H=H_0\oplus H_1$ and require
\[
 H_0=A_+\oplus A_-,\qquad
 H_1=B_+\oplus B_-=C_+\oplus C_- .
\]
The six named subspaces, collectively $T$, are nonzero. The
two occurrences of each $A_s$ designate the same point. Write
$X_{i,s}$ for the sign $s$ space of $x_i$, also for its projection,
where
\[
 X_{1,s}=A_s\oplus B_s,\quad X_{2,s}=A_s\oplus C_s,\quad
 X_{3,-}=H_0,\quad X_{3,+}=H_1.
\]
We will obtain $B_s\vee C_t=H_1$ for all signs in the positive
construction. Decoding needs only the displayed decompositions.

\begin{lemma}\label{height4:source}
Suppose three hidden reflections $F_i$ are simultaneous unitary
conjugates of the $x_i$. Require a reflection $R$ commuting
separately with $F_2,F_3$, a reflection $S=F_1RF_1R$, and
a reflection conjugating $S$ to $F_3$. The negative spaces of
$F_3,S$ form a nonzero orthogonal pair.
\end{lemma}
\begin{proof}
Undo the common conjugation. On $H_0$ the first two reflections
agree, and $R$ preserves this space by commutation with the
third. Hence $S$ acts there as identity. This proves orthogonality,
and conjugacy gives nonvanishing of both spaces.
\end{proof}

\paragraph{Preferred realization.}
On a space $K$ index the basis by
$(u,t,j,d)$ with $u=0,1,2$, $t=\pm$, $j\in J$ countably
infinite and $d\in\{0,1\}^5$ indexed by $a,s,0,1,2$.
Use type zero for $H_0$ and types one and two for $H_1$ in
the standard configuration. Here and below the same names denote
the standard subspaces before transport and their copies in
the indicated configuration. Let $F_1$ be diagonal with entries
$1,-1$ on the $t$ plane. Let $F_2$ agree on type zero and
rotate its positive line by $\theta_j$ on the other types,
with angle $\pi/4$ on type one and strictly between zero and
$\pi/2$ on type two. The third reflection is negative precisely
on type zero. Take $R=F_2$ on type one and identity elsewhere.
Then $S$ is negative precisely on type one. Swap types zero
and one at matching coordinates for the conjugacy. The defining
word for $S$ uses a finite dihedral group on type one and
commuting signs elsewhere. The other words use commuting
reflections or an exchange of two orthogonal pieces. No word
requires $F_1,F_2$ together.

\subsubsection{The test pair and the relays}
Partition $J$ into infinite parts $J_a,J_0,J_1,J_2$. Place the
sector sum at $u=2,j\in J_a$, amplified on $t,d$. Use the
following five regions outside the two distinguished graph axes:
$a$ is the remaining sector sum, $s$ consists of $u=0,1$ at
$J_a$, and region $b=0,1,2$ consists of $J_b$ at every type.
In region $b$ (including $a,s$) use spaces $P_b,Q_b$ given
by the first line of the auxiliary factor $d_b$ and its rotation
through $\phi_j\in(0,\pi/2)$ respectively. Impose
\[
 P=F_{R_*}\prod_b F_{P_b},\qquad Q=F_{Z_*}\prod_b F_{Q_b}
\]
as two words, adding primitive pairs $R_*\perp P_b$,
$Z_*\perp Q_b$. In arbitrary solutions the negative spaces
therefore contain the respective graphs. In the model the
products are on disjoint pieces within each list. All four
intersections of signs of $P,Q$ vanish by the plane descriptions.

For each primitive pair indexed by $l$ let $c(l)=0$ for sector
pairs or targets involving $a,s$, and $c(l)=b+1\bmod 3$ for
targets involving region $b=0,1,2$. Inside $J_{c(l)}$ reserve
four private infinite sets $I_{l,r},W_{l,r}$, $r=1,2$, all
sets disjoint, with infinite remainders. Set both variable angles
to $\pi/4$ except on unused indices of $J_0$, where each has
subsequences tending to zero and to $\pi/2$. The angles are
independent of $d$ and the auxiliary test angles are identical
on types zero and one.

Impose transport of the source pair of Lemma~\ref{height4:source}
to each primitive pair by three successive reflections
$\chi_l,\rho_l,\psi_l$. Give intermediate spaces their own
signs. At each step write two separate conjugation words with
the same conjugator. In the model exchange types zero and one
respectively with the two type-two pieces on $I_{l,r}$ by
fixed bijections $J\to I_{l,r}$ preserving $t,d$. Exchange
these pieces with the corresponding type-two $W_{l,r}$ pieces
by $\rho_l$. Finally exchange these last pieces with their
targets by $\psi_l$. The targets avoid the relay region and
are independent of $t,d_{c(l)}$. Match bases after removing
these factors, then amplify back. The two orthogonal targets
admit adapted bases by exhausting with finite reducing spaces
for their projections and splitting successive differences.
Every coordinate vector has a finite expansion after projection
in these bases, so both directions preserve finite support.
All exchanges are identity off the indicated sums.

\begin{lemma}\label{height4:local}
Each individual word in this model uses a finite group. The
operators of any two relations admit finite-support reduction.
\end{lemma}
\begin{proof}
A transport swaps orthogonal spaces, normalizing the group of
their signs. For the pair assertion we detail the changes to
\cite[Lemma~4.1]{D25139717}. Sector relations and the two test
products use the same reduction there, with $t$ a spectator.
In particular a test product adds a constant auxiliary projection
away from the distinguished axes in the sector sum. At the
distinguished sector group corresponding graph coordinates
together, including their copies for a transport.

Two first exchanges have common source and disjoint private
ends unless identical. Second exchanges have disjoint supports
unless identical, and a first and a second can meet only in
succession for the same index. Their point orbits are finite.
They avoid the sectors and meet auxiliary tests only pointwise.
For a last exchange remove its private pieces when the other
operators reduce them. On the complement include the target
projections and the actions on the private pieces transported
to the targets, extended by zero. Enclose the original vectors
on the complement and the images of the private components in
a finite reducing space there. Adjoin inverse images of its
target parts. This reduces the exchange and preserves finite
support in both directions by the basis choice.

For a sector relation this adds only the target projections.
For a test product the private action on component projections
is zero or a constant matrix on $d_{c(l)}$, hence adds that
matrix times a target projection. Keep the finite auxiliary
factor in full. A first exchange or a different second exchange
meets targets outside the sectors only in finite point orbits
with auxiliary factors. For the matching second exchange remove
the $I$ ends before the $W$ ends. For two different last exchanges
the cyclic choice of relay regions allows a private piece to
meet the opposite targets in at most one direction. Remove the
unaffected private end first. The remaining opposite targets
act on the other private end by zero or the constant auxiliary
projection just considered. The remaining target calculations
are the two sector lists, or one graph per test list together
with the pointwise auxiliary data. They admit the preceding
reductions.

Finally the new central words act by finite matrices on $u,t$
at fixed $j,d$. Only types zero and one can interchange. Their
actions on the sectors are constant on $t$, and their type
exchange preserves the common auxiliary tests. With a first
exchange include both private destinations of each matched
source pair. A second exchange stays on type two. At a last
exchange the private action is constant on $t$, so its transport
adds only a matrix on $t$ times a target projection. Targets
involving types zero and one include them symmetrically.
This covers also two central words by using whole local matrices.
\end{proof}

\subsection{Separate transport and local paths}\label{height4:transport}\label{orig:height4:4}
An ordinary context consists of three commuting reflections
with specified product $\epsilon I$, $\epsilon=\pm1$. Its four
outcomes are the joint sign assignments with product $\epsilon$.
Their projections are products of spectral projections and may
initially vanish. A pin is one variable of a context.

\subsubsection{Words and their placement}
Use five positive root contexts $v_i=(x_i,y_i,z_i)$,
$i=1,2,3,P,Q$. The first three attach to $T$ as above.
For $1\le i\le3$ impose $F_i=a_{i0}b_{i0}$. The factors
commute since their product is a reflection. With $k=10$
use one common reflection $W_r$ at each step $1\le r\le k$,
but six distinct words
\[
 W_r a_{i,r-1}W_r=a_{ir},\qquad
 W_r b_{i,r-1}W_r=b_{ir}\qquad(1\le i\le3).
\]
Put $Y_i=a_{ik}, Z_i=b_{ik}$. For each test $i=P,Q$ take
32 new signs, in two nonempty lists. Require all 64 to commute
pairwise and each to commute with both tests, one pair per word.
Use the first list for $Y_i$ and the second followed by $i$
for $Z_i$. Use independent scalar values in the model.

For each root take a private list of twelve reflections with
product $G$ and two side words
\[
                 y_i G Y_i^{-1}=I,\qquad
                 z_i Z_i^{-1} G^{-1}=I .
\]
Thus $x_i=Y_iZ_i$ even without any commutation assumption on $G$.
In particular the three central variables are the conjugates
of $F_i$ by the \emph{same} $W_k\cdots W_1$. Also, a nonzero
common sign space of $P,Q$ would reduce all the added signs.
Simultaneous diagonalization on that space gives a nonzero
common sign vector of $x_P,x_Q$. This is the reverse implication
we need for the tests.

Include a square word for every hidden reflection. Give every
occurrence a separate name, even the two occurrences in a square.
Connect occurrences of the same symbol by a tree of equalities
$ab^{-1}=I$ of degree at most three, with a private branch
of at least 100 equality words from each occurrence before
merging. Replace each name by a segment of twelve distinct
reflection variables, read backwards for an inverse. Thus the
decoded products are involutions by the squares and agree by
the trees. Leave $y_i,z_i$ and the individual positions of $G$
unsplit and without equality branches.

\paragraph{Disk facts used.}
We use the five-ring disks of \cite[\S\S5--7]{D25137874} in the
form of \cite[\S6]{D25139717}. For a word of length $n$ use $32n$
cyclic columns. The rings in order are
$(A_l)$, $(B_{1,l},C_{1,l})$, $(B_{2,l},C_{2,l})$,
$(B_{3,l},C_{3,l})$, $(Z_l)$, each read by columns. Here the
letters denote vertices only. Join $A_l$ to $B_{1,l}$,
$C_{j,l}$ to $B_{j+1,l}$ for $j=1,2$, and $C_{3,l}$ to $Z_l$.
Insert a port in $A_{l-1}A_l$ every 32 columns for the next
exterior letter. Interior edges carry private variables. Vertices
are positive triples except the first port for a negative word.
Write $q_y,q_z$ for the two entrance ports at $y_i,z_i$.

The disk forces the ordered boundary word. Indeed correct the
sign at the first leg, then follow each ring multiplying outer
legs on the left and inner legs on the right using local
commutation. One circuit gives $r=O^{-1}rI_0$ for the starting
edge and the ordered outer and inner products. Induct outwards
from the empty inner list, using cyclic invariance of a product
equal to identity. Conversely a boundary tuple in a finite
group with the prescribed product extends with finite identity
multiplicity by the matrix construction of
\cite[Lemma~5.2 and \S6]{D25137874}, \cite[\S6.2]{D25139717}. We use
its precise uniformity property. For a fixed finite group the
construction uses the two group indices, their swap, translations
by pairs of prefix products and their inverses, and diagonal
group entries. Thus it works under any unitary representation
of that group, with entries in the algebra of the given letters
when the group is generated by them. The multiplicity indices
are independent of the representation. For commuting letters
one may simply run cumulative products around the outer ring
and use identities elsewhere.

\subsubsection{Base solutions and reduction}\label{height4:base}
Pair the type-zero planes bijectively with the planes of types
one and two together. In each resulting four-dimensional block
the six points have rank one and the three sign halves rank two.
Only these central data need respect the pairing.
Use $K^{\otimes(k+1)}$ with factors numbered from zero, putting
the previous hidden relations on factor zero. Allow unitaries
$g_r$ on $K$ which are block diagonal except on a finite union
of whole blocks where arbitrary mixing is allowed. Set
$g_0=\cdots=g_{k-3}=I$ from the outset. Choose three independent
scalar signs $e_i$ and put
\[
 a_{ir}=e_i I,\qquad b_{ir}=e_i(g_r F_i g_r^*)^{(r)},\qquad
 W_r=(\bigotimes g_l)\,\mathrm{swap}_{r-1,r}\,(\bigotimes g_l)^* .
\]
The superscript specifies the acting factor. Place the six
points on the last factor conjugated by $g_k$. Set all $G$
letters to identity and place a decoded letter in the first
position of its segment, filling the rest by identities.
Then $x_i=(g_k F_i g_k^*)^{(k)}$, $y_i=e_iI$, $z_i=e_i x_i$
at a central root. Use the indicated products at the test roots.

Normalize cumulative products on side disks to identity throughout
the $G$ interval including its bounding edges, immediately after
$y_i$ and immediately before $z_i$. Near an entrance values are
identity or its leg value. Use cumulative products also on
equalities and squares, including squares of the variable swaps.
Each individual transport uses a representation of
$(\pSevenGZ/2)^2\rtimes\pSevenGZ/2$ with the last generator interchanging the
first two. Indeed the transported signs are on distinct factors
or scalar. Use the fixed group construction above. For all
remaining words there are only finitely many choices before
the conjugation below. Use the subgroup generated by the tuples
of corresponding letters in the product of their finite groups.
A fixed word in these generators evaluates identically whenever
the corresponding boundary values agree. Give each disk its
own finite multiplicity factor. Finally conjugate the entire
solution by a unitary $h$ on factor zero equal to identity off
finitely many coordinates. In particular this conjugates $W_1$.
All solutions now act on one separable space $H_*$.

\begin{lemma}\label{height4:reduce}
For two marked contexts, counting $T$ as one, their operators
in any finite collection of base solutions admit simultaneous
finite-support reduction.
\end{lemma}
\begin{proof}
Include all finite multiplicities. A disk uses only the algebra
of one relation, an equality only its one letter. Without $W_1$
there are at most two relations on factor zero as in
Lemma~\ref{height4:local}, allowing single letters and scalars. Include
the supports of all $h$ before reducing. On the remaining factors
take the same finite union of blocks containing the required
coordinates and all exceptional blocks of the finitely many
$g_r$. Its tensor powers reduce the swaps and their conjugates.

If $W_1$ occurs with a separate factor-zero relation, the first
transport adds at most one $F_i$ to that relation. Use
Lemma~\ref{height4:local} on factor zero including all coordinates
needed on factors zero and one and the supports of $h$. Take
the same reducing space on factor one. The plain swap preserves
their tensor square since $g_1=I$ before the final conjugation.
There is no second transport at the other mark in this case.
With $W_1$ and only transport or central data, use common finite
unions of blocks on all factors, including the supports of $h$.
This includes $W_1,W_2$ together and equality or square disks
of the swaps. Tensor products of the indicated spaces contain
the original finite list after including all its coordinate
supports.
\end{proof}

\subsubsection{Paths and two distances}\label{height4:paths}
Ordinary distance counts shared variables between triples with
$T$ omitted. The bipartite incidence graph has girth at least
ten by the disk argument of \cite[\S6.2]{D25139717}. Radial edges
are a matching, two crossings of an interface require arcs of
length at least one and two, and distinct ports are separated
by 32 columns. No disk repeats a letter. Thus adjacent triples
share just one pin, triangles share one variable and a shortest
two-step connection has a unique middle.

An ordinary mask is a bit on each variable, even at each triple,
zero on all $x_i$ and on $T$. Its support consists of the triples
with a nonzero pattern. Temporarily suppress each root and
identify its two legs. This gives one segment of thirteen
positions in reverse orders on the side disks. We use
\cite[Lemma~6.1 and \S6.4]{D25139717} with the following specifications.
\begin{enumerate}
\item At a disk mark use two different nonzero even patterns
as a basis. For two marks in the shortened diagram, bases at
distance at least three have disjoint supports across marks.
At distance two only the two patterns using the links to the
middle may meet across marks. At distance one share one link
mask, with disjoint remaining masks. Except for the shared
mask each vanishes at the opposite mark.
\item A mask is internal to one disk or pairs two positions in
one segment across its occurrences, within their intervals
enlarged by at most fourteen columns. Reinserting roots marks
both legs together. The only distance classes changed are the
two entrances and one entrance with a ring neighbor of the other.
A mask meeting both entrances, even with one replaced by its
radius-two window, uses the root. The short root path pairs the
entrance with the first $G$ position. Any ordinary mask meeting
it stays in the two side disks and that root since $32>2\cdot14$.
\item At an entrance use an internal pattern and a path through
the root. At its ring neighbor the root path can miss the mark
and avoid the free internal pattern there, leaving the link
pattern to use the edge to the entrance. For a disk mark at
distance at least three from a root its basis can avoid a path
through the root. On the same arm away from the entrances the
basis needs just that side, its private equality and possibly
the identity interval on the opposite side.
\end{enumerate}
These statements use the local windows of
\cite[Lemma~7.1]{D25137874}. Their application is unchanged because
each ordinary segment still occurs at most three times. In the
last assertion pass beyond a nearby $G$ port using the
outer-to-outer bypass around an internal basis. At a marked
$G$ port choose two unused partners in $G$ for the entrance
and the mark without crossing. In a nesting the root path is
the outer one and can detour on the innermost ring. The other
path sees only identity values on both disks.

For each test use also the special mask $M_i$ of
\cite[\S6.5]{D25139717}. Select a scalar letter in $Z_i$ and mark
one corresponding position of every copy. Connect the two
marked legs on each equality, square or commutation disk along
the outer ring, connect the marked leg to $q_z$ on its side,
and mark $z_i,x_i$ at the root. This is even everywhere and
uses only test data. It avoids the other test's sides and root.

For locality of parameter changes use a second graph. Collapse
each disk to a site, combining a root and its two sides into
one site. Connect sites sharing a segment. Each ordinary mask
above has site diameter at most one. A basis at a disk mark
and all old ordinary masks meeting it therefore stay within two
site steps. Such a ball contains at most one original constraint
site because of the long private branches. Without one it sees
equalities of a single symbol. With one it can also see the
incident equality branches. This argument makes no separation
claim about two positions within a disk. In particular a common
$W_k$ cannot bring two different transport words into that
ball. We use only these localized ordinary masks below.

\subsection{Changing one factor at a time}\label{height4:changes}\label{orig:height4:5}
A finite layer is a direct sum of base solutions indexed by a
finite nonempty set $F$. Write $\lambda$ for the two lists of
test bits. For a finite list of masks, allowing repetitions,
assign reflections $U_m$ on $\C^F$. Multiply each base variable
by the factors marking it, acting on the index. Require
\begin{enumerate}
\item commutation for intersecting supports and for every pair
of special factors,
\item for each nonzero matrix entry between labels, equality of
all three base values at every triple touched by its mask,
also after any common addition to $\lambda$,
\item for special factors, equality also of $h$ and both lists
of test bits between those labels.
\end{enumerate}
We regard the base operators as block diagonal on
$H_*\otimes\C^F$, so a matrix on the label index has entries
that are scalar multiples of the identity on $H_*$.
The second rule ensures commutation with all base values there,
and even parity cancels the factors in the product. Thus the
triple equations persist. The six points and central $x_i$
are unaffected by masks. Grouping labels of equal $h,\lambda$
gives on each such group
\begin{equation}\label{height4:pair}
 x_P=\epsilon_P(hPh^*)^{(0)}\otimes U_P,\qquad
 x_Q=\epsilon_Q(hQh^*)^{(0)}\otimes U_Q ,
\end{equation}
suppressing spectator factors. Here $\epsilon_i$ multiplies the
scalar bits and $U_i$ multiplies the special matrices for $i$.
Simultaneous diagonalization gives four zero sign intersections.
Also $B_s\vee C_t=H_1$ for each finite layer. We will impose
the requisite density conditions again at the limit.

\subsubsection{Keeping a prescribed neighborhood fixed}
Add copies of the whole old layer. Keep on every added copy
the same old matrices for masks meeting a new mask that mixes
old and new copies. Keep also those needed for any variables
to be preserved. If a special mask crosses between old and new,
keep all old special factors. Delete all unneeded factors on
the added copies by setting them to identity there, uniformly
over the copies. On the old layer keep everything. A deleted
factor then cannot interfere with a new factor confined to the
added copies. A retained matrix acts identically across the
copies and commutes with new matrices on the copy index.
We give explicitly below the one exception acting on $F$ itself.

For a crossing mask all three base values must stay exactly
fixed on its support. For a retained old matrix the weaker
requirement is equality \emph{between its linked labels} after
the change. Multiplying each base variable by a sign common
to all old labels preserves this equality. All comparisons
include arbitrary future common test-bit additions. We make
no blanket invariance assumption for $g_r,e_i$.

\begin{lemma}\label{height4:steer}
At a disk mark other than a central entrance one can keep its
two basis masks available for crossing and vary the terminal
configuration so that any one designated central point averages
to $I/4$, or any one central half to $I/2$, over finitely many
choices. At a central entrance the internal pattern alone allows
the same changes. To keep the central root of arm $i$ and both its side disks
fixed, keep $e_i$ fixed and use right block changes commuting
with $F_i$. This specifies no other terminal transport disk.
\end{lemma}
\begin{proof}
Work on the right of $g_k$, separately for each old label.
Examine the radius-two site ball of Section~\ref{height4:paths}.
If no terminal transport or terminal data occur, change $g_k$
freely. If only $W_k$ is seen, change $g_{k-1},g_k$ by the
same right multiplier $L$. The two copies of $L$ commute with
the plain swap. The preceding transport is outside this ball.

If the ball sees one terminal transport, it sees only one of
the two factors for its index $i$, besides the swap. Choose
\[
 LF_iL^*=\sigma F_i,\qquad g_k'=g_kL,\qquad
 e_i'=\begin{cases} e_i&\text{for the }a\text{ factor},\\
                    \sigma e_i&\text{for the }b\text{ factor}.
       \end{cases}
\]
Take $\sigma$ common to all labels. Use the same right change
at $k-1$ when the swap is seen. In the terminal transport disk this fixes both endpoints
and also $W_k$. Indeed the extra $L\otimes L$ commutes with
the swap of factors $k-1,k$. Thus every boundary value,
including both occurrences of the swap, is unchanged. With
the same multiplicity coordinates the prescribed disk filling
is unchanged as well.
For example, on the $b$ side the two factors of $\sigma$
from $e_i'$ and $LF_iL^*$ cancel at each transported endpoint.
Transporting $F_i$ directly would forbid this sign reversal.
A single terminal letter on an equality or square uses the
same prescription. A branch for a preceding letter alone
can simply be left unchanged. No other original constraint
in the ball can impose the opposite prescription.

At a side site the base triple at the root is
$(x_i,e_i I,e_i x_i)$. To preserve the $y$ side keep $e_i$,
and to preserve the $z$ side take $e_i'=\sigma e_i$.
In both cases $x_i'=\sigma x_i$. The internal or one-sided
basis from Section~\ref{height4:paths} sees identical triples, including
the identity interval across $G$. This applies also to marks
on a terminal equality branch, which can use only its one
symbol to enter the side. On the opposite side, at the root
and on the other incident equalities, every base variable
changes at most by a common sign by the cumulative product
rule. Thus retained old factors still satisfy the entry rule.
Keeping both sides requires only $\sigma=1$ and unchanged $e_i$.
Test masks and the ordinary factors meeting them involve no
terminal data. The locality assertion here concerns the crossing masks
at the side and the retained ordinary masks meeting them.
Their supports cannot reach a transport disk across the private
equality branches of length at least 100, by the radius-two
bound. The underlying solution can change elsewhere. For
instance changing $g_k$ alone can change $W_k$, and a change
of $e_i$ can affect other transports. On added copies we delete
unneeded factors as above, while the original layer is untouched.
Thus no equality of base values at those distant disks is
required by the retained side masks.

In each four-dimensional block use an eigenbasis of $F_i$.
Average over independent coordinate signs, permutations in
the two halves and interchange of halves. Signs kill off-diagonal
entries and the permutations act transitively. The average of
a matrix in that block is its trace times $I/4$. Use the same
finite list simultaneously in all blocks and labels, so that
$\sigma$ is common for each choice. The projections being
averaged are block diagonal before applying $g_k$. Their ranks
give the assertion. Without the interchange the average in
each half is its trace there times half the identity there.
In particular a central point contained in a specified half
averages to half that half's projection. For unrestricted
changes one can use the same list with any $i$.
\end{proof}

\subsection{The approximation argument}\label{height4:approx}\label{orig:height4:6}
Fix once and for all one preferred solution of the computational
input on the positive side. Its letters are weighted permutations
and its diagonal clock unitary has entries $d+i\sqrt{1-d^2}$
with $0<d<1$. Fix the associated sector model and the auxiliary
angle sequences of Section~\ref{height4:core}. All layers below are
built from these data. Label choices, conjugations, repetitions
and the choice of unused blocks may vary. None requires choosing
a different run or changing a clock entry.

Write $Q_a$ for an outcome projection and $V_a$ for its range,
including the six central points. On countably many copies
of $H_*$ take the strong closure of countable repetitions
of finite layers, allowing permutations of the copy indices.
Include the central projections in the tuple. This is a nonempty
completely metrizable space since the strong unit ball is
completely metrizable on a separable space by testing on a dense
sequence. Products on bounded sets are strongly continuous,
and self-adjointness passes by matrix coefficients. Thus the
local equations persist.

Every join or closed sum below means the closed linear span.
In particular we need no closedness of the algebraic sum and
no uniform lower angle bound. Write $\mathsf T$ for the
projection directly targeted in one approximation, distinct
from the central configuration $T$. For $\mathsf T$ depending
strongly continuously on the tuple we test
$\mathsf T H\subseteq V_a\vee V_b$ by the open conditions
\begin{equation}\label{height4:op}
 \exists u,v\quad\|\mathsf T\xi-Q_a u-Q_b v\|<1/n
\end{equation}
for basis vectors $\xi$ and positive integers $n$. Nonvanishing
of each outcome is open dense. Indeed retain complete finite
index blocks approximating the neighborhood vectors and adjoin
a fresh block. At a disk use scalar signs for a basis of even
patterns to move an occurring outcome to the desired one.
At a root both signs of $x$ occur and the short path exchanges
the two choices over each sign. Central points already occur.
Repeat the enlarged layer. Similarly the tests for
$B_s\vee C_t=H_1$ are dense by the finite layers themselves.

For the other tests begin at a repeated finite layer in the
neighborhood. Truncate all vectors to finite coordinate support
and retain whole $F$ blocks containing their indices. The
direct sum is again a finite layer. The error on discarded
tails is bounded by twice the tail norm for a change of contractions.
It suffices to achieve strict slack on the truncations and make
the change arbitrarily small on the old layer. All new copies
are placed on unused indices before repeating.

\subsubsection{Transfer and rotation}
We record the argument of \cite[\S\S7.4--7.5]{D25139717} to specify
the commutations required here. Work on a finite-dimensional
reducing space $L$ containing the input vectors, using
Lemma~\ref{height4:reduce} and the full old index factor. Include the
finitely many changed base data at the two marks and compute
the operators after any deletions. For the approximations below
only the ideal data and the unchanged mark need reduce $L$.
Given projections $E_\delta$ there with $\sum E_\delta=cD$,
$c>0$, take as new index space the conjugate of
$\bigoplus_\delta L$, with a copy of the whole old layer per
coordinate. Put
\[
 J:DL\to\bigoplus_\delta L,\quad Jv=c^{-1/2}(E_\delta v)_\delta,
 \qquad \omega=\sum_{\delta,l} E_\delta e_l\otimes
                       \overline{e_l}^{\,\delta}
             =\sqrt c\sum_m t_m\otimes\overline{Jt_m}
\]
for orthonormal bases of $L,DL$ respectively. Positivity gives
$E_\delta\le D$, and $J$ is isometric. For a reflection $S$ on
$DL$ transfer it to $\overline{JSJ^*}$ on the conjugate image,
identity elsewhere. The tensor product with $S$ fixes $\omega$
by unitary invariance of the displayed sum. Transfers on the
same image preserve commutations.

For groups with $\sum_\gamma E_{\delta\gamma}=c_\delta D_\delta$
use the analogous $J_\delta$ separately. If $S$ commutes with
each $D_\delta$, these transfers together preserve the global
image and act there as the global transfer. Indeed the component
of $Jv$ is $\sqrt{c_\delta/c}\,J_\delta D_\delta v$, which
is sent before conjugation to the same expression with $Sv$.
This includes individual ranges. We never require commutation
with each finer projection in the grouped case.

At a triple multiply each variable by its requested sign.
The three signed reflections commute with product identity.
For each basis pattern transfer the signed reflection at the
pin it alone marks. The third follows by multiplication. For
one pattern the unmarked sign must already hold, and either
marked signed reflection suffices on the invariant range.
Thus the new factors put $\omega$ in the desired outcome.
A transfer within one setting mixes only identical copies.
A global transfer requires exact agreement on its support
across settings as specified in Section~\ref{height4:changes}.

The projection $D$ is the support of the sum of the auxiliary
projections. It determines the domain of $J$, even when only
a proper part of this domain is needed. On the original layer
use the prescribed direct target $\mathsf T\le D$, including
it in the finite reduction. Set $\eta=\mathsf T\xi\in DL$
for the truncated vector. Unless a smaller target is specified,
$\mathsf T=D$. On the added index take the functional $d$
given by inner product with $\overline{J\eta}/\sqrt c$, linear
in its argument. On the original index and the added indices put
\[
 W(\tau)=\exp\!\left(\tau\begin{pmatrix}0&d\\-d^*&0\end{pmatrix}\right).
\]
Suppress the whole old space. Conjugate the new free factor,
or both new basis factors, at the first mark by $W(\tau)$,
having extended them by identity on the original index.
An unrotated link factor at this mark must commute with
the rotation. Extended by identity at the original index, it
does so if it fixes $\overline{J\eta}$, since it then fixes
$d^*$ and leaves $d$ invariant. In the link applications its
restriction to the conjugate image is the transfer of
$(2\mathsf T-I)|_{DL}$, so this follows from
$(2\mathsf T-I)\eta=\eta$. The grouped formula gives the same
conclusion when this action is obtained group by group. Other
factors whose supports meet a rotated mask need their specified
commutations with that mask. A disjoint mask need not commute
with the rotation itself. At that mark all three
base entries agree across the mixing and all old factors there
are replicated. Its entire projection is therefore conjugated.
The other projection $Q_b$ is unchanged by the rotation.
In the common-link case only the free pattern is rotated.
When both basis factors are rotated, any old matrix meeting
either was retained. Hence these conjugations preserve all
required commutations, including with special factors when a
special transfer crosses layers.
If both contained $\omega$ beforehand, the difference quotient
$(W(\tau)\omega-\omega)/\tau$ lies in the sum and tends to
$(\eta,0)$ by $(I\otimes d)\omega=\eta$. If only the first
containment is exact use
\begin{equation}\label{height4:error}
 (W(\tau)\omega-Q_b\omega)/\tau,\qquad
 \text{additional error}\ \le\|(I-Q_b)\omega\|/|\tau|.
\end{equation}
Each rotated factor changes by at most $2\|W(\tau)-I\|$.
Thus the old neighborhood and the target on old vectors are
controlled. Witness norms in \eqref{height4:op} need not be bounded.

\subsection{Closed sums outside the angle cases}\label{height4:sums}\label{orig:height4:7}
Use $X,Y,Z$ for the requested sign projections of $x,y,z$
at a root, possibly with signs specified instead by an endpoint
of a path. We identify projections with ranges in joins.
Call a point of $T$ compatible with $i$ if contained in an
$x_i$ half. The only incompatible pairs are $C_t$ with $1$
and $B_t$ with $2$. All upper inclusions below follow from
containment in the specified halves or their joins.

\subsubsection{Ordinary pairs}
Except for two distinct central roots, the required joins for
outcomes at distinct triples are as follows. At neighbors with
equal shared sign take the shared half. Opposite shared signs
already give orthogonality. At distance two take the join of
the two specified link halves. At larger distance take $H$.
At distance two it suffices to target one half directly. At
the common limit an outcome of the middle with both signs
lies in that half, and its join with the other endpoint is
the other half by the neighboring tests.

\paragraph{Disk pairs.}
When shortening preserves the distance class, take one unchanged
setting with $E=D=I$. Transfer both bases. A shared link requires
just one transfer, and two links at distance two commute at the
middle. These are all required cross commutations by the path
properties. Rotate the free factor for neighboring and distance-two
pairs, targeting the first link half, or both factors at one
end for distant pairs. Explicitly $D=I$ in both cases.
For a shared or first link of requested sign $s$ and reflection
$l$, take $\mathsf T=(I+sl)/2$. The unrotated link transfers
$sl$, which need not fix the transfer of an arbitrary vector
of $DL$. For distant pairs take $\mathsf T=I$.

For the two exceptions write $Y$ for the entrance sign on the
side to be varied and $Z$ for the fixed side. For a test arm
keep the $z$ side fixed when treating the two entrances.
At a central arm choose the two signs $\sigma$ of
Lemma~\ref{height4:steer} preserving the fixed side. At a test arm
toggle a scalar bit on the varying side by common addition.
The two $x$ signs interchange. Since $y=xz$ and the fixed
$z$ commutes with both versions of $x$, the resulting projections
satisfy $Y_0+Y_1=I$ by splitting into the two $z$ signs.
Here and in the neighbor case the names of the sides can be
interchanged when the fixed side is $y$.

For an entrance and a ring neighbor of the opposite entrance
keep the neighbor side fixed. Take $E_\delta=Y_\delta$.
Transfer the remaining entrance sign internally on each range,
and transfer both internal patterns of the neighbor globally
and rotate both. These supports are disjoint. The target is $I$.
For two entrances retain on new layers only old factors meeting
the fixed entrance's internal pattern. All ordinary factors
marking a leg remain, since they mark both legs. On a test
arm the special factors marking $z$ remain too. Thus both
leg operators retain their factors. Every remaining ordinary
factor at the varying entrance traverses the root by the
radius-two property. Its base entries there are identity or
the leg value, commuting with the fixed leg and its factors
by the root rules. No special factor touches the varying
entrance. Consequently its triple commutes with $Z$.
Take $E_\delta=Y_\delta Z$ of sum $Z$. Transfer the remaining
varying sign internally on each range and the fixed entrance's
internal sign globally on $ZL$. Rotate the latter, targeting $Z$.

\paragraph{A root and its own side.}
For its entrance keep the entrance side $Y$ fixed and exchange
the $x$ signs as above. Retain the factors at the root and
those meeting the internal pattern. The root projections
$E_\delta=X_\delta Y$ sum to $Y$. Transfer the other entrance
sign globally on $YL$ by the internal pattern and rotate.
For a ring neighbor connected to the entrance by $l$ take
$E_\delta=X_\delta$, of sum $I$. Use the root path missing
the neighbor to transfer $2Y-I$ on each range. Preserve the
old leg factors, including those meeting the neighbor link
at the entrance, and the test special factors at the root
when applicable. The path transfer acts globally on the image
as the transfer of $2Y-I$. The neighbor link transfer commutes
with it since $l,y$ commute at the entrance. Its free pattern
avoids the path. Rotate just this free factor targeting the
specified $l$ half. Thus $D=I$ and $\mathsf T$ is this
$l$ half. The path transfer of $2Y-I$ commutes with the
unrotated link and misses the rotated free pattern. It need
not fix $\overline{J\eta}$. Here the two internal neighbor masks see
only the fixed side. All root-path mixing is within each setting.

\paragraph{A distant disk and a root.}
Choose the disk basis disjoint from the root path. At a central
root $i$ use Lemma~\ref{height4:steer} at the disk to obtain
$\sum X_{i,s,\delta}=cI$. Retain only factors meeting the
disk basis. Deletions do not affect central $x_i$.
Take $E_\delta=X_{i,s,\delta}$ and transfer the remaining
root sign on each range using the actual post-deletion triple.
Transfer both disk signs globally and rotate both. At the
entrance of another central root $j$ keep both its sides.
If one of $i,j$ is 3, the two signs commute with rank-one
joint spaces in each block. Within each $F_j$ half exchange
the two $F_i$ signs. This gives the same sum with $c=1$.
The pair $1,2$ is deferred to Section~\ref{height4:angles}.

For a test root retain the old factors and toggle a scalar
bit of its list invisible to the disk basis. On its own side
use the opposite list part, on the other test arm use independence.
For a hidden mark its internal patterns and one segment see
at most three occurrences, each original hidden word seeing
at most two bits per test. If a side occurrence is used it
has only its private equality as the other occurrence and one
uses the bit missed by that side. Thus 32 bits suffice.
At a central arm test changes are invisible. Formula~\eqref{height4:pair}
gives complementary $X_\delta$ and the same transfer works.

\subsubsection{Central points and roots}
For a compatible point in $X_{i,s}$ and an outcome of $v_i$
with that sign the join is $X_{i,s}$. Keep both sides fixed,
retaining the factors meeting the short root path. The point
projections average to $X_{i,s}/2$ by Lemma~\ref{height4:steer}.
Use these as $E_\delta$, transfer the remaining root sign
on the global range and rotate. Opposite signs give orthogonality.

For the same point and an entrance of arm $i$, keep its side
$Y$ fixed. Use two settings $\delta$ exchanging $x_i$ signs,
each followed on the right by the full list $\gamma$ preserving
$F_i$. The point projections $E_{\delta\gamma}$ average over
$\gamma$ to $X_{i,s,\delta}/2$ and overall to $I/4$.
Keep old factors meeting either entrance pattern, including
the root path. Within each $\delta$ both sides are unchanged
over $\gamma$. Use that path to transfer $2Y-I$ through
$J_\delta$ on $X_{i,s,\delta}L$. Since $Y$ commutes with
each $X_{i,s,\delta}$, the grouped transfer preserves the
global image of $J$ and acts there by the transfer of $2Y-I$.
No commutation with a single central point is assumed.
Transfer the remaining entrance sign globally. It commutes
with the grouped factor on that image by the entrance equation
and is identity outside. Rotate the internal factor to target
$Y$. Here $D=I$, $\mathsf T=Y$, and the grouped factor
fixes $\overline{J\eta}$ by the global restriction just computed.
At the limit the root outcome with signs $s$ and the
specified leg sign lies in $Y$ and joins with the point to
give $X_{i,s}$. The join is therefore $Y\vee X_{i,s}$.

For a central point and any disk mark other than the three
central arms' entrances use Lemma~\ref{height4:steer} to average the
point to $I/4$, transferring and rotating both disk factors.
For a test root use its short path and special mask instead.
Keep both families of old special factors. All their supports
and the ordinary masks meeting the new paths involve only
test data or their equality branches, unaffected by $g_k$.
The new special transfer mixes identical $h,\lambda$ at each
old index. This gives the whole space. For a central root
against a test root do the same with two complementary settings
of the central half and transfer its remaining sign within each
setting by its disjoint short path. Again the target is $I$.

For two distinct central roots $i,j$ with one index 3 preserve
$i$ and reverse $j$ within the $F_i$ halves. Keep just the old
factors meeting the short path of $i$. None reaches $j$.
Take $E_\delta=X_{i,s}X_{j,t,\delta}$ of sum $X_{i,s}$.
The remaining variables at $j$ are scalar or scalar times its
$x$, so transfer on each range by its short path. Transfer at
$i$ globally on $X_{i,s}L$ and rotate. A central point in
the two specified halves lies in the resulting join and spans
$X_{j,t}$ with the $j$ outcome by the compatible case. This
gives $X_{i,s}\vee X_{j,t}$ at the same limit.

\subsubsection{The two test roots}
We give the adaptation of \cite[\S8.6]{D25139717} since it changes
factor zero, including the first swap. Let $p,q$ be the desired
test signs. First target $D=(I+q x_Q)/2$. Take $E=D$ and
transfer the remaining signed $y_Q$ by the short ordinary
path at $Q$. On new layers keep only old factors meeting this
path, namely ordinary factors confined to this arm and all
$M_Q$ factors. They include every factor at the root. Thus
$\omega,d$ are determined by the old $Q$ data.

For each old $h$ choose $h'$ preserving $hQh^*$ under replacement
of $h$ by $h'$ and making $h'P(h')^*$ arbitrarily close to
$hQh^*$ on the finitely many coordinates needed by $\omega$.
Indeed remove $h$, complete the coordinates to test planes,
and swap each with a distinct unused plane with sufficiently
small angle, matching both $Q$ signs. The swapping unitary
commutes with $Q$, and on those planes the reflection difference
has norm at most twice the sine of the small angle. Compose
on the left with $h$. The same choice works for all occurrences
of $h$. The altered $W_1$ is outside the retained ordinary
supports. Replace all $P$ bits on added layers by a common
list making $y_P$ the requested scalar. The retained special
entries still link equal $h'$ and test lists, and the whole
$Q$ arm is unchanged even under further common bit additions.

On the added layers alone use a new $M_P$ matrix on the old
index $F$. On each old group of equal $h$ and test bits put
\[
                 U'_P=pq\,\epsilon_P'\epsilon_Q U_Q .
\]
These groups reduce the old special matrices. The new factor
commutes with all retained special factors, avoids the retained
ordinary supports and mixes only equal new data as required.
Extend by identity on the original layer. By \eqref{height4:pair}
the signed $p x_P$ on added layers now agrees with the old
$q x_Q$ up to replacement of the geometric reflection.
Thus the $P$ outcome moves $\omega$ arbitrarily little.
There is no need for the new $P$ to preserve $L$. Rotate
the $Q$ transfer, choosing $\tau$ first and then the angle
accuracy for \eqref{height4:error}.

On the old finite reducing space the two requested halves
span algebraically because the opposite halves intersect
trivially by \eqref{height4:pair}. Split the test vector exactly.
Approximate its $Q$ part as above. The original $x_P,x_Q$
are unchanged on the old layer. Take the enlargement as the
next old layer, choose a new finite reduction for the other
part and reverse the roles. Choose this perturbation small
enough on the two already selected witnesses to retain the
first approximation. Their norms are finite. Adding gives
density for the whole space without assuming zero intersections
in the strong limit.

\subsection{The two noncommuting signs}\label{height4:angles}\label{orig:height4:8}
Let $i,j$ be distinct in $\{1,2\}$. We keep both sides of
$i$ fixed. In the standard four-dimensional blocks write
$P_{0s}=A_s$ and let $P_{1s}$ be the point of $H_1$ for
$F_i$ of sign $s$. Denote the other decomposition of $H_1$
by $P'_{1t}$, using $F_j$. In formulas on the old layer these
symbols include the old terminal conjugations.

\begin{lemma}\label{height4:angle}
On any prescribed finite union of standard blocks and for
$b=0,1$ and any signs $s,t$, a right change of the terminal
unitary preserving $F_i$ can place the old $H_1$ component
in position $b$ and the old $H_0$ component in position $1-b$
there, with the transformed $P'_{1t}$ as close as desired to
$P_{b,s}$. The transformed $A_t$ there is $P_{1-b,t}$.
\end{lemma}
\begin{proof}
Use the type-two planes on the unused indices of $J_0$
in Section~\ref{height4:core}. Their angles have subsequences tending
to each endpoint. Removing the specified blocks and the finite
exceptional blocks for every label in the finite layer leaves
infinitely many choices at either requested accuracy. Each
selected plane comes with its paired type-zero plane.
Choose a different unused block for each specified block, with
relative angle close to zero for $s=t$ or to $\pi/2$ otherwise.
Exchange the blocks matching the $F_i$ eigenvectors by component
and sign. Within the receiving block exchange the components
if needed, again matching signs. This commutes with $F_i$
globally. On the receiving block the projection difference
has norm the sine of the remaining angle between the lines.
The relative angle is symmetric in the choice of reference
decomposition. All changes mix only finitely many blocks.
\end{proof}

The estimate is in norm from the specified blocks to the
whole space. Undo the old $g_k$ separately at each label to
cover any finite support by such blocks. In each use below
choose the ideal projections $E$ first. They are old central
data, so Lemma~\ref{height4:reduce} applies with the fixed mark.
Use only the factors meeting the crossing masks at that mark
on the added copies. All its base triples and old matrices
are unchanged. In particular a path going through the root
may see both sides. No such retained factor reaches $v_j$.
For an entrance use the internal pattern and the short root
path, and for the root itself use just the latter.

\begin{enumerate}
\item For $P'_{1t}$ and an outcome at $v_i$ of sign $s$ use
$E_b=P_{b,s}$ for $b=0,1$. Their sum is $X_{i,s}$.
Transfer the remaining root sign on that range and rotate.
The other projection approximately fixes the corresponding
components of $\omega$ by Lemma~\ref{height4:angle}. This targets
$X_{i,s}$. At the limit $P_{1s}\vee P'_{1t}=H_1$,
so the actual join is $A_s\oplus H_1$, both terms being
orthogonal to $A_{-s}$.
\item For $P'_{1t}$ and an entrance of $i$ use the four
$E_{b,s}=P_{b,s}$ of sum $I$. Transfer and rotate both
entrance patterns. The join is the whole space.
\item For an outcome of $v_j$ with $x_j$ sign $t$ against
an entrance of $i$ take
\[
        E_b=P_{1-b,t}+P_{b,-t},\qquad E_0+E_1=I .
\]
Set $e_j$ on all added labels to the desired $y_j$ sign.
Thus the outcome is exactly the new $x_j$ half. The agreement
on the first component and the near right angle on the second
give the desired approximation to $E_b$ on the chosen blocks.
Transfer and rotate both entrance patterns, targeting $I$.
\item For outcomes at $v_i,v_j$ of respective signs $s,t$
use $E_b=P_{b,s}$ as in the first case. Set $e_j$ as in the
third. The new $j$ half approximately fixes the range of
$E_b$ on the selected blocks. Only this restriction is needed,
since the whole half has rank two per block. Rotate the $i$
path to target $X_{i,s}$. Register also the reverse tests
targeting $X_{j,t}$ by preserving $j$. Separate density suffices.
The resulting closed sum is
\[
 X_{i,s}\vee X_{j,t}=
 \begin{cases}A_s\oplus H_1&s=t,\\ H&s\ne t,\end{cases}
\]
using all the $B,C$ sums at the limit.
\end{enumerate}

In all four cases the ideal data determine $\omega,d$ and the
rotation before choosing the unused blocks. First take $\tau>0$
small for the neighborhood and derivative errors. Then choose
$\varepsilon>0$ so that $\varepsilon\|\omega\|/\tau$ fits
the remaining tolerance. Cover all components of $\omega$
and use Lemma~\ref{height4:angle} with this accuracy. On each copy
the ideal component lies in its $E$ range, so the actual
second projection has defect at most $\varepsilon\|\omega\|$
on the combined vector. Formula~\eqref{height4:error} applies without
reducing the changed mark or transferring any of its operators.

\begin{proposition}\label{height4:limit}
For each fixed preferred computational solution as at the
start of Section~\ref{height4:approx}, a dense $G_\delta$ in the
corresponding strong closure consists of solutions with all
outcomes nonzero and all the closed sums of Sections~\ref{height4:approx}--\ref{height4:angles}.
\end{proposition}
\begin{proof}
The cases exhaust the pairs, including the two types of incompatible
central points and both directions of the last root tests.
Intersect the countably many open dense requirements by Baire's
theorem in that one closure. Indeed every neighborhood
starts with repetitions from the same data. The changes of
$h$ in the test case only conjugate the fixed model using
auxiliary planes, and the terminal changes use the fixed
type-two subsequences. All enlarged layers therefore still
belong to the defining family. Closedness and linearity extend the inclusions from the
basis to the target ranges. All arguments using neighboring
sums and the $B,C$ sums now apply in this one solution.
\end{proof}

\subsection{Recovering every operation}\label{height4:polar}\label{orig:height4:9}
Let $\pSevenGOm$ consist of the six points of $T$ and a disjoint set
of four outcomes for each triple. We define a region to be
one of the following finite configurations, with two halves
and one or more decompositions into pairs per half.
\begin{enumerate}
\item A single triple split by any one pin, or all triples
at an ordinary variable split by its sign. Each triple gives
one pair in each half.
\item For $i=1,2$ take $v_i$ together with the four points
$A_\pm,B_\pm$ or $A_\pm,C_\pm$ respectively. In each sign
half use the pair from $v_i$ and the pair defining $X_{i,s}$.
\item Take $v_3$ with all of $T$. In $H_0$ use the $A$ pair
and the root pair. In $H_1$ use the $B,C$ pairs and the root pair.
\end{enumerate}
Declare points perpendicular if they are in opposite halves
of a region or are partners in one pair. Take the union of
these declarations. On overlaps they agree: within a triple
all different points are perpendicular, and among central
points the $A$ pair is orthogonal to both other pairs with
no cross orthogonality between $B$ and $C$.

Work for now in Proposition~\ref{height4:limit}. In each region the
halves are complementary. Within a half any two different
points span it after closure, by decomposition or by the
proved sums. For distinct decompositions the corresponding
spaces have zero intersection, by taking the complements in
the half of their partners' sum. The same holds against the
relative complement of the second space by replacing that
partner. Thus the orthogonal complement of any subset of a
region is an orthogonal sum of points. In each half retain
the entire half for no points, the partner for one point
and zero for two or more.

\begin{lemma}\label{height4:outside}
For points $a,c$ without a common region,
$K(a,c)=V_a^\perp\cap V_c^\perp$ is zero or a single point
space. For either ordering there exists $b\perp a$ with
$b,c$ still without a common region and $K(b,c)\perp V_a$.
\end{lemma}
\begin{proof}
We list the complements of the computed sums.
\begin{enumerate}
\item For ordinary triples other than a pair of central roots
the distance is at least two. At greater distance the answer
is zero even after replacing either point by another of its
triple. At distance two take the middle outcome opposite both
link signs. Replacing either endpoint by its partner on the
link half keeps this answer perpendicular to that endpoint.
\item For $v_1,v_2$ the answer is zero for unequal signs and
$A_{-s}$ for equal signs $s$. For $v_1$ of sign $s$ against
$v_3$ the answer is $B_{-s}$ if the latter selects $H_0$,
and $A_{-s}$ if it selects $H_1$. Use $C$ for $v_2$.
In either triple choose the same-sign partner.
\item For $v_1$ of sign $s$ against $C_t$ the answer is
$A_{-s}$. Use the root partner or $C_{-t}$ respectively.
For $v_2$ exchange $B,C$.
\item For a central point against a central entrance the
incompatible case gives zero, also for its incompatible
partner. In the compatible case take the root outcome opposite
the two prescribed signs. Use another orthogonal central point
in the same half, choosing the partner in the same decomposition
for $H_1$ at $v_3$. On the entrance side use its leg partner.
\item All other central-point pairs with an ordinary point
outside a common region give zero. Use a central partner or
another outcome in the same triple, respectively.
\end{enumerate}
The replacements in each case retain absence of a common region.
\end{proof}

It follows for all $a,c$ that
\[
              a\not\perp c\quad\Longrightarrow\quad
              V_a\cap V_c^\perp=0 .
\]
Indeed inside a region use the half calculation. Outside,
the intersection lies in $K(b,c)$ and is perpendicular to itself.
Since all points are nonzero, operator orthogonality coincides
with the declaration. Distinct points are separated in either
order by a point perpendicular to the first and not the second.
Use the second itself for perpendicular points, the first one's
partner for two different decompositions in one half, and $b$
of Lemma~\ref{height4:outside} otherwise.

If every two points of a set lie together in some region, a
single region contains the entire set. For ordinary
points in different triples the shared variable is common to
all by incidence girth. In the presence of a central point the
only possible triples are the three central roots, no two of
which share a region. The permitted central partners of one
such root all lie in its specified region. Central points alone
lie in the region of $v_3$.

For $D\subseteq\pSevenGOm$ let $D^\circ$ consist of the points
perpendicular to every member, and let $R(D)$ be the closed
span of the spaces $V_a$, $a\in D$. Then
\[
                         R(D)^\perp=R(D^\circ).
\]
Indeed if all pairs have a common region the preceding argument
reduces the calculation to one region, including the empty
case. Otherwise one pair already cuts the complement down to
zero or one point space. Each remaining cut retains that point
or kills it by the intersection property. The resulting summands
belong to $D^\circ$ and the converse inclusion is immediate.

Take all double polars with intersection, double polar of union,
polar and bounds $\varnothing,\pSevenGOm$. Separation makes singletons
closed, hence precisely the atoms. The displayed formula gives
$R(D^{\circ\circ})=R(D)$ and preservation of complement and
join, hence meet and both bounds. If closed $D,E$ differ at
$a\in D\setminus E$, some $c\in E^\circ$ is not perpendicular
to $a$. Thus $R(E)\subset V_c^\perp$ while $R(D)$ is not.
This proves injectivity and hence orthomodularity.

Every maximal orthogonal family lies in one region and must
complete a pair in each half, so has size four. Any maximal
orthogonal family below an element spans it by orthomodularity
and finiteness. Adjoining a fixed orthogonal decomposition
of its complement shows that all its decompositions have the
same size. Dividing that size by four gives an additive faithful
state. Strict comparison increases it by at least a quarter,
and a full decomposition gives four strict steps.

\subsection{The finite algorithm and simplicity}\label{height4:end}\label{orig:height4:10}
Construct the symbols, words, equality trees, disks and regions
by finite operations, using a fixed ordering for choices.
Enumerate double polars by their bit strings and compute all
operation entries as in Section~\ref{height4:polar}. No numerical
angle, run or approximating space is needed. Check the following.
\begin{enumerate}
\item The result is an OML of height four, with the distinct
singleton points as exactly its atoms, every maximal orthogonal
atom set of size four and the quarter state. Check the state
by finite enumeration.
\item Both central decompositions into four points and every
ordinary decomposition are orthogonal with join one. The two
$A$ points agree across decompositions, the $B$ and $C$ sums
agree, and the specified central halves agree with the root
halves. At every variable all positive occurrences yield one
and the same join, and likewise for negative occurrences.
The two joins are complements.
\item All four intersections of sign halves of $x_P,x_Q$ vanish.
\end{enumerate}
For positive inputs these checks hold. For the last check take
one outcome in each opposite half at the two test roots. Their
closed sum is the whole space, which gives the required zero
meet by injectivity.

If a check fails use a fixed negative table. As in
\cite[\S10]{D25139717}, take two disks prescribing products $I,-I$
on the same ordered twelve letters. Their ordinary outcome
lattice satisfies the height and quarter conditions by
\cite[Proposition~2.2 and \S6]{D25137874}. Indeed the shared
letters occur at separated ports, so the same girth bound
holds. Each maximal orthogonal family completes a triple's
four outcomes or two opposite halves at a shared variable.
A representation would recover both contradictory products
on a nonzero space.

Conversely an embedding of a table passing the checks gives
nonzero outcome spaces. Taking identity minus twice the
negative-half projection gives consistent reflections with
the prescribed local products and commutations. Disk recovery,
equalities and squares give all hidden words. The common
transport yields Lemma~\ref{height4:source}, so all primitive pairs
are nonzero and orthogonal by their three conjugations. The
test scalar argument gives zero sign intersections for $P,Q$,
hence $R_*\cap Z_*=0$. Sector identification now recovers
the signed sums and the kernel condition of Section~\ref{height4:input}.
Thus $n\in\pSevenGU$. This direction assumes no tensor structure
or numerical choices in the given representation.

\begin{lemma}\label{height4:simple}
For any output $L$ so far, its horizontal sum with the Boolean
algebra on four atoms belongs to $\mathcal D$ and is Hilbert
embeddable exactly when $L$ is.
\end{lemma}
\begin{proof}
Identify only the bounds, assigning cross meets zero and cross
joins one for proper nonzero elements. Comparable interior
elements lie in the same summand, so orthomodularity holds.
Height, maximal orthogonal families and the state are preserved,
using uniform Boolean weights. For $0<a<d<1$ in one summand
and an atom $b$ in the other,
$a\vee(b\wedge d)=a$ while $(a\vee b)\wedge d=d$.
A noninjective homomorphism identifies a strictly comparable
pair by taking a meet, hence kills a nonzero orthogonal
difference. Killing the unit collapses everything. Killing
an interior element sends two complementary interior elements
of the other summand both to one, again collapsing everything.
This proves simplicity.

Restriction gives one direction of embeddability. For the
other take a separable complex representation and amplify
countably so every interior image has infinite dimension and
codimension. Represent the four Boolean atoms by an orthogonal
decomposition into four infinite-dimensional spaces. For each
pair $V,W$ of interior images from the respective summands
the unitaries $U$ with $V\cap UW=0$ form a dense $G_\delta$.
Indeed test density of $V^\perp+U(W^\perp)$ on a countable
basis to every positive rational accuracy. For fixed witness
vectors the inequalities are strongly open.

To prove density fix a unitary and finitely many neighborhood
vectors. Approximate them on a finite set of domain basis
vectors adapted to $W,W^\perp$. Approximate the images of
these basis vectors by a finite-support orthonormal family
in a basis adapted to $V,V^\perp$, by truncation followed
by Gram--Schmidt. Enlarge both finite coordinate spaces to
have dimension $N$ in each half for the same sufficiently
large $N$. Extend the partial isometry to a unitary between
the two $2N$ spaces. The determinant of the compression from
the $W$ half to the $V^\perp$ half is nonzero on a dense set
of such unitaries. Its squared modulus is real analytic on
the connected unitary group and is nonzero at a half exchange.
Perturb within the neighborhood to achieve this and exchange
the remaining infinite halves unitarily. The compression now
has zero kernel, as required.

The strong unitary group is Polish, for instance by recording
both a unitary and its inverse in the strong unit balls with
both products identity. Inversion is strongly continuous there
on unitaries since $\|U^*x-U_0^*x\|=\|x-UU_0^*x\|$.
Choose one unitary for all finitely many pairs. Complementary
pairs are included, so cross joins are one as well. Conjugating
the Boolean summand gives the embedding. Countable amplification
and adjoining this summand preserve the norms of all
$*$-polynomials in the old projections.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{height4:main}]
Apply Lemma~\ref{height4:simple} in both branches of the finite algorithm.
The resulting computable map $F$ reduces $\pSevenGU$ to recognition
within $\mathcal D$. Section~\ref{sec:finite} gives the upper bound and target
equivalences. In fact no positive output has a finite-dimensional
representation, since every finite-dimensional subspace lattice
is modular.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{height4:promise}]
Apply the simultaneous argument of \cite[\S10]{D25139717} to this
new map $F$. Extend $\mathcal T$ by the OML axioms and sentences
asserting arbitrarily many elements. Fix a lightface analytic
complete set $A$. Put $b_e(a)=\langle e,\langle e,a\rangle\rangle$.
Let $D(e)$ assert that a contradiction is provable from the
extended theory with the full diagrams of $F(b_e(a))$ for
some finite set of indices $a$. Each diagram names all elements,
records every operation and both bounds, and separates its
distinct elements. Use disjoint names with no cross inequalities.
The predicate is recursively enumerable by finite proof search.
By universality choose $d$ indexing the analytic predicate
$a\in A$ or $D(e)$ on paired inputs $\langle e,a\rangle$.
Thus $b_d(a)\in\pSevenGU$ exactly when $a\in A$ or $D(d)$.
If $D(d)$ held, every table in the sequence would embed in
the same infinite-dimensional Hilbert lattice witnessing the
hypothesis. Their diagrams could be interpreted together,
contradicting the proof. Hence $D(d)$ fails. Compactness and
downward L\"owenheim--Skolem give one countably infinite model
of the extended theory realizing all the diagrams. Taking $L_a=F(b_d(a))$ proves both
assertions. This model is an OML and need not be a Hilbert
lattice or have a computable presentation.
\end{proof}

\paragraph{Scope of verification.}
Formal verification of the main theorems and of this paper as
a whole is incomplete. The local window certificates of
\cite{D25137874} used in Section~\ref{height4:paths} concern the indicated
finite patterns. They do not establish the transport, density
or full-table arguments here.
\section{Sharpness on a single finite table}\label{sec:fixed}
The finite-input decision complexity of Section~\ref{sec:finite} allows the input table to vary. We now ask what a single finite table can encode in its projection norms. The words below are products of the reflections $s_x=1-2p_x$, not evaluation of lattice terms in the finite source table. We use the exact intersection norm defined in Section~\ref{sec:norm}.
\begin{theorem}\label{norm:sharp}
There is one finite embeddable simple nonmodular $L$ of height four, with a state of weight $1/4$ on each atom and four atoms in every maximal orthogonal set of atoms, for which the first stationary stage is $\omega_1^{\rm CK}$. A single irreducible embedding attains $N_\infty$ on all polynomials. There are three fixed words $A,W,D'$ such that
\[
 c_n=[A,W^n D'W^{-n}],\qquad [u,v]=uvu^{-1}v^{-1},
\]
is the identity in every embedding for a $\pSevenMPiC$-complete set of $n\in\N$ (starting at zero). The same test in the single embedding has exactly the same answers. Strict rational upper bounds are also $\pSevenMPiC$-complete.
\end{theorem}
\subsection{An input selected inside a fixed system}\label{orig:norm:7}
We use the fixed machine of \cite[Proposition 2.1]{D25139717}, based on \cite[Lemmas 3.1 and 4.1]{D25138969}. Recall its acceptance set $\pSevenMU$. A paired index and parameter specify a tree of finite strings of naturals. At each prefix of length $k$ reject if one of the first $k$ oracle tests rejects within $k$ steps using only positions below $k$. Branch existence is $\pSevenMSig$-complete, since number witnesses can be coded as functions of earlier universal choices together with the existential real, and rejection has finite use. A fixed counter machine guesses successive digits by increments and commitment, checks the prefixes and passes a single hit edge after each success. Infinite delay cannot give recurrence. The finite computations use two stacks coded in a fixed base by nonzero digits, with multiplication and division with remainder by transfers and finite control. From $(n,0,\ldots,0)$ the machine admits infinitely many hits exactly for $n\in\pSevenMU$. Use changes $\delta(e,j)\in\{-1,0,1\}$, zero guards and nonnegative counters. A unique start edge leaves a vertex with no return and an idle loop for the negative past. Start, idle and hit are unguarded and unchanged in counters. Separate successive hits by a compulsory non-hit.

On $K\ne0$ take commuting unitaries $S,T$, put $U=ST$, take a projection $E$, two orthogonal partitions of identity $A_e,B_e$ allowing zeros and self-adjoint contractions $C_j,D$. Write $\{a,b\}_-=ab-ba$. Retain the equations
\begin{align*}
 \{S,B_e\}_-=\{T,A_e\}_-=\{A_e,B_f\}_-&=0,\\
 \{E,U\}_-=\{E,A_e\}_-=\{E,B_e\}_-=(A_e-B_e)E&=0,\\
 \{C_j,T\}_-=\{C_j,B_e\}_-=\{C_j,E\}_-=\{D,E\}_-&=0,\\
\end{align*}
\begin{align*}
 U^*A_fUA_eE&=0 &&\text{for nonconsecutive }e,f,\\
 (C_j-I)A_eE&=0 &&\text{for a zero guard on }j,\\
 U^*C_jUA_eE&=2^{-\delta(e,j)}C_jA_eE,\\
 2DE&=(A_{\pSevenMhit}+U^*DU)E,\qquad \ker D=0 .
\end{align*}
Nonconsecutive means the vertices fail to match. Put $P_0=A_{\pSevenMstart}E=B_{\pSevenMstart}E$ and retain $C_jP_0=P_0$ for $j>1$. Remove the isometry into the start space, both permutations and the sign used solely to implement it, and the prescribed value of $C_1$ on the entire start space.

Introduce commuting unitaries $L_1,L_2$, $V_0=L_1L_2$, projections $F,Y,R,B$ independent in notation of the $B_e$, and require
\begin{align*}
 \{F,V_0\}_-=\{F,P_0\}_-=\{F,Y\}_-=\{L_2,P_0\}_-
 =\{L_1,Y\}_-=\{Y,P_0\}_-&=0,\\
 B=FY,\quad RB=B,\quad RV_0R=V_0R,\quad C_1B=B,\quad
 2C_1V_0R&=V_0C_1R .
\end{align*}
Name $T_P=1-2P_0,T_B=1-2B,V_0$ as separate unitary variables with defining equations. Represent each projection by $(1-u)/2$ with $u^2=1$ unitary and each self-adjoint contraction by the real part of a unitary, using $V$ for $D$. Clearing denominators gives signed sums of unitary words set equal to zero and the sole kernel condition $\ker(V+V^*)=0$.

\begin{lemma}\label{norm:select}
In every solution
\[
 B(n)=V_0^nBV_0^{-n},\qquad Q(n)=P_0 B(n)
\]
are projections, with the $B(n)$ mutually orthogonal. If $Q(n)\ne0$ then $n\in\pSevenMU$. For each $n\in\pSevenMU$ a solution with $Q(n)\ne0$ exists by weighted permutations of a countable basis with diagonal $V$ having entries $d+i\sqrt{1-d^2}$, $0<d<1$.
\end{lemma}
\begin{proof}
$B(n)=FL_2^nYL_2^{-n}$ commutes with $P_0$. Since $RK$ is forward invariant and contains $BK$, induction gives $C_1B(n)=2^{-n}B(n)$. Self-adjointness gives orthogonality.

Choose a nonzero $v\in Q(n)K$. On $EK$ the partitions $A_e(k)=U^{-k}A_eU^k$ agree with the corresponding $B_e(k)$. They use respectively only $S$ and only $T$ for translation, so commute across all times by the cross relations. The second description gives commutation with all $C_j$. Thus every nonzero $w=\prod_{k=0}^l A_{e_k}(k)v$ retains the initial eigenvalues. Since $U^kw$ lies in $A_{e_k}EK$, adjacency forces a path from start. The updates give eigenvalues $2^{-c_j(k)}$ on $U^kw$ for the counters before step $k$ and also after the final step. Guards hold and contractivity excludes negative values. If no extension with nonzero product has a later hit, inserting all intervening partitions gives $A_{\pSevenMhit}U^qw=0$ for every $q>l$. Iterating the clock yields $\|DU^{l+1}w\|\le 2^{-r}\|w\|$ for every $r$, impossible. Starting with start and extending repeatedly gives recurrence without requiring a nonzero infinite intersection.

Conversely take a successful run padded by negative idle steps. On $\ell^2(\pSevenMZ^2)$ shift the first and second coordinate by $S,T$ respectively, take $E$ on the diagonal and read the edge indicators on the respective coordinates. On first coordinate $t$ put $C_j=2^{-c_j(t)}$ and
\[
 D=d(t)=\sum_{r\ge0}2^{-r-1}{\bf1}_{e(t+r)=\pSevenMhit}.
\]
The recurrence follows by shifting this series, whose values are strictly between zero and one. All other computational equations follow on the diagonal by the run. Amplify countably and adjoin countably many dummy basis vectors with $E=0$, both shifts identity, both partitions idle, $D=1/2$ and diagonal counter contractions.

Identify just the start basis and dummy basis together with a second $\pSevenMZ^2$, assigning the whole row $a=n$ to start and all other points to dummies. Shift $a,b$ respectively by $L_1,L_2$ and act identically outside. Take $F,Y,R$ on $a=b$, $b=0$, $a=b\ge0$ respectively, zero outside. Then $B$ selects the origin. Set $C_1=2^{-k}$ at $(k,k)$ for $k\ge0$, changing only dummy values since $k=n$ already agrees. This verifies the new equations and selects $(n,n)$ for $Q(n)$. Diagonal real contractions $C$ use $C+i\sqrt{1-C^2}$. All letters and inverses preserve finite support.
\end{proof}

\subsection{Tracking a word through the finite construction}\label{orig:norm:8}
We apply the construction of \cite[\S\S2--10]{norm:four} before its final horizontal sum, using the signed sums of Section~\ref{orig:norm:7} in place of the input-dependent sums there. Denote the resulting table by $L_0$. For specificity, the finite ground set consists of the six central points and four outcomes per ordinary commuting triple. Each pair of partners in a sign half and each pair across opposite halves of a region are declared perpendicular, using the central regions of \cite[\S9]{norm:four} as well. For a set $D$ of points let $D^\circ$ be its common perpendicular set. Enumerate the fixed sets of $D\mapsto D^{\circ\circ}$ with meet intersection, join double polar of union and complement polar. The reason for imposing the closed sum conditions below is to realize these operations on the nose. We give the interface in detail. Two points matter. A named operator has to be recoverable without choosing coordinates in an embedding, and a strict lower test in a particular initial solution has to survive passage to a full table.

\subsubsection{Where the letters are placed}
Use \cite[\S\S3--4]{D25139717} with $m\ge8$ axes exceeding all padded row lengths and with spare axes for temporary moves. The exchange
\[
 S_{ij}(T)(u,v)=(T^*v,Tu)
\]
acts identically off the indicated pair. Its negative space is the graph of $-T$. Support on the pair and conjugation of the two axis projections force this form. Reference exchanges identify the axes by a hub, with consistency and multiplication imposed by
\[
 S_{bc}(W)S_{ab}(T)S_{bc}(W)=S_{ac}(WT)
\]
on distinct axes. Reference edges move either endpoint via fresh axes, reversal takes adjoints and the two axis signs change the sign of a label. Place $T_P,T_B,V_0$ on $(1,5),(1,6),(1,7)$ respectively, retaining the reference exchanges there.

For clarity, a signed sum is doubled and padded with cancelling pairs to length $r$ a power of two at least four. For its terms $U_i$ require orthogonality of the constant row and the row $(U_i x)_i$. The latter is forced by orthogonality to the negative graphs for $U_iU_1^*$ on $(1,i)$ and partition by its binary character translates. Indeed the graph tests give containment, and the full candidate rows with those signs already form an orthogonal decomposition by character orthogonality. Partition therefore gives equality in each. Use separate signs for the row support and character diagonals, retaining their defining words separately. Add the zero sum $I-I$ to obtain the constant row on axes one through four. Write $R_{\rm row}$ for its reflection. This is the
reflection of the constant row on four axes and is distinct
from the private product denoted by $G$ in the side disks of
\cite{norm:four}. Neither $P_0$ nor $B$ nor $Q(n)$ is required to be an atom or even nonzero.

Each local word or primitive orthogonality pair goes in a private sector. Copies of a symbol are linked by conjugating with reference sector exchanges via private intermediate sectors. A support partition with a private complement makes the copy identity off its sector. A square relation accommodates a readout-only letter. Use the separate relays of \cite[\S3]{D25139717} for the two graphs
\[
 R_*=\{(x,x)\},\qquad Z_*=\{(x,-V^2x)\}
\]
in one special sector. They have zero intersection exactly when $\ker(V+V^*)=0$. In the preferred solutions they are distinct nonorthogonal lines at each index, by the strict clock inequalities.

Here the local hypotheses of the construction are unchanged. The added variable exchanges are graphs of weighted permutations, even for scalar signs. Both graph and complementary graph have infinite multiplicity. Row pieces and their proper complements in the support have infinite multiplicity too. Individual triangles become permutations in adapted coordinates, and character translates of a row give a finite signed permutation action on the row decomposition. Orthogonal pairs and individual support partitions give commuting signs. In particular expanded defining words are never substituted into another local relation. For the two-relation reduction of \cite[Lemma 3.1]{D25139717}, one local finite group enlarges finite support by finitely many images. Reference sector moves only copy coordinates. A transport incident to a local word copies its one letter to the relay, and two incident transports reduce there to the two transported reflections on the common coordinates. At an ordinary shared sector both transported values belong to its one local list, or there is just one relay value. Take the span of orbits of the finitely many required coordinates under that finite group and copy the resulting reducing space to the incident sectors. At the special sector use the simultaneous two-dimensional clock blocks and the remaining identity coordinates instead. Support constraints add only the same values and sector signs. All added exchanges and their inverses preserve finite support. This is why no general assumption about two arbitrary weighted permutations generating a finite group is needed.

\subsubsection{Decoding and the topology used}
The source pair and relay construction of \cite[\S3]{norm:four} forces the primitive pairs by common conjugations. The two tests $P,Q$ have negative spaces containing the respective special graphs, by the separate orthogonal padding of \cite[\S3.1]{norm:four}. In its preferred realization the padding is by pairs of distinct nonorthogonal lines. The two root signs are the tests multiplied by commuting auxiliary signs commuting with both tests. A common sign space for the tests would reduce these auxiliary signs, so simultaneous diagonalization there would yield a common root sign vector. Indeed the two side words at each root cancel the private intervening product, leaving precisely the product of the auxiliary signs and the test. The table excludes every such intersection. To check this at the level of the polar table, let $D_s$
be the two outcomes of a test root with $x$-sign $s$. The pin
$x$ occurs only there. The two outcomes have opposite signs
on each of the other two pins, since the product is prescribed.
By the region rules of \cite[\S9]{norm:four}, an outside outcome
perpendicular to both would have to use both remaining pins.
No other triple shares two pins with the root, and the test
root belongs to no central region. Within the root exactly the
opposite pair is perpendicular to both. Thus
$D_s^\circ=D_{-s}$ and $D_s^{\circ\circ}=D_s$.
The two-point sets themselves therefore represent the joins.
Those at different test roots are disjoint, so every cross
meet is empty, as also required by \cite[\S10]{norm:four}. Preservation of this meet in the target is essential. This recovers the kernel test in every embedding. The nonzero sector pairs recover a nonzero common axis space and hence an actual solution of Section~\ref{orig:norm:7}.

Here is an explicit substitution for reading any of the required symbols.
\begin{enumerate}
\item Choose a sector copy. Conjugate it to one fixed hub sector by the reference sector exchange, omitting conjugation at the hub. Triangle equations make the identifications coherent.
\item For each hidden reflection in that expression choose a positive occurrence, for example the first in its square. Replace it by the ordered twelve positions of that occurrence, reversing order for an inverse. The equality trees and squares of \cite[\S4.1]{norm:four} identify these products and force involutions. The disk implication used here is the ordered boundary identity of \cite[\S\S5--7]{D25137874}, in the form of \cite[\S6]{D25139717}.
\item At each position choose one incident ordinary triple and take the reflection of its negative sign half, the join of its two outcomes having that sign. This half is a named element of the polar table of \cite[\S9]{norm:four}. A scalar minus, if needed, is $s_1$.
\end{enumerate}
This finite prescription uses no compression operation. The decoded symbols are identity outside the hub sector. Prior to obtaining an embedding evaluate each chosen half by the sum of its two outcome projections in the specified triple. This convention requires no equality of names inferred only from the final table.

\begin{lemma}\label{norm:persist}
For each preferred solution of Lemma~\ref{norm:select}, fix the
computational data on factor zero, the initial sector placement,
the test planes in that initial model and the auxiliary angle
sequences. The finite layers allow label-dependent finite-support
conjugations $h$, including changes of plane placement on added
copies, as well as terminal unitaries, scalar signs, masks and
copy permutations as in \cite[Proposition 8.2]{norm:four}. In the strong
closure of repeated finite layers built from these data there
is a relatively dense $G_\delta$ of tuples yielding embeddings
of the same $L_0$. In particular, if a polynomial $a$ in the
specified words satisfies $\|a\xi\|>r$ at the repeated
unmodified base solution, some such embedding satisfies this
inequality for the same vector and threshold.
\end{lemma}
\begin{proof}
We spell out the dependence on the starting solution in \cite[\S\S4--9]{norm:four}. Use identical sector copies and plain swaps. The base solution of its Section 4.2 puts the computational data on factor zero. The remaining factors, finite group disk multiplicities and later repetitions act as identity multiplicities for the decoded data. In each segment put the hidden value first and identities elsewhere. Take identity conjugation, one label and no masks in Section 5 there, and repeat countably. In particular this point is available for the chosen run separately.

Fix these underlying computational data throughout. Take the strong closure of countable repetitions of finite layers allowing copy permutations and including the central projections. This is a complete metrizable space by strong convergence on bounded sets on a separable space. All local equations persist by bounded multiplication and matrix coefficients. By \cite[Proposition 8.2]{norm:four} the nonvanishing and closed
span requirements hold on a dense $G_\delta$ relative to this
very space. The fixed data specify the initial model. The
finite-support conjugations $h$ at individual labels, terminal
unitaries $g_r$, scalar signs, masks and copy arrangements
are allowed to vary. In particular the two-test argument in
\cite[\S7.3]{norm:four} changes $h$ on added copies to move test
planes while preserving the selected test reflection. More explicitly its Section 6 tests each required inclusion in a closed sum by approximating a target vector on a basis by the sum of two range vectors to accuracy $1/k$. Its Section 5.1 keeps old factors needed on a prescribed finite neighborhood while adjoining copies. The ordinary tests use local masks and finite reducing pieces, the two test roots use the unused auxiliary angles of Section 3.1, and the central tests use the finite block rotations of Section 8. Those changes vary labels, auxiliary coordinates and finite layers, with no change of machine run. The hypotheses used are the local reductions above and the four trivial sign intersections on the preferred test planes. The endpoint angle approximations take place on unused coordinates and impose no uniform condition on clock values. This relative density is what permits a prescribed open
condition at the starting tuple.

The chosen half projections are strongly continuous in the tuple. Inverse words use reversed reflections, avoiding adjoint continuity for general strong limits. A strict vector lower bound therefore defines an open neighborhood of the repeated point. Intersect it with the dense $G_\delta$ of nonvanishing and closed sum tests. For a set $D$ let $R(D)$ be the closed span of its outcome spaces, including central points. The polar calculation of \cite[\S\S9--10]{norm:four} now gives $R(D^\circ)=R(D)^\perp$ for all $D$, hence $R(D^{\circ\circ})=R(D)$ and preservation of joins and complements. Distinct closed sets are separated because a point outside a closed set fails orthogonality to some point in its polar, and the same failure holds for their ranges by that calculation. This gives the entire operation table, with the selected halves interpreted as named. Since $\pSevenMU$ is nonempty at least one such construction exists, so the finite table checks succeed without a fallback. The polar declarations depend only on the finite incidence data. Auxiliary multiplicity and the test vector may vary with the run.
\end{proof}

\subsubsection{The commutator}
In the hub notation define the fixed words
\begin{align*}
 X&=S_{15}(I)S_{15}(T_P),& Y'&=S_{16}(I)S_{16}(T_B),\\
 W&=S_{17}(I)S_{17}(V_0),& A&=R_{\rm row}XR_{\rm row},\qquad D'=Y'.
\end{align*}
Use $c_n$ of Theorem~\ref{norm:sharp} and put $d_n=(2-c_n-c_n^*)/3$. On its two axes the product of a reference exchange and a labelled exchange is $\operatorname{diag}(T,T^*)$. Thus axes five, six and seven contribute identity to the commutator, as does the remaining space off the first four axes. On these four axes the negative spaces of the two involutions in the commutator are
\[
 R_{\rm row}e_1\otimes P_0K,\qquad e_1\otimes B(n)K,\qquad
 R_{\rm row}e_1=e_1-\tfrac12(e_1+e_2+e_3+e_4),
\]
where $R_{\rm row}$ acts on the coordinate factor. Their coordinate directions have inner product $1/2$. Split $K$ by the commuting projections $P_0,B(n)$. Except on the joint range at least one reflection is identity. On $Q(n)K$ the commutator is the square of the product of two plane reflections at angle $\pi/3$, with eigenvalues the two primitive cube roots on the complexified plane and identity on its complement. Hence
\[
 c_n^3=1,\qquad d_n=P_{\operatorname{span}\{e_1,R_{\rm row}e_1\}}\otimes Q(n)
\]
with zero extension in the second formula. The projections are pairwise orthogonal and $\|c_n-1\|$ is zero or $\sqrt3$. This angle is independent of the auxiliary angles used to obtain closed sums.

In every embedding, nonzero $d_n$ implies $n\in\pSevenMU$ by Lemma~\ref{norm:select}. Conversely for $n\in\pSevenMU$ the same computation at the unmodified base point gives a nonzero projection by the explicit placement of the letters. Choose a unit vector $\xi$ there with $\|d_n\xi\|>1/2$ and apply Lemma~\ref{norm:persist}. Only the strict inequality needs to persist.

\subsection{Sharpness and spectral consequences}\label{orig:norm:9}
Set $L=L_0\boxplus\mathcal B_4$. By \cite[\S\S9--10]{norm:four} the first summand has height four, atom weights $1/4$ for a state (a normalized finitely orthogonally additive function), and all maximal orthogonal sets of atoms have size four. Chains and orthogonal atom sets stay within one summand, and the two states agree at the bounds. The sum is simple by Section~\ref{orig:norm:6} and nonmodular since $0<a<d<1$ on the Boolean side and a proper $b$ on the other give $a\vee(b\wedge d)=a$ but $(a\vee b)\wedge d=d$. Restriction preserves all tests and extension after amplification preserves each positive witness.

Apply Theorem~\ref{norm:hs} and denote its single embedding by $\pi_*$. Faithfulness on the stationary algebra gives pairwise orthogonal projections $d_n$ there and
\[
 n\in\pSevenMU\ \Longleftrightarrow\
 (\exists\text{ embedding})\ c_n\ne1
 \ \Longleftrightarrow\ N_\infty(d_n)=1
 \ \Longleftrightarrow\ \pi_*(c_n)\ne1.
\]
The binary values refer to norms. The projections need not be scalar. For every word $u$, universal identity is equivalent to identity under $\pi_*$ and to derivability of $(1-u,1/k)$ for every positive integer $k$. This uniform conjunction is $\pSevenMPiC$. The maps $n\mapsto c_n$ and $n\mapsto(d_n,1/2)$ reduce the complement of $\pSevenMU$ to identity and to strict upper bounds respectively. Section~\ref{orig:norm:5} now gives the exact closure ordinal for this one positive table, proving Theorem~\ref{norm:sharp}. 
For precision let $\Gamma$ be the group generated by all
$\pi_*(s_x)$ for $x\in L$, and $\Gamma_0$ the subgroup
generated by the evaluations of $A,W,D'$. Both are finitely
generated. Faithfulness identifies both word tests with the
corresponding universal tests. In fact hardness already holds
in $\Gamma_0$, since the displayed commutators use only these
three words. No finite presentation or polynomial time
reduction is asserted.

By contrast the subgroup generated just by the sequence
$(\pi_*(c_n))_{n\ge0}$ is isomorphic to
$\bigoplus_{n\in\pSevenMU}\mathbb Z/3\mathbb Z$.
Indeed each nonidentity term has order three and acts as
identity off the range of its own $\pi_*(d_n)$. The ranges
are mutually orthogonal, so these terms commute. Restricting
any finite relation to one range forces the corresponding
exponent to be divisible by three. Only finite products are
used in this group.

In the stationary algebra the positive element
\[
 z=\sum_{n\ge0}3^{-n-1}d_n
 \quad\text{has spectrum}\quad
 \{0\}\cup\{3^{-n-1}:n\in\pSevenMU\}.
\]
Indeed the tail starting at $N$ has norm at most $3^{-N-1}$ by orthogonality. In the faithful realization $z$ acts by the indicated
scalar on each nonzero range and by zero on the orthogonal
complement of their closed span. Outside the closure of these
values and zero, the block inverses are uniformly bounded,
so no further spectral points occur. In the uniform coding of
\cite[Proposition 2.1]{D25139717} take an index $e$ of an
always-true analytic predicate. The distinct codes
$\langle e,a\rangle$ belong to $\pSevenMU$ for all $a\in\N$.
Thus the set of indices is unbounded, and zero is a limit
point even if the common orthogonal complement vanishes. This describes a spectrum without inferring noncomputability of the norm of $z$.

Finally no simultaneously norming embedding on a fixed separable space can have hyperarithmetic strong names for all its projections in a fixed orthonormal basis. Specifically, number the orthonormal basis $(e_j)_{j\in\N}$
and code a name by a function of $(x,j,k)$ returning a finite
vector with rational real and imaginary coordinates within
$2^{-k}$ in norm of $p_x e_j$. For real spaces use rational
coordinates. Interleave the entries using a fixed computable
coding of finite lists and tuples. A finite rational linear
combination can be evaluated by choosing column errors whose
sum weighted by the absolute coefficients is below the desired
tolerance. For a reflection allow the factor two in $1-2p_x$.
For a word of length $m>0$ allocate less than $2^{-k}/m$ to
each successive application. Earlier errors are not amplified
because each exact reflection is an isometry. This computes the
action uniformly in the word, with the empty word immediate. Nonidentity is witnessed on some basis vector by a positive rational lower bound on the displacement. Thus $\pSevenMU$ would be enumerable relative to a hyperarithmetic name and itself hyperarithmetic. This obstruction concerns the simultaneous attainment requirement.
\section{Effective selection of representations and their degrees}\label{sec:choice}
The preceding criteria characterize existence but need not compute a representation. Fix a separable infinite-dimensional Hilbert space over either field, with computable orthonormal basis $(e_j)$. Identify subspaces with their range projections, writing $[v]$ for their one-dimensional span (including $[0]=0$). The name representation below is shared by the countable- and finite-table choice results.
\subsection{Uniform choice for countable tables}\label{orig:degrees:1}
A name of $M$ gives, for each $j,k$, a finite rational vector $w_{jk}$ with $\|w_{jk}-P_Me_j\|\le 2^{-k}$ (Gaussian rationals over $\C$). The closed error bound is intentional. Reading precision $k+1$ instead also meets a strict error request at precision $k$. The topology is the strong operator topology. Contraction gives effective evaluation on arbitrary named vectors by finite approximation, and hence evaluation of finite products. A sequence is named by interleaving. In particular the answer to an embedding problem names \emph{all} images. Countably infinite tables give total operations on $\N$ and the distinguished constants. Finite tables include their size. Equations are equalities of finite terms in this language, with additional named constants as specified. We allow a stream of equations with blanks, or the characteristic function of a set of syntactic equations. The input promise for choice is existence of an answer of the required kind.

Here is a guide to the distinctions proved below. Throughout the degree statements a \emph{fixed} constant has a computable strong name available to the algorithms. An \emph{input} constant can be arbitrary, with its strong name supplied as part of the instance. A line requirement specifies the answer even if the system also has other solutions.
\begin{center}
\small
\begin{tabular}{lll}
\hline
Constants & Required answer & Ordinary degree or bound\\
\hline
One fixed trivial & Any subspace / line & $\pSevenNCh_2$ / computable\\
One fixed nontrivial & Any subspace / line & $\pSevenNCh_2\times\pSevenNCh_2$ / $\pSevenNCh_2$\\
One input, nontrivial & Any subspace / line & $\pSevenNCh_2\times\pSevenNCh_2$ / $\pSevenNCh_2$\\
One input, arbitrary & Any subspace / line & $\pSevenNCh_2\times\pSevenNCh_2$ / $\pSevenNlpo$\\
Finitely many fixed, commuting & Finite rank & At most $\pSevenNCh_{\N}$\\
Two fixed adjacent averages & Line & $\pSevenNCB$\\
One fixed diagonal pair & Any subspace & $\pSevenNCB$\\
\hline
\end{tabular}
\end{center}
We use closed choice $\pSevenNCh_X$ in the sense of \cite{Brattka12,degrees:category}. Negative information enumerates the complement of a nonempty closed set by basic open sets. The output is any member. Write $\pSevenNCh_n$ for a discrete $n$-point space. In a strong Weihrauch reduction $F\pSevenNsw G$ a computable transformation of names prepares one instance of $G$ and another transforms \emph{any} answer name into an answer to $F$, without the original input. Ordinary reduction allows the latter procedure to read the original input too. Products ask both questions in parallel. Mutual strong reduction is denoted by $\pSevenNew$. For fixed sets of names we use Medvedev equivalence, computable conversion of arbitrary members in both directions.

For $\pSevenNCB$ we may equivalently ask for a branch of a rooted tree $T\subseteq\N^{<\N}$ given by its characteristic function. Indeed, enumerate cylinders of missing nodes. Conversely retain a word of length $k$ if none of the first $k$ enumeration slots excludes a prefix of it. A blank is distinct from the empty word. This retains the root, gives a tree and preserves exactly the branch set $[T]$.

\begin{theorem}\label{degrees:main}
Choosing a Hilbert lattice embedding of a countable orthomodular table is strongly equivalent to $\pSevenNCB$. The equivalence persists under either of the following restrictions.
\begin{enumerate}
\item The lattice is complete, simple and modular of height three, and every finite diagram is realizable in dimension three.
\item The lattice is a three-atom-generated plane of \cite{degrees:planes}, with a common finite obstruction to finite-dimensional representation. One may also require extension of the fixed complex representation of that paper, or of its specified realification.
\end{enumerate}
\end{theorem}
The finite diagrams here record the indicated operations and distinctions. The two restrictions are separate. The proof uses the field and graph arguments of \cite{D25132370} and the plane construction of \cite{degrees:planes}. The additional step is uniform extraction of a branch from strong names alone.

\begin{theorem}\label{degrees:eqmain}
Choosing one solution of a countable system in one subspace is strongly equivalent to $\pSevenNCB$ for each of two explicit pairs of fixed computable constants.
\begin{enumerate}
\item Both matrices have half-bandwidth one. One may require a line. In the reduction all solutions are lines, and their space is computably homeomorphic to $[T]$ times the space of unimodular scalar functions in $L^2(0,\pi)$.
\item Both matrices are diagonal. In the reduction every solution has infinite rank and corank.
\end{enumerate}
In both constructions every explicitly supplied finite subsystem has a computable solution, even for trees without branches.
\end{theorem}
Here equations impose no separate injectivity condition. We obtain the first pair by encoding bits in moments of one compression. For the second pair the unknown itself supplies one side of the compression. Sections~\ref{degrees:finite}--\ref{degrees:strong} explain why finite rank obstructs the second construction and why one constant cannot replace two. Our one-constant calculation uses the classical two-subspace decomposition \cite{degrees:halmos}, but its uniform version must work without deciding either dimension.

\subsection{A closed set of witnesses}\label{degrees:upper}\label{orig:degrees:2}
\begin{lemma}
The three embedding tasks above and solution choice with finitely many named projections reduce strongly to $\pSevenNCB$. The latter bound also holds for line solutions.
\end{lemma}
\begin{proof}
For extension the inclusion of the fixed base table is supplied, and the required images have fixed computable names. Put all unknown names and names of all needed subterms into one sequence, together with witnesses described below. Reserve fixed positions for the outputs, recording the finite size when applicable and padding unused positions.

For each column require approximants at precisions $m,n$ to differ by at most $2^{-m}+2^{-n}$. Require contraction on finite rational vectors. The resulting linear map extends to $H$. Require self-adjointness and idempotence on basis entries and columns respectively. Equality, constants, prescribed restrictions and complementation are closed tests. Distinct images have a witness $j,q$ with $q>0$ rational and $\|(P-Q)e_j\|\ge q$. For a line include a unit vector and its rank-one projection formula.

For $R=P\wedge Q$ require $PR=QR=R$ and, for every $j,k$, finite rational witnesses $u,v$ with
\[
 \|(1-R)e_j-(1-P)u-(1-Q)v\|\le 2^{-k}.
\]
The product equations give one inclusion between the orthogonal complements, and the estimates give the reverse by density. Joins follow by duality.

All failures are effectively open relative to the instance. Run consistency and contraction tests in parallel with all other checks. A finite calculation with putative names can exclude a cylinder only when its residual exceeds the permitted bound even after allowing the errors valid names would incur. For example, on a finite sum the column errors are multiplied by the absolute coefficients and added, and replacing the input of a contraction costs at most the input error. Thus no prior certification of an infinite name is required. Invalid columns or failures of contraction are independently detected, and on valid contractions the residual errors tend to zero. Enumerated equations activate their tests when seen. Actual solutions admit all witnesses, using strict approximations where needed. Reading the reserved coordinates suffices for postprocessing.
\end{proof}

For ordinary embeddability we require a nonzero target throughout. In particular a one-element bounded lattice cannot be a positive input. With this convention the fixed $H$ loses nothing. In any representation on a nonzero space choose a nonzero vector in each nonzero image. The closed span of all their translates by finite projection words is separable and reduces every projection. Restrictions preserve intersections and complements. A homomorphism with trivial zero class is injective, since for $x\not\le y$ the difference $x\wedge(x\wedge y)^\perp$ is nonzero by orthomodularity. Countable amplification now suffices. Realification and complexification preserve the finite operations. Extension, by contrast, concerns the prescribed space from the outset.

We use a syntactic convention throughout. A stream can be replaced by an equivalent decidable-in-the-stream system. Tag the equation in slot $n$ by replacing each side $U$ with $U\wedge1$ under $2n$ outer complements. Count these complements up to the meet delimiter and compare the entire expression with the tagged slot, omitting blanks. No simplification is made. For several tests per stage encode stage and position together. This changes the raw set of equations but preserves solutions.

\subsection{Reading a branch from five images}\label{orig:degrees:3}
\subsubsection{Coordinates and specialization}
We recall the construction of \cite[Theorem 5.1 and Lemmas 5.2--5.3]{D25132370} with the effective choices needed here. Encode each integer $n$ by $0^{2n+\delta}1$, with a free bit $\delta$. A binary prefix is admissible if its completed blocks decode to a node of $T$. Interpret the digits as ternary digits $0,2$. The resulting compact set $C_T$ is the intersection of decreasing finite unions of closed cylinder intervals. Enumerate all rational $-1<a<b<1$ with $[a,b]\cap C_T=\varnothing$ by testing disjointness at finite stages. Their interiors cover $(-1,1)\setminus C_T$.

Over $k=\Q$ or the real algebraic numbers form
\[
 F_T=k(z)\big(\sqrt{1-z^2},\sqrt{(z-a)(z-b)}:\ (a,b)\text{ enumerated}\big).
\]
Each finite stage embeds in $\R$ by choosing a transcendental value just to the right of $-1$, so the union is formally real. Keep independent square classes by binary elimination on the parities of linear factors and the leading sign. These data suffice since all leading coefficients are $\pm1$. Products of distinct retained roots give the multiquadratic basis. Indeed the sign changes on the earlier roots have these products as their separate character spaces, so a square root of a base element already present must be a base multiple of one product. This also gives expressions for dependent roots. Equality and operations are effective on finite expressions, with no need to decide whether further gaps will appear.

Use reduced bases for subspaces of $F_T^3$ with its standard dot product. Elimination computes the ortholattice table. Dovetail the finite stages, removing duplicates and numbering first the axes and the lines of $(1,1,0),(1,z,0)$. This reindexing uses the constructed coordinates. Finite height gives completeness, and modularity is linear algebra. A nontrivial congruence kills a point by orthomodularity and downward closure. In the plane spanned with any other point a third point complements both, so the other point is killed as well. Every finite diagram specializes faithfully in dimension three since a transcendental specialization of its finite stage preserves all nonzero minors.

Given a branch, choose its successive free bits so that the two disjoint candidate cylinders at step $j$ are resolved in favor of one avoiding the $j$th real algebraic number. This comparison is effective. The resulting transcendental value is computable from the branch alone. With $T$ also available we compute a field embedding by sending retained roots to positive roots and following the chosen expressions for dependent ones. Specialized bases give projection matrices by Gram inversion and then names on $H$ by countable amplification. All divisions have nonzero denominators.

\subsubsection{A positive spectral test}
Let an arbitrary embedding be given. Denote the axis projections by $P_1,P_2,P_3$, the diagonal projection by $G$ and the last marked projection by $L$. We use the graph identification in the proof of \cite[Theorem 4.2]{D25132370}. In the common coordinates of the axes the diagonal identifies $E=P_1H$ with $P_2H$ by the isometry onto
$J=2P_2G|_E$, with inverse $2P_1G|_{P_2H}$. Since $1-z^2$ is a square, $L$ projects onto the graph $(u,JXu,0)$ of an everywhere defined self-adjoint contraction $X$ on $E$. These conclusions use the whole embedding.

Only the five names are needed for the computation. Given $u\in E$, search finite rational $w$ until $\|P_1Lw-u\|<\pSevenNeps$. Density ensures success. Then $J^*P_2Lw$ approximates $Xu$ within $\pSevenNeps$ by contractivity. Closedness of a graph alone would give no such bound.

The bounded-slope ring in the same proof represents sums and products by operators, with nonzero slopes injective. In particular $p(X)$ is injective for every nonzero $p\in\pSevenNZ[t]$. For an enumerated gap write $g(z)=(z-a)(z-b)=s^2$. The slopes
\[
 d=2/(1+s^2),\qquad f=2s/(1+s^2)
\]
are bounded since $(d-1,f)$ lies on the unit circle. Their operators $D,F$ are self-adjoint and $D$ is injective. Clear denominators by a positive integer $M$ in $Mf^2=d(Mg(z))d$, transfer the integral identity and divide by $M$. Thus $F^2=Dg(X)D$. The range of $D$ is dense, so $g(X)\ge0$ without assuming a bounded inverse.

Consequently the spectrum $K$ (using complexification if needed) lies in $[-1,1]$ and $K\cap(-1,1)\subseteq C_T$. An isolated algebraic spectral point would give an eigenvector killed by an integer polynomial. Also $K$ meets $(-1,1)$, since otherwise $X^2=I$ on the nonzero space $E$.

We can semidecide that a rational open interval meets $K$. Search nonnegative rational polygonal tents supported inside it and indices $i$ for which $\|f(X)P_1e_i\|>0$. Continuous functional calculus and density give the equivalence. Polynomial approximation is effective, for example by the Bernstein bound on $[0,1]$ of the rescaled Lipschitz constant divided by $2\sqrt n$. Constant terms act on $E$. Starting in $(-1,1)$, search successively for rational open intervals meeting $K$, of length below $2^{-j}$, with closure inside the preceding interval and avoiding the $j$th algebraic number even on the closure. Non-isolation at algebraic points ensures success. The common limit belongs to $K\cap C_T$ and is transcendental. Separated cylinders recover the digits. There must be infinitely many completed blocks, since an eventually zero expansion is rational. Reading the run lengths and discarding parity recovers a branch without consulting the table or tree.

\subsubsection{Three generators and a prescribed restriction}
For the second restriction use $k$ real algebraic. We specify the dependence on \cite[Theorems 1.1--1.2]{degrees:planes}. Its twisted division ring construction embeds the scalar plane as an ortholattice subplane, generates the larger plane by three atoms and supplies a common finite obstruction. Proposition 2.2 and the finite dictionaries of Section 6 there compute the scalar inclusion and the larger table relative to $T$. Renumber the five scalar marks first, transporting all operations and inclusions together. The extension input includes the inclusion of the base plane specified in \cite[Sections 7--8]{degrees:planes}. Restriction to the scalar subplane gives the preceding decoder even if we ignore the base constraint. This argument does not compute arbitrary terms from the three generator images.

For clarity the positive direction also admits an effective realization relative to $T$ and a branch. In the representation of \cite[Section 4]{degrees:planes}, clear Ore denominators in a basis. Its finite coefficient vectors and their right translates are computable under the specialization. The closed span formula and orthocomplement preservation there give dense generating sequences for both the image and its perpendicular by using the two algebraic bases. Approximate each $e_j$ by a sum of two finite rational combinations, one from each sequence. The first summand approximates the projected vector with no larger error.

For the prescribed restriction of \cite[Section 8]{degrees:planes}, membership in $\Delta=\delta_4(\Gamma)$ is decidable by divisibility by four of time and every lamp support position. Enumerate right cosets by first representatives, testing equality by membership in $\Delta$. Searching gives the unique decomposition relative to these representatives. The basis map on the copy indexed by $g$ is
$b_h\mapsto b_{\delta_4(h)}b_g$, including the computable twisting phase. The inverse decomposition with conjugate phase computes the inverse unitary. Conjugating all images back gives exactly the fixed base representation. For the real version use its realification with basis vectors $e_j,i e_j$. No assertion about arbitrary real base representations is needed. Together with Section~\ref{degrees:upper} this proves Theorem~\ref{degrees:main}.

\subsection{A language for moments}\label{degrees:moment}\label{orig:degrees:4}
For any subspace $M$ the term
\[
 T_M(X)=M\wedge(X\vee M^\perp)
\]
is $\overline{P_M X}$, by decomposing each vector into its two components before taking closure. For a line there is no need for closure. The following construction concerns syntax. It will never be necessary to compute the projection of a general term.

\begin{lemma}\label{degrees:arithmetic}
Suppose $D$ is a positive contraction on $R$, $h$ a unit vector and $v_j=D^jh$ linearly independent as a family. Given terms for $r_j=[v_j]$ and $[v_j-v_{j+1}]$, one can effectively form a term $Z_f$ for each integer polynomial $f$ which equals $r_0$ if $\langle h,f(D)h\rangle=0$ and $0$ otherwise.
\end{lemma}
\begin{proof}
All joins used in the arithmetic are finite dimensional. For $i<j$ use
\[
 [v_i-v_{j+1}]=([v_i-v_j]\vee[v_j-v_{j+1}])\wedge(r_i\vee r_{j+1}).
\]
For distinct members $a,b,c$ of the family form
\[
 [a-b-c]=([a-b]\vee[c])\wedge([a-c]\vee[b]),\quad
 [b+c]=([a-b-c]\vee[a])\wedge([b]\vee[c]).
\]
These identities follow by equating the three coefficients. For degree at most $N$ put $B=\bigvee_{j\le N}r_j$, $a=v_{N+1}$ and $c=v_{N+2}$. Starting at $u=a$, add or subtract $b=v_j$ repeatedly according to the coefficients, using
\[
 [u+c]=([u]\vee[c])\wedge([a+c]\vee B),\quad
 [u\pm b]=([u+c]\vee[c\mp b])\wedge([a]\vee B).
\]
Indeed $u$ always has $a$-coefficient one and $c$-coefficient zero, so matching the former and cancelling the latter work even when the accumulated $B$ component vanishes. Finally $\ell_f=([u]\vee[a])\wedge B=[f(D)h]$, also valid for zero. Take $Z_f=r_0\wedge\ell_f^\perp$.
\end{proof}

Use now the simpler code $n\mapsto0^n1$. The sequences coding branches are exactly those with infinitely many ones whose prefixes ending in one all decode to nodes. Fix integer polynomials $f_j$ with a polynomial bound in $j$ on their sup norms on $[0,1]$. Set $g_j=2f_j-f_{j+1}$. Impose
\begin{equation}\label{degrees:bits}
 Z_{g_j}\vee Z_{g_j-1}=r_0,\qquad Z_{f_j}=0\quad(j\ge0).
\end{equation}
For each word $w$ ending in one that decodes outside $T$, add
\begin{equation}\label{degrees:words}
 Z_{F_w}=0,\qquad F_w=\sum_{j<|w|}w_j+\sum_{j<|w|}(1-2w_j)g_j.
\end{equation}

\begin{lemma}\label{degrees:read}
Under the hypotheses of Lemma~\ref{degrees:arithmetic}, these equations hold exactly when the moments $m_j=\langle h,f_j(D)h\rangle$ are the tails
\[
 m_j=\sum_{k\ge j}2^{j-k-1}b_k
\]
of a branch code $b$. This equivalence requires only the stated
growth bound on the integer polynomials.

For the effective conclusion assume in addition uniform access,
on input $j$, to the complete finite list of integer coefficients
of $f_j$, including its length. The branch is uniformly computable
from this list function, a name of $h$ and the action of $D$ on
named vectors in $R$. In particular, when the list function is
computable, only $h$ and the action of $D$ are needed as data.
Neither $T$ nor the system of equations is needed.
\end{lemma}
\begin{proof}
Since the constant moment is one, \eqref{degrees:bits} requires $b_j=2m_j-m_{j+1}\in\{0,1\}$ and $m_j\ne0$. Iterating the recurrence gives the series because its remainder is bounded by a polynomial times a decaying exponential. Thus ones occur arbitrarily late. The moment of $F_w$ is the Hamming distance from the corresponding prefix, giving precisely the remaining constraints in both directions. 

For the effective conclusion form the list for $g_j$ by padding
the lists for $f_j,f_{j+1}$ with zeros to equal length, doubling
the first and subtracting the second. Write $g_j=\sum_l c_lX^l$.
Successive applications of $D$ give names of $D^lh$ in $R$.
Compute the real part of each inner product with $h$ to error
at most $1/(4(1+\sum_l|c_l|))$. The integer linear combination
then differs from $b_j$ by less than $1/4$. Round and read the
successive zero runs up to each one. The infinitely many ones
ensure termination for every requested digit of the branch. Ambiguity of binary expansions is immaterial since each difference determines its own bit.
\end{proof}

\paragraph{Why the list function matters.}
A polynomial bound on sup norms cannot supply this information.
Here is a single fixed sequence illustrating the obstruction.
Let $K$ be the halting set and let $s_i\ge1$ be the halting time
of machine $i$, with $s_i=\infty$ for divergence. On scalar
$L^2((0,\pi),dt/\pi)$ take $D$ to be multiplication by
$x=(1+\cos t)/2$. For $n\ge1$ write
$H_n(X)=16n^2T_n(2X-1)$, where $T_n(\cos t)=\cos(nt)$.
Use the array
\[
 a_{i,2j+1}=\mathbf 1_{j\le i}2^{j-i-1}
           +\min(1,2^{j-i-1-s_i}),\qquad
 a_{i,2j+2}=\mathbf 1_{i=j}\quad(i,j\ge0),
\]
where $2^{-\infty}=0$. These numbers lie in $[0,1]$ and are
uniformly computable. After $N$ steps without halting the
uncertainty in the second term is at most $2^{j-i-1-N}$.
Set
\[
 h_i(t)=\left(1+2\sum_{n\ge1}
       \frac{a_{i,n}}{16n^2}\cos(nt)\right)^{1/2}.
\]
The series converges effectively uniformly and the radicand is
at least $1-\pi^2/48$. Cosine orthogonality gives computable
unit vectors with $\langle h_i,H_n(D)h_i\rangle=a_{i,n}$.
Their powers under $D$ are independent for each $i$ since $x$
is injective and $h_i$ never vanishes. The line terms required
above are available by the construction in the next section.

Now take the same integer polynomials for all $i$,
\[
 f_j=H_{2j+1}+\sum_{\substack{k<j\\k\notin K}} H_{2k+2}.
\]
Their sup norms on $[0,1]$ are $O((j+1)^3)$. The added sum
contributes exactly $\mathbf 1_{i<j,\ i\notin K}$ to the
moment at $h_i$. In the divergent case the moment is therefore
$2^{j-i-1}$ up to $j=i$ and one thereafter. In the halting
case the isolated bit at position $i$ contributes the first
term of $a_{i,2j+1}$, and the run of ones from position
$i+1+s_i$ contributes its second term. Thus the respective
tail codes are $0^{i+1}1^\infty$ and $0^i1\,0^{s_i}1^\infty$.

Even the trees can be chosen uniformly computable. Include the
root, $(i)$ and $(i+1)$. Keep $(i+1,0^n)$ for $n\ge1$ only
while machine $i$ has not halted by step $n$, and keep
$(i,s,0^n)$ for $n\ge0$ exactly when it halts at step $s\ge1$.
There are no other nodes. Each tree has just the branch coded
above, so all the moment equations hold. A uniform decoder
using only $h_i,D$ would distinguish first entries $i+1$ and
$i$, deciding $K$. The obstruction concerns uniform recovery
for an arbitrary fixed sequence. It does not affect the
mathematical equivalence or the computable sequences below.

\subsection{Two adjacent averages}\label{degrees:line}\label{orig:degrees:5}
Work in $\pSevenNfield e\oplus\ell^2(\N;\pSevenNfield)$. Both projections fix $e$. Let $P$ average coordinates $2n,2n+1$ in pairs, and let $Q$ fix coordinate zero and average $2n+1,2n+2$. The entries belong to $\{0,1/2,1\}$. A common fixed sequence is constant and hence zero, so
\[
 E=P\wedge Q=[e],\qquad R=P\wedge E^\perp.
\]
Write $s_n=(e_{2n}+e_{2n+1})/\sqrt2$ for the basis of $R$. Direct averaging gives for $D=P_RQ|_R$
\[
 4Ds_0=3s_0+s_1,\qquad 4Ds_n=s_{n-1}+2s_n+s_{n+1}\quad(n\ge1).
\]
With measure $dt/\pi$ on $(0,\pi)$ the map
$s_n\mapsto\sqrt2\cos((n+1/2)t)$ identifies $D$ with multiplication by $x=(1+\cos t)/2$. The product formula proves orthonormality and the recurrence including the boundary row. The span consists of $\cos(t/2)$ times all polynomials in $\cos t$, by the recurrence and its nonzero leading coefficients. Orthogonality to this span forces the product with $\cos(t/2)$ to vanish by cosine density, proving completeness. Both directions are computable by searching finite approximations using norms and inner products with rational step functions.

\subsubsection{Forcing the normalization}
Impose the following equations, expressing order by meet.
\[
 Y\le P,\qquad Y\wedge E^\perp=0,\qquad Y\vee E^\perp=1,\qquad Y\wedge E=0.
\]
Projection onto $E$ is injective on $Y$, which is nonzero. Thus $Y=[e+h]$ for a unique nonzero $h\in R$. Put $r_0=T_R(Y)$, $r_{j+1}=T_RT_Q(r_j)$. Then $r_j=[D^jh]$ and $T_RT_{Q^\perp}(r_j)=[D^jh-D^{j+1}h]$. The powers are independent since $h$ is nonzero on a set of positive measure and a nonzero polynomial in the injective function $x$ has only finitely many zeros.

Set $a=e,b=h,c=Dh$. We have $[a+b]=Y$ and $[a+c]=T_PT_Q(Y)$. Independence gives, by comparing coefficients,
\begin{align*}
 [a+b+c]&=([a+b]\vee[c])\wedge([a+c]\vee[b]),\\
 [b+c]&=([a+b+c]\vee[a])\wedge([b]\vee[c]),\\
 [a-b]&=([a+c]\vee[b+c])\wedge([a]\vee[b]).
\end{align*}
The additional equation $Y\le[a-b]^\perp$ now forces exactly $\|h\|=1$. In particular $h=2P_Ye-e$ is computable from the single output projection.

\subsubsection{All solutions and their orbits}
Use the first Chebyshev polynomials $T_n(\cos t)=\cos(nt)$ and set
\[
 a_j=\frac1{16(j+1)^2},\qquad f_j(X)=a_j^{-1}T_{j+1}(2X-1).
\]
For the shifted polynomials $L_n(X)=T_n(2X-1)$ start with
$L_0=1$, $L_1=2X-1$ and iterate
$L_{n+2}=(4X-2)L_{n+1}-L_n$. Shifting, scaling and adding
finite integer lists computes every coefficient, including
zeros, uniformly in $n$. Scaling $L_{j+1}$ by $16(j+1)^2$
therefore gives the list function of Lemma~\ref{degrees:read}.
The sup norm on $[0,1]$ is at most $a_j^{-1}$. Both the
action of $D$ and the list function are fixed computable data. Add \eqref{degrees:bits} and \eqref{degrees:words}. For a branch code $b$ use the tails of Lemma~\ref{degrees:read} and put
\[
 \rho_b(t)=1+2\sum_{j\ge0}a_jm_j\cos((j+1)t),\qquad
 \pSevenNU_1=\{u\in L^2((0,\pi),dt/\pi;\pSevenNfield): |u|=1\ \text{a.e.}\}.
\]
The series converges effectively uniformly since $0\le m_j\le1$ and $2\sum a_j<1/4$. Thus $3/4\le\rho_b\le5/4$ and its integral is one.

\begin{proposition}
The map $(\alpha,u)\mapsto[e+\sqrt{\rho_{b(\alpha)}}u]$ is a computable homeomorphism from $[T]\times\pSevenNU_1$ onto the solution space, with computable inverse. The orbits under the unitaries commuting with both constants (orthogonals over $\R$) are precisely the fibers over branches.
\end{proposition}
\begin{proof}
Cosine orthogonality gives the required moments for $h=\sqrt{\rho_b}u$. Conversely Lemma~\ref{degrees:read} fixes all cosine moments of $|h|^2$ and its integral is one. Cosine polynomials are uniformly dense on $[0,\pi]$, so uniqueness of finite measures gives $|h|^2=\rho_b$ almost everywhere. Recover $u$ from $h$ by division. The multipliers and their reciprocals are uniformly computable continuous functions by the bounds above. Multiplication on named $L^2$ vectors follows by step approximation and the sup norm estimate. The projection formula and the formula for $h$ give both conversions in the stated topologies. This is a homeomorphism of objects, not of the many names for each object.

For two directions $u,v$ let $U$ multiply by $v\bar u$ on $R$. It commutes with $D$. Put $V=(1-P)Q|_R$. Since $V^*V=D-D^2$, the map $Vr\mapsto VUr$ extends to a unitary on $\overline{VR}$. Use this extension there, $U$ on $R$ and identity elsewhere. It commutes with $P$ and also with $Q$ by
$Qr=Dr+Vr$ and $QVr=Q(r-Dr)$, which show reduction of the sum and intertwining on a dense set. It carries the first solution to the second. Conversely the vanishing of each $Z_{g_j}$ is invariant and determines the bits. No effective operator norm approximation of conjugators is asserted. The orbit quotient is homeomorphic to $[T]$ by the product description and admits the computable section $u=1$, using representatives as quotient names.
\end{proof}

Given an explicit finite list, remove any syntactic tags from
Section~\ref{degrees:upper}. For each resulting equation search the
tree-independent enumeration of all candidate equations,
allowing every word ending in one, until a syntactic match is
found. Any matching origin suffices since it yields precisely
that equality. This recovers a finite list of word lengths,
taking maximum zero if none occur. No end test on an infinite
enumeration is involved. For this finite subsystem take $b=0^M1^\infty$ with $M$ larger than the lengths of all displayed forbidden words and take $u=1$. No such word matches. This gives a common computable list independent of the tree. The densities converge uniformly to one as $M\to\infty$ by summable domination, hence the projections converge in norm, but all $m_j$ vanish in the limit. This explains why finite satisfaction does not supply the missing branch. The construction and Section~\ref{degrees:upper} prove the first part of Theorem~\ref{degrees:eqmain}.

\paragraph{A bilateral variant.}
On $\pSevenNfield e\oplus K\oplus K$, $K=\ell^2(\pSevenNZ;\pSevenNfield)$, take the bilateral shift $S$, $D=(2I+S+S^*)/4$, $A=(S-S^*)/4$ and
\[
 P=1\oplus I\oplus0,\qquad Q=1\oplus
 \begin{pmatrix}D&A\\-A&I-D\end{pmatrix}.
\]
These are projections since $A^*=-A$, $AD=DA$ and $-A^2=D(I-D)$. Interleave the copies in order $0,1,-1,2,-2,\ldots$ after $e$. Neighbors in $\pSevenNZ$ differ by at most two positions before interleaving, giving half-bandwidth at most five. Sending $e_n$ to $(\cos nt,\sin nt)$ gives a computable orthonormal basis by the cosine difference formula and separate cosine and sine completeness using both signs. Thus $D=xI$ and $A=(\sin t)J/2$ for the quarter turn $J$. Again $E=[e]$ and $R$ is the first copy. The same proof gives the factor of a.e.\ unit two-vectors instead of $\pSevenNU_1$, with density determined by squared length. Pointwise use the unitary with columns $u,(-\bar u_2,\bar u_1)$ and its counterpart for $v$ to carry $u$ to $v$, then extend as above.

\subsection{Putting the compression inside the unknown}\label{orig:degrees:6}
Let the only constants be diagonal $E=[e]$ and $A$, where $H=E\oplus A\oplus B$ is a computable coordinate decomposition with $A,B$ infinite dimensional. Impose $Y\vee E^\perp=1$, $Y\wedge E=0$ and define
\[
 R=Y\wedge E^\perp,\qquad Z=Y\wedge R^\perp,\qquad V=T_{E^\perp}(Z).
\]
Now $z=P_Ye\ne0$ and $R=Y\ominus[z]$, since on $Y$ the functionals of $e$ and $z$ coincide. Thus $Z=[z]$, $V=[v]$ for $v=(1-P_E)z\ne0$, and $V\perp R$. Require
\[
 V\wedge(T_A R)^\perp=0,\quad
 r_j\wedge(T_A R)^\perp=0,\quad
 r_{j+1}\wedge\bigvee_{i\le j}r_i=0\quad(j\ge0),
\]
where $r_0=T_RT_A V$ and $r_{j+1}=T_RT_A r_j$. A vector is perpendicular to $T_A R$ just when $P_RP_A$ kills it. The first condition therefore gives
\[
 h=P_RP_Av/\|P_RP_Av\|,\quad D=P_RP_A|_R,\quad r_0=[h].
\]
On $R$ the same test assures survival of the next power, and the last condition gives independence inductively. The adjacent differences are $T_RT_{A^\perp}r_j$. The operator $D$ is a positive contraction and $P_R=P_Y-P_Z$ is computable from $Y$ alone. This recovers the normalized direction without any general intersection algorithm.

Use the second Chebyshev polynomials $U_l(\cos t)=\sin((l+1)t)/\sin t$ with
\[
 a_j=\frac1{16(j+1)^2(j+2)},\qquad f_j(X)=a_j^{-1}U_{j+1}(2X-1).
\]
Here $L_n(X)=U_n(2X-1)$ starts with $L_0=1$, $L_1=4X-2$
and satisfies $L_{n+2}=(4X-2)L_{n+1}-L_n$. Multiplying the
resulting list for $L_{j+1}$ by $16(j+1)^2(j+2)$ computes the
full integer list for $f_j$ uniformly. Separately,
$|U_l|\le l+1$ on $[-1,1]$ gives the required polynomial
growth. Impose \eqref{degrees:bits} and \eqref{degrees:words}. Here $D$ can
vary with the solution. Its action on $R$ and the vector $h$
were recovered above from $Y$, so Lemma~\ref{degrees:read} again
decodes from the answer alone.

To realize a branch, identify each of $A,B$ computably with scalar $L^2((0,\pi),dt/\pi)$, for instance by the basis of Section~\ref{degrees:line}. Define complementary isometries into $A\oplus B$ by
\[
 Cu=(\sqrt{x}u,\sqrt{1-x}u),\qquad C'v=(\sqrt{1-x}v,-\sqrt{x}v).
\]
The two columns form a pointwise orthogonal matrix. On $R=\pSevenNran C$ the compression is multiplication by $x$ in $C$ coordinates. Put
\[
 w=1+\sum_{j\ge0}a_jm_jU_{j+1}(\cos t),\quad
 u=\sqrt2\sin t\sqrt w,\qquad v'=2\sqrt2\sqrt w.
\]
The effective uniform error from one is at most $\sum_j1/(16(j+1)^2)<1/8$. The $U_l(\cos t)$ are orthonormal for $2\sin^2t\,dt/\pi$ by sine orthogonality. Hence $Cu$ has norm one and the required moments. Moreover
\[
 P_RP_A C'v'=C(\sqrt{x(1-x)}v')=Cu.
\]
Take $Y=R\oplus[e+C'v']$. Then $P_Ye=(e+C'v')/(1+\|v'\|^2)$ so normalization recovers precisely $Cu$. The powers are independent since $u$ is nonzero almost everywhere. The projection is computable as $CC^*$ extended by zero on $E$ plus the line projection. The finite-subsystem argument with $0^M1^\infty$ applies unchanged.

Every solution has infinite rank by independence. If $R$ were cofinite in $E^\perp$, then $(A\cap R)\oplus(B\cap R)$ would be cofinite in $R$ and reduce $D$, with restriction a projection. The remaining finite-dimensional restriction is algebraic, hence so is $D$, a contradiction. Adding one line does not change infinite corank. This proves Theorem~\ref{degrees:eqmain}.

\subsection{Individual instances and the absence of low solutions}\label{degrees:individual}\label{orig:degrees:7}
For each computable tree, the sets of names of embeddings in Section~\ref{orig:degrees:3}, including the extension version, are Medvedev equivalent to its branch set. This holds even for the projection of the answer set onto the five marks, where the marks must extend to an actual embedding. The tree is a computable parameter for the construction from a branch. For both equation constructions the same equivalence holds for \emph{every} tree, since the realization from a branch needs no tree oracle.

Conversely the full embedding names for any computable table are Medvedev equivalent to an effectively closed set. In Section~\ref{degrees:upper} every required term image can now be looked up. Strict searches find the positive lower bounds for distinctions and the rational approximants for the meet tests. Thus a full name computes the extra witnesses. For arbitrary systems an answer need not supply subterm images, so this last argument is specific to tables.

We give details of the recursion-theoretic consequence to distinguish a failure of uniform selection from failure even for one instance. We use hyperarithmetic in the lightface $\Delta^1_1$ sense \cite{degrees:sacks}. Recall the tree normal form for $\pSevenNSig$. After the existential function quantifier, put the arithmetic formula in prenex form and code each existential number by a Skolem function of the preceding universal numbers. Combine the functions with the original witness. For a finite prefix of length $n$ reject only failures on the first $n$ tests completed within $n$ steps using the available prefix. This gives uniformly recursive rooted trees, since every actual failure is eventually detected. It also gives a universal enumeration by coding the tests. Thus existence of a branch is $\pSevenNSig$-complete for recursive trees. Section~\ref{degrees:upper} and the two equation constructions show the same completeness for solvability indices for either pair, even with the finite-subsystem promise, and for line solvability with the adjacent averages. Requiring arithmetic validity or totality of input codes leaves the upper bound unchanged.

\begin{lemma}
There is a computable rooted tree with branches but without hyperarithmetic branches.
\end{lemma}
\begin{proof}
Enumerate pairs of lightface analytic sets $(U_j,V_j)$ via trees $S_{j,i},T_{j,i}$ whose branches witness membership of $i$ in the respective sets. Write $S_i=S_{i,i}$ and $T_i=T_{i,i}$. Write $R\preceq W$ if there is a map taking root to root and children to children, allowing repetitions, and $R\prec W$ if the root instead goes to a child of the root. Both relations are analytic. Both hold when $W$ has a branch. For well-founded $W$ they require well-founded $R$ and compare root ranks by $\le$ and $<$ respectively. Indeed rank cannot decrease under such a map by induction, and a parent of rank greater than $\beta$ has a child of rank at least $\beta$ by the supremum formula. This constructs maps recursively down the levels.

The sets $A=\{i:\neg(T_i\prec S_i)\}$ and $B=\{i:\neg(S_i\preceq T_i)\}$ are therefore disjoint. If a $\Delta^1_1$ set $C$ contains $A$ and misses $B$, choose $i$ with $(U_i,V_i)=(C,\N\setminus C)$. If $i\notin C$, then $T_i$ has a branch and $S_i$ does not, giving $i\in A$. Otherwise $i\in B$. Both are impossible.

For every $i$ record either a zero with a map witnessing $T_i\prec S_i$ or a one with a map witnessing $S_i\preceq T_i$. There is always a choice. Interleave the bits and maps on numbered finite strings, allowing arbitrary entries off the source trees, and check the first finitely many available root, membership and edge constraints at each length. This recursive tree has branches, and the ones of any branch separate $A$ from $B$.
\end{proof}

The resulting computable positive instances have no hyperarithmetic answer names, even jointly for the five marks. In the three-generator plane even the three generator images cannot have simultaneous hyperarithmetic names. Indeed $(PQ)^n$ converges strongly to the meet projection. To see this, use the spectral theorem on $PQP$ on $\pSevenNran P$, whose one-eigenspace is the intersection, and apply its powers to $PQ$. One jump suffices to find Cauchy rates on basis vectors since existence of two later values farther apart than a given rational bound is relatively enumerable. Complements and duality then evaluate every fixed finite term with finitely many jumps. The five marks are such terms, contradicting closure of hyperarithmetic names under finite jumps. This argument supplies no computable three-image decoder.

\subsection{Commuting constants and finite rank}\label{degrees:finite}\label{orig:degrees:8}
\begin{theorem}
For any fixed finite family of commuting computable projections, solution choice for one unknown of specified finite rank, of rank at most a supplied finite bound, or of unspecified finite rank reduces strongly to $\pSevenNCh_{\N}$. The same holds for corank. Every solvable computable instance in these classes has a computable answer.
\end{theorem}
\begin{proof}
Decompose into the finitely many joint eigenspaces $H_\nu$. Their projections are computable products. Their dimensions are fixed parameters, without any claim to recover them uniformly. Computable bases can be obtained by the procedure in Section~\ref{degrees:one}. For actual rank $d$ use the space $W$ spanned by the first $\min(d,\dim H_\nu)$ basis vectors in each type. The projection of a solution onto each type spans at most $d$ dimensions, so a direct sum of unitaries preserving the constants moves it into $W$. Both $W$ and its perpendicular then reduce all terms. On the latter the unknown is zero and evaluation uses just the surviving Boolean types.

On $W$ use an orthonormal frame of $d$ columns. We claim that preserving the rational polynomial \emph{equalities} of its real coordinates (including imaginary parts) suffices to preserve all equations simultaneously. Indeed a sum is computed by column concatenation, an orthogonal complement by a kernel of a conjugate transpose, and an intersection of column spaces of $M,N$ by taking the first components $u$ of a kernel basis of $[M,-N]$ and forming $Mu$. Reduction and equality of spans use only field operations and zero tests. Complex arithmetic is performed in pairs. The diagonal constants have rational entries. Thus even for infinitely many equations no ordering of the generated field needs to be preserved.

Here are explicit countable candidates for these equality patterns. The real field generated by the coordinates has a transcendence basis $t$ among them and is a finite separable extension of $\Q(t)$. Choose a primitive element $y$ with monic irreducible polynomial $g$ and express the coordinates as polynomials in $y$ with rational function coefficients in $t$. Include trivial extensions by a linear polynomial. Since $y$ is a simple real root, take a closed rational box around $t$ and a rational interval around $y$ on which denominators stay nonzero, the derivative in the last variable never vanishes and the endpoint values have opposite signs throughout the box. Such certificates can be enumerated by real closed field decision, with irreducibility decided by clearing content and factoring over the rationals.

Inside the box compute an algebraically independent tuple by shrinking rational subboxes of nonempty interior to diameter zero while avoiding successive nonzero rational polynomials. A proper polynomial zero set contains no open box, and strict separation can be certified on a sufficiently small closed subbox. For the empty tuple omit this step. Compute the new root by searching arbitrarily short rational brackets with opposite signs inside the isolating interval. No test of equality of real approximations is needed. Independence identifies the rational function fields and preserves irreducibility, so adjoining the chosen root gives an isomorphic field. Formal equality is decidable by reduction modulo $g$. In particular orthonormality is preserved and can be tested.

A natural number codes rank, the complement option, the finite coordinate block, transcendence degree, polynomial, coordinate expressions and isolating data. Exclude invalid codes, wrong ranks and frames, and any candidate failing a presented equation on either summand. These exclusions are enumerable. The preceding construction leaves a candidate whenever there is a solution. Its number alone computes a projection name via the fixed bases and frame, taking the complement when appropriate. For unspecified finite rank simply pool all ranks.
\end{proof}

Choice on $\N$ reduces strongly to $\pSevenNCB$ by coding each number as a sequence with zero tail and excluding forbidden first coordinates. The converse fails even ordinarily by the preceding tree, since each answer number on a computable instance is computable. Thus half-bandwidth one in Section~\ref{degrees:line} is minimal for lines among fixed computable projections. Half-bandwidth zero forces simultaneous diagonality. We do not require sharpness of the $\pSevenNCh_{\N}$ bound here.

\subsection{One constant and two parallel choices}\label{degrees:one}\label{orig:degrees:9}
Put $Y_1=Y$, $Y_0=Y^\perp$. Split $H=A\oplus B$ using the constant $P$ and its complement in either order. The four corners
\[
 A_i=A\cap Y_i,\qquad B_i=B\cap Y_i\quad(i=0,1)
\]
are mutually orthogonal and reduce both projections. Let $G$ be the orthogonal complement of their sum. This is the generic part of the two-subspace decomposition \cite{degrees:halmos}. Each term evaluates summand by summand. A nonzero corner has a two-element Boolean evaluation. On nonzero $G$ all cross meets vanish and all cross joins are full by complementation. The two complementary pairs there form the six-element ortholattice $MO_2$. Indeed each side projects to either member of the other pair with zero kernel and zero adjoint kernel, so polar decomposition gives equal Hilbert dimensions for all four restricted subspaces. None can vanish unless $G=0$.

Consequently an equation just bans those of five types on which it fails. Banning a corner is itself an equation setting it to zero, and banning $G$ sets the join of the four corners equal to one. A support is the set of types actually present. If $0<\dim A<\infty$ and $B$ is infinite, some $B$ corner is necessary since the generic part uses at most $\dim A$ directions of $B$.

\paragraph{Why a fixed projection must be computable.}
If no name of $P$ is supplied, the assumption in Section~\ref{orig:degrees:1} is
essential. Let $P$ be the coordinate projection of a
noncomputable set $S\subseteq\N$. The single equation $Y=P$
has computable syntax. Its unique solution has no computable
strong name, since approximating $\|P e_j\|$ within $1/4$
decides membership in $S$. Every possible discrete answer to
two parallel binary choices has a computable name. Even an
ordinary reduction would therefore give a computable solution
on this instance. This argument does not apply when a name of
$P$ is part of the input.

\begin{theorem}\label{degrees:parallel}
For one fixed computable $0<P<1$ the ordinary Weihrauch degree of solution choice is $\pSevenNCh_2\times\pSevenNCh_2$. The same ordinary degree holds uniformly when the name of an arbitrary $P$ is part of the input. For a fixed trivial projection, or no extra constant, the degree is $\pSevenNCh_2$.
\end{theorem}
\begin{proof}
For the lower bound fix a nontrivial computable $P$ and ban $G$. For each of two independent binary choices ban the corresponding corner on its side whenever a bit is excluded. A pair of surviving bits yields a Boolean solution. Every solution commutes with $P$, so the corner projections are products. On each nonzero side find a nonzero product by searching for a nonzero basis image. This lower reduction is strong.

For the upper bound stream the bans by evaluating the five finite types. Use stages starting at one, including blanks, and a deterministic order within each stage. For each side send only its first banned bit, if any, to its binary choice. Write $a,b$ for the answers. Until both bits on some one side have been banned the candidate is
\[
 Y^0=aP_A+bP_B.
\]
If no such stage occurs it solves every equation. Let $N$ be the first such stage, processing the whole stage and renaming sides and answers so that $A$ has lost both bits. Existence forces $\dim A\le\dim B$, hence $B$ infinite. If $A\ne0$, $G$ must be allowed. If $A$ is finite, $b$ is permanently allowed. These implications include the possibility $A=0$ without testing it.

We construct a single solution $Y^*$ within $2^{-N-3}$ of $Y^0$ on the first $N+1$ standard basis vectors. On any paired unit directions from opposite sides use a line with both components nonzero. Its projection can approximate either bit on one specified direction to arbitrary accuracy by choosing the line sufficiently close to that direction or its partner. Such a plane is entirely generic. With fixed dimensions one could simply pair each protected direction to a fresh opposite direction when both sides are infinite, and pair the remainders in order. For finite $A$ one could pair all of $A$ to fresh $B$ directions and use $b$ elsewhere. We detail a uniform construction to eliminate this dimension test.

\smallskip\noindent\emph{Enumerating bases.}
For each side process all projected basis vectors at every positive dyadic tolerance $\epsilon$. Compute the residual from the finite orthonormal list already built. Race the tests that its norm is below $\epsilon$ and above $\epsilon/2$, passing in the first case and adjoining the normalized residual in the second. Fix ties deterministically. The closed span contains every projected basis vector. Run in elementary stages with at most one new vector per stage, possibly none, without an end signal. This clock is independent of the equation slots.

\smallskip\noindent\emph{Protecting the initial columns.}
Enumerate until on each side the finite span approximates all its projections of the first $N+1$ standard vectors within $\delta=2^{-N-8}$, using strict residual tests. Pause the $A$ enumeration. Pair each already listed $A$ vector with a distinct newly listed $B$ vector, leaving the old $B$ list unpaired. On these planes approximate $a$ on the $A$ direction within $\delta$.

\smallskip\noindent\emph{Completing the pairing.}
Resume the $A$ clock at stages $t\ge1$, advancing the $B$ enumeration as well. For each new $A$ vector take the least unused $B$ vector, waiting only for $B$ if necessary before advancing $A$ again. On this plane approximate $b$ on the $B$ direction within $2^{-N-t-8}$. Use $b$ on every permanently unmatched $B$ vector. These prescriptions define an orthogonal sum. All $A$ directions are paired. If infinitely many appear, every $B$ direction is eventually used by the least-index rule. Otherwise the residual bit is allowed. Thus the support is legal even if neither dimension is known. On protected columns the two residuals cost at most $4\delta$ by contraction of both operators, and the two finite components at most $2\delta$ by orthogonality of the plane errors. This gives the promised bound.

\smallskip\noindent\emph{Computing the projection.}
Approximate a standard input vector by finite basis combinations on both sides, with error below one quarter of the target tolerance. Every listed $A$ vector can be followed to its partner. For unused $B$ vectors run only to a finite $A$ stage after which the error bound for later pairings times the norm of the finite combination is below another quarter. On still unmatched vectors approximate by $b$. The errors on these vectors are orthogonal. The rest of the tolerance covers finite arithmetic. No search for the last $A$ vector is involved.

Finally, to answer column $j$ to precision $2^{-k}$ inspect equation stages through $j+k+1$. If $N$ has appeared use the deterministic construction for that $N$. Otherwise approximate $Y^0$ within $2^{-k-2}$. Any later switch respects this answer by the protected-column bound. All queries therefore name one projection. This postprocessing uses the original input.

For a fixed trivial constant the only types are nonzero $Y_0,Y_1$. Choose one allowed type and make it the whole space. Conversely set each banned part to zero and detect a nonzero part in any answer.
\end{proof}

For fixed nontrivial $P$ choose $B$ infinite. If both sides are infinite, existence means both sides have an allowed corner or $G$ is allowed. For finite $A$ it means $B$ has an allowed corner and either $A$ has one or $G$ is allowed. The constructions above realize these alternatives. Thus unsatisfiability is enumerable, and solvability is co-enumerable complete for enumerations or under a total-stream promise, by adding $0=1$ upon halting. The same conclusion follows for the trivial cases and the fixed line tests below.

\subsection{When the answer must be a line}\label{orig:degrees:10}
\begin{theorem}
For fixed nontrivial computable $P$, and uniformly for input $0<P<1$, line choice has ordinary degree $\pSevenNCh_2$. For fixed trivial $P$ it is computable. For arbitrary input $P$, including zero, the ordinary degree is $\pSevenNlpo$, deciding whether a binary sequence ever contains a one.
\end{theorem}
\begin{proof}
For nontrivial $P$ find a unit vector on each side by positive search. There are three possible line types, pure on either side or mixed. Each has a fixed support for given dimensions. A pure $A$ line needs $A_1$, also $A_0$ if $\dim A\ge2$, and $B_0$ if $B\ne0$. A pure $B$ line needs $B_1$, also $B_0$ if $\dim B\ge2$, and $A_0$ if $A\ne0$. A mixed line uses a generic plane on its component directions and the zero action on the remainders (that is, type $A_0$ or $B_0$ when the respective remainder is nonzero). Thus exclusion of a pure candidate on a known nonzero side is semidecidable by Gram determinants for the dimension lower bounds.

Send only the first excluded pure side to $\pSevenNCh_2$. If both are excluded at stage $N$, a mixed line must be permitted. Tilt the chosen pure line toward the other direction with both coefficients nonzero and projection norm change below $2^{-N-3}$. The same finite look-ahead as in Theorem~\ref{degrees:parallel} computes a name. For the converse, even in the input-constant version the
preprocessor supplies a single known nontrivial computable
projection, for example the projection onto the even basis
vectors. Its two sides are available to the decoder independently
of the choice instance. Require $(Y\wedge A)\vee(Y\wedge B)=Y$ and kill a banned intersection. A nonzero component detected by projection products gives an allowed side without the input. With a fixed trivial constant every line has the same support.

For arbitrary $P$ first find a nonzero side $B$ and a pure line there. Ask $\pSevenNlpo$ whether this candidate is ever excluded. If not, return it. Otherwise $A\ne0$, since for $A=0$ all lines would have been excluded. Start with a pure $A$ line and switch to a nearby mixed line if this candidate too is excluded. The switch uses the stage of observed exclusion in this second search, and needs no further choice.

For the converse impose $P\le Y$. If the first one occurs at $k$, put $P=[e_k]$, and otherwise put $P=0$. Each column is computable from a finite prefix. From any answer find $m$ with $P_Ye_m\ne0$. If a one occurs then necessarily $m=k$. Inspect the original sequence through $m$ to decide. This last step uses ordinary reducibility.
\end{proof}

\subsection{Strong reductions with one fixed constant}\label{degrees:strong}\label{orig:degrees:11}
Fix a computable nontrivial constant and label the infinite side $B$. Dimensions are fixed data throughout this section.

\begin{proposition}
The least $n$ for which unrestricted solution choice reduces strongly to $\pSevenNCh_n$ is five if both sides are infinite and six otherwise. For lines the least $n$ is three.
\end{proposition}
\begin{proof}
There are four minimal Boolean supports, one corner on each side. If both sides are infinite add $G$ alone. Otherwise add $G$ with either one of the $B$ corners. The dimension argument shows every realizable support contains one listed support. Each has a computable representative by pairing bases at angle $\pi/4$ and using the designated bit on any remainder. For lines take the three types above. Exclude representatives as soon as a failed equation is seen. The surviving index alone suffices.

Conversely each listed minimal support is forced by banning every other type. The line examples use $Y\le A$, $Y\le B$, or both intersections zero, respectively. These instances have pairwise disjoint answer sets within each problem. The sets of possible returned indices of a strong finite-choice reduction must also be disjoint since the same index name must give the same output. This proves minimality, without claiming equivalence to the bounding finite choice.
\end{proof}

An explicit description of the strong degree explains why the ordinary upper procedure needs the input. Give
$V=\{0\}\cup\{2^{-m}:m\ge1\}$ its real Cauchy representation. Enumerate bans of the five types with a realizable support remaining. Request $(a,b,t)\in\{0,1\}^2\times V$ satisfying one of
\begin{itemize}
\item $t=0$ and $A_a,B_b$ are allowed,
\item $t>0$ and $G$ is allowed, with $B_b$ also allowed if $A$ is finite.
\end{itemize}
For lines enumerate bans of the three line types and request $(a,t)$ selecting the pure side $a$ at zero or the mixed type at a positive value.

\begin{proposition}
Each of these two elementary problems is strongly equivalent to the corresponding fixed-constant solution problem.
\end{proposition}
\begin{proof}
Translate equation failures to bans. From an answer at zero take the Boolean representative. At $2^{-m}$ use the fixed-dimension pairing of Theorem~\ref{degrees:parallel} to realize the generic alternative within $2^{-m-3}$ on the first $m+1$ adapted basis vectors. Pair protected directions with distinct unprotected partners, or all finite $A$ directions with fresh $B$ vectors. For lines tilt the pure representative. For adapted column $j$ and precision $2^{-k}$ identify only the first $j+k+2$ isolated values, each effectively separated from its complement in $V$. For all other values approximate the zero representative within $2^{-k-2}$. Convert to standard columns by finite approximation and contraction. This never decides equality to zero.

Conversely impose bans by equations as above. From a solution find $a,b$ with $P_{Y_a}P_A$ and $P_{Y_b}P_B$ nonzero. If $\dim A=d<\infty$, require the second product to have rank greater than $d$, witnessed by a positive Gram determinant on $d+1$ basis images. At least one product on the $B$ side has infinite rank since their sum is $P_B$. The generic contribution has rank at most $d$, so this choice certifies an allowed $B_b$. Search for a nonzero commutator of $P_A$ and $P_Y$. At first success stage $m\ge1$ set $t=2^{-m}$, and otherwise take zero. This gives a Cauchy name by bounded simulation, even though the success time may depend on the projection name. In the commuting case both detected products are actual corners. In the other case $G$ occurs. For lines ban pure sides by zero intersections and ban mixing by the join equation of the preceding section. Select a nonzero component and use detection of both components as the positive event. Neither decoder needs the bans.
\end{proof}

The parallel product in Theorem~\ref{degrees:parallel} keeps two separate lists of forbidden bits. The finite support counts above concern a single strong postprocessor and do not identify this product with choice from four arbitrary alternatives.

\paragraph{Verification scope.}
Formal verification of the main theorems and of this paper as a whole is incomplete.
\section{The structure of the finite-table solution space}\label{sec:spectra}
We refine Section~\ref{sec:finite} by requiring uniform extraction of a branch from any named strong embedding, with the option of demanding irreducibility or scalar commutant. The complete construction and exact-zero admission tests are necessary, rather than density of arbitrary algebraic unitaries.
\subsection{From existence to a space of witnesses}\label{orig:spectra:1}
A finite operation table leaves no uncertainty about its own lattice operations. It can nevertheless take more than hyperarithmetic information to exhibit closed subspaces realizing those operations. We study this distinction for the embedding problem raised by Harding and Wang \cite[Problem 7]{HWcurrent}. Our input includes \emph{all} entries of the two binary operations, the complement and the bounds. The output gives actual images, without identifying unitarily conjugate answers.

Let $H$ be the standard infinite-dimensional separable Hilbert space over $\pSevenOfield=\R$ or $\C$, with numbered basis $(e_j)_{j\ge0}$. Write $\Lh(H)$ for the closed subspaces with intersection, closed linear span and orthogonal complementation. An embedding of an orthomodular lattice (OML) preserves both bounds, both binary operations and complement, and is injective. We identify spaces with orthogonal projections. Irreducibility means absence of a nontrivial common reducing subspace. A scalar commutant means that every bounded $\pSevenOfield$-linear operator commuting with the images is scalar. This implies irreducibility. Over $\R$ the converse need not hold.

A strong name of $P$ returns on $j,k$ a finite rational vector within norm error at most $2^{-k}$ of $Pe_j$, using Gaussian rationals in the complex case. A name of a finite tuple starts with its length, equal here to the table size, followed by the interleaved names in table order. We always name all images. This representation induces the strong operator topology. Finite sums and products of named contractions act computably on named vectors by finite approximation with the known bounds. Adjoints of the projection variables are the variables themselves. Throughout, a polynomial is a noncommutative rational $*$-polynomial evaluated as an operator. It need not be a lattice term.

A tree $T\subseteq\N^{<\N}$ contains the root and is closed under prefixes. Write $[T]$ for its branches and $[s]$ for the cylinder of a finite word. A nonempty subtree is pruned if every node has a child. Two sets of names are Medvedev equivalent if each admits a computable transformation of every member into a member of the other. Branches are their own names. We allow empty sets, which are equivalent only to each other.

\begin{theorem}\label{spectra:degree}
From an index of a computable tree $T$ one can construct a finite simple nonmodular OML $L$ of height four, with a state of weight $1/4$ at every atom and with exactly four members in every maximal orthogonal family of atoms. Each of the following sets of names is Medvedev equivalent to $[T]$, uniformly in the index, over either field:
\begin{enumerate}
\item embeddings of $L$ into $\Lh(H)$,
\item irreducible such embeddings,
\item such embeddings with scalar commutant.
\end{enumerate}
Conversely, given any finite OML, for each of the three tasks separately one can compute a tree whose branch set is Medvedev equivalent to its answer set.
\end{theorem}

A state here is normalized and additive on orthogonal pairs. The converse need not give the same degree for the three tasks on a given table. For example a nontrivial finite Boolean algebra embeds on $H$ but a commuting family of projections there cannot be irreducible.

\begin{theorem}\label{spectra:distribution}
For the constructed table there are uniformly specified polynomials $q_s$ such that in every embedding their values are projections with
\[
 q_\varnothing\ne0,\qquad q_s=\sum_{a\in\N}^{\rm SOT} q_{s\pSevenOcat a},
 \qquad q_s=0\quad(s\notin T),
\]
where siblings are orthogonal. The sets $S=\{s:q_s\ne0\}$ obtained are exactly the nonempty pruned subtrees of $T$. One can enumerate $S$ from an embedding and compute a realizing embedding from an enumeration of $S$.

Fix $e=e_0$ and require $q_\varnothing e=e$. The arrays $(\|q_s e\|^2)_s$ obtained are exactly the cylinder probabilities of Borel probability measures on $[T]$. Conversions are computable in both directions using uniform real names of cylinder values. In realizing a measure one can arrange $S=\{s:\|q_se\|^2>0\}$. All the realizations can have scalar commutant.
\end{theorem}

In particular these are equivalences relative to any oracle. A procedure producing an embedding from a measure name need not give identical embeddings on different names of the same measure. Section~\ref{spectra:uniform} treats uniform choice from a natural number index. Section~\ref{spectra:universal} gives a single universal table and distinguishes an effective index problem from a boldface analytic-complete subset of a Polish space of embeddings.

\subsubsection{What must be made effective}
The finite constructions of \cite{D25137874,D25139717,norm:four} concern existence. In particular \cite[Theorem 1.1]{norm:four} already gives lightface analytic completeness with the restrictions in Theorem~\ref{spectra:degree}. Its reduction does not by itself classify the information in individual solutions. A fixed-word argument in \cite[Section 8]{spectra:norm} preserves a strict lower bound in a neighborhood. Here we have countably many exact zeros to preserve. We prove cancellation before taking limits, then verify that the density argument survives restriction to a countable family of explicitly testable configurations. We include the irreducible extension argument, including the real case and the effective openness tests.

We use the name convention and the closed witness idea of \cite{spectra:choice}, where arbitrary countable tables are supplied by infinite names. The present tables are finite. For comparison, Medvedev degrees of finite-type constraints in symbolic dynamics are studied in \cite{spectra:bar}. Our witnesses range over a noncompact space and the trees can be infinitely branching. Effective Baire methods are standard \cite[Fact 1.4]{degrees:category}. The issue here is the presentation of the particular complete spaces and the density of the required conditions in them. For computability of measures see \cite{spectra:hr}. We specify the probability representation directly. In particular we do not infer a result for a countable alphabet from the finite-alphabet statement of \cite[Corollary 4.2.1]{spectra:hr}.

\subsection{A clock which sees the next hit}\label{spectra:machine}\label{orig:spectra:2}
\subsubsection{Successful finite paths}
In this section $T_0$ in operator formulas denotes a shift, unrelated to the indexed trees in the last section. Use the counter machine implementation of \cite[Proposition 2.1]{D25139717}, following \cite{D25138969}, with the following precise conventions. On integer input $n$, use a program enumerating excluded cylinders. A decider for $T$ gives such a program by enumerating missing words. Let $\widehat T_n$ retain a word of length $k$ if no prefix was excluded in the first $k$ steps. This is a tree uniformly decidable for every program index, with the same infinite paths as the original negative description. A finite retained word need not belong to $T$.

There is a single start edge at time zero with no return. Negative times are idle. The counters initially read $(n,0,\ldots,0)$. At each digit the only choices are to increment the tentative value or to commit it. After commitment, append the digit, test the new prefix in $\widehat T_n$, and on success pass exactly once through a distinguished hit edge, then prepare the next digit. Rejection never leads to another hit. Use deterministic subroutines: in a zero test the zero-guarded branch and the branch beginning with a decrement are mutually exclusive on valid counters. A nonzero test preserving the register restores the decremented unit. In particular the two-stack simulation by base expansion with nonzero digits, using repeated transfers for multiplication and division with remainder, introduces no choices. All finite tests terminate. Insert neutral control steps to separate successive hits.

For a retained word $s$ there is a unique successful edge string $p_s$ from start through the hit for its last digit, with $p_\varnothing$ just start. It is computed by prescribing the exact number of increments for each digit. Starting after this string, any valid continuation through the \emph{first} next hit is precisely the extra part of one $p_{s\pSevenOcat a}$. An infinite string of increments has no such hit. This uniqueness concerns successful finite strings, not all computations.

\subsubsection{The operator equations}
On a nonzero complex space $K$ use commuting unitaries $S,T_0$, put $U=ST_0$, and use a projection $E$, two orthogonal partitions of identity $(A_f),(B_f)$ indexed by edges (zeros allowed), and self-adjoint contractions $C_j,D$. Write $[X,Y]=XY-YX$. With $\delta(f,j)$ the change in counter $j$, impose
\begin{align*}
 [S,B_f]=[T_0,A_f]=[A_f,B_g]&=0,\\
 [E,U]=[E,A_f]=[E,B_f]=(A_f-B_f)E&=0,\\
 [C_j,T_0]=[C_j,B_f]=[C_j,E]=[D,E]&=0,\\
 U^*A_gUA_fE&=0 &&\text{for nonconsecutive }f,g,\\
 (C_j-I)A_fE&=0 &&\text{for a zero guard on }j,\\
 U^*C_jUA_fE&=2^{-\delta(f,j)}C_jA_fE .
\end{align*}
Nonconsecutive means that the terminal and initial vertices do not agree. With $P_0=A_{\pSevenOstart}E$, require
\[
 J^*J=I,\quad P_0J=J,\quad C_1P_0=2^{-n}P_0,\quad C_jP_0=P_0\ (j>1).
\]
Here $J$ is the isometry specified below by two unitaries and an involution. The only change to the clock of \cite[Section 2]{D25139717} is
\begin{equation}\label{spectra:clock}
 2DE=(A_{\pSevenOhit}+U^*DU(I-A_{\pSevenOhit}))E,\qquad \ker D=0 .
\end{equation}
The reset at a hit will make the positive model algebraic column by column.

\begin{lemma}\label{spectra:branch}
Put $A_f(k)=U^{-k}A_fU^k$ and for an edge string $p=(f_0,\ldots,f_l)$ put
\[
 Q(p)=E\prod_{k=0}^l A_{f_k}(k).
\]
Then $Q_s=Q(p_s)$, taken to be zero on rejection, satisfies $Q_\varnothing\ne0$, $Q_s=\sum_n Q_{s\pSevenOcat n}$ (orthogonal strong sum), and $Q_s=0$ off $T$. Thus the nonzero nodes form a nonempty pruned subtree. This is only the necessary direction. Realization of prescribed supports on the standard space will use direct sums and Proposition~\ref{spectra:extend} in Section~\ref{orig:spectra:7}.
\end{lemma}
\begin{proof}
On $EK$ the translated partitions agree with the corresponding $B_f(k)$ since $U$ commutes with $E$. Translations of $A$ use only $S$ and translations of $B$ only $T_0$. The cross relations thus give commutation at all times on $EK$, and the $B$ description gives commutation with $C_j$ there. All translated projections reduce $E$. The leading $E$ therefore makes the products projections on $K$. They decrease on extension and incompatible strings have orthogonal projections. The root is nonzero by the equations for $J$.

If $0\ne w\in Q(p)K$ for a string starting at start, then $U^kw\in A_{f_k}EK$. Adjacency follows from the zero products. From the prescribed initial eigenvalues, induction using the update equation gives $C_jU^kw=2^{-c_j(k)}U^kw$ with $c_j(k)$ the integer counter before step $k$, also giving the value after the last step. Guards force zero and contractivity rules out negative counters. Thus every such string is a valid computation.

Let $w\in Q_sK$ be perpendicular to every child range and write $l$ for the last time of $p_s$, assuming $s$ retained. For $q>l$ insert all the intervening finite partitions up through time $q$. Each nonzero extension product ending at a hit would pass through a first later hit, hence through one child by uniqueness. It annihilates $w$. Consequently $A_{\pSevenOhit}U^qw=0$ for every $q>l$. Equation~\eqref{spectra:clock} now gives
\[
 DU^{l+1}w=2^{-r}U^{-r}DU^{l+1+r}w\qquad(r\ge1).
\]
The right side tends to zero, so injectivity forces $w=0$. This proves equality with the closed orthogonal sum, including the trivial rejected case. Every nonzero node therefore extends infinitely through nonzero children. Only now may we conclude that it lies in the original $T$, since every delayed rejection is eventually seen.
\end{proof}

\subsubsection{A model for a single branch}
Given $\alpha\in[T]$, use its run on $\ell^2(\pSevenOZ^2)$. Shift the two coordinates forward separately by $S,T_0$. Read $A_f,B_f$ on the respective time coordinates and take $E$ on the diagonal. Use $2^{-c_j(t)}$ on the first coordinate for $C_j$, with the initial counters also in the idle past. If $r(t)$ is the distance to the first hit at or after $t$, set $d(t)=2^{-r(t)-1}$ on this coordinate for $D$. The search always terminates. At a hit $2d(t)=1$, and otherwise $2d(t)=d(t+1)$. This verifies \eqref{spectra:clock}, with $0<d(t)<1$. The remaining equations on the diagonal are the run itself.

Amplify countably. The start basis is now a decidable infinite set with infinite complement. Map the entire basis bijectively onto that subset by enumeration. Partition the domain into two computable infinite pieces and extend the restriction on each to a permutation by matching the two infinite remainders in order. For the corresponding unitaries $U_1,U_2$ and the sign $R$ positive on the first piece use
\[
 J=\tfrac12\big(U_1(I+R)+U_2(I-R)\big).
\]
This gives the required isometry. In this model $Q_s=P_0$ on prefixes of $\alpha$ and $Q_s=0$ elsewhere, since every start copy has the same future.

Represent each projection by $(I-u)/2$ for a unitary involution $u$, and each self-adjoint contraction by the real part of a unitary, using $V$ for $D$. In the preferred model take $C+i\sqrt{I-C^2}$ for each such contraction $C$. Clearing denominators gives finite signed sums of unitary words required to vanish, together with $\ker(V+V^*)=0$. The unknowns are $S,T_0$, the signs for $E,A_f,B_f$, the unitaries for $C_j,D$, and $U_1,U_2,R$. In particular $J$ is a sum, not an extra unitary. The positive model uses weighted permutations with effective finite algebraic columns and adjoint columns relative to $\alpha$.

\subsection{Passing through the height-four construction}\label{spectra:table}\label{orig:spectra:3}
We describe precisely the input and output of the earlier construction used here. We invoke its finite incidence and closed-sum theorems, without inferring any effective selection from their existence conclusions.

\subsubsection{Axes, sectors and the table}
Use the exchanges, row tests and one-relation finiteness argument of \cite[Section 3 and Lemma 3.1]{D25139717} for the signed sums. From Section 4 there we need the private relay device only. We do not import the sixteen-colour table. Use sufficiently many axes and reserve fresh ones for moves. On axes $i,j$ the exchange $S_{ij}(T)$ sends $(u,v)$ to $(T^*v,Tu)$ and is identity elsewhere. Reference exchanges have $T=I$. Give every unitary in the preceding list a designated pair $(1,j)$. Reversal takes adjoints and
\[
 S_{bc}(W)S_{ab}(T)S_{bc}(W)=S_{ac}(WT)
\]
on distinct axes. Reference moves via unused axes therefore link repeated uses of a letter, including the designated pair, to its defining triangles. Only finitely many extra moves are needed.

For orientation, padding a doubled signed sum by cancelling pairs gives length $r$ a power of two. Orthogonality of the constant row to the row $(U_i x)_i$ tests the sum, signs included in the $U_i$. The latter row has projection blocks $U_iU_j^*/r$. The negative exchange graphs for $U_iU_1^*$ impose containment in the row, and the partition by binary character translates forces equality since the full candidate rows already decompose the support. The construction separates local relations into sectors, identifies copies by exchanges and uses separate relays for the two graphs $(x,x)$ and $(x,-V^2x)$. Their intersection vanishes precisely when $\ker(V+V^*)=0$. At each preferred clock entry the two lines are distinct and nonorthogonal by $0<d(t)<1$. The restriction to a single relation and finite-support reduction for two incident relations are those of \cite[Lemma 3.1]{D25139717}. Additional moves are reference triangles of the same kind.

\paragraph{From local axes to central points.}
The axes $K_i$ live inside a sector. In particular their sign changes $F_{K_i}=I-2P_{K_i}$ are hidden letters, distinct from the central $F_i$. Extend local operations trivially outside their sectors, using the complementary sector reflection to localize the constraints. Copies communicate through a hub and private intermediate exchanges. In the coordinates of \cite[Section 3]{norm:four} the sector sum occupies type $u=2$ over $J_a$ in factor zero, with sign coordinate $t$ and auxiliary bits $d$ as spectators. Reserve two axes there for the distinguished graphs $R_*,Z_*$. The rest of this sum is region $a$, types zero and one over $J_a$ form region $s$, and all types over $J_b$ form region $b$ for $b=0,1,2$. Thus the test letters are
\[
 P=F_{R_*}\prod_{b=a,s,0,1,2}F_{P_b},\qquad
 Q=F_{Z_*}\prod_{b=a,s,0,1,2}F_{Q_b}.
\]
Each graph is required orthogonal to its own auxiliary spaces. In the preferred model these are the first line and the rotated line of bit $d_b$, respectively, on region $b$.

The six points are $A_\pm,B_\pm,C_\pm$. Write $H_0=A_+\oplus A_-$ and $H_1=B_+\oplus B_-=C_+\oplus C_-$. The first two sign decompositions pair $A_s$ with $B_s$ and $C_s$, respectively. The third has negative space $H_0$. The relay transports the three reflections by the same ordered product $W_k\cdots W_1$, using separate equations for successive conjugations. It is the source-pair construction of \cite[Section 3]{norm:four} that ties this central geometry to each primitive orthogonality constraint. No individual machine axis is identified with a central point.

Use now \cite[Sections 2--10]{norm:four}. Its six central points give two four-outcome decompositions sharing two points. Source pairs, relays and separate transport impose the primitive relations and the two test reflections $P,Q$. Every hidden occurrence gets its own twelve positions, reversed for an inverse. Even a square has two distinct occurrence names. Equality trees and squares enforce common involutory products. The five-ring disks of \cite[Sections 5--7]{D25137874} in the form of \cite[Section 6]{D25139717} enforce the ordered boundary products. A triple contributes four outcomes of the prescribed parity. The paired regions declare orthogonality across complementary halves and between partners within a half. With $D^\circ$ the common neighbors of $D$, enumerate the sets $D=D^{\circ\circ}$ and use intersection, double polar of union and polar as the operations.

As in \cite[Section 10]{norm:four}, check the OML laws, height, singleton atoms, quarter state, maximal orthogonal sets, decompositions, half identifications and the four empty cross intersections of the test root halves. State values can be checked on the quarter grid by orthogonal atomic decompositions. On failure use the fixed negative table there, obtained from two disks imposing opposite products on the same ordered boundary. It has the same height and state restrictions. Call the table before the final horizontal sum $M$, and put
$L=M\boxplus\mathcal B_4$, identifying just the bounds with those of the Boolean algebra on four atoms. This algorithm uses no infinite run. In particular it terminates for every program index. For a branch the preferred model meets the hypotheses of \cite[Proposition 8.2 and Sections 9--10]{norm:four}, so the checks succeed. The final sum is simple and nonmodular with the stated restrictions by \cite[Lemma 10.1]{norm:four}.

Conversely an embedding of a passing table gives consistent reflections by taking identity minus twice each negative half. The ordered disk implication and sector identifications recover the signed sums on a nonzero axis. The two test roots exclude common test eigenvectors: their private intervening products cancel, and on a common sign space the commuting auxiliary signs could be diagonalized, contradicting the empty root intersections. The separate padding contains the two distinguished graphs in the corresponding negative spaces. These are the reverse steps of \cite[Sections 3, 4 and 10]{norm:four}. They apply to arbitrary embeddings and require no preferred coordinates in the target.

\subsubsection{Operator readout}
Following the substitution in \cite[Section 8]{spectra:norm}, move the chosen copy of each local symbol into a single hub sector by conjugating with the reference sector exchange. Replace every hidden letter, including the sector exchanges, by the twelve-position product of a chosen occurrence, reversing for an inverse. For each position take $I-2p$ with $p$ its negative half in one incident ordinary triple. This is a table image. Choose occurrences and triples in a fixed finite order. With the axis sign $F_{K_1}$ set $\Pi=(I-F_{K_1})/2$. In the hub coordinates
\[
 \Pi S_{1j}(I)S_{1j}(U_i)\Pi=U_i\oplus0
\]
on the first axis and its complement. The left reference factor fixes the order. Use $\Pi$ as the unit throughout the corner, including empty words, so a positive half there is $(\Pi+R')/2$ for the compressed reflection $R'$. Substituting in $Q_s$ gives the required rational polynomials $q_s$. Adjoints reverse products of self-adjoint projection variables. Set all polynomials to zero in the fallback case, which has no embedding. Lemma~\ref{spectra:branch} applies in every embedding, also over $\R$ by complexification since all coefficients are real.

\subsubsection{Why exact zeros survive}
Before a full embedding has been obtained, interpret a negative half as the orthogonal sum of the two negative outcomes in the chosen triple. For an element known to be that half we use this expression in the polynomial throughout the approximation. It agrees with the named image once the table has been realized.

\begin{lemma}[Cancellation on a computational segment]\label{spectra:cancel}
In a finite layer of \cite[Section 5]{norm:four}, with the local masks of its Section 4.3, the product along each twelve-position occurrence used in the computational readout equals the unmasked product.
\end{lemma}
\begin{proof}
A mask assigns bits to variables with even parity at each triple. A reflection on the finite label index multiplies the marked variables. Factors whose supports meet commute, and a factor commutes with the base values on the triples it touches. The computational segments for axes, local letters and sector exchanges are disjoint from the auxiliary scalar segments marked by the two special masks. The latter also act at test roots. We make no cancellation assertion for those segments.

Read first in the positive direction. In each label the base letter is at the first position and the other eleven base entries are identities. At the first position only its own marking factors need commute with the base letter to put that letter first. No global commutation with arbitrary label mixing is needed. Each ordinary factor marks zero or two positions here: it is internal to a disk or pairs two positions of one segment across all its occurrences. Count repeated factors separately.

Choose a disk carrying this segment. It occurs there only once. The marked edges for a pair have two exterior legs there and even degree internally, hence contain a path joining these legs. If the four ends of two pairs alternate, the paths extended to the boundary intersect by planarity. A shared vertex or edge puts both supports at a common triple, so the factors commute. Shared positions already give commutation. Order the factors at each position in any fixed way. Each letter in the remaining word occurs twice and interleaving pairs commute. Choose a letter of shortest gap. Every intervening letter has its mate outside the gap, hence commutes with the chosen one. Move the copies together, cancel and induct. Reversal gives the inverse statement.
\end{proof}

For a fixed branch $\alpha$ all decoded letters therefore have their initial values up to the same conjugation within each label on factor zero, identity multiplicities and index permutations. This holds simultaneously for every computational segment. Consequently throughout these layers and their repetitions,
\begin{equation}\label{spectra:zeros}
 q_s=q_\varnothing\quad(s\preceq\alpha),\qquad
 q_s=0\quad(s\npreceq\alpha).
\end{equation}
Products on bounded sets are strongly continuous and the basic variables are self-adjoint. Thus \eqref{spectra:zeros} holds on the entire strong closure. Nonvanishing of the root at an embedding follows separately from the start isometry. A strict open lower test alone would not have preserved the zeros.

\subsection{A countable family of layers}\label{orig:spectra:4}
Fix one branch $\alpha$. Our task is to compute an embedding of $M$ relative to this branch, preserving \eqref{spectra:zeros}. There are two obstacles. Equality of two computable operators is generally undecidable, and restricting a dense construction to a countable family may destroy the perturbations that made it dense. We address these separately. We retain the notation for the finite diagrams of \cite[Sections 3--8]{norm:four}. A layer is a finite direct sum of settings of the base data, with extra reflections on the finite label space multiplying variables on specified paths (masks). The physical space in each summand is infinite.

\subsubsection{Exact columns}
Use matrices whose columns and adjoint columns are given by terminating finite lists of algebraic entries with their basis indices. This property passes to sums, products, adjoints, finite tensor products and effective permutations with effective inverses. There need be no common bound on the supports. In the branch model the search for the next hit from a given time terminates. Thus the shifts in both directions and the diagonal entries are available. This does not require bounded inverses of the counter or clock contractions. Axis exchanges, row projections with blocks $U_iU_j^*/r$ for a row of length $r$, and sector exchanges preserve the property. Use computably split infinite sets with bijections given by enumeration.

In the central four-dimensional blocks the first plane has fixed coordinates and the second can vary. For each variable angle, including the auxiliary test angle, reserve two infinite sequences of unused positions and take rational $u=\tan(\theta/2)$ tending respectively to zero and one in $(0,1)$. Elsewhere take $\theta=\pi/4$, also the constant choice on type one. The sine and cosine are $2u/(1+u^2)$ and $(1-u^2)/(1+u^2)$. Pair the planes effectively. The central matrices in any one block require at most one variable.

More precisely the central angle $\theta$ varies only on type two. Type one uses $\pi/4$ and type zero keeps its prescribed planes. The auxiliary angle $\phi_j$ depends only on $j$, so in particular agrees on types zero and one and is independent of $d$. Use disjoint computable reserves for the variable choices within $J_0$, leaving the other free choices at $\pi/4$. For instance on each reserve use half-angle parameters $1/(n+3)$ and $1-1/(n+3)$ on alternate indices. Either endpoint remains approachable after any finite exclusion.

For each final exchange $\psi_l$ of \cite[Section 3.1]{norm:four}, suppress the spectator factors $t,d_{c(l)}$. For each target projection $P$ orthonormalize $Pe_j$ in order, discarding zero residuals by exact algebraic arithmetic. Both targets have infinite rank. The expansion of $Pe_j$ uses only vectors obtained through stage $j$. Thus matching the two bases gives finite columns also in the reverse direction. The targets are orthogonal and the identity on their common complement contributes $I-P_1-P_2$. Restore the spectator identities. This implements the prescribed exchange without losing the required commutations.

\subsubsection{Choosing interiors uniformly}
The finite group disk construction \cite[Lemma 5.2 and Section 6]{D25137874}, in the form used in \cite[Section 6.2]{D25139717}, must give identical interiors whenever the needed boundary values agree. For a single hidden relation we can bound the group order effectively. Indeed the local list of \cite[Section 3]{D25139717} and \cite[Sections 3--4]{norm:four} uses commuting signs, the permutation of three identified axes for a triangle, signed permutations on two components, or two orthogonal range signs normalized by an exchange. The character conjugations exchange the two signs. The central relation for $S$ uses a finite dihedral factor and commuting signs. Sector signs either commute or are interchanged in the same description. Thus for $d$ equal to 100 plus the total number of local symbols, axes, sectors and letter occurrences, $(2^d d!)^d$ suffices, allowing a signed permutation group per component and the additional diagonal signs. This bound concerns one relation only.

Correct the first letter for the boundary sign when necessary, doubling the bound for a central minus identity. Enumerate all group tables up to this bound and marked assignments satisfying the ordered product and square equations, allowing identity letters. In their product take the subgroup generated by the tuples of corresponding letters. Projection to a suitable component realizes any actual assignment. Choose representative words by breadth first search. The disk recipe with this one finite group uses finite permutations, translations and diagonal entries evaluated on those words, with inverse prefix products on the return paths. It therefore works under each projection and fixes the same auxiliary dimensions and formulas once and for all. Here it is important to use the matrix argument in \cite[Section 6.2]{D25139717}. The solvability hypothesis in the group formulation of \cite[Lemma 5.2]{D25137874} is not imposed on the product group. Indeed for corrected legs $s_j$ with prefixes $p_j=s_1\cdots s_j$, let $W_j$ translate a pair of group indices on the left by $(p_j,p_j^{-1})$, and let $\sigma$ swap them. On constant diagonal copies put
\[
 a_{j+1}=\sigma W_j,\quad b_j=s_ja_j,\quad
 c_j=s_jW_{j-1}^{-1}W_j,\quad C_j=p_jW_j.
\]
Then $a_j a_{j+1}$ translates by $(s_j,p_{j-1}s_jp_{j-1}^{-1})$, so the first two triples $(s_j,a_j,b_j)$ and $(b_j,a_{j+1},c_j)$ consist of commuting involutions of product identity. For $T$ diagonal with entry $r$ at $(r,s)$ in the chosen representation, $C_j=T W_jT^{-1}$. Hence $d_0=T\sigma T^{-1}$ inverts $C_j$ and $d_j=d_0 C_j$ gives $d_{j-1}d_j=c_j$. The prefix at the last position is identity, closing the cycle. This calculation uses only finite group operations. The algorithm never asks which group the actual operators generate. Use the fixed swap action on two binary signs for transport, and the cumulative products of \cite[Section 4.1]{norm:four} on legs, equalities and squares.

For the side disks use the normalization of \cite[Sections 4.1--4.2]{norm:four}. Write $x=yz=YZ$ with side words $yGY^{-1}$ and $zZ^{-1}G^{-1}$. Here $Y$ is the first scalar list and $Z$ the second followed by the test letter. Put all twelve private positions of $G$ equal to identity in the preferred solution. Read cumulative values from the cut just after $y$ and just before $z$ on the respective disks. On the common segment they are identity, including both endpoints. This choice matters when only that segment is visible.

\subsubsection{Terminal coordinates}
Allow any algebraic unitary $h$ supported on finitely many coordinates of factor zero. In the relay of length $k$ take $g_0,\ldots,g_{k-3}=I$. For each remaining $g_r$ allow an arbitrary algebraic unitary on a finite union of exceptional four-blocks. On all other blocks use one common unitary matrix of rational functions of $u$ with complex algebraic coefficients and no poles on $(0,1)$. These requirements are decidable by real closed field elimination. This class is closed under adjoint and composition by taking the union of exceptions. It includes finite block exchanges and simultaneous signed permutations in an eigenbasis of the central reflections $F_i$ by the half-angle formulas. To diagonalize $F_3$ with another $F_j$, choose the latter's eigenbasis separately in the two planes $H_0,H_1$.

Compare signed conjugates $g_rF_i g_r^*$ directly on common exceptional blocks and by rational identities elsewhere. Infinitely many distinct parameters remain, so this is exact. For $r\ge2$ the transported exchange is
\[
 W_r=(g_{r-1}g_r^*\otimes g_rg_{r-1}^*)\,\mathrm{swap}_{r-1,r}.
\]
Cancel the common swap and compare on exceptional and regular blocks in every combination. Two regular axes have independent parameters, and a polynomial vanishing on the product of two infinite sets vanishes identically. The first exchange involving $h$ will be handled separately.

\subsubsection{A finite admission test}
Enumerate finite lists of settings and algebraic label reflections. Use only the internal paths and the pairs of positions repeated across all occurrences in \cite[Section 4.3]{norm:four}, with its window, distance and short root path restrictions, including the thirteen positions in the contracted diagram. These are finite graph tests. More explicitly, one may generate the permitted paths by the finite disk searches of the cited construction, retaining the specified short patterns at the roots and checking parity at every triple. The distance for preserving old factors is measured on ordinary supports, without treating a special mask as a shortcut between its ends. Allow just the two specified special masks. Check self-adjointness, squares and the required mutual commutations exactly. For a special factor require identical $h$ and both bit lists on labels joined by any nonzero entry.

\paragraph{Which values are compared.}
Write $B_\rho(v)$ for the unmasked value at position $v$ in setting $\rho$ and $F$ for the finite label space. On an old layer the value is
\[
 R_o(v)=\operatorname{diag}_\rho B_\rho(v)
              \prod_{m:\,v\in m}(I\otimes U_m).
\]
Count factors with multiplicity. Ordinary masks mark an even number of positions per triple and leave the central points and root $x$'s alone. For the special mask $M_i$ select one scalar in $Z_i$, mark the corresponding position in every copy, join the two marks along the outer ring on equality, square and commutation disks, run to $q_z$ on its side and mark $z_i,x_i$ at the root. It misses the other test's sides and root. Intersecting factors commute, as do all special factors. In a group with common $h$ and both lists the test value is therefore
\[
 R_o(x_i)=\epsilon_i(h i h^*)^{(0)}\otimes U_i,\qquad i\in\{P,Q\},
\]
where $\epsilon_i$ multiplies both scalar lists for that test and $U_i$ multiplies its special factors (empty product $I$).

On added copy $\delta$ use $R_\delta$ with the changed base setting and only the retained old factors, before inserting the new transfers. Retain factors meeting the transfer support and those needed for the variables being transferred, including the whole corresponding special product when crossed. A crossing compares \emph{base} triples on either side, pin by pin. A retained old matrix instead requires agreement between the two labels it links in the changed setting, also after each common bit translation. These conditions are different. Transfer the signed reflection $sR_\delta(v)$ after deletions, whereas the requested original half is $(I+sR_o(v))/2$. The original layer loses no factor.

For every factor check every triple it touches on each pair of labels so joined. Repeat the checks after every common translation of the two lists $\lambda$ of bits. The following sufficient tests replace unrestricted operator comparisons. Apply the first applicable rule. In particular a one-letter equality or square for $W_k$ compares only that letter when needed, even though it also occurs in transport.
\begin{enumerate}
\item Compare the actual cumulative triple values on root and leg disks. Besides scalar signs these involve signed central conjugates and signed $hPh^*,hQh^*$ for the test reflections. For the latter complete the finite supports to entire test planes and compare there, requiring equal signs since a common nonzero reflection survives outside. In a single-letter equality or square ignore formal even powers and compare the individual letter for odd powers.
\item On a transport disk for $r\ge2$ require agreement of the whole boundary, namely $W_r$ and the two adjacent values of $a_{ir}=e_iI$ or of $b_{ir}=e_i(g_r F_i g_r^*)^{(r)}$, where $e_i$ here denotes a sign. Ignore $h$. A single-letter test requires just its own value.
\item On other hidden disks require equality of $h$ and of the scalar parameters and bits actually used by the boundary. Thus $W_1$ alone needs only $h$, and first transport also uses the relevant sign. A single letter uses only its own data, and a pure scalar needs no $h$. No variable terminal factor enters these hidden disks.
\end{enumerate}
By the common interior construction these checks imply the required agreement, even if they sometimes ask for more. The computational data are common to all labels. This gives an enumeration relative to $\alpha$ starting with an unmasked single label.

\subsection{Density with the admission test}\label{orig:spectra:5}
Repeat each admitted layer countably often and allow finite permutations of the physical indices (copy number, finite label). Let $Z_\alpha$ be the strong closure of the resulting tuples of basic reflections together with the six central point projections as explicit coordinates. Direct sums of finite layers are allowed by extending each old mask by identity on the other summand. Finite placements of copies extend to finite permutations. Thus one can work around any enumerated point by protecting finitely many indices, with fresh copies available.

For a finite neighborhood first truncate the inputs, pull their indices back through the permutation and protect the finitely many whole layers encountered. Allocate new labels in fresh copies. The resulting finite injection extends to a permutation by closing the finite chains on the union of its domain and range.

\begin{lemma}\label{spectra:dense}
The nonvanishing and direct closed-span tests of \cite[Sections 6--8]{norm:four} are dense in $Z_\alpha$ at each positive tolerance on a single basis vector.
\end{lemma}
\begin{proof}
We verify that the perturbations in the cited proof can be performed starting from \emph{each admitted layer}. This is stronger than density of algebraic unitaries in isolation. First truncate the input and the neighborhood tests to finite algebraic vectors with slack. Preserve the old layer on the original indices. On added copies retain precisely the needed old factors and set discarded ones to identity as in \cite[Section 5.1]{norm:four}. Deletion removes equality tests. Sign choices witnessing nonvanishing require only additional copies. We check the changes on retained factors and on new factors crossing between copies separately.

\paragraph{Invisible data.}
On the test arms the change is a common translation of bits invisible to the crossing. For a hidden disk choose a bit unused by the relation, for a square or equality one unused by its letter. If only one leg is visible use the opposite list. If only the $G$ segment is visible its value is identity. The count of available positions in \cite[Section 7]{norm:four} gives these choices. Thus the entire touched triples pass the crossing tests. On each old pair of labels the same translation was already tested.

\paragraph{The central relay.}
When the protected ball misses the hidden end change just $g_k$, keeping the signs if free. If only $W_k$ is visible multiply $g_{k-1},g_k$ on the right by the same $L$, leaving the exchange unchanged. For a visible terminal transport use $LF_iL^*=\sigma F_i$ as in \cite[Lemma 5.1]{norm:four}. Keep $e_i$ on the $a$ side and replace it by $\sigma e_i$ on the $b$ side. This fixes both visible ends and the exchange. For an isolated letter fix only that letter. If it is earlier than the terminal step, changing $g_k$ alone suffices. The radius-two separation for ordinary paths in that lemma applies to the union of the retained and crossing supports, so two conflicting terminal prescriptions cannot occur, nor can a changed sign then be seen at first transport. The required simultaneous permutations and their products are in our class.

On central legs the crossing side agrees exactly. On the other side each retained pair changes by a common sign at each affected position, including cumulative root and equality values. The $G$ segment stays identity. If both sides must be kept take $\sigma=1$. The approximate angle exchanges preserve both signs of $F_i$ and use finitely many exceptional blocks. When $e_j$ is reset the retained ordinary factors for arm $i$ do not see that value on arm $j$. Against a test mark the retained test factors, including the special ones, miss the variable terminal data.

\paragraph{Two exceptional roots.}
To keep $Q$ use $h'=hL$ with a finite algebraic exchange of planes matching the $Q$ signs. Make the same change for all labels with the same old $h$. Retained ordinary factors on the short $Q$ path see only its legs and root, unchanged after every common translation since $h'Q(h')^*=hQh^*$. They miss $W_1$. Keep the $Q$ list and standardize the $P$ list on added copies. Old special entries joined identical old $h$ and lists, hence still join identical new data. Within each such old group the replacement special product on the $P$ side is $pq\,\epsilon'_P\epsilon_Q U_Q$ in the sign notation of \cite[Section 7.3]{norm:four}. It mixes old labels only within that group on added copies. Do not merge groups that happen to acquire equal new data. The reverse prescription interchanges $P,Q$.

\paragraph{Finite reduction and transposition.}
For the one or two local relations in \cite[Lemma 4.1]{norm:four}, enlarge the span of the finite input by successive applications of the necessary matrices and adjoints. That lemma supplies a common finite-dimensional reducing space containing the orbit. Exact algebraic elimination detects stabilization. No finiteness of a two-relation group is needed. Reduce the physical data across labels and tensor with the entire old label space. For approximate angles reduce only the ideal data and fixed mark. The splittings of the finite targets are algebraic linear systems.

On this reduced space $B$ let the auxiliary projections sum to $\sum_\delta E_\delta=cD$, $c>0$. For the prescribed direct target $\mathsf T\le D$ put $\eta=\mathsf T\xi$. The map and tensor used for transfer are
\[
 Jv=c^{-1/2}(E_\delta v)_\delta\quad(v\in DB),\qquad
 \omega=\sum_{\delta,l} E_\delta e_l\otimes\overline{e_l}^{\,\delta}
 =\sqrt c\sum_m t_m\otimes\overline{Jt_m},
\]
with orthonormal bases of $B,DB$. Positivity gives $E_\delta\le D$ and $J$ is isometric. Transfer a reflection $S$ on $DB$ by $\overline{JSJ^*}$ on the conjugate image, identity elsewhere. Its tensor with $S$ fixes $\omega$. For a group summing to $c_aD_a$ the component of $Jv$ is $\sqrt{c_a/c}\,J_aD_av$, so the separate transfers agree there with global transfer if $S$ commutes with each $D_a$. No finer commutations are needed. Transfer the signed pin for each independent path pattern. The remaining signed pin follows from the triple product, or the unmarked sign already holds on the selected range.

These matrices act on a new index containing a conjugate copy of the whole reduced space, including the old label factor. Old matrices are repeated identically across copies, subject to the exceptional prescription above. Within-setting transfers use identical copies. Global transfers cross only where the preceding checks fixed the data for each old label. Grouped transfers respect their groups. Equality persists along products of nonzero entries.

Let $d$ be the linear functional represented by $\overline{J\eta}/\sqrt c$. Replace the exponential of \cite[Section 6.1]{norm:four} by
\[
 K=\begin{pmatrix}0&d\\-d^*&0\end{pmatrix},\qquad
 W(t)=(I+tK/2)(I-tK/2)^{-1},\quad t\in\Q .
\]
This algebraic unitary has derivative $K$ at zero and preserves the same commutations. In particular a stationary link transferring $2\mathsf T-I$ fixes the representing vector because $\eta\in\mathsf T B$. Conjugate the free factors at the first mark, extended by identity on the original index. The rotated outcome contains $W(t)\omega$ and the second contains $\omega$ in the ideal case. Their difference divided by $t$ tends to $\eta$ on the original copy, with zero added component. In the approximate case first choose nonzero $t$ giving strict slack, then make the defect of the second outcome on $\omega$ smaller than that slack times $|t|$. This uses only finitely many angles approaching the required endpoints. The rotation is arbitrarily small on protected inputs.

\paragraph{Order of the two test approximations.}
Here is the precise order in \cite[Section 7.3]{norm:four}. Before passing to a limit take a finite reduction containing the truncated vector for both old test values, including the entire old label space. On each equal-data group diagonalize the commuting special products together. The geometric pairs on each joint eigenspace have all four sign intersections zero, since scalar signs merely permute the four cases. On the finite reduction the perpendiculars of the requested halves therefore intersect trivially. Split the vector algebraically into the sum of vectors in these halves, before trying to approximate either by outcomes.

First take $E=D=(I+qR_o(x_Q))/2$ and transfer the remaining signed $y_Q$ along the short path. Retain on added layers only the ordinary factors meeting this path and all $M_Q$ factors. This fixes $\omega,d$ before the change of $h$. Choose the small rational rotation parameter first. Undo each old $h$ on the required coordinates of $\omega$, complete to test planes and exchange them with fresh planes matching both $Q$ signs. The reflection error there is at most twice the sine of the fresh angle, so one finite choice per $h$ makes the defect on $\omega$ as small relative to $|t|$ as required. No operator norm estimate on the entire space is needed.

The replacement $M_P$ described above acts on $F$ only on added copies. Its blocks preserve equal new data, commute with every retained special matrix and miss the retained ordinary supports. Choose the common new list to give the requested scalar $y_P$. Substitution cancels the two copies of $\epsilon'_P$ and gives $pR_\delta(x_P)=q\epsilon_Q(h'P(h')^*)^{(0)}\otimes U_Q$. Thus the second outcome approximately fixes $\omega$. Neither old test value changes on the original layer. Regard the enlargement as old, reduce afresh for the other summand and reverse the roles. Impose the first two finite witness vectors as extra neighborhood constraints, with slack smaller than the first remaining tolerance. Adding the approximations now works without asserting trivial intersections in a strong limit.

\paragraph{Coverage of the tests.}
For clarity we specify where the above changes enter the pair list of \cite[Sections 7--8]{norm:four}. Ordinary neighbors target the common link half for compatible signs. At distance two the direct test supplies the first link half and the neighboring tests supply the remaining span. Distant independent patterns target identity. The opposite entrance against a neighbor targets identity, the two entrances use the fixed leg, and a root against its entrance uses the leg half, with the neighboring link tested separately. For a compatible central point at its own root the direct target is $X_{i,s}$, at the entrance the leg half with the neighboring test supplying the central half, and away from the arm identity. Commuting root pairs require both halves. The two test roots use the exceptional change in both directions.

For the noncommuting pair use the plane projections $P_{b,s}$ of \cite[Section 8]{norm:four}. Against $P'_{1t}$ use $P_{0,s},P_{1,s}$ at root $i$ and all four projections at its entrance, targeting $X_{i,s}$ and identity respectively. Against root $j$ the entrance uses $E_b=P_{1-b,t}+P_{b,-t}$ of total sum identity, setting the added $j$ sign to the requested one. For two roots use $P_{b,s}$ and the same reset, targeting $X_{i,s}$, and register the reverse test separately. Only the restriction to these ranges must have small defect. The distinct second-plane lines span $H_1$ blockwise, giving the closed span there by finite truncation. Thus every use of the cited density proof survives the restrictions. Successive changes can start from the new layer.
\end{proof}

\subsubsection{Computing the limit}
Enumerate component and basis-column pairs by $i$. Sum their norm differences truncated at one with weights $2^{-i-1}$. On tuples of self-adjoint contractions this is a complete strong metric. Column limits extend by the common bound and symmetry passes to the limit. The distances between enumerated centers are computable relative to $\alpha$ by the geometric tail bound.

Nonzero means positive norm on some column. For each direct target $D'$ and pair $A,B$ of outcome projections use the tests
\[
 \|D'e_j-Au-Bv\|<2^{-l}
\]
with existential finite rational vectors $u,v$. The target is an explicit polynomial, possibly only one part of the required join. Each successful test yields a rational radius on which it persists. Indeed a radius $r$ controls column $i$ by $2^{i+1}r$ when this is below one. Telescope each product, approximating the intermediate vectors at the center by finite rational vectors and bounding the tails by the uniform operator bounds. This gives arbitrary strict margins effectively.

Starting with the whole space, dovetail over centers and witnesses inside the current open ball for the next test. Lemma~\ref{spectra:dense} ensures success. Choose a positive radius at most $2^{-l-2}$ at stage $l$ whose closed ball stays inside the old ball and the test. The limit is computable columnwise. The closed equations persist and the span tests give all meets by \cite[Section 9]{norm:four}. Every table element is a finite orthogonal sum of atoms by repeatedly splitting off an atom from a nonzero orthomodular remainder. Thus its projection is computable by addition. We have computed an embedding of $M$ satisfying \eqref{spectra:zeros} without computing a general meet.

Indeed a ball of radius below $2^{-i-1}\epsilon$ controls column $i$ to within $\epsilon<1$. Propagate finite column tolerances through products by approximating intermediate vectors by finite vectors and using contractivity on each tail. Strict rational slack thus certifies a closed subball by finitely many inequalities. Dovetail these certificates, never waiting for a test of equality of computable reals.

\subsection{An effective irreducible extension}\label{orig:spectra:6}
We give the argument over both fields, adapting the geometric idea of \cite[Section 6]{spectra:norm}. For the real construction first forget the complex structure of the preceding representation, using the real basis obtained by adjoining the imaginary multiples. This preserves intersections and complements since the original spaces are complex linear. It also preserves our real-coefficient readout. Realification alone would leave a complex structure in the commutant.

\begin{proposition}\label{spectra:extend}
From a named embedding of a finite OML with a proper nonzero element one can compute an embedding of its horizontal sum with $\mathcal B_4$ having scalar commutant. The restriction is a countable amplification in fixed coordinates.
\end{proposition}
\begin{proof}
Amplify first so that every proper nonzero image has infinite dimension and codimension. Fix one such projection $P$. Split the standard basis into four infinite parts with spans $F_j$ and seek a unitary (orthogonal in the real case) $U$. Write $Q_j=UP_{F_j}U^*$. For every proper nonzero old image $V$ and every proper nonempty sum $F$ of the four parts require $V\cap UF=0$. By taking complements these tests also give full cross joins. We further require $P,Q_1,\ldots,Q_4$ to have scalar commutant.

\paragraph{Density.}
For one intersection condition take a finite list of input vectors specifying a strong neighborhood of $U_0$. Fit their components along $F,F^\perp$ into two blocks of equal finite dimension $m$, and the corresponding components of their images along $V,V^\perp$ into two such target blocks. Extend the prescribed partial isometry to an isometry between the two $2m$-spaces. Perturb so that the compression from the first source block to the second target block is invertible. The determinant is nonzero at a block exchange, and real analytic on each component. In the real case reversing one column gives an example on the other component. Thus the perturbation can be arbitrarily small. Match the remainders crosswise.

For the commutant use instead $F_1\oplus F_2$ and $\pSevenOran P$ as first sides. Perturb to make the first-to-first compression have distinct singular values strictly between zero and one. The determinant tests at zero and one and the discriminant are simultaneously nonzero on a direct sum of rotations through distinct acute angles, again in both real components by a column sign change. Complete the remainders by further rotations with all angles distinct from one another and the old ones. With $Q=Q_1+Q_2$, the compression $QPQ$ on $QH$ now has a complete basis of simple eigenlines. Each unit eigenvector $v$ together with $Pv$ spans its principal plane, and these planes exhaust $H$ by the singular value decomposition and the chosen completion. An operator commuting with $P,Q$ must act by a scalar on each plane.

Perturb inside $QH$ alone to make all off-diagonal entries of $Q_1$ nonzero in this basis. For one pair enlarge a finite subspace to contain the pair and a unit vector from each of $Q_1H,Q_2H$. A rotation taking the latter vectors to the normalized sum and difference of the pair gives a nonzero entry (equivalently use the inverse change of basis). A sign change on an initial vector in $Q_1H$ handles the other real component. Real analyticity gives density near identity, also starting at any splitting. The countable intersection of these open dense conditions is dense by Baire. Commuting with $Q_1$ now equates all plane scalars.

\paragraph{Finding the perturbation.}
Use the sum of the column metrics for $U,U^*$. It is complete since simultaneous strong limits are inverse isometries. Finite-coordinate algebraic unitaries are effectively dense. Truncate finitely many basis images, approximate by rational vectors, orthonormalize and complete on a finite block. To meet inverse tests include the corresponding inverse images at the desired unitary among the forward tests. Intersection zero is density of $V^\perp+UF^\perp$, tested as in the preceding section.

For the remaining tests fix a potential witness of nonscalarity, an off-diagonal entry or difference of two diagonal entries of absolute value at least $1/k$, $k\ge1$. Search for the impossibility of a commuting contraction $X$ with this witness. In the compact product of entry intervals or complex squares impose contractivity of every initial finite compression. This suffices since the matrix then defines a bounded form on finite vectors. For each $R=P,Q_j$ require
\[
 \langle XRe_i,e_l\rangle-\langle Xe_i,Re_l\rangle=0.
\]
Approximate the two $R$ columns by rational vectors. For contractions the error is bounded by the sum of the column errors. Impose the closed inequality bounding the absolute value of the approximate expression by twice this error budget, at every positive dyadic precision. The intersection imposes exact commutation. Include the fixed witness inequality. Emptiness is equivalent by compactness to finite infeasibility, decidable for each finite system by real closed field elimination, squaring absolute values. The spare error budget allows movement of the columns by the original budget while preserving exclusion of actual solutions. The product estimates above thus give a positive ball around a successful center. This is an effective open test for each witness. Scaling covers all nonscalar operators.

All these tests are dense by the constructions above. The nested ball search now computes $U$ relative to the input. Boolean sums use ordinary addition and the cross tests give precisely the horizontal sum rules.
\end{proof}

\subsubsection{The upper bound for arbitrary tables}
For each task form a tree of column names with auxiliary finite records. Require consistency of successive rational approximations by all pairwise bounds $2^{-k}+2^{-l}$ at precisions $k,l$. The limits then satisfy the advertised errors. Impose contraction on rational finite vectors, symmetry, idempotence, bounds, complement and order ($P\le Q$ means $QP=P$). These closed conditions have finitely detectable strict violations, using the contraction bounds for products on candidate names. Require distinct images to differ on some column by a positive rational margin. For $c=a\wedge b$ require in addition that every $(I-P_c)e_j$ be approximable to every strict dyadic tolerance by sums from the two complementary ranges. Together with order this is exactly the meet equation, and joins follow by duality.

For scalar commutant add the preceding exclusion tests for all images together. For irreducibility restrict the candidate $X$ to self-adjoint contractions by closed entry equations. A nonscalar self-adjoint commutant element has a nontrivial spectral projection, also over the reals, and a reducing projection itself gives such an element. This explains the distinction between the two trees.

For every open test record a finite accepting computation including oracle queries and answers. Check agreement with the name as its entries arrive. Every failure is eventually detected, including malformed finite records. At length $m$ reject only violations detected within $m$ steps on available data, retaining all earlier checks. This is a computable tree uniform in the table. From a genuine name one can search for every record afresh, and from a path simply discard the records. This proves the converse of Theorem~\ref{spectra:degree}.

\subsection{Prescribing the nonzero tree and the measure}\label{orig:spectra:7}
In every embedding the polynomial columns are computable from the given name. Dovetail positive norm tests on all columns to enumerate $S=\{s:q_s\ne0\}$. The strong orthogonal sums of Lemma~\ref{spectra:branch} make $S$ pruned, and starting at the root we can repeatedly wait for a child, consulting the entire enumeration including past entries. Conversely the construction through Proposition~\ref{spectra:extend} realizes a single given branch by \eqref{spectra:zeros}. This completes Theorem~\ref{spectra:degree}.

Given an enumeration of any nonempty pruned subtree, compute a branch through each listed node by the same child search, using the root at idle stages. Take the orthogonal direct sum of the corresponding $M$ representations, identified with the standard space by pairing indices. Meets and complements act coordinatewise. The nonzero tree is precisely the union of the prefix sets, hence the given subtree. Realify if desired and apply Proposition~\ref{spectra:extend}. Amplification preserves all polynomial zeros. In particular a subtree is realizable relative to an oracle exactly when enumerable relative to it.

To compute a direct-sum column only its own summand is needed. Index summands by enumeration stages, with repetitions and the empty prefix as default. Each child search terminates by pruning, even if no bound on the delay is given.

\subsubsection{A continuous field with a marked vector}
If $q_\varnothing e=e$, orthogonal summation gives $p_\varnothing=1$ and $p_s=\sum_a p_{s\pSevenOcat a}$ for $p_s=\|q_se\|^2$. The consistent finite distributions give a unique Borel probability by the extension theorem for countable products. The countably many excluded cylinders are null. These numbers are uniformly computable from the embedding.

Conversely fix one deterministic implementation of the branch construction through the $M$ stage, realifying here if necessary. Normalize a nonzero root column found by search and conjugate to send it to $e$. For this and later changes of basis use the following procedure. Starting with the designated unit vector, process a dense list with each entry revisited at arbitrarily small tolerances $\delta$. Race the tests that the distance to the current span is less than $\delta$ or greater than $\delta/2$. In the second case append the normalized residual. This gives a complete orthonormal basis without deciding equality to zero. Compute expansions by comparing partial squared sums to the known squared norm. Thus both directions of the change of basis are computable.

Write $P_x(\alpha)$ for the resulting projections. Each requested column approximation uses finitely many digits of $\alpha$, which has just one input name. At arbitrarily fine precisions the same output therefore works on a neighborhood in $[T]$. The field is strongly continuous, in particular measurable, even though choices inside the algorithm need not be canonical.

\subsubsection{Computing the direct integral}
Given the cylinder values of a probability $p$ on $[T]$, act pointwise on $L^2([T],p;H)$. The action on simple functions is measurable by strong continuity and extends by contraction. Range membership is almost everywhere fixation, giving binary meets and complements pointwise. For each nonzero element the sets where a particular basis column is nonzero cover the base as the column varies. Some such set has positive measure. The same argument on a difference separates distinct elements. By \eqref{spectra:zeros}, $q_s$ equals the root on $[s]$ and vanishes elsewhere. The constant vector $e$ therefore gives precisely $p_s$, and $q_s\ne0$ exactly for $p_s>0$.

Use finite rational combinations of $\mathbf1_{[s]}e_i$ as a dense list. Cylinder intersections compute all inner products, even for redundant or null vectors. Density follows since the cylinders generate the Borel sets and the constant coordinate vectors span the fiber. To compute a constant column to accuracy $2\delta$, enumerate finite successful branch computations of accuracy less than $\delta$, expanding sparse answers to all consistent prefixes through the largest query. Each recorded value is valid on all branches in that cylinder. No extendibility decision is required. These cylinders cover $[T]$. Search for a finite union of measure greater than $1-\delta^2$, deleting contained cylinders and using the value for the broader cylinder. The resulting disjoint list permits the strict measure test from cylinder names. Use zero on the remainder. The squared error is at most $\delta^2+\delta^2$ by contraction. Restriction to another cylinder does not increase it. Thus the action on the whole dense list is computable.

Apply the basis procedure starting with the constant $e$. Constants already give infinite dimension. Transport to standard coordinates and keep $e$ in the first copy under amplification. Proposition~\ref{spectra:extend} preserves the marked values, proving Theorem~\ref{spectra:distribution}. The procedure works relative to any oracle computing the cylinder array and does not require a computable point chosen from every positive cylinder in advance.

\paragraph{Information in the images.}
If a binary oracle $X$ computes a branch, choose the scalar-commutant realization and a fixed proper nonzero old element. Its range and kernel are infinite after amplification. Orthonormalize projected dense lists on both sides by the same procedure. Conjugate so that precisely $e_{2j+X(j)}$ of each consecutive pair belongs to the range and the other belongs to the kernel. Every valid name recovers $X$ with column error $1/4$, and one such name is computable in $X$. Global conjugation leaves the nonzero tree unchanged. This assertion need not preserve a prescribed vector state.

\subsection{Uniform finite input}\label{spectra:uniform}\label{orig:spectra:8}
Let $\pSevenOPath$ take a natural number program enumerating forbidden cylinders, promised to leave a branch, and return one such branch. This is a discrete input, unlike the arbitrary infinite negative descriptions for closed choice in \cite{spectra:choice}. Strong Weihrauch reduction requires computable preprocessing and a computable postprocessor which receives only the answer.

\begin{corollary}
Each of the three finite-table tasks of Theorem~\ref{spectra:degree}, promised to admit the requested kind of answer, is strongly Weihrauch equivalent to $\pSevenOPath$. The lower bounds hold under all the simultaneous table restrictions there.
\end{corollary}
\begin{proof}
The upper construction places the tuple length at the beginning of the path and the names at fixed interleaved locations, so extraction needs no table. For the reverse direction compute the bounded test tree of Section~\ref{spectra:machine} for each index through the given $n$. For each in order append at least one Boolean summand to $M$, continuing until the size exceeds all preceding sizes. Each adds fourteen elements. The tree used for each program is obtained directly by its bounded simulation, including when it rejects every branch. The construction terminates even for negative instances. The horizontal sum argument of \cite[Lemma 10.1]{norm:four} still applies, and orthogonal families of atoms lie within summands. Repeated application of Proposition~\ref{spectra:extend} gives the stronger outputs on positive instances. The output length recovers $n$ by recomputation. Restrict to the original numbered part and extract a branch.
\end{proof}

Taking a computable tree with paths but no hyperarithmetic path (the Kleene tree construction, see also \cite{spectra:choice}) yields a single finite representable table with no hyperarithmetic embedding name. The obstruction applies even to unrestricted embeddings on the specified space.

\subsection{One fixed table}\label{spectra:universal}\label{orig:spectra:9}
Take $T_0$ full and $T_{n+1}$ the bounded test tree for program $n$. Apply Theorem~\ref{spectra:degree} once to
\[
 T_*=\{\varnothing\}\cup\{\langle n\rangle\pSevenOcat s:s\in T_n\}.
\]
The resulting $L_*$ has a computable scalar-commutant embedding via the zero component. For each $n$ its embeddings subject to $q_{\langle n\rangle}\ne0$ have exactly the Medvedev degree of $[T_n]$. Start the child search at that node, or prepend $n$ to a branch and realize it. The same holds with $q_{\langle n\rangle}e=e$ by the marked construction. These statements include the irreducible and scalar-commutant variants. Uniformly with $n$ available in decoding this gives ordinary Weihrauch equivalence to the indexed path problem. The varying input specifies which polynomial is required. Feasibility is lightface $\pSevenOSig$-complete by the recursive tree normal form for analytic sets. Thus even on this computably solvable table one fixed extra polynomial can exclude every hyperarithmetic name. The condition is on operator products, not a word equation of the OML.

\begin{theorem}
In each of the three embedding spaces of $L_*$, the set of embeddings whose support meets
\[
 C=\{\alpha\in[T_*]:\alpha(0)=0,\ \alpha(i)>0\text{ for all }i>0\}
\]
is boldface analytic-complete under continuous reductions from zero-dimensional Polish spaces (in particular Baire space), hence non-Borel.
\end{theorem}

Zero-dimensional here refers to a clopen basis in the source topology, as in the tree completeness convention of \cite{criterion:Kechris}. The Hilbert space remains nonzero. The rooted trees form a closed subspace of the binary product indexed by finite strings.
\begin{proof}
Support means $[S]$ for the nonzero tree. It is also the support of the cylinder probability obtained by summing $\|q_se_j\|^2$ with weights $2^{-j-1}$ and normalizing at the root. No nonzero intersection along an infinite branch is required. The embedding spaces are $G_\delta$ in the finite product of self-adjoint contraction balls by the closed and open tests above. Each polynomial nonvanishing condition is open. Existence of a point in the closed set $C$ satisfying all prefix tests is therefore analytic.

From a rooted tree $D$ in characteristic function coordinates enumerate all prefixes of
\[
 \langle0\rangle\pSevenOcat(s+1)\pSevenOcat 0^\infty,\qquad s\in D,
\]
adding one coordinatewise. This is a nonempty pruned tree. Use the subtree construction with scalar commutant. With deterministic choices every requested approximation depends on finitely many membership answers, giving continuity into the actual strong topology. A branch of $D$ yields a point of $C$ in the support. Conversely every positive tail prefix of such a point must come from a node of $D$ before the zero padding. Subtracting one gives a branch. Ill-foundedness of rooted trees is analytic-complete \cite[Theorem 27.1]{criterion:Kechris}. This proves the claim in all three spaces.
\end{proof}

Meeting $C$ is distinct from assigning it positive measure. The padded paths alone can carry a probability of full support on the constructed tree by giving each positive weight. For a fixed old embedding code in transitive models of ZFC the predicate is absolute. The finite-column tests are arithmetic in the code, and restricting its nonzero tree to the allowed digits of $C$ gives an old tree. A branch remains a branch and a well-founded tree retains an ordinal rank in an outer model. This says nothing about the absence of new embedding codes.

\paragraph{Verification scope.}
Formal verification of the main theorems and of this paper as a whole is incomplete.
\section{Geometric recognition and the limits of finite certificates}\label{sec:obstructions}
The positive constructions of Section~\ref{sec:construct} exploit exact control of intersections and closed joins. We collect here results that refine those mechanisms or separate them from insufficient local tests. Many are deliberately stated for proper subclasses of OMLs.

\subsection{Graph lattices and positive charts}
For a simple graph $G=(V,E)$ having no triangles or four-cycles, attach to each edge $\{u,v\}$ a private third atom $b_e$ and form the corresponding three-atom Boolean blocks. Isolated vertices contribute complementary pairs. This is the class in \cite[Theorem 1.1]{D25136424}: the graph lattice has a strong representation of density at most $\max(\aleph_0,|V|)$, and a representation of density at most an infinite $\kappa$ requires $|V|\le\kappa^{\aleph_0}$. When the vertex space is second-countable, zero-dimensional, locally compact metrizable and adjacency is closed, a separable representation can be chosen with strongly continuous vertex projections. The result treats arbitrary vertex cardinalities and explicit topological presentations; the private-atom hypothesis cannot be dropped. For a graph $R$ on $Z$, its once-subdivided private-edge graph lattice has a separable strong representation exactly if $|Z|\le2^{\aleph_0}$ and the ordered-pair adjacency relation can be written as
\[
R=\bigcup_{n<\omega}\bigcap_{m<\omega}(Z^2\setminus(U_{nm}\times V_{nm}))
\]
for arbitrary subsets $U_{nm}, V_{nm}\subseteq Z$. One separable subdivision lattice contains all satisfying this test, and the stated locally compact graph construction supplies a single universal graph for input vertex size at most $\aleph_1$. These are separate cardinal and descriptive conditions. It does not thereby characterize arbitrary finite or countable Greechie diagrams.

For arbitrary pure triadic full tables, the budgeted atomic Gram tests of \cite[Theorem 2.1]{D25372990} retain all block decompositions and exact joins between nonadjacent atoms (a common-neighbour case has its prescribed coatom as join, and the far case has join one). In particular these are not merely partial-diagram consistency conditions. The 92-element Tutte--Coxeter example \cite[Theorem 1.1]{D25254368} has a strong representation over either field, necessarily infinite-dimensional, with the indicated far sums dense and proper. Other exact non-private constructions use reciprocal operators and controlled copies \cite{D25344603,D25375494,D25385590,D25386624}. Relative ear extensions and pinned chart modifications \cite{D25367923,D25368035,D25368330,D25383666,D25402858,D25402816} supply scoped positive extension theorems and distinguish failure of a particular chart from abstract nonrepresentability.

Theorem 1 and Theorem 3 of \cite{D25535827} exhibit continuous strong charts of closed perfect matchings on countable zero-dimensional Polish spaces while locally compact graph models may require arbitrarily large finite maximum degree. A single countable example requires unbounded degree in the stipulated type of target. Thus a graph-topological obstruction to a particular representation method need not be an obstruction to the OML's strong Hilbert representability.

\subsection{Scalar forms, gluing, and actual ranges}
The scalar embedding criterion in Section~\ref{sec:countable} is complemented by \cite[Theorem 8]{D25534409}: a positive-definite symmetric bilinear space over ordered $\mathbb Q(t)$ with an infinite orthonormal family has its finite/cofinite lattice embeddable into a $\sigma$-complete OML if and only if a real field embedding is positive on every nonzero squared norm. In the positive case it strongly embeds in a real and a complex Hilbert lattice. In the negative case every orthogonal representation into a $\sigma$-complete OML vanishes on the finite-dimensional subspaces. The proof does not require a global diagonalization. It is a restricted scalar criterion, not an arbitrary analogue of Soler's theorem.

For two supplied separable real Hilbert witnesses with output vectors $x_i,x_j$, an exact shared-projection gluing criterion is
\[
\langle x_i,w_i x_i\rangle=\langle x_j,w_j x_j\rangle
\quad\text{for every shared projection word }w.
\]
Theorem 1 of \cite{D25566167} proves sufficiency as well as necessity for the stipulated gluing problem, describes all cross-Gram matrices through intertwiners on the orthogonal reducing complements, and obtains the largest rank by using the zero contraction. In contrast, Theorem 1 of \cite{D25534206} exhibits two supplied strong charts of a fourteen-element horizontal sum agreeing on a far pair and its $MO_2$. Their twenty-two-element labelled amalgam is an abstract OML, but no unitary in the shared projection commutant makes the supplied charts a common strong realization. Every eigenspace of the squared-cosine operator has infinite multiplicity. Halmos's two-subspace analysis \cite{degrees:halmos} explains the spectral invariant used here but does not remove the obstruction for larger charts. The stronger quasivariety amalgamation obstruction for a specified span is separate \cite{D25266458}.

Exact range inclusion is subtler than containment in a closed range. For every finite number of receivers $m\ge3$ and countable scalar test field, \cite[Theorem 1.1]{D25552292} constructs two strong charts on one separable space with identical receivers and numerator. Every proper nonempty marginal actual range agrees and admits lifting; the full actual range contains the numerator in one chart but not in the other. The same pair agrees on every finite qualitative test in the specified projection language, including unbounded finite nesting. It follows that no criterion based only on those qualitative observations can decide the stipulated full actual-range lifting question. This does not prove that all possible representation tests fail.

\subsection{Effective budgets, bounded-variable obstructions, and moment tests}
From \cite[Theorem 1 and Corollary 1]{D25535979}, for finite pure height-three tables the existence of an admissible total computable atomic budget is equivalent to existence of a strong chart named by a hyperimmune-free oracle. Given an admissible computable budget and any countable family of noncomputable sets, one may choose a chart name computing none. This is an existence refinement of the Gram reconstruction; it does not establish an unrestricted computable budget or selector.

The critical family \cite{D25256527} gives simple pure height-three tables defeating bounded-variable tests even though the relevant smaller generated sublattices admit Hilbert representations. Seven- and nine-variable Horn conditions and an eleven-variable incidence certificate in \cite{D25406321} are explicit sound negative tests on validated pure height-three tables. The seven-variable rule detects a named McKay example which passes the specified two-valued-state and 3OA/4OA tests. They are not a complete bounded-arity recognition theory. The gram-balancing finite-dimensional condition of \cite[Theorem 1]{D25548265} gives a dimension bound for certain three-layer terms; two nonorthogonal rows may already force infinite-dimensional witnesses. Hence finite-dimensional tests must retain their structural hypotheses.

Projection moments and order of sums provide useful relaxations, but positivity of finitely many local tests is not exact representation. The related Problem 8 result \cite{D25557368} provides explicit finite-moment obstructions in the weak OMP setting. It must not be treated as an identical theorem about strong all-operation embeddings. Further exact state, range and norm criteria for the indicated marked models appear in \cite{D25266409,D25266456,D25266405,D25256510,D24890033,D25370766,D25373984,D25383718,D25372680,D25372101,D25378915,D25377255,D25382330,D25384979,D25379814,D25398899,D25399450,D25399763,D25399703,D25399911}; each needs its own stated restrictions.

\section{Preservation, quotients, and set-theoretic reflection}\label{sec:permanence}
The recognition criteria in Sections~\ref{sec:recognition} and \ref{sec:norm} distinguish global representation from countable consistency. The following results locate the obstruction under lattice constructions. We state the precise endpoints relevant to the programme, citing the original proofs rather than duplicating long set-theoretic arguments.

\subsection{Projection-lattice quotients}
Let $M$ be a complex von Neumann algebra and $J$ the zero class of a congruence of $P(M)$ for the finitary lattice operations. Split $M$ into its maximal abelian and type $I_2$ central summands and their complement $M_{\mathrm h}$. The quotient is strongly representable if and only if each projection outside $J$ on $M_{\mathrm h}$ has positive value under a state vanishing on $J$ that is countably additive on orthogonal projections \cite[Theorem 1.1]{D25134274}. The same paper gives the separate density and finite-dimension tests: its bounded state condition on $M_{\mathrm h}$, condition (B) on the abelian part, and (B) plus (R) on the type $I_2$ part. These distinguish unrestricted representability from a representation of a specified size. Bunce and Wright's extension of bounded additive projection measures \cite{BW94} and Hamhalter's Jordan-map results \cite{Ham15} explain the need to exclude type $I_2$ in operator reconstruction. Countable additivity is not a convention in the definition of strong embedding; it must be obtained from the hypotheses.

For $M=B(H)$ the rank cuts give the quotient order in terms of the dimension of $p\ominus(p\cap q)$; the cofinality of the cut determines which joins exist and are preserved. These statements and the specified rank, density, and generalized Calkin comparisons are proved in \cite{D25134274}. They do not authorize replacing an arbitrary OML congruence by an arbitrary norm-closed ideal.

\subsection{Reduced products and reflection}
For a proper filter $F$ on $I$, write $\operatorname{Sep}(F)$ when every $F$-positive subset has positive mass under some countably additive probability on $\mathcal P(I)$ assigning one to every member of $F$.
The exact reduced-product criterion \cite[Theorem 1.1]{D25134666} says that this is equivalent to preservation of Hilbert representability for every family of representable OMLs under the reduced product modulo $F$. A single fixed countably infinite three-generated base OML tests the criterion, and fewer than three generators do not suffice in that uniform test. The density bound and the maximal representable quotient are governed by the same family of probabilities. The cocountable-filter example on $\omega_1$ shows that even separability of every countable subortholattice does not imply global representability. This complements the projective local/global counterexample in Section~\ref{sec:countable}.

Fine additive probabilities characterize the corresponding reflection principles \cite{D25134666,D25135898}. For specified uncountable cardinal parameters, the latter article proves equivalent regular-cardinal tests, compression at successors and a filter extension form, as well as its stated relative consistency separations. The cardinal assumptions are essential; no unrestricted reflection property is asserted in ZFC.

\subsection{A tree-coded horizontal sum and infinitary logic}
A separate obstruction comes from a tree $T$ (its predecessors form chains). Let $\mathcal A(T)$ be the finite antichains of $T$, including the empty antichain; let $B(T)$ be the Boolean subalgebra of $\mathcal P(\mathcal A(T))$ generated by $p_t=\{A:t\in A\}$, and let $D(T)=B(T)\boxplus B(T)$, identifying only the bounds. The criterion of \cite{D25133906} is exact:
\[
D(T)\text{ embeds at density }\le\kappa
\iff T\text{ is special and } |T|\le\kappa^{\aleph_0}
\]
for any infinite $\kappa$. Here special means that the tree is the union of countably many antichains. The proof uses the horizontal-sum probability condition and the finite-antichain presentation. This yields two OMLs of cardinality $\aleph_1$ with the same $L_{\infty,\omega_1}$ theory, only one of which embeds in any Hilbert lattice (the positive one is separably representable). In the generalized Baire coding on $\omega_1$, unrestricted and separable embeddability are non-Borel in ZFC and analytic-complete under $V=L$. The same source gives a parameter-free particular table whose embeddability is independent of ZFC, assuming its consistency. The independence is about that table, not the whole open-ended question of Problem 7. Only the tree density criterion is covered by the associated formal supplement.

\subsection{Forcing and descent}
Descent means that representability in a forcing extension under a specified condition implies the existence of a ground-model representation, not that the same forced representation belongs to the ground model. For a Boolean algebra of forcing below that condition, the unrestricted descent criterion in \cite[Theorem 1.1]{D25135686} is existence of a countably additive probability on the algebra. The separable-target criterion also imposes the stipulated restriction on collapse/injection of the ground-model continuum successor and asks for separable metric density of probabilities on the relevant subalgebras. The bounded-density theorem uses labelled name pseudometrics. This is not merely absoluteness of a countable sequence of projection equations. The regular-cardinal reflection argument \cite{D25135898} treats the additional additivity thresholds explicitly.

\section{Comparative conclusions and remaining questions}\label{sec:conclusion}
As a consolidated programme, the results provide a general necessary and sufficient criterion for strong embedding, a countable analytic norm recognition criterion, constructive classes, sharp decision complexity on finite full tables at height four, and effective classifications of witness selection. The characterization by coherent bounds is not an algorithm, nor is analytic completeness an identification of all individual negative instances. The computational scope of the finite-table reductions should be measured against the different input formats in \cite{HZ,Herrmann22,criterion:Fritz,Slofstra}. The use of closed choice in Sections~\ref{sec:choice}--\ref{sec:spectra} is likewise distinct from the existence results.

The published discrete criterion \cite{D25132370} was registered on 12 December 2026, 17:33:09 UTC; the complete finite height-four undecidability paper \cite{D25133164} was registered on the same day at 18:09:23 UTC. The separate simple-height-four analytic-completeness theorem \cite{D25139729} was registered on 13 December, 00:56:06 UTC. The revised criterion \cite{D25403273} and the proof revision \cite{D25407202} precede Sun's 21 December preprint \cite{Sun21}. The latter also discusses strong embeddability by word moments and decay, private-atom representation, and countable analytic completeness in its specified setting. The shared conclusions and their different proofs should be compared without equating the hypotheses or asserting priority beyond these verified records.

Sun's 23 December preprint \cite{Sun23} states that strong embeddability is $\Pi^0_1$-complete on a specified class of finite simple nonmodular height-three OMLs (Theorem 1.2). It uses a potentially missing join and an approximate common-kernel test, and also treats weak embeddability, its particular height-four class, and an arbitrary computable finite-test cutoff. It cites the author's Problem 8 finite-moment work. The main height-four analytic-completeness theorem here is different in height and complexity strength; it does not subsume the height-three construction. That new paper's proofs have not been independently verified here. Analytic completeness of the unrestricted finite pure height-three recognition problem is not established by either comparison. The precise finite full-table height-three classification remains a separate frontier.

\subsection{Verification and provenance}
This article integrates six main proof streams: the published discrete criterion and simple height-four construction, and four internally reviewed author working manuscripts on three-generated planes, transfinite norms, strong Weihrauch choice, and Medvedev degrees. Their mathematical arguments are retained in the corresponding thematic sections; shared definitions, motivation, numbering and bibliography are consolidated. Auxiliary published structural, computational and set-theoretic results are stated with their source citations, not claimed to be proved anew here. In particular the four archived working drafts are not claimed to have an established public DOI for these exact versions. Their exact frozen source and recorded internal reviews were checked. Their separate formal verification supplements cover only the stated portions; neither complete formalization nor an external peer review of this integrated version is claimed. Cross-references to numbered sections of separately cited source manuscripts refer to their own versions.

\section*{Source concordance}
\addcontentsline{toc}{section}{Source concordance}
\begin{tabular}{@{}p{.38\textwidth}p{.5\textwidth}@{}}
\toprule
Integrated proof stream & Original publication or working version\\\midrule
Discrete rows, fields, horizontal sums and block trees & \cite{D25132370} (original proof source); \cite{D25403273} (revised record)\\
Simple height-four full tables & \cite{D25139729} (original proof source); \cite{D25383668} (revised record)\\
Three-generated planes & Author working draft 4, incorporated in Sec.~\ref{sec:planes}\\
Transfinite norm calculus & Author working draft 3, incorporated in Secs.~\ref{sec:norm}, \ref{sec:fixed}\\
Uniform embedding choice & Author working draft 2, incorporated in Sec.~\ref{sec:choice}\\
Finite embedding degrees & Author working draft 2, incorporated in Sec.~\ref{sec:spectra}\\\bottomrule
\end{tabular}

\end{document}